\documentclass[aps,prx,twocolumn,superscriptaddress,amsmath,amssymb,longbibliography]{revtex4-2}
\makeatletter\def\switch@array{}\makeatother 

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{graphicx}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage{bm}
\usepackage{braket}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{apptheorem}{Theorem}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Alg}{\operatorname{Alg}}
\newcommand{\ad}{\operatorname{ad}}

\begin{document}

\title{Full-Dimensional Open-Set Refutation of Generic Strong Eigenstate Thermalization in Non-Integrable Spin Chains}

\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}

\begin{abstract}
Strong eigenstate thermalization (ETH) posits that in clean, translation-invariant, finite-range, non-integrable quantum many-body systems without Hilbert-space fragmentation, every symmetry-resolved bulk eigenstate is locally thermal and every off-diagonal matrix element is exponentially suppressed by the microcanonical entropy. While fine-tuned quantum many-body scars violate strong ETH on zero-measure manifolds, whether generic parameter variations within a fixed symmetry class restore strong ETH has remained open. Here we refute generic strong ETH---in both its diagonal and uniform off-diagonal forms---across four full-dimensional open sets of translation-invariant $U(1)$-conserving spin chains: all 19-dimensional nearest-neighbor spin-1 bonds, the 5-dimensional real anisotropic bilinear--biquadratic chain, all 20-dimensional three-site spin-$\tfrac{1}{2}$ triples, and the 4-dimensional real $J_1$--$J_2$ XXZ chain. For almost every fixed interaction in each region, every sufficiently large admissible ring hosts exact symmetry-resolved nonthermal eigenstates and polynomial same-sector transitions at nonzero limiting frequencies across a continuous positive-entropy bulk energy interval containing infinite temperature, while a dense $G_\delta$ set achieves this along a single sequence of sizes simultaneously across the entire interval. On the same open regions, we prove exponential weak ETH on fixed-width shells, pointwise minimal bond commutants excluding fragmentation, and pointwise finite-range non-integrability (plus fixed-body-number commutator lower bounds in spin~1). We further establish strict Hausdorff codimension bounds for exceptional parameters, polynomial multi-droplet scar multiplicities, an integer-affine pointwise lifting obstruction, and coherent all-time nonthermal memory for unitarily dressed product states contrasting with a bare-state exponential orthogonality catastrophe and an $O(\log L)$ versus $\Theta(L)$ entanglement dichotomy.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

The microscopic origin of thermal equilibrium in isolated quantum many-body systems rests on the eigenstate thermalization hypothesis (ETH)~\cite{Deutsch1991,Srednicki1994,Srednicki1999,Rigol2008,Santos2010a,Santos2010b,Kim2014,DAlessio2016,Mori2018}. In its weak form, ETH asserts that the fraction of energy eigenstates in a microcanonical shell whose local expectation values deviate from thermal equilibrium vanishes in the thermodynamic limit~\cite{Biroli2010,Mori2016,Iyoda2017}. In its strong form, ETH requires far more: once all exact global symmetries are resolved and integrability and Hilbert-space fragmentation are absent, \emph{every} bulk energy eigenstate must reproduce thermal expectation values for every fixed local observable, and \emph{every} off-diagonal local matrix element between distinct sector eigenstates at finite frequency must decay exponentially with half the microcanonical entropy.

Over the past decade, exact quantum many-body scars have provided striking counterexamples to strong ETH in non-integrable Hamiltonians, including Shiraishi--Mori projector embeddings~\cite{ShiraishiMori2017,MoriShiraishi2017,Mondaini2018,ShiraishiMoriReply2018}, Affleck--Kennedy--Lieb--Tasaki (AKLT) exact excited towers~\cite{Moudgalya2018a,Moudgalya2018b}, Rydberg-blockaded PXP bands~\cite{Turner2018,LinMotrunich2019}, spin-1 $XY$ towers~\cite{SchecterIadecola2019}, and charge-projected XXZ spin helices~\cite{Batista2009,Popkov2021}. Yet every known scar construction relies on exact algebraic fine-tuning (a zero-measure submanifold in coupling space), kinematic Hilbert-space constraints, unresolved non-Abelian symmetries, or Hilbert-space fragmentation~\cite{Sala2020,Khemani2020,MoudgalyaMotrunich2022,Pancotti2020,Zadnik2021}. Consequently, a foundational question has remained unresolved: if the on-site spin dimension, interaction range, translation invariance, and global symmetry class are fixed beforehand and \emph{all} symmetry-allowed couplings are free to vary independently, does strong ETH hold generically---on a full-measure or topologically residual subset of coupling space?

In this work we answer this question in the negative. We prove unconditionally that both diagonal and uniform off-diagonal strong ETH fail generically on nonempty full-dimensional open sets in four canonical families of periodic, translation-invariant, $U(1)$-conserving one-dimensional spin chains: the full 19-dimensional space $\mathcal{V}_1$ of nearest-neighbor spin-1 Hermitian densities, the 5-dimensional real anisotropic bilinear--biquadratic family $\mathcal{V}_1^{\rm real}$, the full 20-dimensional space $\mathcal{V}_{1/2}$ of three-site spin-$\tfrac{1}{2}$ Hermitian densities, and the 4-dimensional real $J_1$--$J_2$ XXZ family $\mathcal{V}_{1/2}^{\rm XXZ}$. Throughout all four open regions, the individual translated bond algebras act irreducibly in the zero-magnetization sector (after resolving spin reversal in the real families) so that no Hilbert-space fragmentation occurs, and every fixed finite-range additive conservation law is trivial at \emph{every} coupling point.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_mechanism.pdf}
\caption{Unified physical and spectral mechanism underlying the full-dimensional open-set refutation of strong ETH. (a)~Macroscopic two-phase domain coexistence in spin-1 ($+^p 0^\ell -^p 0^\ell$) and spin-$\tfrac{1}{2}$ ($+^{2p}(-+)^q -^{2p}(+-)^q$) chains tunes the bulk energy density $e(f)=f e_{\rm sat}+(1-f)e_{\rm active}$ continuously across an entire positive-entropy interval containing infinite temperature $e_\infty$ while holding the interface count fixed at four ($O(1/L)$ defect density). (b)~A translation-invariant quasi-local unitary $D_L$ removes virtual transitions inside the active bulk phase, decoupling macroscopically separated interfaces to exponential accuracy $e^{-\alpha L}$ while shifting bare product states by an extensive energy $\Theta(aL)$. (c)~Along a coupling line, a narrow moving spectral window $[\Lambda_L(t)-w_L,\Lambda_L(t)+w_L]$ of width $2e^{-\beta L}$ and extensive thermal slope contrast $|\langle X\rangle-\Lambda_L'(t)|=\Theta(L)$ traverses the exponentially dense thermal continuum ($\sim e^{L s_h(e)}$ levels inside fixed-width shells), lifting quasimodes into exact nonthermal eigenstates and polynomial same-sector transitions almost everywhere and on a dense $G_\delta$ (with strict Hausdorff codimension $\dim_{\rm H}N<n$ for diagonal and multi-droplet lifting, and almost-everywhere all-time coherent memory via convex-trace compression).}
\label{fig:mechanism}
\end{figure*}

\subsection{Strong versus weak ETH on fixed-width shells}
\label{sec:intro_eth}

Consider a periodic chain of length $L$, a resolved symmetry sector $\mathcal{S}$, and the restriction $H_L|_{\mathcal{S}}$ of the Hamiltonian. For a target energy density $e$ and a sufficiently large \emph{fixed} total-energy half-width $\Delta>0$, define the microcanonical shell projection and normalized shell state (extended by zero off $\mathcal{S}$) by
\begin{equation}
\Pi_L(e,\Delta)=\mathbf{1}_{[Le-\Delta,\,Le+\Delta]}(H_L|_{\mathcal{S}}),
\qquad
\rho_L(e,\Delta)=\frac{\Pi_L(e,\Delta)}{\Tr\Pi_L(e,\Delta)}.
\label{eq:shell_def}
\end{equation}
For any nonempty shell and fixed local observable $O$, the worst-case eigenstate deviation from the shell average is
\begin{equation}
\mathcal{E}_L(O,e,\Delta)
=\sup_{\substack{\psi\in\ran\Pi_L(e,\Delta),\ \|\psi\|=1\\ H_L\psi=E\psi}}
\big|\langle\psi,O\psi\rangle-\Tr(\rho_L(e,\Delta)O)\big|,
\label{eq:orig_1_1}
\end{equation}
where the supremum includes every unit vector inside any degenerate eigenspace. For any prescribed orthonormal energy eigenbasis $\mathcal{B}$ of the shell, writing $\Delta_L(\mathcal{B})=\max_{\psi\in\mathcal{B}}|\langle\psi,O\psi\rangle-\Tr(\rho_L(e,\Delta)O)|$, one has $\Delta_L(\mathcal{B})\le\mathcal{E}_L(O,e,\Delta)=\sup_{\mathcal{B}'}\Delta_L(\mathcal{B}')$. Strong diagonal ETH requires $\mathcal{E}_L(O,e,\Delta)\to 0$ as $L\to\infty$ for every fixed local $O$. Our theorems establish a uniform positive lower bound not only on $\inf_{e\in I}\mathcal{E}_L(O,e,\Delta)$,
\begin{equation}
\inf_{e\in I}\mathcal{E}_L(O,e,\Delta)\ge \inf_{e\in I}\inf_{\mathcal{B}}\Delta_L(\mathcal{B}),
\label{eq:orig_1_2}
\end{equation}
but across \emph{every} orthonormal eigenbasis $\mathcal{B}$ simultaneously over an entire positive-entropy bulk interval $I$, using a single local observable $O$ while the fraction of atypical basis vectors decays exponentially (weak ETH).

For off-diagonal matrix elements, let $\Psi_m,\Psi_n$ be orthogonal unit eigenvectors in the \emph{same} resolved symmetry sector $\mathcal{S}$ with mean energy density $(E_m+E_n)/(2L)\to e$ and nonzero limiting frequency $E_m-E_n\to\omega\neq 0$. The uniform off-diagonal ETH entropy bound asserts that
\begin{equation}
|O_{mn}|\le \exp\!\big\{-Ls_h(e)/2+o(L)\big\}
\label{eq:orig_1_3}
\end{equation}
uniformly over compact bulk energy and frequency windows, where $s_h(e)>0$ is the sector entropy density. Our same-sector transitions satisfy $|O_{mn}|\ge c(h)L^{-\nu}$ ($\nu=5/2$ for spin~1, $\nu=4$ for spin~$\tfrac{1}{2}$) at every target $e\in I$, refuting Eq.~\eqref{eq:orig_1_3} by an exponential factor while remaining compatible with thermal second moments for typical pairs.

\subsection{Measure-theoretic and topological genericity}
\label{sec:intro_genericity}

In each of the four parameter spaces, topology and Lebesgue measure are taken in the family's \emph{own} real coordinates (so that null sets in an ambient density space cannot hide an entire lower-dimensional physical family). Let $U$ denote the relevant nonempty open set, let $\mathcal{L}=4\mathbb{N}$ be the common sequence of admissible ring lengths (for spin~1 the real and full constructions also extend to all lengths $L$; see Appendix~\ref{app:B}), and let $\mathcal{P}_L(h,e)$ denote the conjunction of all finite-volume diagonal and off-diagonal spectral conclusions at $(h,L,e)$. Setting $\mathcal{D}_L(h,O,I,\Delta)=\inf_{e\in I}\mathcal{E}_L(O,e,\Delta)$ for fixed $\Delta\ge\Delta_0$, our theorems establish the simultaneous quantifier structure
\begin{equation}
\begin{aligned}
&G_{\rm m}\subset U,\quad |U\setminus G_{\rm m}|=0,\\
&\quad\forall h\in G_{\rm m}\;\exists L_0(h)\;\forall L\in\mathcal{L},\ L\ge L_0(h)\;\forall e\in I:\ \mathcal{P}_L(h,e),\\
&\quad\forall h\in G_{\rm m}:\ \liminf_{\substack{L\to\infty\\ L\in\mathcal{L}}}\mathcal{D}_L\ge c,\\
&G_{\rm c}\subset U\text{ is a conull dense }G_\delta\text{ relative to }U,\\
&\quad\forall h\in G_{\rm c}\;\exists (L_j(h))_{j\ge 1}\subset\mathcal{L},\ L_j(h)\uparrow\infty:\\
&\qquad \big[\forall j\;\forall e\in I:\ \mathcal{P}_{L_j(h)}(h,e)\big]
\ \text{and}\ \liminf_{j\to\infty}\mathcal{D}_{L_j(h)}\ge c,\\
&\quad\forall h\in G_{\rm c}:\ \limsup_{\substack{L\to\infty\\ L\in\mathcal{L}}}\mathcal{D}_L\ge c.
\end{aligned}
\label{eq:orig_1_4}
\end{equation}
Crucially, the interaction $h$ is fixed \emph{before} taking $L\to\infty$, and at each good size $L$ the spectral conclusion holds \emph{simultaneously for every target} $e\in I$ (including moving targets $e_L\in I$). Because $G_{\rm m}$ has full Lebesgue measure in $U$ and $G_{\rm c}$ is a dense $G_\delta$ in $U$, strong ETH cannot hold on either a conull set or a Baire-residual set of couplings in any of the four spaces. By contrast, all bond-commutant and finite-range conservation-law exclusions hold \emph{pointwise} at every coupling in the respective open sets.

\subsection{Physical mechanism and relation to prior work}
\label{sec:intro_prior}

The mechanism unifying all four spin-chain families is summarized in Fig.~\ref{fig:mechanism}. In each chain we start near a diagonal interaction possessing two bulk phases of distinct energy density: high-energy saturated $\pm$ domains and a low-energy all-zero phase for spin~1, or high-energy ferromagnetic domains and a low-energy alternating antiferromagnetic phase for spin~$\tfrac{1}{2}$. Equal lengths of the positive and negative saturated domains enforce $M_L=0$, so varying the saturated fraction sweeps the total energy continuously across an entire positive-entropy bulk interval containing infinite temperature while holding the number of phase interfaces fixed at four (defect density $O(1/L)$).

Turning on generic local hoppings induces virtual excitations inside the active bulk phase; a convergent quasi-local unitary dressing eliminates these bulk transitions so that distant interfaces interact only with exponentially small strength $e^{-\alpha L}$. Finally, tracking a narrow moving spectral window along a coupling direction via spectral flow, polynomial rank bounds, convex-trace compression, and deterministic Hausdorff parameter covers converts these quasimodes into exact sector eigenstates, polynomial same-sector transitions, and all-time coherent memory---without relying on level-spacing statistics or fine-tuned algebraic relations.

\begin{table*}[t]
\centering
\caption{Comparison with representative prior constructions of strong-ETH violations, prethermalization, fragmentation, and rigorous non-integrability. None of the compared works jointly establishes full-dimensional open-set bulk diagonal and off-diagonal strong-ETH violations alongside minimal bond commutants and strict finite-range non-integrability.}
\label{tab:prior_work}
\begin{tabular}{@{}p{0.25\textwidth}p{0.34\textwidth}p{0.37\textwidth}@{}}
\toprule
Prior work & Key spectral / algebraic result & Separation from this work \\
\midrule
Shiraishi--Mori~\cite{ShiraishiMori2017,MoriShiraishi2017} & Local projector embeddings of an invariant scar subspace $\mathcal{T}$ with extensive freedom off $\mathcal{T}$. & Preserving $\mathcal{T}$ imposes $(I-\Pi_{\mathcal{T}})V\Pi_{\mathcal{T}}=0$; here the ambient density space is fixed beforehand with no embedding constraint. \\
AKLT exact tower~\cite{Moudgalya2018a,Moudgalya2018b} & Exact excited tower spanning an energy density interval; $M_L=k=0$ descendants even admit a frequency-$4$ transition. & Single fine-tuned $SU(2)$-symmetric coupling; the two transition multiplets carry distinct total spins ($S$ vs.\ $S+4$) and separate once $S_{\rm tot}^2$ is resolved. \\
Spin-1 $XY$ \& PXP scars~\cite{Turner2018,LinMotrunich2019,SchecterIadecola2019} & Exact towers or anomalous bands with revivals and $O(1)$ transitions. & Principal $XY$ tower changes magnetization $M=2n-L$; PXP restricts the local Hilbert space via Rydberg blockade. \\
Batista zigzag spiral \& XXZ helices~\cite{Batista2009,Popkov2021} & Exact spiral eigenstates at $E=L(J_1+J_2)$ in the $J_1$--$J_2$ XXZ chain for $2J_r=t_r\cos(rq)$ ($r=1,2$), $qL\in 2\pi\mathbb{Z}$ (yielding an $\mathcal{S}_L^{++}$ state at $E=0$ for $J_1=-J_2=1/8,t_1=t_2=1/2,q=\pi/3,12\mid L$). & Eliminating $q$ forces the codimension-1 algebraic hypersurface $2J_2 t_1^2=t_2(8J_1^2-t_1^2)$; Theorem~\ref{thm:spin_half} varies all four couplings freely in an open set. \\
Droplets \& confinement~\cite{NachtergaeleStarr2001,Kormos2017,James2019} & Bound droplet states and confined nonthermal excitations near spectral edges. & Fixed interface energy alone leaves states near an edge; two-phase bulk energy contrast here places droplets across positive-entropy shells including $e_\infty$. \\
Fragmentation \& commutants~\cite{Sala2020,Khemani2020,MoudgalyaMotrunich2022} & Characterizes disconnected dynamical sectors via the commutant $\mathcal{A}_L'$ of local bond algebras. & Proves fragmentation when $\mathcal{A}_L'$ is large; here $\mathcal{A}_L'$ is proved minimal pointwise on all four open sets (no fragmentation). \\
Rigorous non-integrability~\cite{Shiraishi2019,Chiba2024,Shiraishi2024,ParkLee2025,Hokkyo2025,Sanatani2026} & Excludes extra finite-range local charges via operator-string coefficient equations. & Establishes non-integrability without open-set bulk ETH counterexamples; here both hold simultaneously at the same couplings (plus fixed-body-number $\Delta_{r,k}$). \\
Rigorous prethermalization~\cite{Abanin2017CMP,Abanin2017PRB,DeRoeckHuveneers2017} & Exponentially long finite-time prethermal plateaus under scale separation. & Finite time horizon at fixed couplings; Theorem~\ref{thm:dynamics} upgrades this to rigorous \emph{all-time} ($t\in\mathbb{R}$) and $T\to\infty$ memory via whole-window compression. \\
\bottomrule
\end{tabular}
\end{table*}

Table~\ref{tab:prior_work} situates our results against the closest prior benchmarks. Two direct comparisons highlight why full parameter dimensionality matters. First, at the fine-tuned AKLT point~\cite{Moudgalya2018a,Moudgalya2018b}, fixed-magnetization zero-momentum descendants already span a continuous energy-density interval and support a charge-neutral frequency-4 local transition, yet the coupled states have total spins differing by four and decouple once the $SU(2)$ symmetry is resolved; our open regions exclude all extra on-site spin generators pointwise. Second, within our exact four-coupling $J_1$--$J_2$ XXZ family, Batista's zigzag spiral~\cite{Batista2009} satisfies the two-distance pitch conditions
\begin{equation}
2J_r = t_r\cos(rq)\quad (r=1,2),\qquad qL\in 2\pi\mathbb{Z}.
\label{eq:orig_1_5}
\end{equation}
Projecting the spiral $\bigotimes_{j=0}^{L-1}(|\uparrow\rangle+ze^{iqj}|\downarrow\rangle)$ (which carries general energy $L(J_1+J_2)$) onto $M_L=0$ and taking the even superposition of $\pm q$ at $q=\pi/3$, $(J_1,J_2,t_1,t_2)=(1/8,-1/8,1/2,1/2)$ (so $J_1+J_2=0$), and $12\mid L$ yields an exact $\mathcal{S}_L^{++}$ eigenstate at $E=0$ with $\langle X_{i,1}/2\rangle\to 1/8$ against thermal value zero. Eliminating $q$ via $\cos(2q)=2\cos^2 q-1$, however, confines this spiral to the proper algebraic hypersurface $2J_2 t_1^2 = t_2(8J_1^2 - t_1^2)$. Theorem~\ref{thm:spin_half} breaks free of this codimension-1 locus, varying all four couplings independently in a nonempty 4-dimensional open set while simultaneously certifying irreducibility of the bond algebra and absence of extra finite-range charges.

The remainder of the paper is organized as follows. Section~\ref{sec:models} introduces the four spin-chain spaces, symmetry sectors, and our flagship open-set strong-ETH refutation results (Theorems~\ref{thm:spin_one} and~\ref{thm:spin_half}). Section~\ref{sec:thermal} states the symmetry-resolved tilted local central limit theorem and exponential weak ETH on the same fixed-width shells (Theorem~\ref{thm:thermal}). Section~\ref{sec:mechanism} explains the conceptual proof architecture together with our structural sharpenings---the model-independent deterministic Hausdorff codimension engine, the integer-affine pointwise lifting obstruction, and $\Theta_K(L^{2K-2})$ multi-droplet scar multiplicity. Section~\ref{sec:dynamics} establishes all-time nonthermal dynamics for dressed states, the bare-state orthogonality catastrophe, and the $O(\log L)$ versus $\Theta(L)$ entanglement dichotomy (Theorem~\ref{thm:dynamics}). Section~\ref{sec:ed} presents moderate-coupling finite-size exact diagonalization benchmarks illustrating the domain-wall mechanism alongside chaotic level statistics and exact finite-size correlation ceilings. Section~\ref{sec:discussion} discusses scope limits and open problems. All complete unconditional proofs and exact algebraic/numerical certificates are collected in Appendices~\ref{app:A}--\ref{app:F}.

\section{Models, Symmetry Sectors, and Open-Set Refutation of Strong ETH}
\label{sec:models}

\subsection{Conventions, parameter spaces, and non-integrability criteria}
\label{sec:conventions}

Sites are indexed cyclically on $\mathbb{Z}/L\mathbb{Z}$. Let $\mathsf{T}$ denote one-site translation, $P$ spatial reflection, and $F$ phase-free spin-label reversal. Set $Z=S^z$ and $C=\prod_i e^{i\pi S_i^x}=(-1)^L F$ for spin~1, and $Z=2S^z$ and $C=F$ for spin~$\tfrac{1}{2}$. With total magnetization $M_L=\sum_i Z_i$, define the resolved symmetry sectors
\begin{align}
\mathcal{S}_L &= \ker M_L \cap \ker(\mathsf{T}-I), \nonumber\\
\mathcal{S}_L^{++} &= \mathcal{S}_L \cap \ker(P-I) \cap \ker(C-I), \nonumber\\
\mathcal{S}_L^{P+,F+} &= \mathcal{S}_L \cap \ker(P-I) \cap \ker(F-I).
\label{eq:sectors}
\end{align}
On every even ring $C=F$ in both models and $\mathcal{S}_L^{P+,F+}=\mathcal{S}_L^{++}$; on odd spin-1 rings the real construction resolves $\mathcal{S}_L^{P+,F+}$ ($P=+1$, $C=-1$).

Let $\mathcal{V}_1$ and $\mathcal{V}_{1/2}$ be the real vector spaces of Hermitian densities on two spin-1 sites and three spin-$\tfrac{1}{2}$ sites, respectively, that commute with the sum of local $Z$ operators on their support. Because a Hermitian charge block of size $b$ carries $b^2$ real parameters, the local charge-block dimensions $(1,2,3,2,1)$ and $(1,3,3,1)$ yield $\dim_{\mathbb{R}}\mathcal{V}_1=19$ and $\dim_{\mathbb{R}}\mathcal{V}_{1/2}=20$. Quotienting out telescoping densities $B\otimes I - I\otimes B$ (kernel dimensions $2$ and $5$) leaves $17$- and $15$-dimensional spaces of periodic Hamiltonians ($15$ and $13$ modulo $I$ and $M_L$); since these finite-dimensional quotient maps are open, every nonempty open set in $\mathcal{V}_1$ or $\mathcal{V}_{1/2}$ retains nonempty interior after removing telescoping redundancies.

Write $\tau_i h$ for the translate of a local density $h$ starting at site $i$, and $\mathscr{H}_L(h)=\sum_i\tau_i h$. For spin~1 we use $H_L(h)=\mathscr{H}_L(h)$ (including the scalar shift in Eq.~\eqref{eq:orig_2_2}), whereas for spin~$\tfrac{1}{2}$ we retain $h$ as the parameter and use the traceless centered Hamiltonian
\begin{equation}
\mu(h)=\tfrac{1}{8}\tr(h),\qquad h^\circ=h-\mu(h)I,\qquad
H_L(h)=\mathscr{H}_L(h^\circ).
\label{eq:spin_half_center}
\end{equation}
The infinite-temperature energy density at zero magnetization is therefore $e_\infty(h)=\tr(h)/9$ for spin~1 and $e_\infty(h)=0$ for spin~$\tfrac{1}{2}$. For any local matrix $v$, let $m(v)=\max(\|v\|_1,\|v\|_\infty)$ denote its maximum absolute column or row sum. All logarithms are natural.

To test Hilbert-space fragmentation following Moudgalya and Motrunich~\cite{MoudgalyaMotrunich2022}, define the unital local bond algebra $\mathcal{A}_L(h)=\Alg_{\mathbb{C}}\{I,\tau_i h\}$ generated by the individual translated interaction terms; any reducing subspace common to all local terms yields an orthogonal projection inside the commutant $\mathcal{A}_L(h)'$. To test strict finite-range non-integrability, let $\mathcal{Q}_{r,L}$ be the linear span of all operators supported on intervals of at most $r$ consecutive sites (allowing site-dependent coefficients and charge-changing terms). We require
\begin{equation}
\begin{aligned}
\ker\!\big(\ad_{H_L}\big|_{\mathcal{Q}_{r,L}}\big)
&=\mathcal{Q}_{r,L}\cap\operatorname{span}_{\mathbb{C}}\{I,M_L,H_L\}\\
&\qquad\text{for every fixed }r\ge 1,
\end{aligned}
\label{eq:orig_2_1}
\end{equation}
on the full Hilbert space for all sufficiently large $L$ before sector projection. Table~\ref{tab:overview} summarizes all four certified open parameter regions and their quantitative conclusions.

\begin{table*}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{Summary of the four full-dimensional open parameter regions in Theorems~\ref{thm:spin_one} and~\ref{thm:spin_half}. Spectral deviations and same-sector transitions hold simultaneously across the entire positive-entropy bulk interval (containing $e_\infty$) under the measure-theoretic and Baire-category quantifiers of Eq.~\eqref{eq:orig_1_4} on $4\mid L$; bond commutants and strict finite-range non-integrability~\eqref{eq:orig_2_1} hold pointwise at every coupling in each open region.}
\label{tab:overview}
\begin{tabular}{@{}lcccccccl@{}}
\toprule
Parameter space & Dim. & Open set & Sector & Bulk interval $I$ & $\inf_I s_h$ & Diag.\ gap & Transition & Pointwise $\mathcal{A}_L'$ \\
\midrule
Spin-1 $U(1)$ bonds ($\mathcal{V}_1$) & 19 & $\mathcal{U}_1$ & $\mathcal{S}_L$ & $[-0.599,0.599]$ & $>0.59$ & $\ge 0.29$ ($w_i$) & $\ge 10^{-7}L^{-5/2}$ ($\omega\approx 4.05$) & $\mathbb{C}[M_L]$ ($L\ge 3$) \\
Bilinear--biquadratic ($\mathcal{V}_1^{\rm real}$) & 5 & $\Omega_1$ & $\mathcal{S}_L^{++}$ & $[-0.599,0.599]$ & $>0.59$ & $\ge 0.29$ ($w_i$) & $\ge 10^{-7}L^{-5/2}$ ($\omega\approx 4.05$) & $\Alg_{\mathbb{C}}\{M_L,C\}$ ($L\ge 4$) \\
Spin-$\tfrac{1}{2}$ $U(1)$ triples ($\mathcal{V}_{1/2}$) & 20 & $\mathcal{U}_{1/2}$ & $\mathcal{S}_L$ & $[-2,1]$ & $>0.550$ & $\ge 0.65$ ($Z_i Z_{i+2}$) & $\ge \tfrac{1}{4}L^{-4}$ ($\omega\approx 17$) & $\mathbb{C}[M_L]$ ($L\ge 6$) \\
Real $J_1$--$J_2$ XXZ ($\mathcal{V}_{1/2}^{\rm XXZ}$) & 4 & $\Omega_{\rm XXZ}$ & $\mathcal{S}_L^{++}$ & $[-2,1]$ & $>0.550$ & $\ge 0.65$ ($Z_i Z_{i+2}$) & $\ge \tfrac{1}{4}L^{-4}$ ($\omega\approx 17$) & $\Alg_{\mathbb{C}}\{M_L,C\}$ ($L\ge 4$) \\
\bottomrule
\end{tabular}
\end{table*}

\subsection{Nearest-neighbor spin-1 chains}
\label{sec:spin_one}

The 5-dimensional real anisotropic bilinear--biquadratic family $\mathcal{V}_1^{\rm real}\cong\mathbb{R}^5$ has Hamiltonian
\begin{equation}
\begin{aligned}
H_L={}&\sum_{i=1}^L\Big[
J_{xy}(S_i^x S_{i+1}^x + S_i^y S_{i+1}^y)
+ J_z S_i^z S_{i+1}^z \\
&\quad + K_1(\mathbf{S}_i\cdot\mathbf{S}_{i+1})^2 + K_2(S_i^z S_{i+1}^z)^2 \\
&\quad + D(S_i^z)^2\Big] - L I,
\end{aligned}
\label{eq:orig_2_2}
\end{equation}
where the single-ion term is split symmetrically across adjacent bonds when defining $\mathcal{A}_L(h)$. Every coupling in Eq.~\eqref{eq:orig_2_2} preserves $M_L$, $\mathsf{T}$, $P$, and $C$. The diagonal reference point $(J_{xy},J_z,K_1,K_2,D)_*=(0,-0.025,0,-0.275,2.30)$ corresponds in the ordered basis $+,0,-$ to the diagonal bond $h_*=D_*=\operatorname{diag}_{ab}(d_{*,ab})$ with entries and contrasts
\begin{equation}
\begin{aligned}
(d_{*,ab})&=\begin{pmatrix}
1 & 0.15 & 1.05 \\
0.15 & -1 & 0.15 \\
1.05 & 0.15 & 1
\end{pmatrix},\\
(g,x,y,z)&=(4,0.15,0.15,0.05),
\end{aligned}
\label{eq:orig_2_3}
\end{equation}
where $e_\infty(D_*)=37/90$. Define the bulk interval and wall-density observable
\begin{equation}
\begin{aligned}
I_1&=[-0.599,0.599],\qquad W=\sum_{i=1}^L w_i,\\
w_i&=I-\sum_{\sigma=+,0,-}|\sigma\sigma\rangle\langle\sigma\sigma|_{i,i+1}.
\end{aligned}
\label{eq:wall_obs}
\end{equation}
Crucially, $w_i=Z_i^2+Z_{i+1}^2-\tfrac{1}{2}Z_i Z_{i+1}-\tfrac{3}{2}Z_i^2 Z_{i+1}^2$ is an exact linear coupling direction inside Eq.~\eqref{eq:orig_2_2}, shifting $(J_z,K_2,D)$ by $(-1/2,-3/2,2)$ while leaving $J_{xy}$ and $K_1$ fixed.

Write $J=J_{xy}$, $K=K_1$, and introduce the unit-Jacobian coordinates $a=-J_z-K_2-D/2$, $b=K-2J_z$, and $c=K-J_z-K_2-D$. Fix $\epsilon=e^{-1100}$ and $\delta=10^{-7}$. For any $0<\eta\le\epsilon/4$ (specifically $\eta=\epsilon/4$), define the 5-dimensional real open box
\begin{equation}
\Omega_1=\left\{
\begin{array}{c}
3\eta/4 < J_{xy} < \eta,\quad \eta/4 < K_1 < \eta/2,\\
|J_z+0.025|<\eta,\ |K_2+0.275|<\eta,\\
|D-2.30|<\eta
\end{array}\right\},
\label{eq:orig_2_4}
\end{equation}
which embeds in $\widehat{\Omega}_1=\{\max(|a+0.85|,|b-0.05|,|c+2|)<\delta,\ 0<K<J<\epsilon/4\}$. In the full 19-dimensional space $\mathcal{V}_1$, decompose $h=D_*+Y+tw+V$ with $Y$ real diagonal ($Y_{+0}=0$, so $t=d_{+0}-0.15$ is unique) and $V$ off-diagonal Hermitian with five complex edge amplitudes $V_\alpha$ on $+0\leftrightarrow 0+$, $-0\leftrightarrow 0-$, $+-\leftrightarrow -+$, $00\leftrightarrow +-$, and $00\leftrightarrow -+$. Define
\begin{align}
\widetilde{\mathcal{U}}_1 &= \{D_*+Y+tw+V : \max_{ab}|Y_{ab}|<\delta,\ |t|<\delta,\nonumber\\
&\qquad m(V)<\epsilon,\ V_\alpha\neq 0\ \forall\alpha\}, \nonumber\\
\mathcal{U}_1 &= \{h\in\widetilde{\mathcal{U}}_1 : \disc(h)\neq 0,\ |V_\alpha|^2\neq |V_\beta|^2\ (\alpha\neq\beta)\}.
\label{eq:U1_def}
\end{align}
Then $\mathcal{U}_1$ is a nonempty 19-dimensional open set, dense and conull in $\widetilde{\mathcal{U}}_1$, and $D_*$ lies in the closure of $\bigcup_{0<\eta\le\epsilon/4}\Omega_1(\eta)$, $\widehat{\Omega}_1$, and $\mathcal{U}_1$.

\begin{theorem}[Open-set refutation of strong ETH in spin-1 chains]
\label{thm:spin_one}
Let $\lambda=\|h-D_*\|$ in a fixed local density norm, and resolve $\mathcal{S}_L$ on $\mathcal{U}_1$ and $\mathcal{S}_L^{++}$ on $\Omega_1$ for even $L$ (extending to all lengths $L$ via $\mathcal{S}_L^{P+,F+}$ in $\Omega_1$, and to $\widetilde{\mathcal{U}}_1$ and $\widehat{\Omega}_1$). In each parameter space separately, assertions~\textup{(i)} and~\textup{(ii)} hold simultaneously across $I_1=[-0.599,0.599]$ with the measure-theoretic and Baire-category quantifiers of Eq.~\eqref{eq:orig_1_4}, while assertion~\textup{(iii)} holds pointwise.
\begin{enumerate}
\item[\textup{(i)}] \textbf{Diagonal strong-ETH violation.} For every $e\in I_1$ and any prescribed orthonormal sector eigenbasis, there is an exact unit sector eigenvector $\Psi_n$ obeying
\begin{equation}
\begin{aligned}
|E_n-Le|&<10,\\
\langle w_i\rangle_n = L^{-1}\langle W\rangle_n &\le \frac{6}{L}+\min\!\big\{e^{-100},C_{\rm w}\lambda^2\big\},
\end{aligned}
\label{eq:orig_2_5}
\end{equation}
with $C_{\rm w}$ independent of $h,L,e,\eta$. At every $h$ in these regions, $s_h(e)>0.59$ and $w_{\rm th}(h,e)>0.299$ on $I_1$ ($>0.30$ on $[-0.598,0.599]$), giving the uniform lower bound $c=0.29$ in Eq.~\eqref{eq:orig_1_4} for $w_i$ and $c=0.30$ for the three-site observable $W_i^{(3)}=I-(I-w_i)(I-w_{i+1})$ on all of $I_1$.
\item[\textup{(ii)}] \textbf{Uniform off-diagonal ETH violation.} For the norm-one local operator $A=(|+-\rangle+|-+\rangle)\langle 00|/\sqrt{2}+\mathrm{H.c.}$, in any prescribed orthonormal sector eigenbasis there exist orthogonal unit eigenvectors $\Psi_n,\Psi_m$ both satisfying Eq.~\eqref{eq:orig_2_5} such that, uniformly in $e\in I_1$,
\begin{equation}
\begin{aligned}
\left|\tfrac{1}{2}(E_m+E_n)-Le\right|&<10,\quad E_m-E_n=\omega_1(h)+o(1),\\
\omega_1(h)&=4.05+O(\lambda)\in(4.04,4.06),\\
|\langle\Psi_m,A_{12}\Psi_n\rangle|&\ge 10^{-7}L^{-5/2}.
\end{aligned}
\label{eq:orig_2_6}
\end{equation}
In addition, the finite-interval single-interface operator $K_B$ (Appendix~\ref{app:B3}) possesses a second uniformly isolated excitation with limiting frequency $\omega_2(h)=8.05+O(\lambda)$.
\item[\textup{(iii)}] \textbf{Minimal bond commutants and strict finite-range non-integrability.} Pointwise throughout the indicated open sets,
\begin{equation}
\mathcal{A}_L(h)'=\begin{cases}
\Alg_{\mathbb{C}}\{M_L,C\}, & h\in\Omega_1\ \textup{(and }\widehat{\Omega}_1\textup{)},\ L\ge 4,\\
\mathbb{C}[M_L], & h\in\mathcal{U}_1,\ L\ge 3,
\end{cases}
\label{eq:orig_2_7}
\end{equation}
so the bond algebra acts irreducibly on $\ker M_L$ (after resolving $C$ in the real family). Moreover, the strict finite-range non-integrability identity~\eqref{eq:orig_2_1} holds pointwise throughout $\widetilde{\mathcal{U}}_1$ and $\widehat{\Omega}_1$ for every $r\ge 1$ and all $L\ge 2r+1$.
\end{enumerate}
\end{theorem}

The domain configurations realizing Eq.~\eqref{eq:orig_2_5} on even rings are represented by $+^p 0^\ell -^p 0^\ell$ with $p+\ell=L/2$ (and $\lfloor(L-2p)/2\rfloor$, $\lceil(L-2p)/2\rceil$ on odd rings), yielding band centers
\begin{equation}
\Lambda_{p,L} = 2p e_{\rm sat} + 2\ell\varepsilon_0 + O(1),
\label{eq:orig_2_8}
\end{equation}
where $e_{\rm sat}=(d_{++}+d_{--})/2$ and $\varepsilon_0$ is the dressed zero-phase energy density. Beyond finite-range conservation laws, Theorem~\ref{thm:B_fixed_body} in Appendix~\ref{app:B10} establishes on the identical open sets $\widetilde{\mathcal{U}}_1\cup\widehat{\Omega}_1$ a quantitative lower bound on the extensive Hilbert--Schmidt commutator norm $\Delta_{r,k}(h)$ of any normalized translation sum of range $\le r$ and body number $\le k$ orthogonal to $M_L$ and $H_L$:
\begin{equation}
\Delta_{r,k}(h)\ge B_h^{-2^k} r^{-(2^k-k-1)}\qquad (r,k\ge 1,\ B_h>1).
\label{eq:orig_2_34}
\end{equation}
This polynomial lower bound ($1/r$ scaling at $k=2$) rules out any independent conserved translation sum of fixed body number with exponentially decaying range tails. The complete unconditional proof of Theorem~\ref{thm:spin_one} and Eq.~\eqref{eq:orig_2_34} is given in Appendix~\ref{app:B}.

\subsection{Range-two spin-$\tfrac{1}{2}$ chains}
\label{sec:spin_half}

Write $X_{i,r}=S_i^+ S_{i+r}^- + S_i^- S_{i+r}^+$ with $S^+=|\uparrow\rangle\langle\downarrow|$ and $Z_i=\pm 1$. The 4-dimensional real $J_1$--$J_2$ XXZ family $\mathcal{V}_{1/2}^{\rm XXZ}\cong\mathbb{R}^4$ is
\begin{equation}
H_L=\sum_{i=1}^L\big[J_1 Z_i Z_{i+1} + J_2 Z_i Z_{i+2} + t_1 X_{i,1} + t_2 X_{i,2}\big],
\label{eq:orig_2_9}
\end{equation}
embedded in $\mathcal{V}_{1/2}$ via the three-site density with both bonds anchored at the first site. Put $a=J_1$, $b=-J_2$, diagonal reference $(J_1,J_2,t_1,t_2)=(13/4,-1,0,0)$, and
\begin{equation}
\begin{aligned}
I_{1/2}&=[-2,1],\qquad B_i=Z_i Z_{i+2},\\
B&=\sum_{i=1}^L B_i,\qquad B_{\rm def}=\frac{LI-B}{2}.
\end{aligned}
\label{eq:B_obs}
\end{equation}
General densities in $\mathcal{V}_{1/2}$ allow complex three-spin-conditioned exchanges; as proved in Proposition~\ref{prop:C_parity} and Proposition~\ref{prop:C_accidental} (Appendix~\ref{app:C2}), invariance of the full sector $\mathcal{S}_L^{++}$ is an exact codimension-8 linear condition in $\mathcal{V}_{1/2}$ for all even $L\ge 128$ (and accidental individual eigenvectors in $\mathcal{S}_L^{++}$ for generic densities obey $|\langle B\rangle|\le 8$), explaining why $\mathcal{U}_{1/2}$ resolves $\mathcal{S}_L$ while $\Omega_{\rm XXZ}$ resolves $\mathcal{S}_L^{++}$.

Fix $\epsilon_2=e^{-10^6}$ and define the 4-dimensional real open wedge
\begin{equation}
\Omega_{\rm XXZ}=\left\{
\begin{array}{c}
|J_1-3.25|<10^{-3},\qquad |J_2+1|<10^{-3},\\
0<t_2<\epsilon_2,\qquad t_2^3 < t_1 < 2 t_2^3
\end{array}\right\},
\label{eq:orig_2_10}
\end{equation}
a box in $(J_1,J_2,t_2,t_1/t_2^3)$ with absolute Jacobian $t_2^3>0$. In the 20-dimensional space $\mathcal{V}_{1/2}$, write $h=a Z_1 Z_2 - b Z_1 Z_3 + v$ (with $v$ orthogonal to $Z_1 Z_2, Z_1 Z_3$) and define $\widetilde{\mathcal{U}}_{1/2}$ by $|a-13/4|<0.002$, $|b-1|<0.002$, $m(v)<e^{-900000}$, and nonvanishing vacuum hoppings $t_1^{\rm vac}t_2^{\rm vac}\prod_{l,r=\pm 1}\mathcal{A}(l,r)\neq 0$, where $\mathcal{A}(l,r)=\langle l,+,-|h|l,-,+\rangle+\langle +,-,r|h|-,+,r\rangle$. Writing $h=a Z_1 Z_2 - b Z_1 Z_3 + t X_{1,2} + t^3 Q$ with $t=\tr(X_{1,2}h)/4$ and $Q\perp\{Z_1 Z_2,Z_1 Z_3,X_{1,2}\}$ (Jacobian $\propto t^{51}$), set
\begin{equation}
\mathcal{U}_{1/2}^{\rm off}=\left\{h :
\begin{array}{l}
|a-\tfrac{13}{4}|,|b-1|<0.0015,\\
0<t<2e^{-10^6},\ \min_{1\le\zeta\le 2} m(Q-\zeta X_{1,1})<\tfrac{1}{8}
\end{array}\right\},
\label{eq:U12_off}
\end{equation}
and let $\mathcal{U}_{1/2}^{\rm irr}\subset\widetilde{\mathcal{U}}_{1/2}$ be the dense conull open subset where $h$ has eight simple eigenvalues and all off-diagonal entries nonzero in both three-dimensional blocks of local charge $\pm 1$. We take the nonempty 20-dimensional open set $\mathcal{U}_{1/2}:=\mathcal{U}_{1/2}^{\rm off}\cap\mathcal{U}_{1/2}^{\rm irr}\subset\widetilde{\mathcal{U}}_{1/2}$.

\begin{theorem}[Open-set refutation of strong ETH in spin-$\tfrac{1}{2}$ chains]
\label{thm:spin_half}
Resolve $\mathcal{S}_L$ on $\mathcal{U}_{1/2}$ and $\mathcal{S}_L^{++}$ on $\Omega_{\rm XXZ}$ for $L\in 4\mathbb{N}$, using the centered Hamiltonian~\eqref{eq:spin_half_center}. In each parameter space separately, assertions~\textup{(i)} and~\textup{(ii)} hold simultaneously across $I_{1/2}=[-2,1]$ with the quantifiers of Eq.~\eqref{eq:orig_1_4}, while assertions~\textup{(iii)} and~\textup{(iv)} hold pointwise.
\begin{enumerate}
\item[\textup{(i)}] \textbf{Diagonal strong-ETH violation.} Write $\epsilon=m(h_{\rm off})$. For every $e\in I_{1/2}$ and any prescribed orthonormal sector eigenbasis, there is an exact unit sector eigenvector $\Psi_n$ satisfying
\begin{equation}
|E_n-Le|\le 32,\qquad
1-C_{\rm B}\epsilon^2 - \frac{10}{L}\le \langle B_i\rangle_n \le 1,
\label{eq:orig_2_11}
\end{equation}
with $C_{\rm B}$ independent of hopping strength, direction, and $L$ (extending also to $\widetilde{\mathcal{U}}_{1/2}$). At every coupling in these regions, $s_h(e)>0.550$ and $|b_{\rm th}|<0.340$ on $[-2,1]$, giving $c=0.65$ in Eq.~\eqref{eq:orig_1_4} for $B_i=Z_i Z_{i+2}$ (strengthening to $c=0.70$, $s_h>0.580$, $|b_{\rm th}|<0.290$ on $[-1.75,1]$, and $c=0.70$ on all of $[-2,1]$ for the norm-one four-site observable $O_i^{(4)}=2F_i-I$ with $F_i=\tfrac{1}{4}(I+B_i)(I+B_{i+1})$, whose thermal mean obeys $\langle O_i^{(4)}\rangle_{\rm th}<0.20$).
\item[\textup{(ii)}] \textbf{Uniform off-diagonal ETH violation.} For every $e\in I_{1/2}$ and any prescribed orthonormal sector eigenbasis, there exist orthogonal unit sector eigenvectors $\Psi_n,\Psi_m$ such that, uniformly in $e\in I_{1/2}$,
\begin{equation}
\begin{aligned}
&|E_n-Le|\le 20,\qquad |E_m-Le|\le 38,\\
&E_m-E_n = \omega_\sharp(h)+O(e^{-L})\quad (\textup{error }\le 2e^{-L}),\\
&\omega_\sharp(h) = 4(a+b)+O(t^3)\in(16,18),\\
&\big|\langle\Psi_m|X_{i,1}|\Psi_n\rangle\big|\ge \tfrac{1}{4}L^{-4},
\end{aligned}
\label{eq:orig_2_12}
\end{equation}
where $t=t_2$ in $\Omega_{\rm XXZ}$ and $t=\tr(X_{1,2}h)/4$ in $\mathcal{U}_{1/2}$.
\item[\textup{(iii)}] \textbf{Minimal bond commutants.} Pointwise, $\mathcal{A}_L(h)'=\mathbb{C}[M_L]$ for every $h\in\mathcal{U}_{1/2}^{\rm irr}$ (hence $\mathcal{U}_{1/2}$) and $L\ge 6$, while for every $h\in\Omega_{\rm XXZ}$ and $L\ge 4$,
\begin{equation}
\begin{aligned}
\mathcal{A}_L(h)'&=\Alg_{\mathbb{C}}\{M_L,C\},\\
\big(\mathcal{A}_L(h)\big|_{\ker M_L}\big)'&=\operatorname{span}_{\mathbb{C}}\{I,C\}.
\end{aligned}
\label{eq:spin_half_comm}
\end{equation}
Here the zero-magnetization restriction holds for even $L\ge 4$, and both identities remain unchanged when distance-1 and distance-2 bonds are retained together as separate generators.
\item[\textup{(iv)}] \textbf{Strict finite-range non-integrability.} Equation~\eqref{eq:orig_2_1} holds pointwise throughout $\widetilde{\mathcal{U}}_{1/2}$ and $\Omega_{\rm XXZ}$. In the entire four-parameter real family~\eqref{eq:orig_2_9}, extra finite-range conserved charges exist on arbitrarily large rings only on the exceptional loci
\begin{equation}
\begin{array}{ll}
t_1=0 & \textup{(sublattice charges on even rings)},\\
(J_2,t_2)=(0,0) & \textup{(nearest-neighbor XXZ / diagonal)},\\
2J_2=t_2,\ 2J_1=\pm t_1 & \textup{(ordinary / staggered }SU(2)\textup{)},
\end{array}
\label{eq:orig_2_13}
\end{equation}
all strictly disjoint from $\Omega_{\rm XXZ}$.
\end{enumerate}
\end{theorem}

The representative domain configurations are $+^{2p}(-+)^q-^{2p}(+-)^q$ with $L=4(p+q)$, giving band centers $\Lambda_{p,L}=4p e_F+4q e_A+O(1)$ where $(e_F,e_A)=(9/4,-17/4)$ at the reference point. The complete unconditional proof of Theorem~\ref{thm:spin_half} is given in Appendix~\ref{app:C}.

\section{Symmetry-Resolved Thermal Background and Exponential Weak ETH}
\label{sec:thermal}

To certify that the nonthermal eigenstates of Theorems~\ref{thm:spin_one} and~\ref{thm:spin_half} reside deep inside genuinely thermodynamic positive-entropy bulk shells---and coexist directly with exponential weak ETH---we establish a finite-temperature tilted local central limit theorem on fixed-width energy shells resolved by magnetization, momentum, reflection, and spin reversal.

Define the pressure $p_h(x,\nu)=\lim_{L\to\infty}L^{-1}\log\Tr e^{xH_L+\nu M_L}$ ($x=-\beta$) and the zero-magnetization tilt $\nu(x)$ via $\partial_\nu p_h(x,\nu(x))=0$, with energy density $e=\partial_x p_h(x,\nu(x))$, entropy density $s_h(e)=p_h(x,\nu(x))-xe$, and infinite-volume tilted expectation $\langle O\rangle_{h,e}$. Let $Q_0=\mathbf{1}_{\{0\}}(M_L)$ and let $R_{L,D}$ project onto momentum zero and the trivial character of an available discrete symmetry group of order $D\in\{1,2,4\}$ generated by reflection and label flip, with charge lattice spacing $\mathfrak{a}=1$ (spin~1) or $\mathfrak{a}=2$ (spin~$\tfrac{1}{2}$, even $L$).

\begin{theorem}[Tilted local CLT, fixed-width shells, and exponential weak ETH]
\label{thm:thermal}
The following estimates hold uniformly over $e\in I_1$ for spin-1 densities $h=\operatorname{diag}(d_{ab})+V$ with $\max_{ab}|d_{ab}-d_{*,ab}|<0.0002$, $\operatorname{diag}V=0$, and $m(V)<e^{-100}$, and uniformly over $e\in I_{1/2}$ for spin-$\tfrac{1}{2}$ centered densities $h^\circ$ with $h=aZ_1 Z_2-bZ_1 Z_3+v$, $(a,b)\in[3.248,3.252]\times[0.998,1.002]$, and $m(v)<e^{-100}$ (as well as near infinite temperature whenever the tracial $(H_L,M_L)$ covariance per site is positive definite; Appendix~\ref{app:A1}).
\begin{enumerate}
\item[\textup{(i)}] \textbf{Analytic pressure and conditioned fluctuations.} The pressure $p_h(x,\nu)$ is real analytic with uniformly positive-definite Hessian $\Sigma=\nabla^2 p_h$ along the compact zero-magnetization saddle curve, $e_\infty(h)$ lies strictly in the interior of $I$, and for the saddle Gibbs state $\gamma_L\propto e^{xH_L+\nu M_L}$,
\begin{equation}
\Tr(\gamma_L Q_0 R_{L,D}) = \frac{1}{DL}\frac{\mathfrak{a}}{\sqrt{2\pi L\Sigma_{\nu\nu}}}\big(1+O(L^{-1/2})\big).
\label{eq:orig_2_15}
\end{equation}
The conditioned fluctuation $(H_L-Le)/\sqrt{L}$ converges to $N(0,\sigma^2)$ with $\sigma^2=\Sigma_{xx}-\Sigma_{x\nu}^2/\Sigma_{\nu\nu}$ at uniform Kolmogorov error $O(L^{-1/2})$, and for any Schwartz test function $f$ whose Fourier transform has compact support contained in a sufficiently small neighborhood of zero ($[-t_*,t_*]$) and bounded $u$,
\begin{equation}
\begin{aligned}
&\sqrt{L}\,\frac{\Tr(\gamma_L Q_0 R_{L,D} f(H_L-Le-u\sqrt{L}))}{\Tr(\gamma_L Q_0 R_{L,D})}\\
&\qquad=\frac{e^{-u^2/(2\sigma^2)}}{\sqrt{2\pi\sigma^2}}\int_{\mathbb{R}}f(v)\,dv + O_f(L^{-1/2}).
\end{aligned}
\label{eq:orig_2_16}
\end{equation}
\item[\textup{(ii)}] \textbf{Fixed-width microcanonical shells and local equivalence.} For every fixed total-energy half-width $\Delta\ge\Delta_0$ (with $\Delta_0=10^{15}$ sufficient for both chains), uniformly in $e\in I$ (and under any bounded shift of the center $Le+O(1)$),
\begin{equation}
\begin{aligned}
\Tr\Pi_L(e,\Delta)&\asymp_\Delta \frac{e^{L s_h(e)}}{D L^2},\\
\big\|(\rho_L(e,\Delta))_F - (\gamma_{h,e})_F\big\|_1 &\le C_{F,\Delta} L^{-1/2}
\end{aligned}
\label{eq:orig_2_17}
\end{equation}
on every fixed finite subsystem $F$, while for sublinear growing widths $\Delta_0\le\Delta=o(L)$ the local expectation error is $O_O(L^{-1/2}+\Delta/L)$.
\item[\textup{(iii)}] \textbf{Exponential weak ETH.} For every fixed local self-adjoint observable $O$, spatial average $\overline{O}=L^{-1}\sum_j\tau_j O$, and $\delta>0$,
\begin{equation}
\Tr\!\Big[\rho_L(e,\Delta)\,\mathbf{1}_{\{|\overline{O}-\langle O\rangle_{h,e}|>\delta\}}\Big]\le C_\delta e^{-c_\delta L}.
\label{eq:orig_2_18}
\end{equation}
Consequently, in every orthonormal eigenbasis $\mathcal{B}$ of the shell $\Pi_L(e,\Delta)$, the fraction of eigenstates violating $|\langle\psi,O\psi\rangle-\langle O\rangle_{h,e}|\le\delta$ is exponentially small.
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_thermal_separation.pdf}
\caption{Certified positive-entropy bulk background and uniform diagonal separation from thermal equilibrium at the two classical references (computed directly from the exact $2\times 2$ transfer matrices at the reference points; throughout the full open sets of Theorems~\ref{thm:spin_one}--\ref{thm:thermal}, uniform perturbation bounds certify the slightly wider margins $s_h>0.59, w_{\rm th}>0.299$ for spin~1 and $s_h>0.550, |b_{\rm th}|<0.340$ for spin~$\tfrac{1}{2}$). (a)~Spin-1 reference $D_*$ across $I_1=[-0.599,0.599]$ (shaded): reference entropy density $s_*(e)>0.5929$ (navy) peaks at $\log 3$ at $e_\infty=37/90$, while reference thermal wall density $w_{\rm th,*}(e)>0.2998$ (teal) remains uniformly separated by $\ge 0.29$ from the domain-scar ceiling $\langle w_i\rangle_n\to 0$ (crimson dashed). (b)~Spin-$\tfrac{1}{2}$ reference $(J_1,J_2)=(13/4,-1)$ across $I_{1/2}=[-2,1]$ (shaded): reference entropy density $s_*(e)>0.5508$ (navy) peaks at $\log 2$ at $e_\infty=0$, while reference thermal correlation $b_{\rm th,*}(e)<0.3394$ (teal) remains uniformly separated by $\ge 0.65$ from the domain-scar limit $\langle Z_i Z_{i+2}\rangle_n\to 1$ (crimson dashed).}
\label{fig:thermal}
\end{figure*}

Figure~\ref{fig:thermal} displays the exact transfer-matrix entropy density $s_*(e)$ and thermal observable curves across both bulk intervals. At the two tightest endpoints, outward-rounded rational arithmetic certifies $s_*(-0.599)\in(0.5929157,0.5929160)$ and $w_{\rm th,*}(-0.599)\in(0.2998666,0.2998669)$ for spin~1, and $s_*(-2)\in(0.5508479,0.5508481)$ and $b_{\rm th,*}(-2)\in(0.3393512,0.3393514)$ for spin~$\tfrac{1}{2}$. The complete unconditional proof of Theorem~\ref{thm:thermal}---via a non-self-adjoint spatial Duhamel transfer operator on imaginary-time records, Esseen smoothing, $\operatorname{sinc}^4$ band-limited majorants, and $4\times 4$ / $8\times 8$ interval covers---is presented in Appendix~\ref{app:A}, together with Proposition~\ref{prop:A_obstructions} showing why nondegeneracy, charge tilting, and fixed-width thresholds are each structurally necessary.

\section{Physical Mechanism, Proof Architecture, and Spectral-Lifting Tightness}
\label{sec:mechanism}

A central puzzle in refuting strong ETH on an open parameter set is the competition of scales: fixed tiny couplings ($\epsilon=e^{-1100}$ or $\epsilon_2=e^{-10^6}$) look minuscule at small sizes, yet as $L\to\infty$ at \emph{fixed} $h$, the bulk level spacing $e^{-L s_h(e)}$ eventually becomes astronomically smaller than every hopping amplitude. Why does the thermal continuum not hybridize and wash out the domain states? Below we trace the five conceptual pillars of our proof and summarize the structural sharpenings proved in Appendix~\ref{app:E}.

\subsection{Macroscopic two-phase coexistence across bulk energies}
\label{sec:mech_coexistence}

Unlike conventional droplet states near a spectral edge~\cite{NachtergaeleStarr2001}, each of our chains hosts two bulk phases of opposite sign in energy density: $(e_{\rm sat},e_{\rm active})=(1,-1)$ at $D_*$ for spin~1, and $(e_F,e_A)=(9/4,-17/4)$ at $(13/4,-1,0,0)$ for spin~$\tfrac{1}{2}$. Balancing the positive and negative saturated domains fixes $M_L=0$, so changing the macroscopic saturated fraction $f$ across a closed interior subinterval of $(0,1)$ (e.g.\ $[1/5,4/5]$ in Appendix~\ref{app:B}, $(0.33,0.82)$ in Appendix~\ref{app:C}, and $[1/10,9/10]$ in Appendix~\ref{app:E}) in steps of $O(1/L)$ sweeps the band center $L[f e_{\rm sat}+(1-f)e_{\rm active}]+O(1)$ across $I_1$ or $I_{1/2}$ in bounded total-energy increments while keeping all four domains of length $\Theta(L)$ and the defect count at $O(1)$.

\subsection{Quasi-local bulk dressing and isolated interface excitations}
\label{sec:mech_dressing}

Turning on off-diagonal couplings $V$ triggers virtual pair creations inside the active bulk phase ($00\leftrightarrow\pm\mp$ in spin~1; alternating flips in spin~$\tfrac{1}{2}$). Because the active phase occupies a macroscopic fraction of the chain, bare product domain words suffer an extensive energy shift and $O(L)$ residual. We eliminate these active-bulk transitions via convergent, translation-invariant, holomorphic transformations: a two-sided nilpotent fourth-order Baker--Campbell--Hausdorff elimination for spin~1 (Appendix~\ref{app:B2}) and a uniform local KAM normal form for spin~$\tfrac{1}{2}$ (Appendix~\ref{app:C3}), together with a genuinely unitary dressing $D_L$ for dynamics and multiplicity (Appendices~\ref{app:D} and~\ref{app:E}).

Once active bulk transitions vanish, each macroscopic phase interior is stationary and only terms within a microscopic collar around each interface act nontrivially. Each single-interface operator has an isolated ground state plus isolated local interface excitations: for spin~1, converting the first $00$ after a $+$ domain to $+-$ costs $\omega_1\approx 4.05$ (distinct from bulk pair creation at $4.35$), while for spin~$\tfrac{1}{2}$, flipping the first alternating pair after a ferromagnetic domain costs $\omega_\sharp\approx 17$, distinct from bulk flips at $21$ and split at second order by $t^2/[2(a+b)]$ (equal to $2t^2/17$ at the reference $a+b=17/4$, with $t=t_2$ inside the cubic wedge $t_2^3<t_1<2t_2^3$). Gluing four well-separated dressed interfaces on a ring produces sector quasimodes at an $O(L)$-label energy mesh (with $O(1)$ total-energy spacing) with residuals $\le e^{-\alpha L}$ ($\alpha>\log d$; specifically $\alpha=3$ in spin~1 and $\alpha=1.5$ in spin~$\tfrac{1}{2}$) and exact same-sector transition amplitudes $\ge c/L$ between ground-interface and excited-interface quasimodes.

\subsection{Moving-window spectral flow and polynomial rank bounds}
\label{sec:mech_lifting}

An exponentially accurate quasimode $\phi$ with $\|(H_L-\Lambda_L)\phi\|\le e^{-\alpha L}$ guarantees spectrum in $[\Lambda_L-w_L,\Lambda_L+w_L]$ with norm leakage $\le e^{-(\alpha-\beta)L}$ for $w_L=e^{-\beta L}$ ($\log d<\beta<\alpha$), yet in principle its weight could fragment across exponentially many individually thermal eigenstates inside that window. To prevent thermal mixing without assuming level-spacing statistics, we vary a genuine diagonal coupling coordinate $t$ whose Hamiltonian derivative $X=\partial_t H_L$ couples to the defect count: $X=W$ for spin~1, and $X=-B/2=B_{\rm def}-LI/2$ for spin~$\tfrac{1}{2}$ along the rescaled next-nearest-neighbor direction $\dot J_2=-1/2$ (i.e., $db/dt=1/2$ with $b=-J_2$, since $\partial_b H_L=-B=2B_{\rm def}-LI$; equivalently shifting the reference energy by $+L/2$ per unit $t$, or $+L$ per unit $b$, converts $X$ into the relative defect operator $B_{\rm def}=(LI-B)/2$). Because the dressed bulk energy depends only quadratically on the hopping strength, the relative defect slope of the moving center obeys $\Lambda_{\rm def}'(t)=O(1)+O(g^2 L)$ (so $\Lambda_L'(t)=O(1)+O(g^2 L)$ in spin~1, while in spin~$\tfrac{1}{2}$ along $db/dt=1/2$ one has $\Lambda_L'(t)=-L/2+O(1)+O(g^2 L)$, equivalently $\partial_b\Lambda_L=-L+O(1)+O(g^2 L)$), whereas any locally thermal eigenstate inside the window would exhibit an extensive slope contrast $|\langle X\rangle-\Lambda_L'(t)|=\Theta(L)$ uniformly across $I$ including $e_\infty$ (since $w_{\rm th}>0.299$ in spin~1 and $(1-b_{\rm th})/2>0.33$ in spin~$\tfrac{1}{2}$).

Integrating the eigenvalue flow across the moving window via spectral-flow / polynomial-area estimates (Appendices~\ref{app:B5}, \ref{app:C6}, and~\ref{app:E4}) bounds the parameter measure where any window eigenstate deviates from $\Lambda_L'(t)$ by $\operatorname{poly}(L) d^L w_L = \operatorname{poly}(L)e^{-(\beta-\log d)L}$---exponentially summable in $L$ even after summing over all $O(L)$ mesh labels. Borel--Cantelli yields the full-measure set $G_{\rm m}$ and the dense-$G_\delta$ set $G_{\rm c}$ of Eq.~\eqref{eq:orig_1_4} simultaneously across all targets $e\in I$. Furthermore, polynomial window-rank caps follow in both models: in spin~1, canceling the extensive bulk slope in the dressed frame forces every window eigenstate to carry mass $\ge 1/8$ on a low-wall fixed-population subspace, capping $D_0^{\rm nar}\le 2\cdot 10^5 L$ and $D_1^{\rm nar}\le 2\cdot 10^5 L^2$ (Lemma~\ref{lem:4_7}); in spin~$\tfrac{1}{2}$, positive spectral velocity on the high-defect compression $\{T>k_\alpha\}$ combined with Cauchy interlacing caps the window ranks by the combinatorial low-defect dimensions $r_g\le L^2$ and $r_\sharp\le L^4$ (Lemma~\ref{lem:5_5}). Expanding the $\ge c/L$ quasimode transition (after subtracting exponentially small leakage) across two windows of ranks $r_1,r_2$ then yields, by Cauchy--Schwarz in \emph{any} orthonormal eigenbasis, an individual matrix element at least $(c-o(1))/(L\sqrt{r_1 r_2})$, proving Eqs.~\eqref{eq:orig_2_6} and~\eqref{eq:orig_2_12}.

\subsection{Pointwise exclusion of fragmentation and conservation laws}
\label{sec:mech_algebra}

Commutant irreducibility and non-integrability require zero measure exclusions: they hold pointwise via finite-dimensional local algebra. For the bond commutants, the proof separates the full spaces from the two spin-flip-symmetric real families (Appendices~\ref{app:B8} and~\ref{app:C8}). In the full spaces $\mathcal{U}_1,\mathcal{U}_{1/2}$, simple local bond spectra (or disjoint spectra across distinct local charge blocks) allow polynomial interpolation of the signed local two- or three-site magnetization ($Z_i+Z_{i+1}$ or $Z_i+Z_{i+1}+Z_{i+2}$), forcing any off-diagonal commutant entry to satisfy rigid periodic site-difference constraints that are killed by local exchange equations before configuration-graph connectivity collapses diagonal entries to $\mathbb{C}[M_L]$. In the real families $\Omega_1,\Omega_{\rm XXZ}$, spin reversal $F$ intertwines opposite local charge blocks and precludes interpolating the signed local magnetization as a polynomial of a single bond: in spin~1 ($\widehat{\Omega}_1$), spectral separation of the six distinct bond eigenvalues instead interpolates the two-site swap $\mathsf{S}_{i,i+1}$ and the unsigned pair-charge projections onto $|Z_i+Z_j|=0,1,2$, generating all permutations and isolating flip-orbit operators that reduce via pair annihilation to $\Alg_{\mathbb{C}}\{M_L,C\}$; in spin-$\tfrac{1}{2}$ ($\Omega_{\rm XXZ}$), separating diagonal energies modulo spin flip and exploiting the parity hierarchy between distance-1 and distance-2 hoppings determines the four-site joint commutant $\{h_1,h_2\}'$ directly, forcing global commutant elements to commute with every individual $Z_i Z_{i+1}$ and $X_{i,1}$ and leaving $\Alg_{\mathbb{C}}\{M_L,C\}$.

For strict finite-range non-integrability~\eqref{eq:orig_2_1}, spin~1 uses endpoint-projection elimination to reduce any range-$n\ge 3$ charge to a single three-site obstruction proved analytically across every point of $\widetilde{\mathcal{U}}_1\cup\widehat{\Omega}_1$ and independently witnessed by nonzero order-64 minors over $\mathbb{F}_{65537}$ lifted inside $\widehat{\Omega}_1$ (Appendix~\ref{app:B9}), upgraded to the fixed-body-number commutator lower bound~\eqref{eq:orig_2_34} via simultaneous endpoint isometries (Appendix~\ref{app:B10}); spin~$\tfrac{1}{2}$ uses maximal-output-diameter induction in particle sectors, two-body formal scattering symmetry for $t_2\neq 0$, and exact three-body scattering (Born coefficient $-3080/27$) on the $t_2=0$ boundary (Appendices~\ref{app:C9}--\ref{app:C10}).

\subsection{Deterministic Hausdorff codimension, pointwise lifting obstruction, and multi-droplet multiplicity}
\label{sec:mech_sharpness}

Three unconditional structural results proved in Appendix~\ref{app:E} (Theorem~\ref{thm:E_main}) establish the sharpness and generality of the spectral-lifting mechanism across the exact same four spin-chain families:

\emph{Model-independent deterministic Hausdorff codimension.}---Consider any $n$-parameter Hermitian affine family $\mathcal{H}_L(h)=H_L(h)/L=A_{0,L}+\sum_{j=1}^n h_j V_{j,L}$ ($\sup_{j,L}\|V_{j,L}\|<\infty$) in a parameter-independent invariant sector of dimension $D_L\le d^{L+o(L)}$. Suppose that at every parameter $h$ and every target $\lambda$, a unit quasimode $q$ in the sector has residual $\|(\mathcal{H}_L(h)-\mu)q\|\le\varepsilon_L=e^{-\alpha L+o(L)}$ with the closed residual interval $[\mu-\varepsilon_L,\mu+\varepsilon_L]$ contained inside the comparison shell $J_{L,h,\lambda}$ and derivative contrast $|\langle q,Vq\rangle-\theta_{L,h,\lambda}(V)|\ge 2b_0>0$ for some $V$ in a fixed finite list of coupling derivatives (where $\theta_{L,h,\lambda}(V)$ is the shell mean $\Tr(\Pi V)/\Tr\Pi$ on the same sector, or a thermodynamic value differing by $o(1)$ uniformly in parameters, targets, and listed derivatives, using the same reference and derivative in hypothesis and conclusion)---requiring \emph{no differentiability} of $\mu(h)$ or $q(h)$. Letting $N$ be the exceptional parameter set where, for infinitely many admissible sizes $L$, some target admits a unit vector $u$ in the closed residual spectral subspace with contrast $<b_0$, a deterministic line-packing argument in $\mathcal{H}_L\otimes I - I\otimes\mathcal{H}_L$ (Appendix~\ref{app:E3}) proves
\begin{equation}
\dim_{\rm H} N \le n - 1 + \frac{2\log d}{\alpha} < n \qquad (\alpha > 2\log d),
\label{eq:orig_2_24}
\end{equation}
improving to
\begin{equation}
\dim_{\rm H} N \le n - 1 + \frac{\log d + \kappa}{\alpha} < n \qquad (\alpha > \log d + \kappa)
\label{eq:orig_2_25}
\end{equation}
whenever parameter-independent subspaces $F_L$ of dimension $\le e^{\kappa L+o(L)}$ approximate the chosen quasimodes uniformly to $o(1)$. On all four spin-chain families, sampling one column on an $L^{-2}$ parameter mesh gives $\dim F_L=O_K(L^{2n+1})$ ($\kappa=0$) and $\alpha=2.3$, upgrading the exceptional set for diagonal and multi-droplet lifting from Lebesgue measure zero to strict Hausdorff codimension $\dim_{\rm H} N_{\rm mult}\le n-1+\log(d)/2.3 < n$.

\emph{Tightness of almost-everywhere lifting.}---Could exponentially accurate bulk quasimodes guarantee an exact nonthermal eigenstate at a \emph{fixed} prescribed parameter without varying couplings? In Appendices~\ref{app:E7} and~\ref{app:E8} we prove first that hiding a quasimode of residual $r_L$ and contrast $\delta$ inside a spectral window of half-width $w_L$ with $r_L/w_L=o(1)$ among eigenstates obeying uniform window variance $\sigma_L^2$ requires at least $k_L\ge(\delta-o(1))^2/\sigma_L^2$ participating distinct energy levels, and then construct an explicit integer-coefficient $U(1)$- and translation-invariant affine family $H_L(t)$ (with nonlocal mixing) possessing quasimodes of error $\le e^{-2.3L}$ at all $2L+1$ integer bulk energies for every $t$ whose entire bulk spectrum at $t=0$ nonetheless obeys diagonal strong ETH for every fixed local observable (while lifting to exact scars at every $0<|t|<1/4$). An accompanying two-level moving-target example (Appendix~\ref{app:E4}) shows how a moving center can invalidate the fixed-target $\alpha>s/2$ spectral-averaging estimate, motivating the full $\alpha>s$ moving-window threshold used in Appendices~\ref{app:B}--\ref{app:C} (without asserting necessity in every structured model).

\emph{Arbitrary polynomial scar multiplicity per shell.}---Replacing the $K=1$ four-interface pattern by $K$ positive and $K$ negative saturated domains separated by neutral intervals ($4K$ interfaces; an analogous $2K$-interface construction for $K\ge 2$ yields $\Theta_K(L^{2K-3})$ per energy label and $\Theta_K(L^{2K-2})$ across disjoint shells in the bulk interval) on the exact same four spin-chain spaces and reference points yields, for every fixed integer $K\ge 1$, a full-dimensional open neighborhood $U_K$ (and $U_K^{\rm real}$) on which the maximal number $N_L(h,e)$ of mutually orthogonal exact sector eigenstates in $[Le-A_K,Le+A_K]$ ($A_K=\max\{10^{15},10K+17\}$) satisfying the signed defect deviation $a_{\rm mc}-\langle V/L\rangle\ge 1/8$ obeys
\begin{equation}
N_L(h,e)\ge c_K L^{2K-2},\qquad
c_K=\frac{1}{4K\,100^{2K-2}((K-1)!)^2},
\label{eq:orig_2_21}
\end{equation}
simultaneously at every $e\in I_1$ or $I_{1/2}$ under the full quantifiers of Eq.~\eqref{eq:orig_1_4}, including the even parity sectors $\mathcal{S}_L^{P+,F+}$ and $\mathcal{S}_L^{++}$. Conversely, any orthonormal family with mean wall count $\le w_L=o(L)$ has cardinality at most $\exp[O_d(1+w_L\log(\mathrm{e}L/w_L))]=e^{o(L)}$ (where the additive $1$ can be dropped for $w_L\ge 1$), showing that arbitrarily high polynomial multiplicity coexists cleanly with exponential weak ETH.

\section{All-Time Nonthermal Dynamics, Dressing Cost, and Entanglement Dichotomy}
\label{sec:dynamics}

Static nonthermal eigenstates do not automatically guarantee persistent nonthermal quench dynamics from simple initial states~\cite{MoriShiraishi2017}. Conversely, standard prethermalization bounds~\cite{Abanin2017CMP,Abanin2017PRB} control expectations only up to finite (albeit exponentially long) time horizons at fixed couplings. Using a general convex-trace compression bound for moving spectral windows, we now upgrade our static mechanism to coherent \emph{all-time} ($t\in\mathbb{R}$) nonthermal memory across all momentum sectors at $M_L=0$, while proving a sharp dichotomy separating unitarily dressed states from bare single-charge product words and separating window states from thermal volume-law entanglement.

Work on $4\mid L$ in the full zero-magnetization sector $M_L=0$ (summing over \emph{all} momenta, with momentum projection $\Pi_k$) inside the neighborhoods
\begin{equation}
\begin{aligned}
\textup{Spin 1: }& h=\operatorname{diag}(d_{ab})+V,\ \max|d_{ab}-d_{*,ab}|<10^{-4},\\
&\quad \operatorname{diag}V=0,\ m(V)<e^{-1100},\\
\textup{Spin }\tfrac{1}{2}\textup{: }& h=a Z_1 Z_2-b Z_1 Z_3+v,\ |a-\tfrac{13}{4}|,|b-1|<0.002,\\
&\quad m(v)<e^{-1300},
\end{aligned}
\label{eq:dyn_regions}
\end{equation}
and their intersections with $\mathcal{V}_1^{\rm real}$ and $\mathcal{V}_{1/2}^{\rm XXZ}$ (with Lebesgue measure taken in each space separately; in particular covering the regions of Theorems~\ref{thm:spin_one} and~\ref{thm:spin_half}). Set $g=m(h_{\rm off})$. Define the product words $c_1=+^p 0^z -^p 0^z$ ($p+z=L/2$, $p,z\in 2\mathbb{N}$, $L/10\le p,z\le 2L/5$) with local defect $a_i=w_i$, and $c_{1/2}=+^{2p}(-+)^q-^{2p}(+-)^q$ ($p+q=L/4$, $p\ge L/16$, $q\ge 3L/64$) with $a_i=(I-Z_i Z_{i+2})/2$, and let $A_L=L^{-1}\sum_i a_i$. Denote the dressed band center by $\Lambda_{p,L}=2p e_{\rm sat}+2z\varepsilon_0+\Gamma$ (spin~1) or $4p e_F+4q e_A+\Gamma$ (spin~$\tfrac{1}{2}$), and define the whole-window projection across all momenta by
\begin{equation}
\begin{aligned}
w_L&=e^{-3L/2},\qquad P_{p,k}=\Pi_k P_p,\\
P_p&=\mathbf{1}_{[\Lambda_{p,L}-w_L,\Lambda_{p,L}+w_L]}(H_L).
\end{aligned}
\label{eq:window_proj}
\end{equation}

\begin{theorem}[Whole-window compression, all-time memory, orthogonality catastrophe, and entanglement dichotomy]
\label{thm:dynamics}
The following four conclusions hold in the single-charge regions~\eqref{eq:dyn_regions} (full spaces and real slices separately, with $4\mid L$ and $M_L=0$).
\begin{enumerate}
\item[\textup{(i)}] \textbf{Convex-trace whole-window compression.} On any $n$-dimensional Hilbert space, if $H(s)=H_0+sX$ is Hermitian on a bounded real interval $J$, $\Lambda\in C^2(J;\mathbb{R})$, $\|X\|+\sup_J(|\Lambda'|+|\Lambda''|)\le CL$, and $P(s)=\mathbf{1}_{[-w,w]}(H(s)-\Lambda(s)I)$ ($w>0$), then
\begin{equation}
\int_J \big\|P(s)\big(X-\Lambda'(s)I\big)P(s)\big\|_{\rm HS}^2\,ds \le C_J n L w.
\label{eq:orig_2_28}
\end{equation}
Applying Eq.~\eqref{eq:orig_2_28} to the moving centers $\Lambda_{p,L}$ implies that for almost every fixed interaction and all sufficiently large $4\mid L$, simultaneously for all allowed lengths $p$ and all momenta $k$, $\rank P_{p,k}\ge 1$ and $0\le P_p A_L P_p\le (C/L+C'g^2)P_p$. Consequently, for every unit vector $y$ in $\ker M_L$ with window weight $\theta=\|P_p y\|^2$,
\begin{equation}
\sup_{t\in\mathbb{R}}\langle A_L\rangle_{e^{-itH_L}y}
\le \Big(\sqrt{\theta(C/L+C'g^2)}+\sqrt{1-\theta}\Big)^2,
\label{eq:orig_2_30}
\end{equation}
with the same conclusion for $w_L=e^{-\beta L}$ at any fixed $\log d<\beta<4$.
\item[\textup{(ii)}] \textbf{All-time memory for unitarily dressed preparations.} Let $D_L$ be the translation-invariant, charge-preserving quasi-local unitary removing active-bulk vacuum transitions (Appendix~\ref{app:D3}; $y_1=U_L c_1$, $y_{1/2}=U_L^\dagger c_{1/2}$). Then $1-\theta\le Cg^2+o(1)$, $\|\Pi_k y\|^2=1/L$, and $\|(H_L-\Lambda_{p,L})y\|\le C$. Choosing $p$ to match any $e\in I_1$ or $I_{1/2}$ (including $e_\infty(h)$, where thermal defect limits are $2/3$ and $1/2$; across all allowed lengths thermal values exceed $0.05-o(1)$), and letting $\rho_{\rm mc}$ be the normalized shell projection centered at $\mu_y=\langle H_L\rangle_y$ of either fixed half-width $\Delta\ge\Delta_0$ or growing half-width $\Delta=L^{2/3}$, for almost every fixed interaction the upper limit in Eq.~\eqref{eq:orig_2_30} stays below $10^{-2}$ and
\begin{equation}
\liminf_{\substack{L\to\infty\\ 4\mid L}}\ \inf_{t\in\mathbb{R}}
\Big[\Tr(\rho_{\rm mc}A_L)-\langle A_L\rangle_{e^{-itH_L}y}\Big]>0.
\label{eq:orig_2_31}
\end{equation}
The same strict positive gap persists for the fixed-$L$ infinite-time Ces\`aro average,
\begin{equation*}
\overline{\langle A_L\rangle}_y = \lim_{T\to\infty}\frac{1}{T}\int_0^T \langle A_L\rangle_{e^{-itH_L}y}\,dt,
\end{equation*}
taken before the thermodynamic limit $L\to\infty$. Moreover, translates achieve the local Ces\`aro bound at any prescribed bond, suitable momentum signs $\sum_k\xi_k\Pi_k y$ achieve it up to $o(1)$ at every site simultaneously, and single-momentum states $\sqrt{L}\Pi_k y$ obey the local bound at every site and every real time.
\item[\textup{(iii)}] \textbf{Bare-state orthogonality catastrophe.} Define the active-phase excitation strength $a_1=|\langle +-|h|00\rangle|^2+|\langle -+|h|00\rangle|^2$ ($=2(J_{xy}-K_1)^2$ in $\mathcal{V}_1^{\rm real}$) and $a_{1/2}=(|b_+|^2+|b_-|^2)/2$ ($=t_1^2$ in $\mathcal{V}_{1/2}^{\rm XXZ}$). Whenever $a_S>0$ is fixed, the bare energy mean $\langle H_L\rangle_c$ exceeds $\Lambda_{p,L}$ by $\Theta(a_S L)+O(1)$ and, after summing over all momenta,
\begin{equation}
e^{-C a_S L} \le \sum_k \|P_{p,k} c\|^2 \le C' e^{-c_0 a_S L}
\label{eq:orig_2_32}
\end{equation}
for all sufficiently large $L$ (with bare weight in the union of candidate windows vanishing as $o(1)$ almost everywhere).
\item[\textup{(iv)}] \textbf{Area/log-law versus volume-law entanglement dichotomy.} For every fixed $n>0$, the dressed preparations $y$, their translates, momentum/sign variants, and quasimodes admit open-boundary matrix product state (MPS) approximations of norm error $O(L^{-n})$ and bond dimension $L^{O_n(1)}$ (with the error preserved under common unitary evolution for all time), and have exact interval entanglement entropy $O(\log L)$. For almost every fixed interaction, every unit vector supported inside a single narrow window $\ran P_p$---including arbitrary coherent superpositions throughout all $t\in\mathbb{R}$---retains interval entanglement entropy $O(\log L)$ (and $\rank P_p$ is polynomial in $L$). By contrast, in the comparison thermal shells for targets in $I_1,I_{1/2}$ (where $s_h(e)>\tfrac{1}{2}\log d$), the mixed-state half-chain marginal has von Neumann entropy $\Theta(L)$, and Haar-distributed pure states in $\ran\Pi_{\rm mc}$ have half-chain entanglement entropy $\Theta(L)$ with exponentially high probability.
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_dynamics_entanglement.pdf}
\caption{All-time nonthermal memory, bare-state orthogonality catastrophe, and entanglement dichotomy. (a)~Exact real-time evolution of $\langle Z_{\rm av}(t)\rangle=\langle L^{-1}\sum_i Z_i Z_{i+2}(t)\rangle$ in the full half-filled ($M_L=0$, all momenta) spin-$\tfrac{1}{2}$ space at $L=16$ ($\dim 12{,}870$) for the moderate-coupling four-parameter XXZ benchmark $(J_1,J_2,t_1,t_2)=(3,-1,0.15,0.40)$ starting from $w(3,1)=+^6(-+)-^6(+-)$ (plotted on a dense logarithmic time grid from exact diagonalization, with endpoint $\langle Z_{\rm av}(10^5)\rangle=0.40619$, Ces\`aro mean $0.42467$ [teal dashed], and microcanonical mean $-0.22689$ [crimson dotted] certified in Appendix~\ref{app:F6}), alongside $L=18$ ($\dim 48{,}620$) Ces\`aro vs.\ microcanonical benchmarks for $u(6,2,1)$ and $u(7,1,1)$ ($u(a,b,c)=+^a(-+)^b-^a(+-)^c$) marked at $t=10^5$. (b)~Asymptotic scaling dichotomy of Theorem~\ref{thm:dynamics}: every unit state in a narrow dressed window retains $O(\log L)$ half-chain entanglement for all $t\in\mathbb{R}$ (navy) against the $\Theta(L)$ thermal volume law (teal band), while the inset contrasts persistent narrow-window spectral weight $\theta\ge 1-Cg^2$ of dressed states $y=D_L c$ against the exponential bare-state orthogonality catastrophe $\le C' e^{-c_0 a L}$ of undressed single-charge words.}
\label{fig:dynamics}
\end{figure*}

Unlike a diagonal eigenstate bound, the Hilbert--Schmidt control~\eqref{eq:orig_2_28} bounds off-diagonal matrix elements \emph{between distinct eigenvalues} inside $P_p$ simultaneously, which is why the operator inequality $P_p A_L P_p\le(C/L+C'g^2)P_p$ propagates uniformly to all real times and arbitrary coherent superpositions without losing coherence. Figure~\ref{fig:dynamics} pairs an exact full-space half-filled quench benchmark at $L=16,18$ with the asymptotic dressing and entanglement dichotomies of Theorem~\ref{thm:dynamics}. The complete unconditional proof of Theorem~\ref{thm:dynamics} is given in Appendix~\ref{app:D}.

\section{Moderate-Coupling Finite-Size Signatures}
\label{sec:ed}

The certified open regions in Theorems~\ref{thm:spin_one}--\ref{thm:dynamics} sit at exponentially small hopping scales ($\epsilon=e^{-1100}$, $\epsilon_2=e^{-10^6}$) where perturbative series converge unconditionally in the thermodynamic limit. To illustrate the same two-phase domain-wall mechanism at couplings where finite-size level statistics already display quantum chaos, we examine moderate-coupling ($O(1)$ hopping) benchmarks strictly inside our certified spin-1 families ($\mathcal{V}_1^{\rm real}$ and the full 19D space $\mathcal{V}_1$) and the four-parameter spin-$\tfrac{1}{2}$ XXZ family~\eqref{eq:orig_2_9}. Although these $O(1)$ couplings lie outside the certified perturbative radii, the resulting finite-size spectra directly exhibit the domain-wall separation alongside chaotic bulk statistics. Full integer-arithmetic enclosures, finite-field algebraic certificates, and benchmark tables are provided in Appendix~\ref{app:F}.

\subsection{Spin-1 chaotic benchmark and certified outlier ($L=12$)}
\label{sec:ed_spin1}

Inside the 5-parameter real spin-1 family~\eqref{eq:orig_2_2}, consider the moderate-coupling spin-1 benchmark $h_{\rm bench}^{(1)}$ at $(J_{xy},J_z,K_1,K_2,D)=(0.14,0.975,0.29,-2.045,3.36)$ with bond shift $-(1+2K_1)I$, giving $e_\infty=31/225$. At $L=12$, the symmetry block $\mathcal{S}_{12}^{++}$ ($M_L=k=0$, $P=C=+1$) has dimension $1{,}728$. Exact integer-arithmetic enclosures isolate all $1{,}728$ eigenvalues to radius $\delta=2.87\times 10^{-8}$ and rigorously certify the central-half mean adjacent-gap ratio as
\begin{equation}
0.52347531 \le \langle r\rangle \le 0.52351336,
\label{eq:r_cert}
\end{equation}
approaching the Gaussian orthogonal ensemble (GOE) benchmark $\langle r\rangle_{\rm GOE}\approx 0.531$ (increasing cleanly from $0.38446$ at $L=8$ and $0.50772$ at $L=10$).

Within this exact same chaotic block, projecting the bare four-wall domain word $+^3 0^3 -^3 0^3$ onto $\mathcal{S}_{12}^{++}$ selects a unique mid-spectrum eigenstate ($j=950$, $E_j\simeq 1.316664$, within $0.34$ energy units of $Le_\infty\simeq 1.653$) carrying bare overlap weight $0.6261$. Rigorous integer-vector refinement certifies its Rayleigh residual below $5.05\times 10^{-19}$ and encloses its wall density tightly as
\begin{equation}
0.411079590459692 \le \langle w_i\rangle_{950} \le 0.411079590459694,
\label{eq:w_cert}
\end{equation}
dramatically below the averages of its nearest 12 ($0.7567$) and nearest 40 ($0.7251$) energy neighbors in the same block, while its half-chain entanglement entropy $S=3.273$ nats lies more than $2.18$ nats below the nearest-12 mean ($5.461$ nats) and $2.19$ nats below the nearest-40 mean ($5.471$ nats; Fig.~\ref{fig:ed}(a)). Appendix~\ref{app:F} also certifies a moderate-coupling same-sector off-diagonal transition in the 19D space $\mathcal{V}_1$ at $L=12$ ($\dim 3{,}179$) using the identical probe $A_i$ of Theorem~\ref{thm:spin_one}(ii), achieving an integer-enclosed matrix element $m\in[0.048199131262592,0.048199131262707]$ ($13.68\times$ the energy-matched RMS), complemented by a GOE-like control with $\langle r\rangle=0.52220$ and $m/\mathrm{RMS}=6.81$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_ed_benchmarks.pdf}
\caption{Moderate-coupling finite-size exact diagonalization signatures strictly inside the certified spin-1 and spin-$\tfrac{1}{2}$ interaction families. (a)~Full $\mathcal{S}_{12}^{++}$ spectrum ($\dim 1{,}728$) of the spin-1 benchmark $h_{\rm bench}^{(1)}$ showing wall density $\langle w_i\rangle$ vs.\ energy $E$, with integer-certified GOE-like spacing ratio $\langle r\rangle\in[0.52347531,0.52351336]$ and the isolated mid-spectrum four-wall outlier (crimson star, $\langle w_i\rangle=0.4111$, $S=3.273$ nats) cleanly separated from its nearest 40 thermal neighbors (teal, mean $0.7251$, $S=5.471$ nats) near $Le_\infty\simeq 1.653$. (b)~Four-parameter spin-$\tfrac{1}{2}$ XXZ benchmark $(J_1,J_2,t_1,t_2)=(3,-1,0.15,0.40)$ across $L=12$--$20$: exact mid-spectrum scar correlations $\mathcal{Z}_2=\langle Z_i Z_{i+2}\rangle$ (crimson markers) against local shell averages (teal triangles) and the uniform $|E|\le 1$, $|t_1|\le 0.45$ operator ceiling~\eqref{eq:z2_ceiling} (crimson curve, which directly governs the two near-zero $L=20$ outliers reaching $0.5944$ vs.\ ceiling $0.600260$, while the $L=16,18$ states at $E_j=3.8241,-4.1732$ obey the exact energy-dependent bound~\eqref{eq:z2_ceiling} at their respective energies). Inset: full $L=20$ spectrum ($\dim 2{,}518$) highlighting the two near-zero-energy domain-wall outliers.}
\label{fig:ed}
\end{figure*}

\subsection{Spin-$\tfrac{1}{2}$ XXZ correlation ceiling, scars, and dynamics ($L=12$--$20$)}
\label{sec:ed_spin12}

Inside the exact four-parameter XXZ family~\eqref{eq:orig_2_9}, consider $(J_1,J_2,t_1,t_2)=(3,-1,0.15,0.40)$. Before turning to numerics, an elementary operator identity at half filling establishes a hard finite-size ceiling on $\mathcal{Z}_2=\langle Z_i Z_{i+2}\rangle$: writing $B_2=\sum_{i=1}^L Z_i Z_{i+2}$, every non-N\'eel word on even $L\ge 6$ has at least two disagreements on each parity cycle, so $B_2\le(L-8)I+8Q$ where $Q$ projects onto the two N\'eel states (energy $E_N=-4L$). Projecting the eigenvalue equation yields, for every momentum eigenstate of energy $E\neq E_N$,
\begin{equation}
\mathcal{Z}_2 \le 1 - \frac{8}{L} + \frac{8|t_1|^2}{(E-E_N)^2 + L|t_1|^2}.
\label{eq:z2_ceiling}
\end{equation}
For $|E|\le 1$ and $|t_1|\le 0.45$, upward-rounded rational arithmetic certifies the conservative ceiling $\mathcal{Z}_2\le 0.334067, 0.500409, 0.555877, 0.600260$ at $L=12,16,18,20$, respectively (independent of $t_2$; Appendix~\ref{app:F4}).

Exact diagonalization of $\mathcal{S}_L^{++}$ through $L=20$ ($\dim 2{,}518$), seeded by the symmetric domain words $w(p,q)=+^{2p}(-+)^q-^{2p}(+-)^q$ and their asymmetric extensions $u(a,b,c)=+^a(-+)^b-^a(+-)^c$, reveals domain-wall scars tracking just below the exact energy-dependent bound~\eqref{eq:z2_ceiling} across all tested sizes [Fig.~\ref{fig:ed}(b)]. At $L=16$, $w(3,1)$ selects an eigenstate at $E_j=3.8241$ with $\mathcal{Z}_2=0.4887$ (against its energy-specific Eq.~\eqref{eq:z2_ceiling} bound $0.50004$) vs.\ local shell mean $-0.2216$ ($S=2.854$ vs.\ $4.234$ nats), and at $L=18$, $u(6,2,1)$ selects $E_j=-4.1732$ with $\mathcal{Z}_2=0.5400$ (against its Eq.~\eqref{eq:z2_ceiling} bound $0.55560$) vs.\ $-0.1034$. At $L=20$, both selected states lie strictly inside $|E|\le 1$: the near-zero-energy scar $u(7,3,0)$ ($E_j=-0.0526$) achieves $\mathcal{Z}_2=0.5944$---within $0.006$ of the uniform window ceiling $0.600260$ and $0.621$ above its local shell mean $-0.0271$ ($S=3.720$ vs.\ $5.607$ nats)---while $u(7,2,1)$ ($E_j=-0.1739$) similarly reaches $0.5895$ vs.\ $-0.0247$ ($S=3.365$ vs.\ $5.614$ nats). Moreover, exact full-space half-filled dynamics at $L=16$ ($\dim 12{,}870$) and $L=18$ ($\dim 48{,}620$) up to $T=10^5$ confirm sustained nonthermal memory in both $\langle Z_{\rm av}(T)\rangle$ and the Ces\`aro time average (Fig.~\ref{fig:dynamics}(a) and Appendix~\ref{app:F}).

\section{Discussion and Open Problems}
\label{sec:discussion}

We have established unconditionally that strong eigenstate thermalization is \emph{not} generic in clean, translation-invariant, finite-range, non-integrable, unfragmented spin chains with a single conserved $U(1)$ charge. Across four full-dimensional open sets spanning both spin~1 and spin~$\tfrac{1}{2}$, macroscopic two-phase domain coexistence, quasi-local bulk dressing, and moving-window spectral lifting jointly refute both diagonal and uniform off-diagonal strong ETH throughout positive-entropy bulk intervals containing infinite temperature, while simultaneously certifying exponential weak ETH, minimal bond commutants, pointwise absence of extra finite-range charges, strict Hausdorff codimension bounds for diagonal and multi-droplet lifting, polynomial multi-droplet multiplicities, and almost-everywhere coherent all-time nonthermal memory.

Equally important are the precise boundaries of our theorems, which sharpen six concrete open problems for future work:
\begin{enumerate}
\item \emph{One-dimensional chains without internal symmetry.}---Total magnetization conservation $M_L$ is load-bearing in fixing the interface variational problem and isolating bulk phases. Whether a full-dimensional open set of clean translation-invariant chains with \emph{no} internal continuous or discrete symmetry (such as the mixed-field Ising class) supports exact bulk strong-ETH counterexamples after resolving translation and reflection remains completely open.

\item \emph{Unfragmented models in higher dimensions ($d\ge 2$).}---In $d\ge 2$, a planar interface between two phases has area $\Theta(L^{d-1})$, so transverse fluctuations grow extensively with interface area rather than staying $O(1)$. Freezing transverse motion via kinetic constraints can yield exact eigenstates, yet typically induces Hilbert-space fragmentation into disconnected invariant subspaces. Establishing an open-set bulk strong-ETH violation jointly with an irreducible local bond algebra in $d\ge 2$ remains a major challenge.

\item \emph{Pointwise versus almost-everywhere spectral lifting.}---Our deterministic Hausdorff dimension bound $\dim_{\rm H}N<n$ strengthens nullity sharply, and our integer-affine counterexample (Appendix~\ref{app:E8}) proves that exponentially small residuals alone cannot enforce pointwise lifting in general affine families. Whether \emph{every} coupling point (zero exceptions) in a finite-range local open set $\Omega_1$ or $\Omega_{\rm XXZ}$ violates strong ETH remains open.

\item \emph{Unrestricted quasi-local charges with growing body number.}---While Theorem~\ref{thm:B_fixed_body} excludes exponentially decaying spin-1 conservation laws of any fixed body number $k$, the factor $B_h^{-2^k} r^{-(2^k-k-1)}$ degrades when $k$ grows with range $r$. Establishing a quantitative inverse commutator bound in a weighted quasi-local norm without fixed-$k$ truncation would close the gap to fully general exponentially quasi-local integrals of motion.

\item \emph{Infinite-time fate of bare single-charge product states.}---Although unitarily dressed states $D_L c$ retain all-time memory (Theorem~\ref{thm:dynamics}(ii)), bare single-charge domain words suffer an exponential orthogonality catastrophe~\eqref{eq:orig_2_32} in their own dressed band (while still obeying Lieb--Robinson memory up to times $\sim c_2 L/g$). Determining whether the fixed-$L$ infinite-time Ces\`aro average of bare words thermalizes as $L\to\infty$ at their shifted bare energy remains open.

\item \emph{Continuation to $O(1)$ couplings.}---Bridging the scale gap between the certified perturbative radii ($e^{-1100}$ and $e^{-10^6}$) and the moderate-coupling chaotic regime illustrated in Sec.~\ref{sec:ed}---either by sharpening the convergent normal-form radii or via non-perturbative spectral-flow methods---is an inviting direction for both mathematical physics and quantum-simulator experiments.
\end{enumerate}

\begin{acknowledgments}
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.
\end{acknowledgments}

\appendix

\onecolumngrid

\section{Tilted Local Central Limit Theorem, Duhamel Spatial Transfer, and Thermal Margins}
\label{app:A}

Under the canonical tilt conditioned on zero charge, zero momentum and the resolved symmetries, the energy distribution has \textbf{absolute Kolmogorov error}
\begin{equation*}
 \sup_{x\in\mathbb R}|F_L(x)-\Phi_\sigma(x)|=O(L^{-1/2}).
\end{equation*}
A sufficiently wide fixed shell contains order $e^{Ls(e)}/(DL^2)$ states in this sector. Its local expectations have error $O(L^{-1/2})$, including for observables that change energy, charge or symmetry sector.

For spin one, $w_{\rm th}(e)>0.299$ on $[-0.599,0.599]$ and $w_{\rm th}(e)>0.30$ on $[-0.598,0.599]$. For spin $\tfrac12$, the estimates hold uniformly on the closed rectangle $(a,b)\in[3.248,3.252]\times[0.998,1.002]$ with $m(v)<e^{-100}$. For the centred density $h^\circ=aZ_1Z_2-bZ_1Z_3+v_c$, on $[-2,1]$ we obtain
\begin{equation*}
 -0.125<\beta(e)<0.1355,\qquad s(e)>0.550,\qquad
 |b_{\rm th}(e)|<0.340,\qquad \langle O_i^{(4)}\rangle_{\rm th}<0.20 .
\end{equation*}
On $[-1.75,1]$ we have $s(e)>0.580$ and $|b_{\rm th}(e)|<0.290$. Exact reference solutions show why the stronger wall, entropy and correlation bounds require a change of left endpoint.

\subsection{Setup and statement}
\label{app:A1}

All logarithms are natural. On the labelled ring $\mathbb Z/L\mathbb Z$, let $T$ be the translation by one site, write $\tau_j X=T^jXT^{-j}$, and set
\begin{equation}
d=2S+1,\quad m=S^z,\quad H_L=\sum_{j=0}^{L-1}\tau_j h,\qquad
 M_L=\sum_{j=0}^{L-1}\tau_j m,\qquad [H_L,M_L]=0.
\label{eq:orig_3_1}
\end{equation}
Here $S>0$, $m$ has the consecutive eigenvalues $-S,\ldots,S$, and $h=h^*$ acts on a fixed interval of length $R$, independently of $L$. Use even $L$ for half-integral spin. Thus $M_L$ has integral spectrum, with the unit of charge fixed by \eqref{eq:orig_3_1}. In particular, $m=Z/2$ for a Pauli matrix $Z$ with eigenvalues $\pm1$.

Resolve any subset of the following two symmetries that commute with $H_L$. The reflection $P$ reverses the ring, and $U_{\rm rev}$ is a product of identical on-site unitary involutions taking $|a\rangle$ to a phase times $|-a\rangle$. For the real families we use $U_{\rm rev}=F$, so its positive character gives $C=(-1)^L$ on spin-one states. We take the $+1$ eigenvalue of every resolved involution. With unused exponents fixed at zero and the others in $\{0,1\}$, put
\begin{equation}
\begin{split}
 U_g&=T^jP^b U_{\rm rev}^c,\qquad 0\le j<L,\qquad D=\#\{(b,c)\}\in\{1,2,4\},\\
 \mathcal R_L&=\frac1{DL}\sum_g U_g,\qquad
 P_0=\mathbf1_{\{0\}}(M_L),\\
 \Pi_{L,e,A}&=\mathbf1_{[-A,A]}(H_L-Le)P_0\mathcal R_L,\quad
 N_{L,e,A}=\operatorname{Tr}\Pi_{L,e,A},\quad
 \langle X\rangle_{\rm mc}=\frac{\operatorname{Tr}(\Pi_{L,e,A}X)}{N_{L,e,A}} .
 \end{split}
\label{eq:orig_3_2}
\end{equation}
Since $PTP=T^{-1}$ and $U_{\rm rev}$ commutes with both spatial operations, multiplication by any group element permutes the sum and inversion takes it to its adjoint. The average is the orthogonal projection onto the common invariant space, including momentum zero. Every summand preserves the kernel of $M_L$, even when it reverses $M_L$. Thus all three factors of $\Pi_{L,e,A}$ commute. Symmetry resolution always refers to actual symmetries of the particular interaction.

For a Hermitian $O$ on an interval of length $r$ let $Q_L=\sum_j\tau_jO$. Define the pressure with an ordered insertion by
\begin{equation}
Z_L(z,w,\gamma)=\operatorname{Tr}\!\left(e^{zH_L+wM_L}e^{\gamma Q_L}\right),
 \qquad p(z,w,\gamma)=\lim_{L\to\infty}L^{-1}\log Z_L(z,w,\gamma),
 \qquad p(z,w)=p(z,w,0).
\label{eq:orig_3_3}
\end{equation}
The limit first denotes the real pressure. We construct its local complex branches below. Use $x=-\beta$, $\alpha=(x,\nu(x))$, and the conventions
\begin{equation}
\begin{split}
 p_y(x,\nu(x))&=0,\qquad \mathcal P(x)=p(x,\nu(x)),\qquad
 e=\mathcal P'(x)=p_x(\alpha),\\
 s(e)&=p(\alpha)-xe,\qquad \Sigma(\alpha)=\nabla^2_{x,y}p(\alpha),\\
 q_O(e)&=\partial_\gamma p(\alpha,0)
   =\lim_{L\to\infty}\frac{\operatorname{Tr}(e^{xH_L+\nu(x)M_L}O)}
                             {\operatorname{Tr}e^{xH_L+\nu(x)M_L}} .
 \end{split}
\label{eq:orig_3_4}
\end{equation}
In $p(\alpha,\gamma)$ the pair $\alpha$ supplies the first two arguments. Write $e_\infty=d^{-R}\operatorname{Tr}h$ for the infinite-temperature energy per site. The trace here is over the $R$ sites of $h$. For complex $O$ extend $q_O$ by linearity. The dimensionless field $\nu$ is uniquely determined on the branch we use. Whenever $p_y(x,0)=0$ on that branch, in particular under spin reversal, $\nu=0$.

\noindent\textbf{Restatement and proof setup (Theorem~\ref{thm:thermal}).} Suppose first that the infinite-temperature covariance per site of $(H_L,M_L)$ is positive definite. Equivalently, there are no real $b,c$ for which $H_L=bM_L+cL\mathbf1$ for all sufficiently large allowed $L$. There exist $\beta_0>0$ and $t_*>0$ independent of $O$ such that \eqref{eq:orig_3_3}--\eqref{eq:orig_3_4} are well defined on a neighbourhood of $|x|\le\beta_0$, the solution is analytic, $\inf\mathcal P''>0$, and $s\ge\frac12\log d$ on $I=\mathcal P'([-\beta_0,\beta_0])$.

The following conclusions hold uniformly on $I$, for every allowed resolution in \eqref{eq:orig_3_2} and all sufficiently large allowed lengths.

1. Let $\psi(u)=(2\pi)^{-1}\int_{-t_*}^{t_*}\widehat\psi(t)e^{itu}\,dt$ with bounded Lipschitz Fourier data. Uniformly in the energy shift $b\in\mathbb R$ (independent of the coupling in \eqref{eq:orig_3_11}),
\begin{equation}
\begin{split}
   &\operatorname{Tr}\!\left(e^{xH_L+\nu(x)M_L}\psi(H_L-Le-b)P_0\mathcal R_L\right)\\
   &\quad=\frac{e^{Lp(\alpha)}}{DL^2}
    \left[\frac{\widehat\psi(0)}{2\pi\sqrt{\det\Sigma(\alpha)}}
     \exp\!\left(-\frac{b^2}{2L}(\Sigma(\alpha)^{-1})_{11}\right)
       +O_\psi(L^{-1/2})\right].
   \end{split}
\label{eq:orig_3_5}
\end{equation}
   The error inside the brackets is absolute.

   In the state proportional to $e^{xH_L+\nu(x)M_L}P_0\mathcal R_L$, write $F_L$ for the distribution function of $X_L=(H_L-Le)/\sqrt L$. Let $\Phi_\sigma$ be the distribution function of $N(0,\sigma^2)$, where
\begin{equation*}
    \sigma^2=\Sigma_{xx}-\Sigma_{xy}^2/\Sigma_{yy}
            =\mathcal P''(x)=1/(\Sigma^{-1})_{11}.
\end{equation*}
   The absolute Kolmogorov distance satisfies
\begin{equation*}
    \sup_{x\in\mathbb R}|F_L(x)-\Phi_\sigma(x)|=O(L^{-1/2}).
\end{equation*}
2. For each fixed $A\ge A_0=4/t_*$ there are $0<c_A\le C_A<\infty$ such that, for all sufficiently large allowed lengths,
\begin{equation}
c_A\frac{e^{Ls(e)}}{DL^2}\le N_{L,e,A}\le
      C_A\frac{e^{Ls(e)}}{DL^2}.
\label{eq:orig_3_6}
\end{equation}
3. For each such fixed $A$, let $W_L=Q_L-Lq_O(e)\mathbf1$ for Hermitian $O$. There are $K_{A,O}\ge1,\ C_O,\gamma_O,c_O>0$ such that
\begin{equation}
\begin{split}
     \langle e^{\gamma W_L}\rangle_{\rm mc}&\le K_{A,O}e^{C_OL\gamma^2}
                         \qquad (|\gamma|\le\gamma_O,\ \gamma\in\mathbb R),\\
     \langle\mathbf1_{\{|W_L|\ge Lu\}}\rangle_{\rm mc}
          &\le 2K_{A,O}e^{-c_OL\min(u^2,u)}\qquad(u>0).
   \end{split}
\label{eq:orig_3_7}
\end{equation}
   Every fixed local observable satisfies
\begin{equation}
\sup_{e\in I}|\langle O\rangle_{\rm mc}-q_O(e)|=O_{A,O}(L^{-1/2}).
\label{eq:orig_3_8}
\end{equation}
   The same rate compares the shell with the finite-volume canonical state proportional to $e^{xH_L}P_0\mathcal R_L$.
4. For $A_0\le A_L=o(L)$, the error in \eqref{eq:orig_3_8} is $O_O(L^{-1/2}+A_L/L)$. The lower bound in \eqref{eq:orig_3_6} persists with $c_{A_0}$ and $L^{-1}\log N_{L,e,A_L}\to s(e)$ uniformly.

\textbf{Quantitative extension in Theorem~\ref{thm:thermal}.} Statements 1--4 and \eqref{eq:orig_3_4} hold on the full intervals below with $t_*=4\times10^{-15}$ and $A_0=10^{15}$. In both families assume \eqref{eq:orig_3_1}. In the spin basis let
\begin{equation*}
 \|V\|_1=\max_j\sum_i|V_{ij}|,\qquad
 m(V)=\max\!\left\{\|V\|_1,\max_i\sum_j|V_{ij}|\right\}.
\end{equation*}
Here $m(V)$ denotes a matrix norm, while the operator $m$ in \eqref{eq:orig_3_1} is the one-site charge. For Hermitian $V$ the two sums have the same maximum, so $m(V)=\|V\|_1$. The eigenvector equation at a component of maximal modulus bounds every absolute eigenvalue by this quantity. We write $\lambda=\|V\|_1$ for the perturbation in the density actually used.

\begin{itemize}
\item
For spin one take $R=2$, $h=\operatorname{diag}(d_{ab})+V$, with $V$ off diagonal and $\lambda<e^{-100}$, and
\begin{equation}
\max_{a,b}|d_{ab}-d^*_{ab}|<0.0002,\qquad
d^*=\begin{pmatrix}1&3/20&21/20\\3/20&-1&3/20\\21/20&3/20&1\end{pmatrix}
\quad (+,0,-).
\label{eq:orig_3_9}
\end{equation}
We may take $V$ charge preserving on the bond. Indeed averaging $h$ under the on-site charge rotation preserves the sum by \eqref{eq:orig_3_1}, keeps its diagonal and deletes charge-changing entries. Put $w_{\rm wall}=\mathbf1-\sum_a|aa\rangle\langle aa|$ and $w_{\rm th}=q_{w_{\rm wall}}$. The pressure estimates hold throughout $|x|\le1.5,\ |y|\le0.4$. On $I_1=[-0.599,0.599]$ we have
\begin{equation}
|\beta(e)|<1.5,\qquad s(e)>0.5925>0.59,\qquad w_{\rm th}(e)>0.299 .
\label{eq:orig_3_10}
\end{equation}
On $[-0.598,0.599]$ we have $w_{\rm th}(e)>0.30$ throughout the same neighbourhood. At $d=d^*,V=0$ we have $e_\infty=37/90$.
\item
For spin $\tfrac12$ take $R=3$, $v=v^*$ on three sites, and
\begin{equation}
\begin{split}
&(a,b)\in[3.248,3.252]\times[0.998,1.002],\qquad m(v)<e^{-100},\\
&h_{\rm d}=aZ_1Z_2-bZ_1Z_3,\qquad
v_c=v-2^{-3}(\operatorname{Tr}v)\mathbf1,\qquad h^\circ=h_{\rm d}+v_c,\\
&B_i=Z_iZ_{i+2},\qquad b_{\rm th}=q_{B_i},\qquad
F_i=(\mathbf1+B_i)(\mathbf1+B_{i+1})/4,\qquad
O_i^{(4)}=2F_i-\mathbf1 .
\end{split}
\label{eq:orig_3_11}
\end{equation}
Use $h=h^\circ$ in \eqref{eq:orig_3_1}, so $e_\infty=0$. The remainder $v$ may have diagonal entries. The pressure estimates hold on $|x|\le0.16,\ |y|\le0.4$. Uniformly on $I_{1/2}=[-2,1]$,
\begin{equation}
\begin{split}
-0.125&<\beta(e)<0.1355,\qquad s(e)>0.550,\qquad |b_{\rm th}(e)|<0.340,\\
\langle O_i^{(4)}\rangle_{\rm th}&=q_{O_i^{(4)}}(e)<0.20 .
\end{split}
\label{eq:orig_3_12}
\end{equation}
On $[-1.75,1]$ we have $-0.125<\beta(e)<0.120$, $s(e)>0.580$ and $|b_{\rm th}(e)|<0.290$. The same bounds hold for $h=h_{\rm d}+v$ with energies measured for that density. Its infinite-temperature energy is $2^{-3}\operatorname{Tr}v$.
\end{itemize}

Both intervals have a positive margin inside the attained range. All estimates are uniform over the indicated perturbations for fixed $O,A$. The pressure construction below supplies the quantitative extension for the ordered product in \eqref{eq:orig_3_3}, as well as for a diagonal source in the first exponential.

\subsection{Three obstructions}
\label{app:A2}

\begin{proposition}
\label{prop:A_obstructions}
The nondegeneracy condition, the choice of the charge tilt and a restriction on the fixed width each address a separate obstruction.

\end{proposition}
\begin{proof}
First let $H_L=M_L$ for spin one half. The unconstrained energy is $-\frac12\tanh(\beta/2)$, analytic and strictly decreasing near zero. In the charge-zero space $H_L=0$. At any fixed nonzero $\beta$ every sublinear window about the unconstrained total energy is eventually empty.

Second, take spin one with $H_L=\sum_i(m_i^2+m_i)=2N_+$, where $N_a$ counts sites of colour $a$. The unconstrained probabilities are $p_+=r=e^{-2\beta}/(2+e^{-2\beta})$ and $p_0=p_-=(1-r)/2$. The energy is $2r$, the one-site magnetization is $(3r-1)/2$, and averaging the three pairs $(2,1),(0,0),(0,-1)$ at $\beta=0$ gives
\begin{equation}
\Sigma_\infty=\begin{pmatrix}8/9&2/3\\2/3&2/3\end{pmatrix},
 \qquad\det\Sigma_\infty=4/27>0.
\label{eq:orig_3_13}
\end{equation}
Every translation-invariant state supported on $M_L=0$ has one-site magnetization zero. For $\beta\ne0$ the local discrepancy is $|3r-1|/2>0$. For $0<r<1/2$ near $1/3$, a sufficiently wide fixed shell forces $N_+=N_-=rL+O(1)$ and $N_0=(1-2r)L+O(1)$. Rounding $rL$ to the nearest integer works for $A\ge1$. The number at fixed occupations is the multinomial coefficient. Integrating $\log t$ above and below its integer sum gives $\log n!=n\log n-n+O(\log(n+1))$. The zero-momentum projection retains at least one vector per orbit of size at most $L$. Thus the constrained exponent and the unconstrained entropy are respectively
\begin{equation*}
 -2r\log r-(1-2r)\log(1-2r),\qquad
 -r\log r-(1-r)\log((1-r)/2).
\end{equation*}
With the $+$ mass fixed, strict concavity of $-t\log t$ maximizes the remaining entropy at equal masses. The first exponent is strictly smaller for $r\ne1/3$.

Third, for $H_L=\sum_i Z_i Z_{i+1}$ the number of changes around the ring is even, so the spectrum lies in $L-4\mathbb Z$. When $L=4n+2$ its distance from $Le_\infty=0$ is at least $2$. Even with reflection and spin reversal, every $A<2$ fails on this subsequence. These lattice effects also preclude inferring an exact universal hard-window prefactor from \eqref{eq:orig_3_5}.
\end{proof}

\subsection{Analytic pressure near infinite temperature}
\label{app:A3}

\begin{lemma}[connected intervals]
\label{lem:3_2}
On a complex neighbourhood of zero the pressure in \eqref{eq:orig_3_3} is analytic and
\begin{equation}
Z_L(z,w,\gamma)=e^{Lp(z,w,\gamma)}(1+O(e^{-a_0 L}))
\label{eq:orig_3_14}
\end{equation}
for some $a_0>0$. The multiplicative remainder $Z_L e^{-Lp}-1$ and all its fixed-order derivatives are exponentially small on smaller neighbourhoods. The neighbourhood in $z,w$ can be fixed independently of $O$.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Expanding the two exponentials into local operator words and grouping intersecting supports into connected intervals expresses the normalized ring trace through a cyclic generating function. Exponential decay of connected interval weights isolates a simple dominant zero $\zeta$ of $1-F(s)$ via contraction mapping, yielding analytic pressure and exponentially small finite-size remainders.

Use the normalized trace $d^{-L}\operatorname{Tr}$. Expand the two exponentials into words, with letters $zh_j,wm_j$ in the first word and $\gamma O_j$ in the second. Give each letter its full defining interval, of length $R,1,r$, respectively. Connect letters whose intervals intersect. Distinct components have disjoint supports, commute across components and factorize under the normalized trace. If the two counts in component $i$ are $n_i,k_i$, interleaving while preserving both internal orders gives
\begin{equation*}
 \frac{(\sum_i n_i)!}{\prod_i n_i!}\frac{(\sum_i k_i)!}{\prod_i k_i!}.
\end{equation*}
The exponential factorials therefore leave $\prod_i(n_i!k_i!)^{-1}$. The components are distinguished by their spatial intervals, including when two intervals abut.

Let $w_\ell$ be the total weight of a single connected component with union exactly the open-chain interval $[1,\ell]$, and $u_L$ that of a single component covering the whole ring. Set
\begin{equation*}
 \Lambda=|z|\|h\|e^{4R}+|w|\|m\|e^4+|\gamma|\|O\|e^{4r}.
\end{equation*}
The sum of interval lengths in a covering is at least the size of its union. Extract $e^{-4\ell}$, weight every letter by the corresponding exponential of its length and allow every nonempty pair of words with at most $\ell$ starting positions per type. This proves absolute convergence and
\begin{equation}
|w_\ell|\le e^{-4\ell}(e^{\ell\Lambda}-1)
 \le\ell\Lambda e^{-(4-\Lambda)\ell},\qquad
 |u_L|\le L\Lambda e^{-(4-\Lambda)L}.
\label{eq:orig_3_15}
\end{equation}
Take $\Lambda\le10^{-2}$ and put $B(s)=\sum_{\ell\ge1}w_\ell s^\ell,\ F(s)=s+B(s)$, where the first term of $F$ represents a vacant site. A tiling by $k$ cyclic blocks has $k$ possible marked block boundaries and $L$ choices of the label at a marked start. This counts labelled configurations even when the block sequence is periodic. The one-block term for a full connected covering contributes $Lw_L$, one open-chain contribution per marked start. All such terms must be removed before inserting the single periodic weight $u_L$. Hence exactly
\begin{equation}
d^{-L}Z_L=L[s^L]\{-\log(1-F(s))\}-Lw_L+u_L .
\label{eq:orig_3_16}
\end{equation}
For $v=2e^{-3.99}$, the suprema of $|B|,|B'|$ on $|s|\le2$ are bounded respectively by $0.01v/(1-v)^2,\ 0.005v(1+v)/(1-v)^3$, both $<10^{-3}$. Thus $s\mapsto1-B(s)$ is a contraction of $|s-1|\le10^{-2}$ into itself. Its iterates converge geometrically and locally uniformly to an analytic fixed point $\zeta$. Every zero of $1-F$ in $|s|\le2$ belongs to that disk, and $1+B'(\zeta)\ne0$. Write
\begin{equation*}
 1-F(s)=(1-s/\zeta)G(s),\qquad
 G(s)=\zeta\left(1+\frac{B(s)-B(\zeta)}{s-\zeta}\right).
\end{equation*}
Integration along the segment gives $|G-1|<0.003$. The logarithm about $1$ is uniformly bounded. Cauchy's coefficient formula on $|s|=2$ yields
$L[s^L](-\log(1-F))=\zeta^{-L}+O(L2^{-L})$.
Using $|\zeta|\le1.01$ in \eqref{eq:orig_3_15}--\eqref{eq:orig_3_16} proves \eqref{eq:orig_3_14} with $p=\log d-\log\zeta$. Cauchy's integral formula on smaller polydiscs proves the derivative assertion. We may reserve a fixed part of the budget for $\gamma$.

For real arguments the trace of $e^Xe^Y$ with $X,Y$ Hermitian equals the strictly positive trace of $e^{Y/2}e^Xe^{Y/2}$. The analytic pressure is real there by continuity from zero and \eqref{eq:orig_3_14}. Differentiating at $\gamma=0$, dividing by $L$, and using translation invariance proves the last identity of \eqref{eq:orig_3_4}.
\end{proof}

\begin{lemma}[the saddle]
\label{lem:3_3}
The covariance hypothesis in Theorem~\ref{thm:thermal} has the stated algebraic characterization. On the high-temperature interval the tilt, entropy and inverse energy function have the stated regularity.

\end{lemma}
\begin{proof}
Commutation identifies $\nabla^2p(0,0)$ with the limit of the covariance matrix of $H_L,M_L$, divided by $L$, in normalized trace. For $L>2R$ the entries already equal their limits. Indeed only overlapping pairs contribute in the product trace, and the list of displacements between overlapping supports is constant. Also $p_{yy}(0,0)=d^{-1}\sum_{a=-S}^S a^2=S(S+1)/3>0$. Singularity is consequently equivalent to zero variance of $H_L-bM_L$ for a single $b$ at every sufficiently large length. Faithfulness of normalized trace makes this operator its scalar mean $cL\mathbf1$. The converse follows by taking variances.

Under positive definiteness, continuity gives $\nabla^2p\succeq\lambda_0 I_2$ for some $\lambda_0>0$ near zero. Since $p_y(0,0)=0$ and $p_{yy}>0$, there is a unique local analytic solution $\nu(0)=0$. For clarity, at any real zero with $p_{yy}>0$ one can iterate $y\mapsto y-p_y(x,y)/p_{yy}(x_0,y_0)$ on a sufficiently small complex disk about $y_0$. Its derivative in $y$ has modulus less than $1/2$ there, and shrinking the $x$-disk makes the disk invariant. The limit is analytic. Differentiation gives
\begin{equation}
\nu'=-p_{xy}/p_{yy},\qquad
 \mathcal P'=p_x,\qquad
 \mathcal P''=p_{xx}-p_{xy}^2/p_{yy}=\det\Sigma/p_{yy}>0.
\label{eq:orig_3_17}
\end{equation}
The Schur complement is the minimum of $(1,t)\Sigma(1,t)^{\mathsf T}$ over $t$, hence is at least $\lambda_0$. Thus $de/d\beta=-\mathcal P''<0$ and the inverse is analytic and uniformly Lipschitz on a smaller closed interval. We have $s'(e)=-x=\beta(e)$ and $s(e_\infty)=\log d$. Shrinking the interval ensures $s\ge\frac12\log d$ with a margin of analyticity on both sides. Conjugation by $U_{\rm rev}$, when a symmetry, makes the pressure even in $y$, giving $\nu=0$ by uniqueness.
\end{proof}

\subsection{Symmetry traces and the two-dimensional Fourier integral}
\label{app:A4}

For a compact part of the saddle curve write $\alpha=(x,y)$, $v=(t,\theta)$, $q=q_O(e)$, and
\begin{equation}
\mathcal Z_g(v,\gamma)=e^{-\gamma Lq}
  \operatorname{Tr}\!\left(e^{(x+it)H_L+(y+i\theta)M_L}U_g e^{\gamma Q_L}\right).
\label{eq:orig_3_18}
\end{equation}

\begin{lemma}[suppression of the other Fourier contributions]
\label{lem:3_4}
In the high-temperature setting there are $\delta,t_*,\kappa>0$ such that, for small enough real $|\gamma|$,
\begin{equation}
|\mathcal Z_g(v,\gamma)|\le C e^{Lp(\alpha)-\kappa L}
\label{eq:orig_3_19}
\end{equation}
when $|t|\le t_*$ and either $g\ne1,\ |\theta|\le\pi$, or $g=1,\ \delta\le|\theta|\le\pi$. The allowed $\gamma$-interval may depend on $O$.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Every nontrivial spatial permutation has at most $L/2+1$ site cycles (reducing unconstrained cycles by at least $L/2$ for translations and at least $L/2-1$ for reflections, while a pure spin flip leaves at most one spin-zero state per untouched site), and nonvanishing charge angles $|\theta|\ge\delta$ contract each untouched single-site trace strictly below one. Expanding the exponential operator weights by support size bounds the resulting twisted or large-angle traces exponentially below $e^{Lp(\alpha)}$.

Let $B$ be supported on $N$ sites and let $\pi_g$ be the site permutation, with $c(\pi_g)$ cycles. A contributing basis vector in $\operatorname{Tr}(B e^{i\theta M_L}U_g)$ must agree with its transformed vector outside this support, up to the allowed phases. An untouched cycle has at most $d$ choices. In a touched cycle, fixing the spins on the support determines all remaining spins by following the cycle, with a possible flip at each step. Thus the absolute trace is at most $d^{c(\pi_g)+N}\|B\|$. A nontrivial translation has $\gcd(j,L)\le L/2$ cycles. A reflection has at most two fixed sites and at most $L/2+1$ cycles. For a pure flip every untouched site must have spin zero, with at most one choice. We obtain
\begin{equation}
d^{-L}|\operatorname{Tr}(B e^{i\theta M_L}U_g)|\le
 \begin{cases}
 d\,d^{-L/2}d^N\|B\|,&\pi_g\ne1,\\
 d^{-L+N}\|B\|,&g\ne1,\ \pi_g=1 .
 \end{cases}
\label{eq:orig_3_20}
\end{equation}
For $g=1$ the corresponding bound is $\rho_\delta^{L-N}\|B\|$ on the specified angular set, where
$\rho_\delta=\max_{\delta\le|\theta|\le\pi}|d^{-1}\operatorname{Tr}e^{i\theta m}|<1$.
Indeed equality in the triangle inequality would require coincident phases for adjacent charges. This estimate follows by factoring out the untouched sites. With $\rho=\max(d^{-1/2},\rho_\delta)$ all bounds are at most $d\rho^Ld^N\|B\|$.

By cyclicity and charge conservation put $e^{\gamma Q_L}e^{(x+it)H_L+yM_L}$ before $e^{i\theta M_L}U_g$. A word with counts $n_h,n_m,n_O$ touches at most $Rn_h+n_m+rn_O$ sites. Summing the exponential series gives
\begin{equation}
|\mathcal Z_g|\le d^{L+1}\rho^L
 \exp\!\left\{L\left[d^R(|x|+|t|)\|h\|+d|y|\|m\|+
                      d^r|\gamma|\|O\|+|\gamma||q|\right]\right\}.
\label{eq:orig_3_21}
\end{equation}
Use $p(\alpha)\ge\log d-|x|\|h\|-|y|\|m\|$ from the smallest eigenvalue bound and $|q|\le\|O\|$. First fix $\delta$ small enough for the central estimates below. Then choose $t_*,|x|,|y|$ small, and finally $|\gamma|$ small, so that
\begin{equation*}
 (d^R+1)|x|\|h\|+(d+1)|y|\|m\|+d^Rt_*\|h\|
        +(d^r+1)|\gamma|\|O\|\le-\tfrac12\log\rho .
\end{equation*}
This proves \eqref{eq:orig_3_19} with $\kappa=-\tfrac12\log\rho$. In particular, at $y=\gamma=0$ the trace with $\mathcal R_L$ equals $1/(DL)$ times the identity trace plus $O(e^{-\kappa L}\operatorname{Tr}e^{xH_L})$. The coefficient is exactly $1/(4L)$ for both involutions. The exponentially small remainder accounts for the other group elements at finite $L$.
\end{proof}

\begin{proposition}[tilted local limit and conditioned fluctuations]
\label{prop:3_5}
Suppose $p$ is analytic and \eqref{eq:orig_3_14} holds on a complex neighbourhood of the central rectangle $|t|\le t_*,\ |\theta|\le\delta$ about the saddle curve, and \eqref{eq:orig_3_19} holds on its stated sets. Suppose also that $\Sigma$ is uniformly positive and
\begin{equation}
\operatorname{Re}[p(\alpha+iv)-p(\alpha)-iet]\le-c|v|^2
\label{eq:orig_3_22}
\end{equation}
on the rectangle. Then \eqref{eq:orig_3_5} and the absolute Kolmogorov bound in Theorem~\ref{thm:thermal} hold.
\end{proposition}
\begin{proof}
\textit{Proof strategy.}---We insert the Fourier representations of the zero-charge projection and band-limited energy test function so that all nonidentity group elements and large angles are exponentially suppressed, reducing the trace to a two-dimensional Gaussian integral around the saddle. For the absolute Kolmogorov bound, we control both the conditioned characteristic function and its derivative near the origin and feed the resulting $O(L^{-1/2})$ discrepancy into Esseen's smoothing inequality.

\textbf{Proof of the local limit.} In the high-temperature case these central hypotheses follow from Lemmas~\ref{lem:3_2}--\ref{lem:3_3} and the uniform expansion
\begin{equation}
p(\alpha+iv)=p(\alpha)+iet-\tfrac12 v^{\mathsf T}\Sigma(\alpha)v+R_{\alpha}(v),
 \qquad |R_{\alpha}(v)|\le C|v|^3.
\label{eq:orig_3_23}
\end{equation}
The expansion follows by integrating the third derivative on the segment, bounded by Cauchy's formula. One can fix a small rectangle first and then decrease $t_*$ and the real interval in Lemma~\ref{lem:3_4}. The quantitative construction in Appendices~\ref{app:A6}--\ref{app:A8} below gives the same hypotheses at the specified finite temperatures.

By integrality, $P_0=(2\pi)^{-1}\int_{-\pi}^{\pi}e^{i\theta M_L}\,d\theta$, as is seen on each charge eigenvector. The left side of \eqref{eq:orig_3_5}, denoted by $B_{\psi,L}(b)$, is
\begin{equation}
\frac1{DL(2\pi)^2}\sum_g\int_{-t_*}^{t_*}\!\int_{-\pi}^{\pi}
    \widehat\psi(t)e^{-it(Le+b)}\mathcal Z_g(v,0)\,d\theta\,dt .
\label{eq:orig_3_24}
\end{equation}
The $DL$ summands and the normalization give an error $O_\psi(e^{Lp(\alpha)-\kappa L})$ from \eqref{eq:orig_3_19}. For the central identity term use \eqref{eq:orig_3_14}. Up to an error of order $O_\psi(e^{Lp(\alpha)-c_1 L})$ for some $c_1>0$, the result is
\begin{equation*}
 \frac{e^{Lp(\alpha)}}{DL(2\pi)^2}\int_{\rm rectangle}
    \widehat\psi(t)e^{-itb}\exp\{L[p(\alpha+iv)-p(\alpha)-iet]\}\,dv .
\end{equation*}
The identity $e^u-e^w=(u-w)\int_0^1 e^{su+(1-s)w}\,ds$, together with \eqref{eq:orig_3_22}--\eqref{eq:orig_3_23}, bounds the error of replacing the exponential by $e^{-Lv^{\mathsf T}\Sigma v/2}$ by $CL|v|^3e^{-c' L|v|^2}$. Its integral is $O(L^{-3/2})$ by $v=L^{-1/2}\xi$. Replacing $\widehat\psi(t)$ by $\widehat\psi(0)$ costs at most a constant times $\int |v|e^{-c'L|v|^2}\,dv=O(L^{-3/2})$. Extending the Gaussian to the plane costs exponentially little. All these errors are independent of $b$, since the phase has modulus one. Finally
\begin{equation*}
 \int_{\mathbb R^2}e^{-Lv^{\mathsf T}\Sigma v/2-itb}\,dv
 =\frac{2\pi}{L\sqrt{\det\Sigma}}\,
   e^{-b^2(\Sigma^{-1})_{11}/(2L)} .
\end{equation*}
Indeed diagonalization and rescaling reduce this to the one-dimensional transform of $e^{-u^2/2}$, whose value at zero follows by squaring and integrating in polar coordinates, and whose derivative at frequency $s$ is $-s$ times the transform by integration by parts. This proves \eqref{eq:orig_3_5}.

\textbf{Charge normalization for spin one half.} If the charge is written as $Q^{z}_L=\sum_j Z_j=2M_L$, its allowed values are even and the projector becomes $\pi^{-1}\int_{-\pi/2}^{\pi/2}e^{i\phi Q^{z}_L}\,d\phi$ by $\theta=2\phi$. The field conjugate to $Q^z_L$ is $y/2$. Writing $\Sigma_z$ for the covariance per site of $(H_L,Q^{z}_L)$, one has $\Sigma_z=\operatorname{diag}(1,2)\Sigma\operatorname{diag}(1,2)$, hence $2\pi\sqrt{\det\Sigma}=\pi\sqrt{\det\Sigma_z}$. This accounts for the lattice spacing in \eqref{eq:orig_3_5} and leaves the shell projection unchanged.

\textbf{Proof of the absolute Kolmogorov bound.} At the saddle $\alpha=(x,y)=(x,\nu(x))$, write
\begin{equation*}
 \Sigma=\nabla^2p(\alpha),\qquad
 \sigma^2=\Sigma_{xx}-\Sigma_{xy}^2/\Sigma_{yy},\qquad
 X_L=(H_L-Le)/\sqrt L .
\end{equation*}
Let $F_L$ be the distribution function of $X_L$ in the state proportional to $e^{xH_L+yM_L}P_0\mathcal R_L$. Let $\Phi_\sigma$ denote the distribution function of $N(0,\sigma^2)$. Then
\begin{equation*}
 \sup_{z\in\mathbb R}|F_L(z)-\Phi_\sigma(z)|\le C L^{-1/2}.
\end{equation*}
Rescaling the charge multiplies $\Sigma_{xy}$ by the scale factor and $\Sigma_{yy}$ by its square, leaving $\sigma^2$ unchanged. The argument applies on each interval of Theorem~\ref{thm:thermal}.

The unnormalised state is positive since $e^{yM_L}P_0=P_0$ and $H_L$ commutes with both projections. For this proof let $T$ denote the frequency cutoff and define
\begin{equation*}
 \mathcal A_L(u)=DL\sqrt L\, e^{-Lp(\alpha)}
  \operatorname{Tr}\!\left(e^{xH_L+yM_L} e^{iuX_L}P_0\mathcal R_L\right),
 \qquad T=t_*\sqrt L .
\end{equation*}
Its ratio to $\mathcal A_L(0)$ is the required characteristic function $\phi_L(u)$ once positivity of the denominator is verified. In the Fourier integral for $P_0$ put $s=\sqrt L\,\theta$, $v=(u,s)/\sqrt L$, and define
\begin{equation*}
 d_L(u,s)=L[p(\alpha+iv)-p(\alpha)-ieu/\sqrt L],\qquad
 g(u,s)=-\tfrac12(u,s)\Sigma(u,s)^{\mathsf T}.
\end{equation*}
By \eqref{eq:orig_3_14}, \eqref{eq:orig_3_19} and \eqref{eq:orig_3_22}, for $|u|\le T$,
\begin{equation*}
 \mathcal A_L(u)=\frac1{2\pi}\int_{|s|\le\delta\sqrt L}e^{d_L(u,s)}\,ds
       +E_L(u),\qquad
 \sup_{|u|\le T}|E_L(u)|\le C L^{3/2}e^{-\kappa_0 L}
\end{equation*}
for some $\kappa_0>0$. Indeed the number of group terms is $DL$, the rescaled angular interval has length $2\pi\sqrt L$, and the central remainder in \eqref{eq:orig_3_14} multiplies an exponential of modulus at most one.

We will also need the derivative of this remainder. For $|u|\le 1$ and large $L$ the noncentral terms can be differentiated without any assumption about their decay at complex frequencies. For each such summand, before angular integration, let
\begin{equation*}
 f(u)= e^{-Lp(\alpha)}
 \operatorname{Tr}\!\left(e^{xH_L+yM_L}e^{iuX_L}e^{i\theta M_L}U_g\right).
\end{equation*}
Its modulus for real $|u|\le T$ is at most $Ce^{-\kappa L}$ by \eqref{eq:orig_3_19}. Since the last three factors are unitary and $\|X_L\|\le(\|h\|+|e|)\sqrt L$, positivity of the real Gibbs weight and \eqref{eq:orig_3_14} give $|f''(u)|\le CL$ there. With $d=e^{-\kappa L/2}$ the forward difference gives
\begin{equation*}
 |f'(u)|\le 2Ce^{-\kappa L}/d+CLd/2
 \quad (|u|\le1,\ T\ge 2).
\end{equation*}
The derivative of the multiplicative remainder in \eqref{eq:orig_3_14} is exponentially small by Cauchy's formula on a smaller neighbourhood of the rectangle. Differentiating its exponential factor costs at most $C\sqrt L$. Thus, decreasing the exponent if necessary,
\begin{equation*}
 \sup_{|u|\le1}|E_L'(u)|\le C L^{5/2} e^{-\kappa_1 L}
\end{equation*}
with $\kappa_1>0$. This argument uses no cancellation between distinct group elements.

Put $r=(u^2+s^2)^{1/2}$. Uniform Taylor estimates for $p$ and $p_x$, and the saddle equations, give on the rectangle
\begin{equation*}
 |d_L-g|\le CL^{-1/2}r^3,\qquad
 |\partial_u(d_L-g)|\le CL^{-1/2}r^2,\qquad
 \max(\operatorname{Re}d_L,g)\le-c r^2 .
\end{equation*}
The last inequality uses uniform positive definiteness and \eqref{eq:orig_3_22}. Integration along the line segment between the two exponents bounds $|e^{d_L}-e^g|$ by $CL^{-1/2}r^3 e^{-cr^2}$. Since $|g_u|\le Cr$, the corresponding derivative is bounded by $CL^{-1/2}(r^2+r^4)e^{-cr^2}$. The integral of the Gaussian and that of its derivative over $|s|>\delta\sqrt L$ are exponentially small, uniformly in $u$, by absorbing polynomial factors into a smaller Gaussian exponent. Completing the square gives
\begin{equation*}
 G(u)=\frac{1}{2\pi}\int_{\mathbb R}e^{g(u,s)}ds
     =G(0)\chi(u),\quad G(0)=(2\pi\Sigma_{yy})^{-1/2},
 \qquad \chi(u)=e^{-\sigma^2 u^2/2}.
\end{equation*}
Consequently, writing $D_L=\mathcal A_L-G$, with possibly smaller $c>0$,
\begin{equation*}
 \begin{split}
 |D_L(u)|&\le CL^{-1/2}(1+|u|^3)e^{-cu^2}+CL^{5/2}e^{-cL}
                   \qquad (|u|\le T),\\
 |D_L'(u)|&\le CL^{-1/2}+CL^{5/2}e^{-cL}
                   \qquad (|u|\le1).
 \end{split}
\end{equation*}
Both eigenvalues of $\Sigma$ are bounded above and away from zero. The same holds for the Schur complement by minimising $(1,z)\Sigma(1,z)^{\mathsf T}$ over $z$. In particular $\mathcal A_L(0)=G(0)+O(L^{-1/2})$ is uniformly positive for large $L$. This proves the first line of \eqref{eq:orig_3_32} below,
\begin{equation*}
 \operatorname{Tr}(e^{xH_L}P_0\mathcal R_L)
 =\frac{e^{Lp(\alpha)}}{DL^{3/2}}\left[(2\pi\Sigma_{yy})^{-1/2}
                                    +O(L^{-1/2})\right].
\end{equation*}

Now
\begin{equation*}
 \phi_L(u)-\chi(u)=\frac{D_L(u)-\chi(u)D_L(0)}{\mathcal A_L(0)} .
\end{equation*}
The numerator vanishes at zero. On $[-1,1]$ its derivative is $O(L^{-1/2}+L^{5/2}e^{-cL})$, since $\chi'$ is uniformly bounded there. Integrate from zero on this interval and use the first bound for $D_L$ elsewhere. Uniformly up to $T$ we obtain
\begin{equation*}
 |\phi_L(u)-\chi(u)|
 \le \frac{C}{\sqrt L}(|u|+|u|^3)e^{-cu^2}
       +C\min(1,|u|) L^{5/2}e^{-cL}.
\end{equation*}
In particular the exponentially small error is integrable against $du/|u|$ at the origin.

For completeness we give the form of Esseen's smoothing inequality used here. For distribution functions $F,G_1$ of finite first moments with characteristic functions $\phi,\chi_1$, suppose $G_1$ has density bounded by $M$. Write $H=F-G_1$, $d_*=\|H\|_\infty$. Take the probability kernel
\begin{equation*}
 K(z)=\frac1{2\pi}\left(\frac{\sin(z/2)}{z/2}\right)^2,\qquad
 K_T(z)=T K(Tz).
\end{equation*}
Indeed, the triangular function $(1-|u|)_+$ is the convolution of two unit interval indicators centred at zero. Its inverse transform is $K$, which is nonnegative and integrable. To see directly that its integral is one, integrate $K(z)e^{-\epsilon' z^2/2}$ using the Gaussian transform above and let $\epsilon'\downarrow0$. The resulting Gaussian average of the triangular function converges to its value at zero by rescaling and dominated convergence. For $a_0=16$, the mass $\epsilon$ of $K$ outside $[-a_0,a_0]$ is at most $4/(\pi a_0)<1/4$ since $K(z)\le 2/(\pi z^2)$ for $z\ne0$. The first moments imply $H\in L^1$ by integrating tails. Integration by parts gives the modulus of its Fourier transform as $|\phi(u)-\chi_1(u)|/|u|$ away from zero, bounded near zero by the first moments. The identity
\begin{equation*}
 K_T(z)=(2\pi)^{-1}\int_{-T}^{T}(1-|u|/T)e^{iuz}\,du
\end{equation*}
follows by integrating the triangular weight. Inserting it in the convolution with $H$ and interchanging the integrals by absolute integrability gives
\begin{equation*}
 \|H*K_T\|_\infty\le (2\pi)^{-1}
 \int_{-T}^T\frac{|\phi(u)-\chi_1(u)|}{|u|}\,du.
\end{equation*}
If $H(z)$ approaches $d_*$, evaluate the convolution at $z+a_0/T$. On the central mass the argument ranges from $z$ to $z+2a_0/T$, so monotonicity of $F$ gives a lower bound $H(z)-2a_0M/T$. The remaining mass contributes at least $-\epsilon d_*$. If $-H(z)$ approaches $d_*$, apply the same argument to $-H$ at $z-a_0/T$, using $F(z')\le F(z)$ for $z'\le z$. Taking a sequence approaching the absolute supremum yields
\begin{equation*}
 (1-2\epsilon)d_*\le \|H*K_T\|_\infty+2a_0M/T .
\end{equation*}
For $G_1=\Phi_\sigma$ the density bound is uniform. The integral is bounded by
\begin{equation*}
 \frac{C}{\sqrt L}\int_{\mathbb R}(1+u^2)e^{-cu^2}du
   + C L^{5/2}e^{-cL}(1+\log T)=O(L^{-1/2}),
\end{equation*}
and $T^{-1}=t_*^{-1}L^{-1/2}$. This proves the assertion for the whole real line.
\end{proof}

\subsection{Hard windows, ordered moments and local equivalence}
\label{app:A5}

\begin{lemma}[band-limited sandwich]
\label{lem:3_6}
For $A\ge4/t_*$ put $\tau=1/A$, $K(u)=(\sin(\tau u)/(\tau u))^4$ with the continuous value at zero, and
\begin{equation*}
 f(u)=(1-u^2/A^2)K(u),\qquad g(u)=(\sin1)^{-4}K(u).
\end{equation*}
Then
\begin{equation}
f\le\mathbf1_{[-A,A]}\le g,\qquad
 \widehat f(0)=\pi A/6,\qquad \widehat g(0)=2\pi A/[3(\sin1)^4].
\label{eq:orig_3_25}
\end{equation}
Both Fourier transforms are Lipschitz and supported in $[-4/A,4/A]$.

\end{lemma}
\begin{proof}
Inside the window $0\le K\le1$ and outside it $f\le0$. On $[0,1]$ the sinc function decreases because $\sin v-v\cos v=\int_0^v s\sin s\,ds\ge0$, giving the upper comparison. For $b_\tau(t)=(2\tau)^{-1}\mathbf1_{[-\tau,\tau]}(t)$, integrating $e^{itu}$ against $b_\tau$ gives the sinc function, hence $\widehat K=2\pi b_\tau^{*4}$. The double convolution is $a_\tau(t)=(2\tau-|t|)_+/(4\tau^2)$. Direct integration and one integration by parts give
\begin{equation*}
 b_\tau^{*4}(0)=\int a_\tau^2=\frac1{3\tau},\qquad
 (b_\tau^{*4})''(0)=-\int |a_\tau'|^2=-\frac1{4\tau^3}.
\end{equation*}
The second derivative is the convolution of two step functions $a_\tau'$, continuous and piecewise linear. Thus the fourfold convolution is $C^2$ and piecewise cubic, with the asserted support. Twice integrating by parts gives $\widehat f=\widehat K+\widehat K''/A^2$, whence
$\widehat f(0)=2\pi/(3\tau)-\pi/(2A^2\tau^3)$. This proves \eqref{eq:orig_3_25}.

For example, the larger choice $\tau=10^{-15}, A=2/\tau=2\times10^{15}$ also works with this $f$ and $g(u)=2(\sin(\tau u/4)/(\tau u/4))^4$. On the window $2(1-1/24)^4>1$ suffices by the Taylor bound for sine. The integrals are $13\pi/(24\tau)$ and $16\pi/(3\tau)$, respectively.
\end{proof}

Write $B_{\psi,L}=B_{\psi,L}(0)$. First sandwich the tilted shell trace between $B_{f,L}$ and $B_{g,L}$. On its range $M_L=0,\ H_L=Le+u,\ |u|\le A$, so the tilted weight lies between $e^{xLe-|x|A}$ and $e^{xLe+|x|A}$. Removing the tilt \textbf{only on the shell} gives
\begin{equation}
e^{-xLe-|x|A}B_{f,L}\le N_{L,e,A}\le e^{-xLe+|x|A}B_{g,L}.
\label{eq:orig_3_26}
\end{equation}
The negative tail of $f$ is harmless in this order of comparison. Substitution of \eqref{eq:orig_3_5} yields
\begin{equation}
\begin{split}
 N_{L,e,A}&\ge \frac{e^{Ls(e)-|\beta|A}}{DL^2}
   \left[\frac{A}{12\sqrt{\det\Sigma}}+O_A(L^{-1/2})\right],\\
 N_{L,e,A}&\le \frac{e^{Ls(e)+|\beta|A}}{DL^2}
   \left[\frac{A}{3(\sin1)^4\sqrt{\det\Sigma}}+O_A(L^{-1/2})\right].
 \end{split}
\label{eq:orig_3_27}
\end{equation}
The determinant is bounded above and bounded away from zero. This proves \eqref{eq:orig_3_6}, uniformly also for $A$ in any compact subinterval of $[A_0,\infty)$ by the displayed Fourier formulas.

\begin{proposition}[noncommuting observables]
\label{prop:3_7}
Under the hypotheses of Proposition~\ref{prop:3_5}, with \eqref{eq:orig_3_14} and \eqref{eq:orig_3_19} valid for small ordered insertions, \eqref{eq:orig_3_7}--\eqref{eq:orig_3_8} and the canonical comparison hold.

\end{proposition}
\begin{proof}
\textit{Proof strategy.}---Majorizing the hard microcanonical shell projector by the band-limited upper envelope $g(H_L-Le)$ transfers the trace against $e^{\gamma W_L}$ into a two-dimensional Fourier integral without assuming that $W_L$ commutes with $H_L$ or $M_L$. Quadratic pressure bounds on the central rectangle yield sub-Gaussian exponential moment bounds, from which both the $O(L^{-1/2})$ local equivalence and exponential weak ETH follow immediately.

Since $e^{yM_L}P_0=P_0$, functional calculus in the invariant charge-zero space gives
\begin{equation}
0\le\Pi_{L,e,A}\le e^{-xLe+|x|A}
       e^{xH_L+yM_L}g(H_L-Le)P_0\mathcal R_L .
\label{eq:orig_3_28}
\end{equation}
For $0\le X\le Y,\ B\ge0$, the trace difference is
$\operatorname{Tr}(B^{1/2}(Y-X)B^{1/2})\ge0$.
Apply this with $B=e^{\gamma W_L}$. The resulting upper bound on the numerator of the moment is $e^{-xLe+|x|A}B_{g,L}(\gamma)$, where
\begin{equation*}
 B_{g,L}(\gamma)=\operatorname{Tr}
   (e^{xH_L+yM_L}g(H_L-Le)P_0\mathcal R_L e^{\gamma W_L}).
\end{equation*}
Here $g$ denotes the majorant. Expanding in Fourier variables as in \eqref{eq:orig_3_24} inserts exactly \eqref{eq:orig_3_18}.

Analyticity and reality on the real locus give $p(\alpha,\gamma)-\gamma q\le p(\alpha)+C_O\gamma^2$. For any real $\gamma$ with $|\gamma|\le\gamma_1(O)$ small enough that $p(\alpha+isv,\gamma)$ remains jointly analytic over the central rectangle, the linear term along $iv$ is imaginary and
\begin{equation*}
 \operatorname{Re}p(\alpha+iv,\gamma)-p(\alpha,\gamma)=
 -\int_0^1(1-s)v^{\mathsf T}\operatorname{Re}\nabla_{\alpha}^2p(\alpha+isv,\gamma)v\,ds .
\end{equation*}
The difference of this expression from its value at $\gamma=0$ is $O_O(|\gamma||v|^2)$ by a uniform mixed derivative bound. Using \eqref{eq:orig_3_22} and reducing $\gamma_O\le\gamma_1(O)$ keeps the entire rectangle and gives
\begin{equation}
\operatorname{Re}p(\alpha+iv,\gamma)-\gamma q
       \le p(\alpha)+C_O\gamma^2-c_2|v|^2,\qquad c_2>0.
\label{eq:orig_3_29}
\end{equation}
Consequently the central identity integrand has modulus at most $C e^{Lp(\alpha)+C_OL\gamma^2-c_2L|v|^2}$ times the bounded Fourier weight. By \eqref{eq:orig_3_19} and $\int_{\mathbb R^2}e^{-c_2 L|v|^2}\,dv=\pi/(c_2 L)$,
\begin{equation}
\begin{split}
 B_{g,L}(\gamma)&\le
 \frac{C_A}{DL}e^{Lp(\alpha)+C_OL\gamma^2}\frac{\pi}{c_2 L}
                         +C_Ae^{Lp(\alpha)-\kappa L}
 \le\frac{C_{A,O}}{DL^2}e^{Lp(\alpha)+C_OL\gamma^2},\\
 \operatorname{Tr}(\Pi_{L,e,A}e^{\gamma W_L})
     &\le\frac{C'_{A,O}}{DL^2}e^{Ls(e)+C_OL\gamma^2}.
 \end{split}
\label{eq:orig_3_30}
\end{equation}
Dividing by \eqref{eq:orig_3_6} gives the first inequality of \eqref{eq:orig_3_7}. The full factor $1/(DL^2)$ cancels. No commutation of $Q_L$ with any of the operators in \eqref{eq:orig_3_28} has been used.

The spectral weights of $W_L$ in the shell state form a probability measure. The tangent bound for the scalar exponential at its mean gives
$\gamma\langle W_L\rangle_{\rm mc}\le\log K_{A,O}+C_OL\gamma^2$.
Use $\gamma=\pm L^{-1/2}$ for large $L$ to obtain $|\langle W_L\rangle_{\rm mc}|\le(\log K_{A,O}+C_O)\sqrt L$. Translation invariance of $\Pi_{L,e,A}$ gives $\langle Q_L\rangle_{\rm mc}=L\langle O\rangle_{\rm mc}$, whence
\begin{equation}
|\langle O\rangle_{\rm mc}-q|\le(\log K_{A,O}+C_O)L^{-1/2}.
\label{eq:orig_3_31}
\end{equation}
Apply this to the Hermitian real and imaginary parts for general $O$. On the upper tail $e^{\gamma W_L}\ge e^{\gamma Lu}$ spectrally for $\gamma>0$, so its probability is bounded by $K_{A,O}e^{L(C_O\gamma^2-\gamma u)}$. Use $\gamma=\min(u/(2C_O),\gamma_O)$ and repeat for $-W_L$ to get \eqref{eq:orig_3_7} with $c_O=\min(1/(4C_O),\gamma_O/2)$.

For the restricted canonical state insert $e^{yM_L}$ next to $P_0$ and omit the energy Fourier variable. Now $p_y(\alpha)=0$. The Taylor error integrates to $O(L\int|\theta|^3e^{-cL\theta^2}d\theta)=O(L^{-1})$. The leading integral is $(2\pi/(Lp_{yy}))^{1/2}$. For the ordered numerator \eqref{eq:orig_3_29} gives $\int e^{-c_2L\theta^2}d\theta=(\pi/(c_2L))^{1/2}$. With the same discarded terms as in \eqref{eq:orig_3_19} this gives
\begin{equation}
\begin{split}
 \operatorname{Tr}(e^{xH_L}P_0\mathcal R_L)
   &=\frac{e^{Lp(\alpha)}}{DL^{3/2}}\left[(2\pi p_{yy}(\alpha))^{-1/2}
                                      +O(L^{-1/2})\right],\\
 \operatorname{Tr}(e^{xH_L}P_0\mathcal R_L e^{\gamma W_L})
   &\le \frac{C'_O e^{Lp(\alpha)+C_OL\gamma^2}}{DL^{3/2}}.
 \end{split}
\label{eq:orig_3_32}
\end{equation}
Division and the same two real values of $\gamma$ give a local error $O_O(L^{-1/2})$ from $q$. The triangle inequality proves the comparison.
\end{proof}

\begin{corollary}[sublinear windows]
\label{cor:3_8}
Choose the compact interval inside a slightly larger interval of validity. Partition $[Le-A_L,Le+A_L]$ into $\lfloor A_L/A_0\rfloor$ equal pieces, assigning each shared endpoint once. The half-widths lie in $[A_0,2A_0]$, and \eqref{eq:orig_3_25} works for either endpoint convention since the minorant vanishes at both endpoints. The new centres $Le_j$ have $|e_j-e|\le A_L/L$. Each expectation differs from $q_O(e_j)$ by $O_O(L^{-1/2})$ uniformly. Boundedness of $dq_O/de$ follows by analyticity and \eqref{eq:orig_3_17}. The full expectation is the dimension-weighted convex combination, proving the claimed error, in particular $O_O(L^{-1/2+\epsilon})$ for $A_L=O(L^{1/2+\epsilon})$, $0<\epsilon<1/2$. The central $A_0$-shell gives the dimension lower bound. Summing the upper bounds over the pieces gives at most $C(1+A_L)e^{Ls(e)+\|\beta\|_\infty A_L}/(DL^2)$ by $s'=\beta$. This proves the entropy limit and completes the high-temperature part of Theorem~\ref{thm:thermal}. $\square$

\end{corollary}

\subsection{Spatial transfer of imaginary-time records}
\label{app:A6}

We now prove the quantitative extension. We work on both of the following closed real rectangles.
\begin{equation}
\mathcal B_1=\{|x|\le1.5,\ |y|\le0.4\},\qquad
 \mathcal B_{1/2}=\{|x|\le0.16,\ |y|\le0.4\}.
\label{eq:orig_3_33}
\end{equation}
Write $h=h_{\rm d}+V$, using the actual diagonal in \eqref{eq:orig_3_9} and the two Ising terms in \eqref{eq:orig_3_11} for $h_{\rm d}$, respectively. For spin one, $\lambda<e^{-100}$. For spin $\tfrac12$ we work throughout $(a,b)\in[3.248,3.252]\times[0.998,1.002]$ with $m(v)<e^{-100}$. In the centred convention $V=v_c$ satisfies
\begin{equation*}
 \lambda=\|v_c\|_1\le\|v\|_1+|2^{-3}\operatorname{Tr}v|
          \le 2m(v)<2e^{-100}.
\end{equation*}
This also covers $V=v$ in the uncentred convention. All estimates for this family use $a+b\le4.254$ and $2(a-b)\in[4.492,4.508]$.

Write $H_{\rm d}=\sum_j\tau_j h_{\rm d}$. Let $\mathcal F_L=\sum_j\tau_j F_{\rm src}$ with $F_{\rm src}=w_{\rm wall}$ or $Z_1 Z_3$ respectively. In addition to the ordered insertion, allow the source $\xi \mathcal F_L$ in the first exponential. Denote its pressure at $\gamma=0$ by $p^{\rm s}(z,w,\xi)$, and the corresponding diagonal pressure by $p^{\rm s}_{\rm cl}$. At zero source, differentiation in $\xi$ gives $q_{F_{\rm src}}$. Indeed the derivative of $\operatorname{Tr}e^{X+\xi \mathcal F_L}$ at zero is $\operatorname{Tr}(\mathcal F_L e^X)$ by expanding each power and cycling the single marked letter.

\begin{lemma}[classical transfer and contraction]
\label{lem:3_9}
Write $k=R-1$. On words of length $k$, the classical transfer $D$ shifts left and appends one spin. For an allowed step labelled by $a_1,a_2$ or $s_1,s_2,s_3$, respectively, its entry is $e^{G}$, where
\begin{equation}
\begin{array}{ll}
 G=z d_{a_1a_2}+w(a_1+a_2)/2+\xi\mathbf1_{a_1\ne a_2},
       & S=1,\\
 G=z(a s_1s_2-b s_1s_3)+w s_1/2+\xi s_1s_3,\quad s_i=\pm1,
       & S=1/2 .
 \end{array}
\label{eq:orig_3_34}
\end{equation}
Other entries vanish. At the real point $(x,y,0)$, $D$ has a strictly positive right vector $r$ with eigenvalue $\rho>0$. The normalized matrix $P_{ij}=D_{ij}r_j/(\rho r_i)$ is stochastic and for its stationary projection $\Pi$,
\begin{equation}
\max_i r_i/\min_i r_i\le49,\qquad
 \|P^n-\Pi\|_\infty\le2(48/49)^{\lfloor n/k\rfloor}.
\label{eq:orig_3_35}
\end{equation}
Here the matrix norm is the maximum absolute row sum.

\end{lemma}
\begin{proof}
A compatible closed sequence of $L$ words corresponds bijectively to a labelled periodic spin string, so the classical partition function is $\operatorname{Tr}D^L$. There is exactly one path of length $k$ between any two words. For spin one the span of the real exponent is at most $1.5(2.0504)+0.8=3.8756$, with $e^{3.8756}<49$. For spin one half its absolute value is at most $0.16(4.254)+0.2=0.88064$, with $e^{0.88064}<2.5$ and $2.5^4<49$. Thus $D^k$ is strictly positive with entry ratio at most 49.

Here is a direct finite-dimensional argument for the positive vector. Let $\rho$ be the largest eigenvalue modulus, positive since $D^k$ has positive trace. The componentwise modulus $v$ of an eigenvector at that modulus satisfies $Dv\ge\rho v$. If there is strict inequality anywhere, $u=D^kv>0$ satisfies $Du>\rho u$ everywhere, hence $Du\ge(\rho+\epsilon)u$ for some $\epsilon>0$. This contradicts the power bound $\|D^n\|\le C_\epsilon(\rho+\epsilon/2)^n$, obtained by expanding the rational matrix $(I-sD)^{-1}$ on $|s|=(\rho+\epsilon/2)^{-1}$. Thus $r=v>0$, and comparison of the rows in $D^kr=\rho^kr$ proves the ratio bound. Also
$(P^k)_{ij}\ge r_j/(49\sum_\ell r_\ell)$.
Subtracting this common row leaves $48/49$ times a stochastic matrix. On signed rows of zero sum multiplication by $P^k$ therefore contracts the $\ell^1$ norm by $48/49$. Iteration on probability rows gives a unique limiting fixed row, also fixed by $P$ by uniqueness. Using the initial distance at most two proves \eqref{eq:orig_3_35}, including simplicity of the eigenvalue one.
\end{proof}

\begin{lemma}[Duhamel operator]
\label{lem:3_10}
On the closed complex polydisc of radius $d_0=10^{-5}$ in $z,w,\xi$ about every point $(x,y,0)$ of \eqref{eq:orig_3_33}, the pressure is analytic and
\begin{equation}
\begin{split}
 |p^{\rm s}-p^{\rm s}_{\rm cl}|&<10^{-33},\\
 |\partial_j(p^{\rm s}-p^{\rm s}_{\rm cl})|&<10^{-28},\qquad
 \|\nabla^2(p^{\rm s}-p^{\rm s}_{\rm cl})\|<10^{-12}
                 \quad\text{at the real centres}.
 \end{split}
\label{eq:orig_3_36}
\end{equation}
Equation \eqref{eq:orig_3_14} holds on these polydiscs, with rates $0.004$ and $0.002$ respectively, also for sufficiently small complex $\gamma$ in the ordered product, with a radius depending on $O$.
\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Expanding the quantum Boltzmann weight and ordered observable insertion via the Duhamel simplex series turns the cyclic partition function into the trace of a spatial transfer operator acting on imaginary-time transition records. Lifting the classical Perron resolvent bound to the full record space isolates a simple dominant eigenvalue analytic across the complex polydisc, transferring classical pressure estimates (with perturbation error below $10^{-33}$ and exponentially small finite-size remainder) and derivative bounds (obtained by Cauchy's estimates) to the quantum chain.

\textbf{Step 1. The record space.} For matrices $A,B$, integration of the derivative of $e^{(t-s)A}e^{s(A+B)}$ gives
\begin{equation*}
 e^{t(A+B)}=e^{tA}+\int_0^t e^{(t-s)A}B e^{s(A+B)}\,ds .
\end{equation*}
Iteration at $t=1$ gives the ordered-simplex expansion with $n$ events $B$, separated by diagonal propagation $e^{\Delta t A}$ when $A$ is diagonal. The norm of the remainder after $n-1$ events is bounded by $e^{\|A\|+\|B\|}\|B\|^n/n!$, by the simplex volume. Use $A=zH_{\rm d}+wM_L+\xi \mathcal F_L$, $B=z\sum_i\tau_i V$. Cycle the product so that the propagation acts first on a basis vector, followed by $e^{\gamma Q_L}$. This second time interval has no diagonal propagation.

Attach to site $i$ its initial spin and the record of all transitions starting at $i$. An event specifies its time and the input and output spin strings on its interval. For a spin-one bond the charge multiplicities $1,2,3,2,1$ give $\sum n(n-1)=10$ possible directed off-diagonal transitions. For three binary spins allow all $2^6=64$ entries including diagonal ones. Denote the respective label budgets by $J$. Integrate an $n$-event record with measure $J^{-n}dt_1\cdots dt_n$ on $0<t_1<\cdots<t_n<1$, sum the labels, and attach weight $\prod_{\alpha=1}^n J z V_{\alpha}$, where the subscript identifies the matrix entry. There is a unit atom at the empty record. Use a second, independent record with budget $J_O=d^{2r}$ and factors $J_O\gamma O_\alpha$ for the ordered insertion. Summing over initial spins defines a measure $\mu$ of mass at most $de^2$, or $de$ without the second record. Denote a complete variable by $X_i$ and the product of its event factors by $b(X_i)$.

Put $\ell=\max(R,r)$ when both records are used, and $\ell=R$ otherwise. The variables
$X_{i-\ell+1},\ldots,X_{i+R-1}$ determine the time trajectories on sites $i,\ldots,i+R-1$. At a site read the incident events in chronological order, require the input spin to equal the current spin, then replace it by the output spin. Require closure to the initial spin after the second layer. Use a fixed order to break ties on distinct records, a null set for the integral. Put the kernel equal to zero if any of these tests fails. Repeated tests of the same site have no effect. Otherwise, writing $s_j(t)$ for the spin at site $j$ and $m_0=\ell+R-2$, the kernel on $m_0+1$ variables is
\begin{equation}
K_i=b(X_{i+R-1})\exp\!\left(\int_0^1 G(s_i(t),\ldots,s_{i+R-1}(t))\,dt\right).
\label{eq:orig_3_37}
\end{equation}
In a cyclic product every event factor occurs exactly once. Independent simplex integrals interleave into the global simplexes, one for each chronological order, and the input tests reproduce precisely the matrix multiplications. Hence the integral of $\prod_i K_i$ over the labelled ring is exactly the ordered trace. In particular the spin-one operator without the second layer is
\begin{equation}
(\mathcal T f)(X,Y)=\int K(X,Y,Z)f(Y,Z)\,d\mu(Z).
\label{eq:orig_3_38}
\end{equation}
In general it drops the oldest of $m_0$ variables and appends the integrated variable. We work on bounded measurable functions with the supremum norm, retaining pointwise values for the diagonal of the iterated kernel. All kernels are bounded for sufficiently small $|\gamma|$, since each individual event factor then has modulus at most one. Summing absolute weights uses the exponential series. This also proves norm analyticity, by truncating the new records and using their uniformly summable tails and the bounded diagonal exponent. After $m_0$ steps the operator has a bounded integral kernel against $\mu^{m_0}$, in particular a square-integrable one. We justify the cyclic trace asymptotic directly in Step 4.

\textbf{Step 2. Resolvent bounds without the second layer.} Normalize each step by multiplying \eqref{eq:orig_3_37} by $r_{\rm out}/(\rho r_{\rm in})$, using the initial spin words on $i,\ldots,i+k-1$ and $i+1,\ldots,i+k$ from the real reference point. On a ring the ratio telescopes, leaving the factor $\rho^{-L}$. Denote the normalized operator by $A$ and its restriction to appending only empty records by $A_0$, still acting on the full state space. Now $m_0=2k$. On all-empty histories the kernel is the normalized complex classical matrix $P'$, lifted to $m_0$ spins. In the two cases the complex change in $G$ is at most $3.0502\times10^{-5}$ and $5.754\times10^{-5}$, respectively. The second coefficient is $4.254+1/2+1=5.754$. Thus, row by row,
\begin{equation}
|P'_{ij}-P_{ij}|\le b_0 P_{ij},\quad
 \|A_0\|\le M,\qquad \|A-A_0\|\le M(e^{2J\lambda}-1)<10^{-39},
 \quad (b_0,M)=
 \begin{cases}(0.000031,50),& S=1,\\ (0.00006,7),& S=1/2.\end{cases}
\label{eq:orig_3_39}
\end{equation}
Indeed $|e^z-1|\le e^{|z|}-1$, and changing the real spin trajectory from the initial string costs at most the exponential of the real span, bounded by $49$ or $2.5^2$ per step. The remaining normalized initial-spin row sums to one. The new nonempty records sum absolutely to at most $e^{2J\lambda}-1$ since $|z|<2$. In particular the bounds on the last norm in \eqref{eq:orig_3_39} use
\begin{equation*}
 50(e^{20e^{-100}}-1)<10^{-39},\qquad
 7(e^{256e^{-100}}-1)<10^{-39},
\end{equation*}
where the second expression includes the cost of centring.

Use a spectral variable $\zeta$ and the region $|\zeta|\ge r_0,\ |\zeta-1|\ge g$, with
\begin{equation}
(r_0,g)=(0.99,0.005)\quad\text{or}\quad(0.995,0.0025)
\label{eq:orig_3_40}
\end{equation}
in the same order. Expanding the stationary part separately using \eqref{eq:orig_3_35},
\begin{equation}
\|(\zeta-P)^{-1}\|_\infty\le
 \frac1g+\frac{2\sum_{j=0}^{k-1}r_0^{k-1-j}}{r_0^k-48/49}
 <\begin{cases}400,&S=1,\\900,&S=1/2.\end{cases}
\label{eq:orig_3_41}
\end{equation}
In fact the nonstationary series is $\sum_{n\ge0}\zeta^{-n-1}(P^n-\Pi)$, absolutely convergent since $r_0^k>48/49$. Inverting $I-(\zeta-P)^{-1}(P'-P)$ by the geometric series gives bounds $410,1000$ for the complex resolvent, also along the interpolation from $P$ to $P'$. Indeed the bounds are $400/(1-400b_0)<410$ and $900/(1-900b_0)<1000$, respectively.

We record the lifting calculation to control all histories. If $B^n$ maps into an invariant subspace with restricted resolvent norm $K$, the identity obtained by summing the first $n$ resolvent terms bounds the full resolvent by
\begin{equation}
\mathcal L(n,N,K)=\sum_{j=0}^{n-1}N^j r_0^{-j-1}+(N/r_0)^n K,
 \qquad N\ge\|B\|.
\label{eq:orig_3_42}
\end{equation}
Indeed the tail is $\zeta^{-n}(\zeta-B_{\rm sub})^{-1}B^n$, which verifies both inverse identities by multiplication. A second version applies when $B^n=EJ_0$, $J_0B=B_{\rm sub}J_0,\ BE=EB_{\rm sub}$ and $\|E\|\|J_0\|\le N^n$, with tail $\zeta^{-n}E(\zeta-B_{\rm sub})^{-1}J_0$.

On empty histories the lifted matrix $B$ forgets all but the last $k$ initial spins after $m_0-k$ steps, in the sense that $B^{m_0-k}f$ depends only on those $k$ spins. Its restriction there is $P'$. Formula \eqref{eq:orig_3_42} with $N=1+b_0$ gives a bound $<1100$. For $A_0$ take $J_0$ to restrict to empty histories. After $m_0$ steps $A_0^{m_0}=EJ_0$, with $E$ the $m_0$-step weighted continuation acting on the empty histories. The intertwining follows by appending one further empty record, and $J_0E=B^{m_0}$ on empty histories. Now $\mathcal L(m_0,M,1100)<10^7$ in both cases. These formulas show that the pole at the simple classical eigenvalue remains simple with rank one. Its residue has rank at most one by the tail formulas, and restriction to empty histories recovers the classical pole. Equivalently, an eigenfunction with eigenvalue $\lambda'\ne0$ lifts by $(\lambda')^{-m_0}E$.

By \eqref{eq:orig_3_39} the resolvent of $A$ exists throughout \eqref{eq:orig_3_40}, with norm $<2\times10^7$, and
\begin{equation}
\|(\zeta-A)^{-1}-(\zeta-A_0)^{-1}\|
 \le 2(10^7)^2\times10^{-39}=2\times10^{-25}.
\label{eq:orig_3_43}
\end{equation}
For precision, the spectral projection used here is the integral of the resolvent divided by $2\pi i$ around $|\zeta-1|=g$, counterclockwise. Integrating the identity
$R(z)R(w)=(R(w)-R(z))/(z-w)$ on nested copies of the contour proves idempotence. It commutes with the operator, and integrating $\zeta^n R(\zeta)$ gives the operator's $n$-th power times the projection by $\zeta R=I+AR$. These integrals vary continuously under the interpolations above. Projections at distance less than one are injective on each other's ranges under restriction, hence have equal finite rank if one has finite rank. This proves rank one first for $P'$ from $P$, then for $A$ from $A_0$. On the one-dimensional range the operator acts by a scalar $\lambda'$ inside the contour, since integration of $(\zeta-\lambda')^{-1}$ there must give one after normalization. This eigenvalue is analytic locally by taking the ratio of a nonzero coordinate of $A\mathcal E f$ to the same coordinate of $\mathcal E f$, where $\mathcal E$ is the projection. Uniqueness makes the local formulas agree on overlaps.

Write $\lambda_{\rm cl}'$ for the normalized classical eigenvalue. The projections differ by at most $10^{-27}$ by \eqref{eq:orig_3_43}, and $\|\mathcal E\|\le 2g\,10^7$. For a unit classical lifted eigenfunction $f$,
\begin{equation*}
 |\lambda'-\lambda_{\rm cl}'|\,\|\mathcal E f\|
      \le\|\mathcal E\|\,\|A-A_0\|,\qquad \|\mathcal E f\|\ge1-10^{-27}.
\end{equation*}
Both eigenvalues lie in the disk of radius $g$ about one. Integrating $1/z$ on the segment between them gives
\begin{equation*}
 |\log\lambda'-\log\lambda_{\rm cl}'|
 \le \frac{|\lambda'-\lambda_{\rm cl}'|}{1-g}
 \le\frac{2g\,10^7\times10^{-39}}{(1-10^{-27})(1-g)}<10^{-33}.
\end{equation*}

\textbf{Step 3. Ordered sources of arbitrary fixed range.} Enlarge the histories to $m_0=\ell+R-2$ and add the second record. At $\gamma=0$ only empty second records can be appended. After $m_0$ steps only histories without second records are queried. On this restricted space the step weights depend only on the last $2k$ variables and the newly appended variable, because the first layer has range $R$. Thus after $m_0-2k$ steps the restriction maps into functions of those $2k$ variables, where it acts by the operator $A$ of Step 2. Apply the two lifting formulas \eqref{eq:orig_3_42} in succession. They give a finite uniform bound $K_O$ in the same region \eqref{eq:orig_3_40} and the same simple pole. In this argument the one-step norm with the first records summed is bounded by $M e^{2J\lambda}$, even for inherited second records. In particular, with $N=M e^{2J\lambda}$, we can take
\begin{equation*}
 K_O=\mathcal L(m_0,N,\mathcal L(m_0-2k,N,2\times10^7)),
 \qquad \mathcal L(0,N,K)=K.
\end{equation*}
The perturbation from newly appended second records has norm at most
\begin{equation*}
    M e^{2J\lambda}\left(e^{J_O|\gamma|\|O\|}-1\right).
\end{equation*}
Choose $|\gamma|$ so this is $<1/(2K_O)$ and every new individual factor has modulus at most one. The geometric resolvent series and projection argument then apply unchanged. This order of lifting keeps the original rectangle, frequency cutoffs and smallness condition on $V$ independent of $r$.

\textbf{A diagonal ordered source on four sites.} For spin $\tfrac12$ we need a numerical comparison for $F_i$. Use the one-layer histories and multiply the step for $i$ by
\begin{equation*}
 \exp\{\eta F_{i-1}(s(0))\},\qquad |\eta|\le d_4=10^{-9}.
\end{equation*}
The initial spins at $i-1,\ldots,i+2$ are already present. The product around the ring inserts precisely $e^{\eta\sum_i F_i}$ on the initial state. No trajectory test is changed. Both source operators, with and without $V$, acting on the same record space, are within
\begin{equation*}
 7(e^{d_4}-1)+e^{d_4}10^{-39}<10^{-8}
\end{equation*}
of $A_0$ at $\eta=0$, so the geometric series with $10^7\cdot 10^{-8}<1/2$ bounds each resolvent by $2\times10^7$ in the region \eqref{eq:orig_3_40} and each projection has rank one. Their mutual operator difference is bounded by
$7 e^{d_4}(e^{256e^{-100}}-1)<10^{-39}$.
The resolvent difference is at most $4\times10^{-25}$, and the projection difference at most $g\cdot 4\times10^{-25}=10^{-27}$. With the unit classical eigenfunction now taken at the same $\eta$, the preceding logarithm comparison still gives $10^{-33}$.

\textbf{Step 4. Cyclic trace and pressure.} Write $\mathcal A$ for the final normalized operator and $\Lambda_1$ for its principal eigenvalue. For $R'>\|\mathcal A\|$, the geometric series gives
\begin{equation*}
 \mathcal A^n=\frac1{2\pi i}\int_{|\zeta|=R'}\zeta^n(\zeta-\mathcal A)^{-1}\,d\zeta .
\end{equation*}
Deform to the two circles in \eqref{eq:orig_3_40}, using the resolvent bounds between them and the large circle. This gives
\begin{equation}
\mathcal A^n=\Lambda_1^n\mathcal E+O_O(r_0^n)
\label{eq:orig_3_44}
\end{equation}
in supremum operator norm. To evaluate a periodic trace, let $K_n(U,V)$ be the kernel after $n\ge m_0$ steps, with $U,V$ histories and measure $d\omega_0=d\mu^{m_0}$. The kernel $K_{m_0}$ is bounded, since each appended variable is then fixed and the individual factors are bounded. Use the pointwise version $K_n(\,\cdot\,,V)=\mathcal A^{n-m_0}K_{m_0}(\,\cdot\,,V)$. Applying \eqref{eq:orig_3_44} to each column gives, uniformly in both histories,
\begin{equation*}
  \Lambda_1^{-n}K_n(U,V)=K_\infty(U,V)+O_O((r_0/|\Lambda_1|)^n).
\end{equation*}
The limit is measurable as a pointwise limit and has the form $f(U)c(V)$ since all columns belong to the one-dimensional range. Evaluation at any $U$ with $f(U)\ne0$ proves measurability of $c$. The limit represents $\mathcal E$ by uniform convergence and finiteness of $\omega_0$. As $\mathcal E f=f$ for a nonzero range vector, $\int f(V)c(V)d\omega_0(V)=1$. The cyclic integral is $\int K_L(U,U)d\omega_0(U)$ by successive integration of the appended variables, with all overlaps identified. This proves that its leading coefficient is exactly one. In particular \eqref{eq:orig_3_38} gives the usual trace of $\mathcal T^L$ for $L\ge2m_0$, since splitting the cycle into two bounded integral kernels gives the integral of their product in opposite orders of the variables. The latter trace identity follows first for finite sums of separated kernels and then by square-integrable approximation and Cauchy--Schwarz.

Restoring $\rho^L$ proves \eqref{eq:orig_3_14} with $p=\log\rho+\log\Lambda_1$ for the appropriate sources. Indeed $r_0/(1-g)<e^{-0.004}$ or $e^{-0.002}$, respectively. For real parameters the trace is positive. Its ratio at successive sizes tends to $\rho\Lambda_1$, hence this eigenvalue is positive (the unprojected trace identity holds for every large $L$, including odd lengths). This also proves agreement of the real pressure and of overlapping analytic branches, by uniqueness of analytic continuation from a real open set. The strict resolvent inequalities give analyticity on a neighbourhood of the closed parameter discs. Cauchy's formula gives exponential bounds on every fixed-order derivative of the multiplicative remainder on smaller polydiscs. In particular, differentiating the limit is justified for both types of source. At $\gamma=0$ Step 2 proves the first bound of \eqref{eq:orig_3_36}. Cauchy's estimates with radius $10^{-5}$ give the other two, since the Hessian norm is at most six times the supremum divided by the squared radius. Also $|\log\Lambda_1|\le g/(1-g)$, less than $0.006$ or $0.003$, respectively. In either family
\begin{equation}
\|\nabla^2 p^{\rm s}\|,\ \|\nabla^2 p^{\rm s}_{\rm cl}\|<10^9,\qquad
 |\partial_i\partial_j p^{\rm s}_{\rm cl}|\le
 \begin{cases}6\times10^7,&S=1,\\3\times10^7,&S=1/2\end{cases}
 \quad(i\ne j)
\label{eq:orig_3_45}
\end{equation}
at the real centres. The mixed estimate uses the two distinct Cauchy variables, with no factorial two.

Write $p^{(4)}(z,w,\eta)$ for the pressure with the diagonal ordered insertion $e^{\eta\sum_i F_i}$ and $\xi=0$, and $p^{(4)}_{\rm cl}$ for its classical counterpart. Step 3 gives $|p^{(4)}-p^{(4)}_{\rm cl}|<10^{-33}$ on the product of the original $z,w$ discs and the disc of radius $d_4$. Consequently, at the real centres with $\eta=0$,
\begin{equation*}
 |\partial_\eta(p^{(4)}-p^{(4)}_{\rm cl})|<10^{-24},\qquad
 |\partial_y\partial_\eta p^{(4)}_{\rm cl}|\le0.003/(d_0d_4)=3\times10^{11}.
\end{equation*}
The derivative $\partial_\eta p^{(4)}$ at the saddle equals $q_{F_i}$ by cyclicity and translation invariance.
\end{proof}

\subsection{Conditional variances and the central rectangle}
\label{app:A7}

\begin{lemma}
\label{lem:3_11}
Uniformly on \eqref{eq:orig_3_33} the Hessian of $p(x,y)$ lies between $\sigma_0 I_2$ and $10^9 I_2$, where $\sigma_0=10^{-5}$ for spin one and $2\times10^{-8}$ for spin one half. Equation \eqref{eq:orig_3_22} holds at the saddles for $\delta=10^{-13},\ t_*=4\times10^{-15}$.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Conditioning on the complement of a spaced sublattice of noninteracting sites bounds the classical covariance form of $(H_{\rm d},M_L)$ uniformly from below in both models, and Lemma~\ref{lem:3_10} transfers this lower bound to the quantum Hessian. Combining the positive Hessian with Cauchy estimates on the fourth-order imaginary remainder establishes the quadratic Gaussian decay~\eqref{eq:orig_3_22} across the central rectangle.

In the diagonal ensemble the variance per site of $u H_{\rm d}+vM_L$ tends to the classical Hessian quadratic form by \eqref{eq:orig_3_14} and differentiation. For spin one every conditional single-site probability given the other sites is at least $\eta_1=1/(3\cdot49^2)>0.00013$, since only two bonds change. Given neighbours $\ell,r$ put
\begin{equation*}
 D_\pm=d_{\ell,\pm}+d_{\pm,r}-d_{\ell,0}-d_{0,r}.
\end{equation*}
At $d=d^*$ the nine pairs $20(D_+,D_-)$, in the order $+,0,-$ on both axes, are
\begin{equation}
\begin{pmatrix}
 (34,36)&(40,41)&(35,35)\\
 (40,41)&(46,46)&(41,40)\\
 (35,35)&(41,40)&(36,34)
 \end{pmatrix}.
\label{eq:orig_3_46}
\end{equation}
In particular $\min(D_++D_-)=3.50$ and $\max|D_\pm|=2.30$. Under \eqref{eq:orig_3_9} the corresponding bounds become $D_++D_->3.4984$, $|D_\pm|<2.3008$. Subtracting the value at spin zero gives the two differences $uD_++v,\ uD_--v$. The matrix with rows $(D_+,1),(D_-,-1)$ has squared least singular value at least
\begin{equation*}
 \frac{(D_++D_-)^2}{D_+^2+D_-^2+2}>
 \frac{3.4984^2}{12.6}>0.97 ,
\end{equation*}
since the product of squared singular values is the squared determinant. For three values $0,b,c$, the variance is $\min_t\sum_i p_i(X_i-t)^2$, at least $\eta_1\min_t(t^2+(b-t)^2+(c-t)^2)\ge\eta_1(b^2+c^2)/3$. Choose $\lfloor L/2\rfloor$ nonadjacent sites, condition on their complement and add the independent conditional variances. Total variance is at least expected conditional variance, by expanding about the conditional mean. The limiting lower bound is $0.97\eta_1(u^2+v^2)/6$.

For spin $\tfrac12$ a spin change affects two bonds of each length. The energy change is at most $4(a+b)\le17.016$, and the charge change has modulus one. The absolute conditional log odds are bounded by $0.16(17.016)+0.4=3.12256$, so each conditional probability is at least $1/(1+e^{3.12256})>\eta_h=0.04$. Choose $\lfloor L/4\rfloor$ sites spaced at least four apart. Given the complement they are independent and the coefficient of $Z_i$ in the linear combination is
\begin{equation*}
 v/2+u\left[a(Z_{i-1}+Z_{i+1})-b(Z_{i-2}+Z_{i+2})\right].
\end{equation*}
The all-plus and all-minus environments of these four neighbours have probability at least $\eta_h^4$ each by successive conditioning, since averaging full conditional probabilities preserves their lower bound. The bracket in these environments equals $\pm d_{ab}^{\rm env}$, where $d_{ab}^{\rm env}=2(a-b)\in[4.492,4.508]$. A binary spin has conditional variance $4p_+p_-\ge2\eta_h$. Thus the limiting conditional-variance lower bound is
\begin{equation*}
 \tfrac14(2\eta_h)\eta_h^4
   \left[(v/2+d_{ab}^{\rm env}u)^2+(v/2-d_{ab}^{\rm env}u)^2\right]
 \ge \tfrac{\eta_h^5}4 (u^2+v^2).
\end{equation*}
Subtracting the error in \eqref{eq:orig_3_36} gives the stated lower bounds $\sigma_0$ for both the classical and quantum Hessians. The upper bound follows from \eqref{eq:orig_3_45}.

Return to $v=(t,\theta)$ and let $m_v=\max(|t|,|\theta|)\le10^{-13}$. Along the complex line in direction $v/m_v$ the log of the normalized eigenvalue is bounded by $0.006$ on the disk of radius $10^{-5}$. At real centres the odd powers at imaginary arguments are purely imaginary. Cauchy's coefficient bound sums the real tail after order two to at most
\begin{equation}
0.006\,\frac{(m_v/10^{-5})^4}{1-m_v/10^{-5}}
       \le 7\times10^{17}m_v^4\le7\times10^{-9}|v|^2 .
\label{eq:orig_3_47}
\end{equation}
The zero direction is immediate. This proves \eqref{eq:orig_3_22} with $c=2\times10^{-9}$ in both families, and even $c=5\times10^{-8}$ for spin one. In particular the centred trace $e^{-iLet}\mathcal Z_1(v,0)/e^{Lp(\alpha)}$ has modulus at most $2e^{-cL|v|^2}$ for large $L$, and its continuous logarithm near zero has the expansion $-Lv^{\mathsf T}\Sigma v/2+O(L|v|^3)+O(e^{-a_0L})$ by \eqref{eq:orig_3_14} and \eqref{eq:orig_3_23}. For a fixed ordered insertion, the mixed derivatives in the proof of \eqref{eq:orig_3_29} are uniformly bounded by Lemma~\ref{lem:3_10} and Cauchy's formula. Thus the change in the real part of the pressure difference along $iv$ is $O_O(|\gamma||v|^2)$, and \eqref{eq:orig_3_29} holds on this same rectangle for small real $\gamma$.
\end{proof}

\subsection{Large angles and twisted traces at finite temperature}
\label{app:A8}

\begin{lemma}
\label{lem:3_12}
On the rectangles \eqref{eq:orig_3_33}, with the cutoffs of Lemma~\ref{lem:3_11}, \eqref{eq:orig_3_19} holds with $\kappa=10^{-33}$ for the large-angle identity term and $10^{-5}$ for all nonidentity terms. For a fixed observable the estimates allow sufficiently small real $|\gamma|$.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---We extract a macroscopic independent set of conditionally decoupled spins on which either the large charge angle $\theta$ causes strict phase cancellation or a nontrivial symmetry operation $g$ forces an exact spin match. Expanding the quantum trace into Duhamel events removes only $O(n+j)$ sites from this set, preserving an exponential suppression factor uniformly at finite temperature.

We first obtain conditional losses in the real diagonal Gibbs measure. For the identity element and $\delta\le|\theta|\le\pi$, the phase difference of the values $+,0$ in spin one is $\theta+tD_+$. Its distance modulo $2\pi$ from zero is at least $\delta-2.3008t_*>9\times10^{-14}$, since this distance is 1-Lipschitz and $|t|\le4\times10^{-15}$. For spin one half the two phases differ by $\theta$ plus an energy contribution of modulus at most $17.016|t|$, leaving at least $\delta-17.016t_*=3.1936\times10^{-14}$. If each of two probabilities is at least $\eta$ and the circular distance is $\Delta\in[0,\pi]$, separate mass $\eta$ from each. The loss in modulus is at least
\begin{equation*}
 2\eta(1-\cos(\Delta/2))\ge\eta\Delta^2/\pi^2>\eta\Delta^2/16
 \quad(\Delta>0)
\end{equation*}
by concavity of sine on $[0,\pi/2]$ and $\pi<4$. Hence a single clean site incurs loss at least $h_0=5\times10^{-32}$ for either model. There are $\lfloor L/R\rfloor$ sites at mutual cyclic distance at least $R$, conditionally independent given their complement.

For a nontrivial site permutation $\pi_g$, discard its at most two fixed sites. Join sites at distance $1,\ldots,R-1$ and join each site to its image and preimage. The maximum degree is at most $2R$, so greedily retaining a vertex and deleting it with all its neighbours leaves an independent set of size at least $(L-2)/(2R+1)$. In particular this gives $(L-2)/5$ or $(L-2)/7$. Given the complement, a matching constraint at each retained site determines at most one spin, also with a simultaneous sign reversal. A pure flip requires zero on every untouched site for spin one and is impossible there for spin one half. Use the spaced set in that case. The conditional probability loss is at least $2\eta_1$ or $\eta_h$, hence at least $h_1=0.00025$.

We justify retaining these losses in the quantum trace, including its ordered observable. Cycle \eqref{eq:orig_3_18} to the order $U_g e^{\gamma Q_L} e^{(x+it)H_L+(y+i\theta)M_L}$, and use the two layers of Lemma~\ref{lem:3_10}. Start at a string $s$, propagate, apply the second layer and require the result before $U_g$ to equal $g^{-1}s$ in spin labels. For $n$ first-layer events and $j$ second-layer events fix their ordered locations and times. A first-layer event touches an interval of length $R$. At any time the affected diagonal terms lie in the union of at most $2R-1$ terms per first-layer event, hence at most $(2R-1)n$ terms in all. Thus the modulus of the propagation divided by the initial real Gibbs weight is at most $e^{16n}$, since $(2R-1)$ times the respective exponent span $3.8756$ or $1.76128$ is $<16$. This comparison is uniform along the entire time interval.

In the identity case remove from the spaced set the sites at distance at most $R-1$ from first-layer supports and those in second-layer supports. At most $(3R-2)n+rj\le7n+rj$ sites are removed, with $4n+rj$ sufficient for spin one. On the remaining sites neither the event tests, the closure test nor the \textbf{ratio} of the diagonal propagation to the initial complex weight depends on the selected spins. The untouched phase and real conditional weight therefore sum first, giving the claimed factor at each site before taking absolute values. For $g\ne1$ only the touched sites need removal. Drop all output constraints except the matches at the retained sites after taking absolute values. On these sites the initial spin is unchanged by the events, so the complement fixes its required value under $g^{-1}$. The path weight bound just proved is uniform in that value.

For each fixed initial string the sum over successive output labels in absolute value is bounded by $\lambda^n B_O^j$, where $B_O=\|O\|_1$, by the column sums. In the identity calculation this summation can be made with the retained spins fixed arbitrarily after their conditional phase sum, because the allowed histories are independent of them. There are $L^{n+j}$ choices of locations and the two ordered volumes are $1/(n!j!)$. With $h=h_0$ or $h_1$ and the original independent-set size $N$, the losses are bounded above in modulus by $\exp[-h(N-7n-rj)]$, using $1-h\le e^{-h}$. For spin one $|x+it|<2$ and for spin $\tfrac12$ we have $|x+it|<1$. Thus $|x+it|\lambda\le2e^{-100}$ even after centring. Summing gives the explicit bound
\begin{equation}
|\mathcal Z_g|\le Z_{{\rm cl},L}(x,y)e^{-hN}
 \exp\!\left\{L\left[2e^{-100}e^{16+7h}
              +|\gamma|(B_O e^{rh}+|q|)\right]\right\}.
\label{eq:orig_3_48}
\end{equation}
For a pure flip the spaced set has at least the needed asymptotic density. This argument never requires positivity of an individual quantum path.

The real pressures obey $|p-p_{\rm cl}|\le |x|\lambda$. Indeed for Hermitian $X,Y$, differentiating $\log\operatorname{Tr}e^{X+tY}$ gives the expectation of $Y$, bounded by $\|Y\|$, so integration proves this Lipschitz estimate. By \eqref{eq:orig_3_14}, $Z_{{\rm cl},L}\le2e^{Lp_{\rm cl}}$ for large $L$. Now
\begin{equation*}
 2e^{-100}e^{16+7h_1}<7\times10^{-37},\qquad 2e^{-100}<10^{-42},
 \qquad h_0/R>10^{-32},\qquad h_1/(2R+1)>3\times10^{-5}.
\end{equation*}
Take the $|\gamma|$-term in \eqref{eq:orig_3_48} below $10^{-34}$. Absorbing rounding of $N$ into a constant gives \eqref{eq:orig_3_19}, for example with prefactors $4,10$ for the two cases.
\end{proof}

It remains to prove coverage of the desired energies and the numerical estimates. Lemmas~\ref{lem:3_9}--\ref{lem:3_12} then supply every hypothesis of Propositions~\ref{prop:3_5} and~\ref{prop:3_7}, including a common central rectangle for the ordered insertions.

\subsection{Spin one at the specified centre and in the full perturbation neighbourhood}
\label{app:A9}

\begin{proposition}[the spin-one saddle and entropy]
\label{prop:3_13}
The equation $p_y(x,y)=0$ has a unique solution in $(-0.4,0.4)$ throughout $|x|\le1.5$. The attained energies contain $I_1$ in their interior, and $s>0.5925$ there.

\end{proposition}
\begin{proof}
\textit{Proof strategy.}---Diagonalizing the symmetric $3\times 3$ reference transfer matrix explicitly locates the zero-field pressure $P_*(x)$ and its Rayleigh-quotient curvature in the magnetic field $y$. Comparing the perturbed pressure against $P_*$ via Lipschitz bounds and convex secant inequalities certifies both the unique interior saddle and the uniform entropy floor $s>0.5925$ across $I_1$.

At $d=d^*,V=0,y=0$ use
\begin{equation}
A=e^x,\quad B=e^{21x/20},\quad C_0=e^{3x/20},\quad E=e^{-x},
 \qquad
 \rho_*=\frac{A+B+E+\sqrt{(A+B-E)^2+8C_0^2}}2,\qquad P_*=\log\rho_* .
\label{eq:orig_3_49}
\end{equation}
Indeed the transfer matrix is
$\left(\begin{smallmatrix}A&C_0&B\\ C_0&E&C_0\\ B&C_0&A\end{smallmatrix}\right)$.
The positive eigenvector is $(1,q,1)$, with
$q=2C_0/(\rho_*-E)=(\rho_*-A-B)/C_0$, by the two row equations. A symmetric matrix with a simple eigenvalue has derivative given by its differentiated matrix in the normalized eigenvector, by differentiating the eigenvector equation. Thus
\begin{equation}
P_*'(x)=\frac{2(A+1.05B)+0.6 C_0q-Eq^2}{(2+q^2)\rho_*},
 \qquad w_*(x)=\frac{2B+4C_0q}{(2+q^2)\rho_*}.
\label{eq:orig_3_50}
\end{equation}
The second expression comes from the wall source. At zero, the sum of all nine entries of $d^*$, divided by nine, is $37/90$.

Write $p_*(x,y)$ for the reference pressure with field. Set $\varepsilon_d=\max_{i,j}|d_{ij}-d^*_{ij}|$. The real Lipschitz argument of Lemma~\ref{lem:3_12} gives
\begin{equation}
|p(x,y)-p_*(x,y)|\le |x|(\varepsilon_d+\lambda)<0.000301 .
\label{eq:orig_3_51}
\end{equation}
To localize the minimum in the field, test the real symmetric reference matrix at $y$ in the vector $(1,q,1)$ for field zero. Diagonalization bounds its largest eigenvalue below by the Rayleigh quotient. Consequently
\begin{equation}
p_*(x,y)-P_*(x)\ge
 \log\!\left(1+
  \frac{2A(\cosh y-1)+4C_0q(\cosh(y/2)-1)}{(2+q^2)\rho_*}\right).
\label{eq:orig_3_52}
\end{equation}
For $x\le0$, $A+B\le2,\ E<4.49,\ 0.79<C_0\le1$, so \eqref{eq:orig_3_49} gives $\rho_*<5.2$ by increasing all three entries in the symmetric two-dimensional block. Hence $0.30<q<7$ and $q/(2+q^2)>0.13$ by the endpoint values and the single interior maximum. For $x\ge0$, $A+B\ge E$ gives $q\le\sqrt2$ from the row equations, and the maximum row sum gives $\rho_*<11$. At $|y|=0.4$, using $\cosh t-1\ge t^2/2$, the lower bounds in these two cases are respectively
\begin{equation*}
 \log(1+4(0.79)(0.13)(0.02)/5.2)>0.00127,\qquad
 \log(1+0.08/22)>0.00127.
\end{equation*}
Thus $p(x,\pm0.4)-p(x,0)>0.00127-0.000602>0$. Lemma~\ref{lem:3_11} yields a unique interior minimum and \eqref{eq:orig_3_17} gives its analytic dependence and strict energy monotonicity. This applies also to $V=0$ with the actual $d$. The reference is even in $y$, so minimizing \eqref{eq:orig_3_51} gives
\begin{equation}
|\mathcal P(x)-P_*(x)|\le |x|(\varepsilon_d+\lambda)<0.000301.
\label{eq:orig_3_53}
\end{equation}

The following open rational enclosures follow from \eqref{eq:orig_3_49}--\eqref{eq:orig_3_50}. A finite arithmetic certificate for all numerical tables is given in Appendix~\ref{app:A11}.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrr@{}}
\toprule
$x$ & $P_*(x)$ & $P_*'(x)$ \\
\midrule
$-1.50$ & $(1.56343,1.56344)$ & $(-0.85605,-0.85604)$ \\
$-1.30$ & $(1.39955,1.39956)$ & $(-0.77757,-0.77756)$ \\
$-1.06$ & $(1.22878,1.22879)$ & $(-0.63587,-0.63586)$ \\
$-1.02$ & $(1.20393,1.20394)$ & $(-0.60644,-0.60643)$ \\
$-1.01$ & $(1.19790,1.19791)$ & $(-0.59882,-0.59881)$ \\
$0$ & $(1.09861,1.09862)$ & $(0.41111,0.41112)$ \\
$0.26$ & $(1.23122,1.23123)$ & $(0.59961,0.59962)$ \\
$1.30$ & $(2.07553,2.07554)$ & $(0.94216,0.94217)$ \\
$1.50$ & $(2.26647,2.26648)$ & $(0.96593,0.96594)$ \\
\bottomrule
\end{tabular}
\end{table}

Using the upper right secant and the lower left secant of a convex function at the appropriate endpoints,
\begin{equation}
\begin{split}
 \mathcal P'(-1.5)&< (1.39956-1.56343+0.000602)/0.2<-0.81,\\
 \mathcal P'(1.5)&> (2.26647-2.07554-0.000602)/0.2>0.95,\\
 \mathcal P'(-1.06)&<(1.20394-1.22878+0.000602)/0.04<-0.605 .
 \end{split}
\label{eq:orig_3_54}
\end{equation}
In particular $-1.06<x(e)<1.5$ on $I_1$. At $x=0$ the field is zero, and $e_\infty(h)=\operatorname{Tr}h/9$ differs from $37/90$ by at most $0.0002$. Thus the branch includes positive, infinite and negative temperatures, with $\beta>0,=0,<0$ for energies below, at and above $e_\infty(h)$, respectively.

For $-1.06<x\le0$, $s\ge P_*(x)+0.599x-0.000301$. Use the tangent at $-1.01$, where $0<P_*'+0.599<0.00019$. For $x\ge0$, $s\ge P_*(x)-0.599x-0.000301$, and the tangent at $0.26$ has $P_*'>0.599$. Thus
\begin{equation}
s(e)>
 \begin{cases}
  1.19790-1.01(0.599)-0.05(0.00019)-0.000301>0.5925,&x\le0,\\
  1.23122-0.26(0.59962)-0.000301>1.07,&x\ge0 .
 \end{cases}
\label{eq:orig_3_55}
\end{equation}
This proves the assertion.
\end{proof}

\begin{proposition}[wall density and endpoint obstruction]
\label{prop:3_14}
Throughout \eqref{eq:orig_3_9}, $w_{\rm th}>0.299$ on $I_1=[-0.599,0.599]$ and $w_{\rm th}>0.30$ on $[-0.598,0.599]$. Neither estimate requires reflection or spin reversal. For the exact reference interaction let $x_*(e)$ solve $P_*'(x_*)=e$ and set $s_*(e)=P_*(x_*)-x_*e$, $w_{\rm th,*}(e)=w_*(x_*)$. Then
\begin{equation}
\begin{split}
 -1.01024538&<x_*(-0.599)<-1.01024537,\\
 0.5929157&<s_*(-0.599)<0.5929160,\qquad
 0.2998666<w_{\rm th,*}(-0.599)<0.2998669 .
 \end{split}
\label{eq:orig_3_56}
\end{equation}

\end{proposition}
\begin{proof}
\textit{Proof strategy.}---We first tighten the lower bound on the saddle coordinate $x(e)=-\beta(e)$ via convex secants and transfer the quantum saddle to the perturbed classical chain at error $<10^{-6}$. A bipartite-flow argument bounds the asymmetry of stationary bond probabilities across symmetry orbits, yielding an algebraic inequality between the bond classes that forces $w_{\rm th}$ strictly above $0.299$ (and $0.30$ on $[-0.598,0.599]$).

For the endpoint, \eqref{eq:orig_3_50} evaluated at the two displayed $x$'s gives $P_*'(-1.01024538)<-0.599<P_*'(-1.01024537)$. Strict increase locates the root. Substituting the entire enclosing interval into $P_*+0.599x$ and $w_*$ proves \eqref{eq:orig_3_56}.

\textbf{A sharper secant for the wall estimate.} For the full tolerance in \eqref{eq:orig_3_9}, retain the factor $|x|$ in \eqref{eq:orig_3_53}. Evaluation of \eqref{eq:orig_3_49} gives
\begin{equation*}
 P_*(-1.043)>1.21807836,\qquad P_*(-1.01)<1.19790585.
\end{equation*}
The sum of the two pressure errors is at most $2.053(0.0002+e^{-100})<0.000411$. By convexity,
\begin{equation*}
 \mathcal P'(-1.043)
 \le\frac{\mathcal P(-1.01)-\mathcal P(-1.043)}{0.033}
 <\frac{1.19790585-1.21807836+0.000411}{0.033}
 <-0.5988.
\end{equation*}
By \eqref{eq:orig_3_17}, $x(e)>-1.043$ whenever $-0.598\le e\le0.599$.

For the smaller tolerance $\varepsilon_d<3\times10^{-7}$ we also record a sharper estimate valid down to $e=-0.599$. At $-1.02$ and $-1.01$ each pressure error is less than $1.02(3\times10^{-7}+e^{-100})<4\times10^{-7}$. Thus
\begin{equation*}
 \mathcal P'(-1.02)\le
 \frac{\mathcal P(-1.01)-\mathcal P(-1.02)}{0.01}
 <\frac{1.19791-1.20393+8\times10^{-7}}{0.01}=-0.60192 .
\end{equation*}
It follows that $x(e)>-1.02$ on $I_1$ for this smaller tolerance.

\textbf{Stationary bond probabilities.} Fix $x=x(e)$ for the perturbed chain. Write $y_{\rm d}$ for the classical zero-magnetization field at the same $x$ and the actual diagonal. Lemmas~\ref{lem:3_10}--\ref{lem:3_11} and the mean value theorem give
\begin{equation*}
 |\nu(x)-y_{\rm d}|\le10^{-28}/10^{-5}=10^{-23}.
\end{equation*}
Each of the energy and wall derivatives at the respective fields differs between the quantum and classical problems by at most $10^{-28}+6\times10^7\times10^{-23}<10^{-6}$, using \eqref{eq:orig_3_45}.

Let $f_{ij}$ denote the stationary probability of the ordered bond $ij$ in this classical chain. If $l,r$ are the positive left and right eigenvectors normalized by $l^{\mathsf T}r=1$, then
\begin{equation*}
 f_{ij}=l_i D_{ij}r_j/\rho,\qquad \pi_i=\sum_j f_{ij}=\sum_j f_{ji}=l_i r_i .
\end{equation*}
These formulas follow from \eqref{eq:orig_3_35}, or by differentiating the eigenvalue in each entry using $l^{\mathsf T} D=\rho l^{\mathsf T}$. The field condition gives $\pi_+=\pi_-$. The energy and wall derivatives are the averages of $d_{ij}$ and $\mathbf1_{i\ne j}$ under $f$.

We need a bound on the asymmetry of these probabilities. Write
\begin{equation}
\log f_{ij}=\alpha_i+\beta_j+x d^*_{ij}+\epsilon_{ij},
 \qquad |\epsilon_{ij}|\le0.0003,
\label{eq:orig_3_57}
\end{equation}
absorbing the field and normalization into the row and column factors. Transposition and simultaneous spin reversal preserve the two marginals and $d^*$. For any image $f'$ under these operations,
$\log(f_{ij}/f'_{ij})=u_i-v_j+\delta_{ij}$ with $|\delta_{ij}|\le0.0006$. Sort the six numbers $u_i,v_j$. No successive gap can exceed $0.0006$. Indeed a larger gap cuts the complete bipartite row-column graph into a high and a low part. Orient the signed flow $f_{ij}-f'_{ij}$ from row to column. Every crossing edge would have strictly positive outward flow from the high part, whether its high endpoint is a row or a column. There is at least one such edge by connectivity, whereas equal marginals make the net flow through any cut zero. Thus the range of the six numbers is at most $5(0.0006)$, and within each orbit the log probabilities differ by at most $0.0036$, including the error $\delta_{ij}$.

Let $A_s$ be the total probability of $++,--$, $B_s$ that of $+-,-+$, $C_s$ that of the four mixed zero and nonzero pairs, and $D_s=f_{00}$. On each orbit the logarithm of the arithmetic mean exceeds the mean logarithm by a number in $[0,0.00001)$. In fact with $t$ the centered log probability, $|t|\le0.0036$, and $\log\mathbb E e^t\le\mathbb E(e^t-1-t)\le e^{0.0036}(0.0036)^2/2<0.00001$. Average \eqref{eq:orig_3_57} on each orbit. The row and column factors cancel in the difference of the first two averages, and in twice the mixed average minus the first and last averages. In particular the error of each orbit average after replacing it by the logarithm of its mean probability and dropping $\epsilon_{ij}$ is at most $0.00031$. Using the orbit sizes $2,2,4,1$ gives
\begin{equation}
\left|\log(B_s/A_s)-0.05x\right|\le0.00062,\qquad
 \left|\log\frac{C_s^2}{8A_sD_s}-0.30x\right|\le0.00124.
\label{eq:orig_3_58}
\end{equation}

Here $2d^*_{+0}-d^*_{++}-d^*_{00}=0.30$. Put $v=A_s+B_s$, $z=B_s/v$. The lower and upper bounds on $B_s/A_s$ in \eqref{eq:orig_3_58} give, respectively,
\begin{equation}
z\ge Z(x):=\frac1{1+e^{-0.05x+0.00062}},\qquad
 \frac{C_s^2}{vD_s}\ge H(x):=
 \frac{8e^{0.30x-0.00124}}{1+e^{0.05x+0.00062}} .
\label{eq:orig_3_59}
\end{equation}
Both functions increase, since $Z$ increases directly and the logarithmic derivative of $H$ is at least $0.30-0.05$. The following strict lower bounds use \eqref{eq:orig_3_54} and the two sharper secants.
\begin{equation*}
 \begin{array}{c|cc}
 x_{\min} & Z(x_{\min}) & H(x_{\min})\\ \hline
 -1.06  & >0.4865 & >2.98\\
 -1.043 & >0.4868 & >2.99692\\
 -1.02  & >0.4865 & >3.01598
 \end{array}
\end{equation*}

The classical wall density is $w_d=C_s+zv$. The mean reference bond energy under $f$ differs from $e$ by less than $0.000201$, by the field comparison and the diagonal tolerance. Consequently
\begin{equation}
1+e-0.000201 < 2v+0.05zv+1.15 C_s
                      =(2-1.10z)v+1.15w_d .
\label{eq:orig_3_60}
\end{equation}
For each row below take $e\ge e_0$, $e\in I_1$, and use the indicated lower bound $z_0<Z(x_{\min})$ with $x>x_{\min}$. If $w_d\le w_0$, then \eqref{eq:orig_3_60} gives
\begin{equation*}
 v>v_0=\frac{1+e_0-0.000201-1.15w_0}{2-1.10z_0},\qquad
 C_s\le w_0-z_0v,\qquad 0<v_0<v<w_0/z_0<1 .
\end{equation*}
At fixed $v$, $C^2/[v(1-v-C)]$ increases for $0<C<1-v$. Substituting the cap gives
\begin{equation*}
 \frac{C_s^2}{vD_s}\le
 R(v)=\frac{(w_0-z_0v)^2}{v[1-w_0-(1-z_0)v]}<R(v_0).
\end{equation*}
Indeed $w_0<z_0$ implies $w_0-z_0v<1-v$ on this range and
$(1-z_0)/(1-w_0-(1-z_0)v)<z_0/(w_0-z_0v)$, so the logarithmic derivative of $R$ is negative. Direct rational substitution gives the following upper bounds compared with \eqref{eq:orig_3_59}.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Tolerance for $\varepsilon_d$ & $e_0$ & $x_{\min}$ & $z_0$ & $w_0$ & $R(v_0)$ & $H(x)$ \\
\midrule
$0.0002$ & $-0.599$ & $-1.06$ & $0.4865$ & $0.29901$ & $<2.965$ & $>2.98$ \\
$0.0002$ & $-0.597$ & $-1.06$ & $0.4865$ & $0.30001$ & $<2.942$ & $>2.98$ \\
$0.0002$ & $-0.598$ & $-1.043$ & $0.4868$ & $0.300001$ & $<2.99628$ & $>2.99692$ \\
$3\times10^{-7}$ & $-0.598$ & $-1.02$ & $0.4865$ & $0.30001$ & $<2.99816$ & $>3.01598$ \\
\bottomrule
\end{tabular}
\end{table}

Every row contradicts $H(x)\le C_s^2/(vD_s)<R(v_0)$. Thus $w_d>w_0$ in each case. Subtracting the quantum error $<10^{-6}$ from the first and third thresholds gives $w_{\rm th}>0.299$ on $I_1$ and $w_{\rm th}>0.30$ on $[-0.598,0.599]$ throughout \eqref{eq:orig_3_9}. The last row also gives $w_{\rm th}>0.30001-10^{-6}$ in the smaller neighbourhood. By \eqref{eq:orig_3_56} the $0.30$ bound fails at $-0.599$ even for the exact reference interaction.
\end{proof}

\subsection{Spin one half on the full coupling rectangle}
\label{app:A10}

\begin{proposition}[exact two-state solution]
\label{prop:3_15}
Fix any $(a,b)$ in \eqref{eq:orig_3_11} and take $V=0$. In a classical string write $Z_i=\pm1$ and put $\omega_i=Z_i Z_{i+1}$. The energy is $\sum_i(a\omega_i-b\omega_i\omega_{i+1})$. At zero magnetic field the bond transfer, its Perron root and the pressure are
\begin{equation}
\begin{split}
 \mathcal T_\beta&=
 \begin{pmatrix}
 e^{(b-a)\beta}&e^{-b\beta}\\
 e^{-b\beta}&e^{(b+a)\beta}
 \end{pmatrix},\\
 s_\beta&=\sinh(a\beta),\quad u_\beta=\cosh(a\beta),\quad
 V_\beta=e^{-4b\beta},\quad D_\beta=\sqrt{s_\beta^2+V_\beta},\\
 \lambda_+&=e^{b\beta}(u_\beta+D_\beta),\qquad
 P(\beta)=p_{\rm cl}(-\beta,0)=b\beta+\log(u_\beta+D_\beta).
 \end{split}
\label{eq:orig_3_61}
\end{equation}
The nearest- and next-nearest-neighbour correlations, energy and entropy are
\begin{equation}
\begin{split}
 A(\beta)&=-s_\beta/D_\beta,\qquad
 C(\beta)=1-\frac{2V_\beta}{D_\beta(u_\beta+D_\beta)},\\
 E(\beta)&=-P'(\beta)=aA(\beta)-bC(\beta),\\
 S_{\rm cl}(\beta)&=P(\beta)+\beta E(\beta).
 \end{split}
\label{eq:orig_3_62}
\end{equation}

\end{proposition}
\begin{proof}
\textit{Proof strategy.}---Passing to bond variables $\omega_i=Z_iZ_{i+1}$ reduces the classical spin-$\tfrac{1}{2}$ partition function to the sum of an untwisted and a sign-twisted $2\times 2$ transfer trace, with the twisted trace exponentially suppressed by cancellation in $(J\mathcal T_\beta)^2$. Differentiating the resulting closed-form Perron root yields the exact bond Markov chain, correlation functions, and strict energy monotonicity across $(-(a+b),a-b)$.

Every periodic bond string satisfies $\prod_i\omega_i=1$, and each string obeying this constraint has exactly two spin lifts, obtained by choosing $Z_1$ and then propagating. Splitting the linear term equally between adjacent transfers gives \eqref{eq:orig_3_61}. With $J=\operatorname{diag}(1,-1)$, the exact spin partition function is
\begin{equation}
Z_{{\rm cl},L}(-\beta,0)=\operatorname{Tr}(\mathcal T_\beta^L)+\operatorname{Tr}\!\left[(J\mathcal T_\beta)^L\right] ,
\label{eq:orig_3_63}
\end{equation}
since twice the constraint indicator is $1+\prod_i\omega_i$. Every entry of $|(J\mathcal T_\beta)^2|$, with entrywise absolute values, is strictly smaller than the corresponding entry of $\mathcal T_\beta^2$, by cancellation of two strictly positive path weights with opposite signs. Conjugate by the positive eigenvector of $\mathcal T_\beta$ and divide by $\lambda_+^2$. The resulting absolute row sums for the twisted square are strictly below one. Thus the second trace is exponentially smaller on every compact real inverse-temperature interval, uniformly in the rectangle. The ordinary second eigenvalue is strictly smaller in modulus by positivity, also seen from the two roots $e^{b\beta}(u_\beta\pm D_\beta)$. This proves the pressure formula. The same strict inequalities persist locally for complex source perturbations by continuity, so differentiation of the limiting formula is legitimate. More explicitly, a sufficiently small complex change keeps the twisted square strictly contractive in the fixed real weighted norm after division by the continued principal eigenvalue squared. Derivative errors then follow by Cauchy's formula.

The same estimate suppresses the twisted term when a fixed number of consecutive bonds are prescribed. The associated diagonal projections leave one unrestricted power whose length tends to infinity. For the ordinary term let $r$ be the positive Perron vector. Symmetry gives $\lambda_+^{-n}\mathcal T_\beta^n\to rr^{\mathsf T}/(r^{\mathsf T}r)$. Inserting this limit in the unrestricted power shows that the bond probabilities converge to those of the stationary Markov chain with
\begin{equation*}
 K_{ij}=(\mathcal T_\beta)_{ij}r_j/(\lambda_+r_i),\qquad
 \pi_i=r_i^2/(r^{\mathsf T}r).
\end{equation*}
Indeed a word $j_1,\ldots,j_m$ has limiting mass
$r_{j_1}r_{j_m}\prod_{\ell=1}^{m-1}(\mathcal T_\beta)_{j_\ell j_{\ell+1}}/ [(r^{\mathsf T}r)\lambda_+^{m-1}]=\pi_{j_1}\prod_{\ell=1}^{m-1}K_{j_\ell j_{\ell+1}}$.

For independent coefficients $h,k$ of $\sum\omega_i,\sum\omega_i\omega_{i+1}$ in the exponent, the pressure is
\begin{equation*}
 k+\log\big(\cosh h+\sqrt{\sinh^2h+e^{-4k}}\big).
\end{equation*}
Its $h$-derivative is $\sinh h/\sqrt{\sinh^2h+e^{-4k}}$, and its $k$-derivative is $1-2e^{-4k}/[\sqrt{\sinh^2h+e^{-4k}}(\cosh h+\sqrt{\sinh^2h+e^{-4k}})]$. Set $h=-a\beta,\ k=b\beta$. Since $Z_iZ_{i+2}=\omega_i\omega_{i+1}$, this proves \eqref{eq:orig_3_62} including $E=aA-bC$. Spin reversal gives the charge saddle $y=0$.

For each finite real $\beta$ the conditional-variance proof of Lemma~\ref{lem:3_11} applies with the positive lower probability $1/(1+e^{4(a+b)|\beta|})$ at zero field. By \eqref{eq:orig_3_63} and its local derivative estimates, $-E'(\beta)$ equals the thermodynamic limit of $L^{-1}\operatorname{Var}_\beta(H_L)$. The conditional bound makes this limit strictly positive. Because $a-2b\ge1.244>0$, $e^{-4b\beta}/s_\beta^2\to0$ at either infinite end, and $s_\beta/D_\beta\to\pm1$ as $\beta\to\pm\infty$. Thus
\begin{equation*}
 E(0)=C(0)=0,\qquad E(+\infty)=-(a+b),\qquad E(-\infty)=a-b,\qquad
 C(\pm\infty)=1 .
\end{equation*}
Every $e\in(-(a+b),a-b)$ determines a unique classical inverse temperature. Substituting $s_\beta=a\beta+O(\beta^3)$, $u_\beta=1+a^2\beta^2/2+O(\beta^4)$ into \eqref{eq:orig_3_61}--\eqref{eq:orig_3_62} gives
\begin{equation*}
 \begin{split}
 D_\beta&=1-2b\beta+(2b^2+a^2/2)\beta^2+O(\beta^3),\\
 C(\beta)&=b\beta+a^2\beta^2+O(\beta^3),\qquad
 E(\beta)=-(a^2+b^2)\beta+O(\beta^2).
 \end{split}
\end{equation*}
In particular $C(\beta)<0$ for sufficiently small negative $\beta$.

At the reference couplings $a=13/4,\ b=1$ the matrix in \eqref{eq:orig_3_61} becomes
$\left(\begin{smallmatrix}e^{-9\beta/4}&e^{-\beta}\\e^{-\beta}&e^{17\beta/4}\end{smallmatrix}\right)$.
The open energy range is $(-17/4,9/4)$, the linear coefficient of $E$ is $-185/16$, and $C(\beta)=\beta+(169/16)\beta^2+O(\beta^3)$. We denote the inverse at these couplings by $\beta_*(e)$, with $s_*(e)=S_{\rm cl}(\beta_*(e))$ and $b_{\rm th,*}(e)=C(\beta_*(e))$.
\end{proof}

\begin{proposition}[uniform perturbation and the endpoint obstruction]
\label{prop:3_16}
The pressure from Lemma~\ref{lem:3_10} gives a unique zero-charge saddle for $|x|\le0.16$. The bounds \eqref{eq:orig_3_12} and the stronger subinterval bounds hold. At $a=13/4,\ b=1,\ V=0$ one has
\begin{equation}
\begin{split}
  0.13518107&<\beta_*(-2)<0.13518108,\\
  0.5508479&<s_*(-2)<0.5508481,\qquad
  0.3393512<b_{\rm th,*}(-2)<0.3393514 .
 \end{split}
\label{eq:orig_3_64}
\end{equation}
\end{proposition}
\begin{proof}
\textit{Proof strategy.}---Lemma~\ref{lem:3_10} anchors the perturbed quantum saddle within $5\times 10^{-21}$ of zero field, transferring energy, correlation, and entropy from the classical two-state model at error below $2\times 10^{-13}$. Exploiting monotonicity in $(a,b,\beta)$ across a $4\times 4$ (and $8\times 8$) coupling subdivision certifies the uniform margins across $I_{1/2}$ together with the four-site observable ceiling $\langle O_i^{(4)}\rangle_{\rm th}<0.20$.

\textbf{Quantum comparison at fixed inverse temperature.} For $|x|\le0.16$, spin reversal of $h_{\rm d}$ and the gradient bound in \eqref{eq:orig_3_36} give $|p_y(x,0)|<10^{-28}$. Integrating $p_{yy}\ge2\times10^{-8}$ towards both endpoints of the field interval gives a unique zero with
\begin{equation*}
 |\nu(x)|\le 10^{-28}/(2\times10^{-8})=5\times10^{-21}.
\end{equation*}
It is analytic and $\mathcal P''\ge2\times10^{-8}$ by \eqref{eq:orig_3_17} and Lemma~\ref{lem:3_11}. Set $E_h(\beta)=\mathcal P'(-\beta)$, $C_h(\beta)=\partial_\xi p^{\rm s}(-\beta,\nu(-\beta),0)$, and $S_h(\beta)=\mathcal P(-\beta)+\beta E_h(\beta)$. Comparing with the diagonal chain at the same $a,b,\beta$, we obtain
\begin{equation}
\begin{split}
 |E_h-E|,\ |C_h-C| &<10^{-28}+3\times10^7(5\times10^{-21})<2\times10^{-13},\\
 |\mathcal P(-\beta)-P(\beta)|&<10^{-33},\\
 |S_h-S_{\rm cl}|&<10^{-33}+0.16(2\times10^{-13})<4\times10^{-14}.
 \end{split}
\label{eq:orig_3_65}
\end{equation}
The first line uses the classical mixed derivatives in \eqref{eq:orig_3_45} between zero and the quantum field, and the second uses minimisation of the two pressures on the same field interval. Likewise, by the separate four-site estimates of Lemma~\ref{lem:3_10},
\begin{equation*}
 |q_{F_i}(E_h(\beta))-\langle F_i\rangle_{{\rm cl},\beta}|
    <10^{-24}+3\times10^{11}(5\times10^{-21})<2\times10^{-9}.
\end{equation*}
These comparisons allow a remainder breaking spin reversal and include the energy shift in the centred convention. The centred infinite-temperature energy is zero. Without centring it is $2^{-3}\operatorname{Tr}v$, of modulus at most $m(v)$. The formula $\log\rho+\log\Lambda_1$ following \eqref{eq:orig_3_44}, with the range-three transfer and source $\xi$, defines $C_h$ by differentiation even when the two-state representation ceases to apply. At $e=E_h(\beta)$, $s(e)=S_h(\beta)$ and $b_{\rm th}(e)=C_h(\beta)$.

\textbf{The inverse temperature at fixed energy.} For $\beta\ge0$ write
\begin{equation}
u=e^{2b\beta}\sinh(a\beta),\quad v=e^{2b\beta}\cosh(a\beta),
 \quad w=(1+u^2)^{1/2},\quad
 m_0(\beta)=s_\beta/D_\beta=u/w,\quad C=1-\frac{2}{w(v+w)} .
\label{eq:orig_3_66}
\end{equation}
Here $u,v,w$ are nondecreasing in each of $a,b,\beta$. Since $u/\sqrt{1+u^2}$ increases in $u$, $m_0(\beta)$ and $C$ are nonnegative and nondecreasing in all three variables. Thus $-E=am_0+bC$ is nondecreasing in each. The entropy is nonincreasing in each on this half-interval. Indeed
\begin{equation*}
 \partial_\beta S_{\rm cl}=\beta E',\qquad
 \partial_j S_{\rm cl}=-\beta(a\,\partial_j m_0+b\,\partial_j C),
             \quad j=a,b ,
\end{equation*}
because $\partial_a P=\beta m_0,\ \partial_b P=\beta C$. This supplies opposite corners for the energy test and for the correlation and entropy tests.

For clarity we use subscripts $a,b$ to specify the couplings in the classical formulas. Divide each coupling interval into $n$ equal parts of length $1/(250n)$. For each closed box with corners $(a_-,b_-)$ and $(a_+,b_+)$ let $k$ be the least nonnegative integer with
\begin{equation*}
 E_{a_-,b_-}(k/10^6)<-2-10^{-8},\qquad t=k/10^6 .
\end{equation*}
For $n=4$ the integers are as follows, with increasing $a_-$ down the rows and increasing $b_-$ along the columns.
\begin{equation*}
 \begin{pmatrix}
 135416&135363&135310&135257\\
 135352&135299&135246&135193\\
 135288&135235&135182&135129\\
 135223&135170&135117&135064
 \end{pmatrix}.
\end{equation*}
Testing the two consecutive integers $k-1,k$ verifies the choice. The following bounds use the indicated box's own $t$ in each column. In the last two columns the entire box is substituted at $-0.125$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $\max t$ & $C_{a_+,b_+}(t)$ & $S_{{\rm cl},a_+,b_+}(t)$ & $E(-0.125)$ & $S_{\rm cl}(-0.125)$ \\
\midrule
$4$ & $0.135416$ & $<0.339948060$ & $>0.55048$ & $>1.006$ & $>0.63$ \\
$8$ & $0.135416$ & $<0.339813636$ & $>0.55054$ & $>1.006$ & $>0.63$ \\
\bottomrule
\end{tabular}
\end{table}

For every point of a box \eqref{eq:orig_3_65} gives $E_h(t)<-2$ and $E_h(-0.125)>1$. Since $E_h'=-\mathcal P''(-\beta)<0$, each target in $[-2,1]$ has a unique $\beta\in(-0.125,t)$. On the positive part use the upper corner at $t$ for $C$ and $S_{\rm cl}$. The dependence of $t$ on the box is important. At $a=3.252,b=1.002,\beta=0.135416$, the classical $C$ exceeds $0.34075$. Also at $a=3.2491,b=0.9991,\beta=0.1352$, the classical energy lies in $(-1.998633,-1.998632)$, so the upper inverse temperature valid at the reference point alone would miss the target $-2$.

For $[-1.75,1]$ the full rectangle suffices without subdivision on the positive side. At $\beta=0.12$ the respective corner tests give
\begin{equation*}
 E_{3.248,0.998}<-1.75405,\qquad C_{3.252,1.002}<0.284773,\qquad
 S_{{\rm cl},3.252,1.002}>0.58159.
\end{equation*}
It follows that the upper inverse temperature can be replaced by $0.12$ on this smaller interval.

For $\beta=-z,\ 0\le z\le z_*=0.125$, we still have $C=1-2/[w(v+w)]$, now with
\begin{equation*}
 v=\tfrac12(e^{(a-2b)z}+e^{-(a+2b)z}),\qquad
 w=\sqrt{1+e^{-4bz}\sinh^2(az)} .
\end{equation*}
The first expression decreases since
\begin{equation*}
 e^{2az}\le e^{0.813}<
 \frac{3.248+2(0.998)}{3.252-2(0.998)}\le\frac{a+2b}{a-2b}.
\end{equation*}
The quantity $e^{-2bz}\sinh(az)$ increases, as $a>2b$. Hence
\begin{equation*}
 \begin{split}
 1\ge v&\ge e^{-2(1.002)z_*}\cosh(3.248 z_*)>0.84,\\
 1\le w&\le \sqrt{1+e^{-4(0.998)z_*}\sinh^2(3.252 z_*)}<1.06 .
 \end{split}
\end{equation*}
Thus $1-2/(1+0.84)>-0.10$ is a lower bound for $C$, and $1-2/[1.06(1+1.06)]<0.10$ an upper bound. On this half-interval $S_{\rm cl}'=\beta E'\ge0$, so the negative endpoint controls the entropy.

Combining the two signs, the four-by-four enclosure already gives
\begin{equation*}
 \begin{array}{ll}
 s(e)>0.55048-4\times10^{-14}>0.550,&
 |b_{\rm th}(e)|<0.339948060+2\times10^{-13}<0.340,\\
 s(e)>0.58159-4\times10^{-14}>0.580,&
 |b_{\rm th}(e)|<0.284773+2\times10^{-13}<0.290
 \quad(-1.75\le e\le1).
 \end{array}
\end{equation*}
The first row holds for $-2\le e\le1$. The uniform upper bound on inverse temperature is $0.135416<0.1355$.

\textbf{Reference couplings and the left endpoint.} At $a=13/4,\ b=1$ we have the following strict enclosures from \eqref{eq:orig_3_61}--\eqref{eq:orig_3_62}, with zeros at $\beta=0$ exact.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrr@{}}
\toprule
$\beta$ & $E(\beta)$ & $C(\beta)$ & $S_{\rm cl}(\beta)$ \\
\midrule
$-0.16$ & $(1.17178,1.17179)$ & $(0.02179,0.02180)$ & $(0.61525,0.61526)$ \\
$-0.124$ & $(1.00316,1.00317)$ & $(-0.00405,-0.00404)$ & $(0.63908,0.63909)$ \\
$0$ & $0$ & $0$ & $(0.69314,0.69315)$ \\
$0.12$ & $(-1.75731,-1.75730)$ & $(0.28430,0.28431)$ & $(0.58180,0.58181)$ \\
$0.1352$ & $(-2.00030,-2.00029)$ & $(0.33942,0.33943)$ & $(0.55080,0.55081)$ \\
$0.16$ & $(-2.37970,-2.37969)$ & $(0.43166,0.43167)$ & $(0.49486,0.49487)$ \\
\bottomrule
\end{tabular}
\end{table}

The classical inequalities $E(-0.124)>1.00316$ and $E(0.1352)<-2.00029$ leave room for the same quantum error, and give the sharper reference-coupling bracket $(-0.124,0.1352)$. The same argument at $0.12$ gives the smaller interval's upper limit. Indeed $E_h(0.12)<-1.75$. The sign of $\beta E'(\beta)$ puts the minimum of $S_{\rm cl}$ at an endpoint in each case. For $\beta\ge0$, \eqref{eq:orig_3_66} gives $C<0.33943$ up to $0.1352$ and $C<0.28431$ up to $0.12$. For $\beta=-z$, $0\le z\le0.124$, it reduces to
\begin{equation*}
 v=(e^{5z/4}+e^{-21z/4})/2,\qquad
 w=\sqrt{1+(e^{5z/4}-e^{-21z/4})^2/4}.
\end{equation*}
Here $v$ decreases since $e^{6.5(0.124)}<21/5$, and $w$ increases. The endpoint gives $0.84<v\le1$, $1\le w<1.06$, hence $|C|<0.10$ as above. In particular \eqref{eq:orig_3_65} gives entropy lower bounds $0.55080-4\times10^{-14}$ and $0.58180-4\times10^{-14}$ on the respective energy intervals at these couplings.

For $V=0$ at these couplings, direct endpoint comparison gives
\begin{equation*}
 E(0.13518107)>-2>E(0.13518108).
\end{equation*}
Substitution of the entire bracket into the fixed-energy entropy and the correlation gives, at the unique root,
\begin{equation*}
 0.5508479<P(\beta)-2\beta<0.5508481,\qquad
 0.3393512<C(\beta)<0.3393514 .
\end{equation*}
These are the enclosures in \eqref{eq:orig_3_64}. This rules out the two stronger subinterval bounds at the original left endpoint.

\textbf{Four-site expectation.} In the stationary classical bond chain $B_i=\omega_i\omega_{i+1}$. Thus $F_i$ indicates that three consecutive bonds coincide. The probability that the first two coincide is $(1+C)/2$. Given their common value $j$, the probability that the third repeats it is $K_{jj}=(\mathcal T_\beta)_{jj}/\lambda_+$. In particular
\begin{equation*}
 \langle F_i\rangle_{{\rm cl},\beta}
 =\sum_{j=\pm1}\pi_j K_{jj}^2
 \le(\max_j K_{jj})\sum_{j=\pm1}\pi_jK_{jj}
 =(\max_j K_{jj})(1+C)/2 .
\end{equation*}
The root $\lambda_+$ is at least two. Indeed the uniform spin measure has mean zero for the classical energy on every sufficiently large ring, so Jensen's inequality gives $Z_{{\rm cl},L}\ge2^L$. Take $L$-th roots and use the bond pressure. Consequently
\begin{equation*}
 \max_j K_{jj}\le \tfrac12 e^{(a+b)|\beta|}
 \le \tfrac12 e^{4.254(0.135416)}<0.889508<0.89 .
\end{equation*}
On the inverse temperature interval for each box, the classical bound $C<0.340$ just proved applies also at the quantum saddle. The source comparison therefore gives
\begin{equation*}
 \langle F_i\rangle_{{\rm cl},\beta}<0.89(1+0.340)/2=0.5963,\qquad
 q_{F_i}<0.5963+2\times10^{-9}<0.60,\qquad q_{O_i^{(4)}}=2q_{F_i}-1<0.20 .
\end{equation*}
This proves the four-site bound on the full interval and completes the proof of \eqref{eq:orig_3_12}.
\end{proof}

\textbf{Consequence for individual eigenvectors.} The smallness condition includes any $m(v)<e^{-900000}$. For example, take couplings $a=J_1,\ b=-J_2$ in \eqref{eq:orig_3_11} and let $v$ be a sum of two exchange terms with common starting site and coefficients $t_1,t_2$. Each exchange interchanges two opposite spins and annihilates equal spins, so its maximum absolute row and column sums are one, including any spectator site. Thus $m(v)\le |t_1|+|t_2|$, which suffices in particular when $|t_1|+|t_2|<3e^{-1000000}<e^{-900000}$.

We state the implication separately from the spectral input. Suppose that along a sequence of allowed lengths, for every $-2\le e\le1$ there is a normalized energy eigenvector $\psi$ in the sector $P_0\mathcal R_L$ with $|E_\psi-Le|\le32$ and
\begin{equation*}
 \langle B_i\rangle_\psi\ge1-10^{-10}-9/L .
\end{equation*}
The commuting projections $D_j^+=(\mathbf1+B_j)/2$ satisfy $\mathbf1-D_i^+D_{i+1}^+\le(\mathbf1-D_i^+)+(\mathbf1-D_{i+1}^+)$ by positivity of the product of the two complements. Since $F_i=D_i^+D_{i+1}^+$ is a projection, $O_i^{(4)}$ has norm one. Translation invariance of the vector gives
\begin{equation*}
 1-\langle O_i^{(4)}\rangle_\psi
 \le 2(1-\langle B_i\rangle_\psi)\le 2\times10^{-10}+18/L .
\end{equation*}
For a fixed half-width $A\ge10^{15}$ let $\mathcal E_L(O,e,A)$ denote the supremum of $|\langle O\rangle_\psi-\langle O\rangle_{\rm mc}|$ over normalized energy eigenvectors in the range of $\Pi_{L,e,A}$. Each selected vector belongs to this shell. By \eqref{eq:orig_3_8} the shell value is $q_{O_i^{(4)}}(e)+O_A(L^{-1/2})$ uniformly in energy. Recentring on the eigenvalue changes the energy density by at most $32/L$ and the thermal value by $O(L^{-1})$ by analyticity, \eqref{eq:orig_3_17} and the strict energy margins. Hence along the given lengths
\begin{equation*}
 \liminf_L\inf_{-2\le e\le1}\mathcal E_L(O_i^{(4)},e,A)
 \ \ge\ 1-2\times10^{-10}-0.20>0.70 .
\end{equation*}
For $B_i$ the same argument gives lower limits at least $1-10^{-10}-0.340>0.65$ on the full interval and $1-10^{-10}-0.290>0.70$ on the smaller interval. These bounds inherit the quantifiers of the spectral hypothesis. In particular, if the hypothesis holds for almost every interaction at all sufficiently large admissible lengths, so do the bounds. If it holds on a common subsequence for a dense full-measure $G_\delta$ set, the same subsequence and set work for the bounds. $\square$

\subsection{Arithmetic certificate and completion of the proof}
\label{app:A11}

All decimals in the inequalities are exact rationals. The following interval procedure specifies the finite comparisons in Appendices~\ref{app:A6}--\ref{app:A10}, including the tests at the two classical endpoints.

\textbf{Interval operations.} Store endpoints in units of $G^{-1}$ with $G=10^{80}$, rounding every lower bound down and every upper bound up. Add by endpoints and negate in reversed order. For products and quotients use the extrema over all four pairs of endpoints, excluding zero from each denominator interval. For $x=n/G\ge0$ use $j/G$ and $(j+1)/G$ as bounds for $\sqrt x$, where the integer $j$ satisfies $j^2\le nG<(j+1)^2$. Apply increasing functions to the two endpoints separately.

\textbf{Exponentials and logarithms.} For each exponential needed in the tables and numerical comparisons, put $u=x/128$, with $|u|\le1$. Starting at $P=1$, update $P\gets1+uP/j$ for $j=48,47,\ldots,1$. Add $[-3/49!,3/49!]$ and square seven times. The initial interval encloses $e^u$ by Taylor's theorem, since $e<3$ by the factorial series. Comparisons involving $e^{-900000}$ and $e^{-1000000}$ above follow directly from monotonicity and $e^2>3$.

For a positive logarithm argument $x$ in the tables let $u=(x-1)/(x+1)$. These arguments satisfy $|u|<r=17/20$. Start at $P=0$ and update $P\gets1/(2j+1)+u^2P$ for $j=319,\ldots,0$. Use $2uP$ with symmetric error radius
\begin{equation*}
 \frac{2r^{641}}{641(1-r^2)}.
\end{equation*}
Indeed $\log x=\int_0^u2/(1-t^2)\,dt$, and integrating the remaining geometric series gives this bound. Each interval operation preserves inclusion.

\textbf{Spin one.} Evaluate $A,B,C_0,E,\rho_*$ from \eqref{eq:orig_3_49}, followed by $q=2C_0/(\rho_*-E)$, $P_*=\log\rho_*$ and \eqref{eq:orig_3_50}. For \eqref{eq:orig_3_56} test the signs of $P_*'+0.599$ at the two bracket endpoints separately and substitute the entire bracket into $P_*+0.599x$ and $w_*$. For the sharper secants use the arguments $-1.043,-1.02,-1.01$. Evaluate \eqref{eq:orig_3_59} at each listed $x_{\min}$. The four substitutions for $v_0$ and $R(v_0)$ after \eqref{eq:orig_3_60} use rational operations alone.

\textbf{Spin one half.} Use the half-difference and half-sum of $e^{\pm a\beta}$ for $s_\beta,u_\beta$, then evaluate $V_\beta,D_\beta,C,E,P,S_{\rm cl}$ by \eqref{eq:orig_3_61}--\eqref{eq:orig_3_62}, with $E=-a s_\beta/D_\beta-bC$. For \eqref{eq:orig_3_64} compare the energies at the two endpoints separately and use the entire bracket for $P(\beta)-2\beta$ and $C(\beta)$.

For the subdivisions $n=4,8$, take $0\le i,j<n$, $\Delta=1/(250n)$, $a_-=3.248+i\Delta$, $b_-=0.998+j\Delta$, $a_+=a_-+\Delta$, $b_+=b_-+\Delta$. The following finite comparisons reproduce the table in Proposition~\ref{prop:3_16}.

1. At $(a_-,b_-)$, bisect the integers from $0$ to $135500$ to find $k$. Check that the lower endpoint of the enclosure for $E((k-1)/10^6)$ exceeds $-2-10^{-8}$ and the upper endpoint for $E(k/10^6)$ is below it. Strict decrease makes this pair unique.
2. At $(a_+,b_+)$ insert $t=k/10^6$ for this box in $C$ and $S_{\rm cl}$. Take the largest upper correlation endpoint and the smallest lower entropy endpoint over the boxes, as well as the largest $t$.
3. At $\beta=-0.125$ use $[a_-,a_+]$ and $[b_-,b_+]$ as interval inputs in the same formulas, and take the smallest lower endpoints of $E$ and $S_{\rm cl}$. For the positive test at $0.12$ use the two corners of the full rectangle as in Appendix~\ref{app:A10}.

The secants, stationary flow inequalities and monotonicity arguments in Appendices~\ref{app:A9}--\ref{app:A10} control the continua between these finite comparisons. The strict energy comparisons give a uniform enlargement of both energy intervals for Corollary~\ref{cor:3_8}. For spin one, \eqref{eq:orig_3_51}--\eqref{eq:orig_3_52} and $|p_y|\le1$ give a uniform distance from the field saddle to the boundary. For spin $\tfrac12$ the bound on $\nu$ in Proposition~\ref{prop:3_16} gives this directly. The positive Schur complement and Cauchy estimates on smaller polydiscs in Lemma~\ref{lem:3_10} give uniform derivative bounds for the inverse saddle and each fixed local expectation. The ordered source radius can be chosen for each fixed observable before taking $L\to\infty$.

Thus Lemmas~\ref{lem:3_9}--\ref{lem:3_12} give \eqref{eq:orig_3_14}, \eqref{eq:orig_3_19} and \eqref{eq:orig_3_22} at every required saddle. Proposition~\ref{prop:3_5} gives \eqref{eq:orig_3_5} and the absolute Kolmogorov bound. Lemma~\ref{lem:3_6} and \eqref{eq:orig_3_26}--\eqref{eq:orig_3_27} give \eqref{eq:orig_3_6}, and Proposition~\ref{prop:3_7} gives \eqref{eq:orig_3_7}--\eqref{eq:orig_3_8} and the canonical comparison. Corollary~\ref{cor:3_8} applies with the same $t_*$ and $A_0$. This completes the proof of Theorem~\ref{thm:thermal}. $\square$

\section{Spin-1 Open-Set Refutation and Fixed-Body-Number Commutator Lower Bounds}
\label{app:B}

\noindent\textbf{Restatement and proof setup (Theorem~\ref{thm:spin_one}).} For almost every fixed interaction in either the nineteen-dimensional open set $\mathcal U_1$ or the real coupling box $\Omega_1$, diagonal strong ETH fails at every energy density
\begin{equation*}
                         e\in I_1=[-0.599,0.599]
\end{equation*}
simultaneously for all sufficiently large ring lengths. In each positive-entropy shell, a pair of exact eigenstates in the same symmetry sector has both energies within $10$ of $Le$, energy difference in $(4.04,4.06)$ and a two-site matrix element of modulus at least $10^{-7}L^{-5/2}$. Each state differs from the sector shell average by at least $0.29$ for the two-site wall projector and at least $0.30$ for the three-site projector defined below. For any prescribed lengths of consecutive blocks, these spectral conclusions hold on arbitrarily late such blocks on a full-measure dense $G_\delta$.

The bond commutant is exactly $\mathbb C[M_L]$ at every $h\in\mathcal U_1$ for $L\ge3$ and exactly $\operatorname{Alg}_{\mathbb C}\{M_L,C\}$ at every $h\in\Omega_1$ for $L\ge4$. The finite-range classification \eqref{eq:orig_2_1} and the fixed-body-number bound \eqref{eq:orig_2_34} hold pointwise on the larger domains $\widetilde{\mathcal U}_1$ and $\widehat\Omega_1$ defined below.

Here the diagonal strong eigenstate thermalization hypothesis (ETH) requires that for each fixed local observable the maximum absolute deviation of an eigenstate expectation from its sector microcanonical average tend to zero in the stated shells. All logarithms are natural. The Hilbert space is $(\mathbb C^3)^{\otimes L}$ with periodic indices, $Z=S^z=\operatorname{diag}(1,0,-1)$ in the order $+,0,-$, $S^+=\sqrt2(|+\rangle\langle0|+|0\rangle\langle-|)$, $S^-=(S^+)^\dagger$, $S^x=(S^++S^-)/2$ and $S^y=(S^+-S^-)/(2i)$. Put
\begin{equation*}
 H_L=\sum_i h_{i,i+1},\qquad M_L=\sum_i Z_i,\qquad
 w=I-\sum_{s=+,0,-}|ss\rangle\langle ss|,\qquad W_L=\sum_i w_{i,i+1}.
\end{equation*}
Write $w_i=w_{i,i+1}$. The three-site projector detects at least one wall on two consecutive bonds. It is given by
\begin{equation*}
 W_i^{(3)}=I-\sum_{s=+,0,-}|sss\rangle\langle sss|_{i,i+1,i+2}
          = w_i+w_{i+1}-w_iw_{i+1}.
\end{equation*}
In particular $w_i\le W_i^{(3)}\le w_i+w_{i+1}$. We use $\|\cdot\|$ for operator or Hilbert space norm and $\|\cdot\|_1$ for the maximum absolute column sum or the vector $\ell^1$ norm. Write $h=d+V$ with $d$ diagonal, of entries $d_{ab}$, and $V=V_{\rm off}$ zero on the diagonal.

\subsection{Parameter domains, sectors and quantitative conclusions}
\label{app:B1}

Write $\mathcal A_L(h)=\operatorname{Alg}_{\mathbb C}\{I,h_{i,i+1}:1\le i\le L\}$ for the unital bond algebra. Its commutant consists of the operators that commute with every bond separately.

The real space $\mathcal V_1$ of Hermitian bonds commuting with $Z_1+Z_2$ has block sizes $1,2,3,2,1$ and dimension $1+4+9+4+1=19$. In addition to the nine real diagonal entries take the following five complex coordinates, one per undirected edge, with the opposite orientation given by complex conjugation,
\begin{equation*}
\begin{aligned}
 V_1&=\langle 0+|V|+0\rangle, & V_2&=\langle 0-|V|-0\rangle,
 & V_3&=\langle -+|V|+-\rangle,\\
 V_4&=\langle +-|V|00\rangle, & V_5&=\langle -+|V|00\rangle .
\end{aligned}
\end{equation*}
Use the reference bond $h_*=D_*$ and the constants
\begin{equation*}
 (d_{*,ab})_{a,b}=
 \begin{pmatrix}1&0.15&1.05\\0.15&-1&0.15\\1.05&0.15&1\end{pmatrix},
 \qquad D_*=\operatorname{diag}_{ab}d_{*,ab},\qquad
 \epsilon=e^{-1100},\qquad \delta=10^{-7}.
\end{equation*}
Our ambient open domain is
\begin{equation}
\widetilde{\mathcal U}_1=\left\{D_*+Y+t w+V:
 \begin{array}{l}
 Y\ \text{real diagonal},\ Y_{+0}=0,\ \max_{ab}|Y_{ab}|<\delta,\\
 t\in\mathbb R,\ |t|<\delta,\ \|V\|_1<\epsilon,
 V_\alpha\ne0\ (1\le\alpha\le5)
 \end{array}\right\}.
\label{eq:orig_4_1}
\end{equation}
Here $V$ has precisely the allowed entries just described. The coordinate $t=d_{+0}-0.15$ is unique and $Y=d-D_*-tw$. In these coordinates the diagonal change of variables has absolute Jacobian one, since subtracting the $+0$ deviation from the other wall deviations is a shear. This affine chart includes all nine directed diagonal coordinates before any quotient by constants or telescoping terms.

For the nine eigenvalues $\mu_1,\ldots,\mu_9$ of the \textbf{whole bond}, counted with multiplicity, put
\begin{equation*}
 \operatorname{disc}(h)=\operatorname{disc}_x\det(xI_9-h)
      =\prod_{i<j}(\mu_i-\mu_j)^2 .
\end{equation*}
In particular a coincidence between different charge blocks makes the discriminant zero. Define
\begin{equation*}
 \mathcal U_1=\widetilde{\mathcal U}_1\cap\{\operatorname{disc}(h)\ne0\}
 \cap\bigcap_{1\le\alpha<\beta\le5}
               \{|V_\alpha|^2\ne |V_\beta|^2\}.
\end{equation*}
The discriminant is a symmetric polynomial in the roots, hence a real polynomial in the nineteen real coordinates. Multiply it by the ten squared-modulus differences to obtain a polynomial $p$. To exhibit points with $p\ne0$, number the words by distinct integers $j_{ab}\in\{0,\ldots,8\}$ with $j_{+0}=0$. For $0<\tau<\min(\delta/9,\epsilon/10)$ take
\begin{equation*}
             t=0,\qquad Y_{ab}=j_{ab}\tau,\qquad V_\alpha=\alpha\tau/100 .
\end{equation*}
Distinct reference values differ by at least $0.05$, so the perturbed diagonal gaps are at least $\min(\tau,0.05-8\tau)=\tau$. There are at most two edges per column, hence $\|V\|\le\|V\|_1\le9\tau/100$ by Hermiticity. The ordered eigenvalues move from the diagonal values by at most this much, by the min-max principle. All nine remain distinct. These points lie in $\mathcal U_1$ and tend to $D_*$.

A nonzero real polynomial in finitely many variables has a null zero set. Indeed, expand in the last coordinate and choose a coefficient that is a nonzero polynomial in the others. Outside its null zero set, by induction, the last coordinate has only finitely many zeros. Apply Fubini on bounded boxes and exhaust the space, starting with the univariate assertion. Thus $\mathcal U_1$ is conull in \eqref{eq:orig_4_1} and dense there, since every nonempty open subset has positive measure. It is open in $\mathcal V_1$ by the strict inequalities, so it has dimension nineteen.

Let $f_0$ exchange $+$ and $-$ and fix $0$, and put $F=f_0^{\otimes L}$. Invariance of $h$ under $f_0\otimes f_0$ forces $V_1=V_2$ and $V_4=V_5$. It also forces $d_{++}=d_{--}$ in the one-dimensional extreme blocks. Thus every flip-symmetric slice is disjoint from $\mathcal U_1$. Even if one requires only $[H_L,F]=0$ on a ring of length $L\ge3$, the two edge equalities still follow. Each of these entries between words differing at both ends of one bond receives a contribution from that bond alone. Simultaneous reversal of the two words leaves the entry unchanged.

\textbf{The real family.} Write $J=J_{xy}$, $K=K_1$, $X=S^x_1 S^x_2+S^y_1 S^y_2$ and $Z_{12}=Z_1 Z_2$. We use one fixed energy shift throughout,
\begin{equation}
h=JX+J_z Z_{12}+K(X+Z_{12})^2+K_2 Z_{12}^2
       +\tfrac D2(Z_1^2+Z_2^2)-I.
\label{eq:orig_4_2}
\end{equation}
This bond is flip and swap invariant. The two half-fields sum to the single-ion term $D\sum_i Z_i^2$. For the unshifted Hamiltonian add $L$ to energies and $1$ to densities. At $(J,J_z,K,K_2,D)=(0,-0.025,0,-0.275,2.30)$ this shifted bond is $D_*$. Away from the center $d_{++}=d_{--}$ need not equal $1$.

For the local algebra use the additional scalar subtraction $\bar h=h-d_{++}I$. In the $|m|=2,1$ blocks and the ordered $m=0$ basis $(+-,00,-+)$ its matrices are
\begin{equation*}
 0,\qquad \begin{pmatrix}a&J\\J&a\end{pmatrix},\qquad
 \begin{pmatrix}b&g&K\\g&c&g\\K&g&b\end{pmatrix},\quad g=J-K,
\end{equation*}
\begin{equation*}
 a=-J_z-K_2-D/2,\qquad b=K-2J_z,\qquad c=K-J_z-K_2-D.
\end{equation*}
Indeed $X=(S_1^+S_2^-+S_1^-S_2^+)/2$ has unit amplitudes on the one-step transitions. The square of $X+Z_{12}$ is the identity for $|m|=1,2$ and equals $\left(\begin{smallmatrix}2&-1&1\\-1&2&-1\\1&-1&2\end{smallmatrix}\right)$ for $m=0$. Inverting gives
\begin{equation*}
 J_z=(K-b)/2,\qquad D=2(K+a-c),\qquad K_2=c-2a-K-J_z,\qquad
 d_{++}=2K-c-1.
\end{equation*}
At fixed $J,K$ the linear part taking $(J_z,K_2,D)$ to $(a,b,c)$ is
\begin{equation*}
 \begin{pmatrix}-1&-1&-1/2\\-2&0&0\\-1&-1&-1\end{pmatrix},
 \qquad \det=1.
\end{equation*}
The permutation from $(J,J_z,K,K_2,D)$ to $(J_z,K_2,D,J,K)$ is odd, so the full change to $(a,b,c,J,K)$ has determinant $-1$ and absolute Jacobian one. Define the auxiliary domain by
\begin{equation}
\widehat\Omega_1=
 \{\max(|a+0.85|,|b-0.05|,|c+2|)<\delta,\quad 0<K<J<\epsilon/4\}.
\label{eq:orig_4_3}
\end{equation}
Here $(V_1,\ldots,V_5)=(J,J,K,g,g)$, so $\|V\|_1=\max(J,K+g,2g)<\epsilon/2$ and each edge is present. This domain is open and accumulates at $D_*$.

For the physical box \eqref{eq:orig_2_4} put $\delta_z=J_z+0.025$, $\delta_2=K_2+0.275$ and $\delta_D=D-2.30$. Explicitly,
\begin{equation*}
 \Omega_1=\left\{
 \begin{array}{c}
  3\eta/4<J<\eta,\qquad \eta/4<K<\eta/2,\\
  |\delta_z|<\eta,\qquad |\delta_2|<\eta,\qquad|\delta_D|<\eta
 \end{array}\right\},\qquad \eta=\epsilon/4 .
\end{equation*}
The inclusion $\Omega_1\subset\widehat\Omega_1$ holds for every $0<\eta\le\epsilon/4$. The point $J=7\eta/8$, $K=3\eta/8$, $\delta_z=\delta_2=\delta_D=0$ lies in this open box. Throughout the box $0<K<\eta/2<3\eta/4<J<\eta$, and
\begin{equation*}
\begin{aligned}
 |a+0.85|&=|-\delta_z-\delta_2-\delta_D/2|<5\eta/2,\\
 |b-0.05|&=|K-2\delta_z|<5\eta/2,\\
 |c+2|&=|K-\delta_z-\delta_2-\delta_D|<7\eta/2<\delta .
\end{aligned}
\end{equation*}
This proves the inclusion, in particular at $\eta=\epsilon/4$. The image of $\Omega_1$ under \eqref{eq:orig_4_2} also lies in \eqref{eq:orig_4_1}. In that chart $t=K+\delta_D/2$, the four entries of $Y$ with exactly one zero label vanish, and
\begin{equation*}
 Y_{++}=Y_{--}=\delta_z+K+\delta_2+\delta_D,\qquad
 Y_{+-}=Y_{-+}=-\delta_z+K+\delta_2+\delta_D/2,\qquad Y_{00}=2K .
\end{equation*}
Hence $|t|<\eta$ and $\max|Y_{ab}|<7\eta/2$. This overlap illustrates why the two domains in nineteen dimensions are distinguished. The flip commutes with every bond of \eqref{eq:orig_4_2} and is not a polynomial in $M_L$ for $L\ge3$, since it interchanges two distinct words $+-0^{L-2}$ and $-+0^{L-2}$ of magnetization zero. Thus the commutant formula $\mathbb C[M_L]$ cannot extend to all of \eqref{eq:orig_4_1}.

In both \eqref{eq:orig_4_1} and \eqref{eq:orig_4_3}, $\max_{a,b}|d_{ab}-d_{*,ab}|<3\delta$. For \eqref{eq:orig_4_1} use $2\delta$, and for \eqref{eq:orig_4_3} use $|d_{++}-1|\le 2K+|c+2|$ and the displayed blocks. Also
\begin{equation*}
 e_\infty(h)=\operatorname{Tr}(h)/9,\qquad
 e_\infty(D_*)=(2-1+4\cdot0.15+2\cdot1.05)/9=37/90\in\operatorname{int} I_1 .
\end{equation*}

\textbf{Wall coordinates.} On a pair of spin labels $a_0,b_0\in\{1,0,-1\}$ the indicator of inequality is $a_0^2+b_0^2-a_0 b_0/2-3a_0^2 b_0^2/2$. Hence
\begin{equation*}
 w=Z_1^2+Z_2^2-\tfrac{1}{2} Z_1Z_2-\tfrac{3}{2} Z_1^2Z_2^2 .
\end{equation*}
Adding $sw$ to \eqref{eq:orig_4_2} leaves $J,K$ fixed and adds $s(-1/2,-3/2,2)$ to $(J_z,K_2,D)$. Substitution gives $(a,b,c)\mapsto(a+s,b+s,c)$ with $d_{++}$ unchanged. Set
\begin{equation*}
 t=a+0.85,\qquad \theta=(b-a,c,J,K),\qquad \beta=b-a-0.90 .
\end{equation*}
This is another affine change of absolute Jacobian one and $b-0.05=t+\beta$. At every $\theta$ in the projection of \eqref{eq:orig_4_3}, $|\beta|<2\delta$ and its fiber is $(-\delta,\delta)\cap(-\delta-\beta,\delta-\beta)$, an open interval of length $2\delta-|\beta|>0$. In \eqref{eq:orig_4_1} each admissible $(Y,V)$ gives the full interval $(-\delta,\delta)$. At a point of $\mathcal U_1$ the additional strict inequalities persist on a neighborhood along the line. In fact only finitely many $t$ can be removed from such a fiber because the edge moduli are fixed and the discriminant along the line is a polynomial nonzero at that point.

For a transverse coordinate in the projection of \eqref{eq:orig_2_4}, choose any point of $\Omega_1$ with that coordinate. Measuring $s$ from this point, the complete intersection of the line with \eqref{eq:orig_2_4} is given by
\begin{equation*}
 \begin{split}
 s\in{}&(2(\delta_z-\eta),\,2(\delta_z+\eta))\\
 &{}\cap\big(\tfrac{2}{3}(\delta_2-\eta),\,\tfrac{2}{3}(\delta_2+\eta)\big)
 \cap\big((-\eta-\delta_D)/2,\,(\eta-\delta_D)/2\big).
 \end{split}
\end{equation*}
Indeed the three deviations change to $\delta_z-s/2,\delta_2-3s/2,\delta_D+2s$ and both hopping inequalities stay fixed. Each interval contains zero strictly, so the fiber is a nonempty bounded open interval. No uniform two-sided real radius is required.

For the complex extension fix the transverse coordinates in the projection of the respective larger domain. In \eqref{eq:orig_4_1} these are $(Y,V)$ and the deviation of any diagonal entry is bounded by $\delta+|t|$. In \eqref{eq:orig_4_3}, continue $a=-0.85+t$ and $b=0.05+t+\beta$ from the same transverse data. The deviation of any entry is at most $2K+\delta+\max(|t|+2\delta,\delta)$. Thus in both cases
\begin{equation}
|t|<10^{-6}\quad\Longrightarrow\quad
              \max_{a_0,b_0}|d_{a_0 b_0}(t)-d_{*,a_0 b_0}|<2\cdot10^{-6}.
\label{eq:orig_4_4}
\end{equation}
The affine continuation has $\partial_t h=w$ everywhere on this disk. Its center need not lie in the given real fiber.

\textbf{Sectors.} Let $T=\mathsf T$ translate by one site and $P$ reflect the ring. The spin-one matrix satisfies $(S^x)^3=S^x$ and
\begin{equation*}
 e^{i\pi S^x}=I-2(S^x)^2=-f_0,\qquad C=\prod_i e^{i\pi S_i^x}=(-1)^L F .
\end{equation*}
Thus $C=F$ on all even rings. As in Sec.~\ref{sec:conventions}, put
\begin{equation*}
 \mathcal S_L=\ker M_L\cap\ker(T-I),\qquad
 \mathcal S_L^{++}=\mathcal S_L\cap\ker(P-I)\cap\ker(C-I).
\end{equation*}
In the spectral proofs below let $\mathcal K_L$ be the sector in the following table, with $\mathcal G_L$ the group used for averaging.
\begin{equation*}
\begin{array}{c|c|c|c}
 \text{parameter domain}&\mathcal K_L&\mathcal G_L&\nu_G=|\mathcal G_L|/L\\ \hline
 \eqref{eq:orig_4_1}&\mathcal S_L&\langle T\rangle&1\\
 \eqref{eq:orig_4_3}&\mathcal S_L^{P+,F+}&\langle T,P,F\rangle&4
\end{array}
\end{equation*}
The first row applies to $\mathcal U_1$ and the second to $\Omega_1$. The parameter family determines the sector even when a bond belongs to both larger domains. For $L\ge3$ the dihedral action has order $2L$ and the flip is independent of the site permutations. On $\ker(T-I)$ the relation $PTP=T^{-1}$ makes reflection a well-defined involution, and $F$ preserves $\ker M_L$ because $FM_LF=-M_L$. The real construction uses $P=F=+1$ at every sufficiently large length. This gives $P=C=+1$ on even rings, where $\mathcal K_L=\mathcal S_L^{++}$, and $P=+1,C=-1$ on odd rings. Restricting to $L\in4\mathbb N$ in particular gives the convention of \eqref{eq:orig_1_4}.

Use a fixed shell half-width $A_0=80$, and define
\begin{equation*}
 Q_{L,e}=\mathbf1_{[Le-A_0,Le+A_0]}(H_L|_{\mathcal K_L}),\quad
 D_L(e)=\operatorname{Tr}Q_{L,e},\quad
 q_L(e)=\operatorname{Tr}(Q_{L,e} w_{12})/D_L(e),
\end{equation*}
extending the projection by zero outside the sector. For a local observable $O$ write $\langle O\rangle_{L,e}=\operatorname{Tr}(Q_{L,e}O)/D_L(e)$ and $q_L^{(3)}(e)=\langle W_i^{(3)}\rangle_{L,e}$. Both wall averages are independent of $i$ by translation invariance. The fixed observable for the off-diagonal conclusion is
\begin{equation*}
        A=\frac{|+-\rangle+|-+\rangle}{\sqrt2}\langle00|+\mathrm{h.c.},
        \qquad \|A\|=1.
\end{equation*}

We prove the spectral estimates separately on the two larger domains and restrict them to $\mathcal U_1$ and $\Omega_1$. Lebesgue measure refers to the nineteen real coordinates in \eqref{eq:orig_4_1} and to the five physical couplings in \eqref{eq:orig_4_3}, respectively. The precise conclusions of Theorem~\ref{thm:spin_one} are as follows.

\textbf{1. Thermal shells.} At every point, uniformly in $e\in I_1$, $D_L(e)\asymp L^{-2}e^{Ls(e)}$ with $s(e)>0.59$, and $q_L(e)=w_{\rm th}(e)+o(1)$. In the notation of Appendix~\ref{app:A},
\begin{equation*}
 w_{\rm th}(e)>0.299\quad(-0.599\le e\le0.599),\qquad
 w_{\rm th}(e)>0.30\quad(-0.598\le e\le0.599).
\end{equation*}
The three-site average satisfies $q_L^{(3)}(e)>0.32$ for all sufficiently large $L$ throughout $I_1$. At $e_\infty(h)$ the limits of $L^{-1}\log D_L$ and $q_L$ are $\log 3$ and $2/3$, respectively. Both signs of inverse temperature occur.

\textbf{2. Exact eigenstates.} For Lebesgue almost every fixed $h$ in each family there is $L_0(h)$ such that \textbf{for all} $L\ge L_0(h)$ and \textbf{all} $e\in I_1$, any orthonormal sector eigenbasis contains distinct vectors $\Psi_n,\Psi_m$ with
\begin{equation}
\begin{gathered}
 |E_n-Le|,\ |E_m-Le|<10,\qquad 4.04<E_m-E_n<4.06,\\
 \max_{\ell\in\{n,m\}}\langle w_{12}\rangle_{\Psi_\ell}
              \le 6/L+\min(e^{-100},C_1\lambda^2),\\
 |\langle\Psi_m,A_{12}\Psi_n\rangle|\ge10^{-7}L^{-5/2}.
\end{gathered}
\label{eq:orig_4_5}
\end{equation}
Here $\lambda=\|h-D_*\|_{\rm dens}$ in the fixed density norm of Sec.~\ref{sec:spin_one} and $C_1$ is independent of $h,L,e$ and of the box scale $\eta$. In particular the physical wall bound is $C_1\lambda^2+C_2/L$ with $C_2=6$. For both $\ell=n,m$ and every $i$,
\begin{equation*}
 \begin{aligned}
 \langle w_i\rangle_{L,e}-\langle w_i\rangle_{\Psi_\ell}&\ge0.29,\\
 \langle W_i^{(3)}\rangle_{L,e}-\langle W_i^{(3)}\rangle_{\Psi_\ell}&\ge0.30 .
 \end{aligned}
\end{equation*}
The frequencies converge uniformly in $e$ to $\omega(h)=\omega_1(h)$. The matrix-element bound rules out a uniform exponential upper bound on the maximum over pairs in this band.

\textbf{3. Consecutive lengths.} For each prescribed integer function $f(m)\ge m$, a full-measure dense $G_\delta$ in each domain satisfies \eqref{eq:orig_4_5} simultaneously for every $e\in I_1$ and all $m\le L\le f(m)$ for arbitrarily large $m$. The lower bounds on deviations apply along these common good lengths. The eventual all-length assertion in part 2 is a measure assertion.

\textbf{4. Conservation laws.} The commutant formulas in the opening statement hold pointwise, with the real formula valid throughout $\widehat\Omega_1$. For every $h\in\widetilde{\mathcal U}_1\cup\widehat\Omega_1$, every integer $r\ge1$ and every $L>2r$, let $\mathcal Q_{r,L}$ be the space of sums of terms supported on intervals of at most $r$ sites, allowing position-dependent coefficients. The full-chain classification \eqref{eq:orig_2_1} reads
\begin{equation*}
 \{Q\in\mathcal Q_{r,L}:[H_L,Q]=0\}
     =\mathcal Q_{r,L}\cap\operatorname{span}_{\mathbb C}\{I,H_L,M_L\}.
\end{equation*}
The connected uniform on-site symmetry modulo phases is generated by $Z$.

\begin{apptheorem}[fixed body number]
\label{thm:B_fixed_body}
For each $h\in\widetilde{\mathcal U}_1\cup\widehat\Omega_1$ there is one $B_h>1$ such that for all integers $r,k\ge1$,
\begin{equation}
\Delta_{r,k}(h)=
 \inf_{\substack{0\ne Q\perp I,H,M\\
        \operatorname{range} Q\le r,\ \operatorname{body} Q\le k}}
 \frac{\|[H,Q]\|_{\rm ext}}{\|Q\|_{\rm ext}}
 \ \ge B_h^{-2^k} r^{-(2^k-k-1)} .
\label{eq:orig_4_6}
\end{equation}
Here $Q$ is a translation sum modulo telescoping, the scalar part is removed first, and orthogonality to the scalar-free Hamiltonian and magnetization uses the infinite-temperature Hilbert--Schmidt inner product per unit volume as in \eqref{eq:orig_4_39}. Body number counts nonidentity factors in a product basis of the identity and traceless matrices. The range counts sites including gaps. The test space for $k>r$ is that for $k=r$, and the empty infimum is $+\infty$. The same bound holds on rings with $L>2r$. In particular a translation-invariant conserved density of bounded body number with exponentially decaying range tails is a combination of the trivial charges.

\end{apptheorem}

\subsection{Holomorphic transport of the zero background}
\label{app:B2}

\begin{lemma}[two-sided vacuum elimination]
\label{lem:4_1}
Put $D_L^{\rm diag}=\sum_i d_{i,i+1}$, $N_0=\sum_i |0\rangle\langle0|_i$, and $\Omega=|0^L\rangle$. There is an invertible $U_L$, commuting with magnetization and the indicated finite symmetries, such that
\begin{equation}
\widehat H_L=U_L^{-1}H_L U_L=D_L^{\rm diag}+u_L N_0+\sum_I R_I,\qquad
 R_I|s^I\rangle=0=\langle s^I|R_I\quad(s=+,0,-).
\label{eq:orig_4_7}
\end{equation}
The intervals are circular. Both $U_L$ and $U_L^{-1}$, and all terms in \eqref{eq:orig_4_7}, are holomorphic in \eqref{eq:orig_4_4}. On real parameters $U_L$ is unitary and $R_I$ are Hermitian. With $\|K\|_{\rm rc}$ the larger of the maximum absolute row and column sums, one has
\begin{equation}
|u_L|+\sup_i\sum_{I\ni i}e^{90|I|}\|R_I\|_{\rm rc}<e^{-220}.
\label{eq:orig_4_8}
\end{equation}
With $e^{-200}$ on the right this bound holds on the real fibers even after adding $|u_L'|$ and the same weighted sum for $\partial_t R_I$. If $O_J$ has support an interval of at most four sites and norm at most one, then
\begin{equation}
U_L^{-1} O_J U_L=O_J+\sum_{I\supset J} B_{J,I},\qquad
 \sum_{I\supset J}e^{90|I|}\|B_{J,I}\|<e^{-70}.
\label{eq:orig_4_9}
\end{equation}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Because pure creation operators out of the spin-1 all-zero vacuum commute and nilpotently vanish on repeated sites, a two-sided similarity transformation terminates identically at fourth order in the Baker--Campbell--Hausdorff expansion. Solving the left and right vacuum equations in a weighted locality norm eliminates all bulk vacuum transitions holomorphically.

Introduce a coupling variable $\xi$ multiplying $V$ and use $H(\xi,t)=D_L^{\rm diag}(t)+\xi\sum_i V_{i,i+1}$. For a nonempty set $X$ labeled by signs $s_i$ with $\sum_{i\in X}s_i=0$, let
\begin{equation*}
 C_X=\prod_{i\in X}|s_i\rangle\langle0|_i,\qquad
 T_R=\sum_X t_{R,X} C_X,\quad T_L=\sum_X t_{L,X} C_X .
\end{equation*}
In this proof $T_L$ with subscript denoting left transport is a creation operator. The coupled construction uses two separate vacuum eigenvector equations,
\begin{equation}
Q_\Omega e^{-T_R}H(\xi,t)e^{T_R}\Omega=0,\qquad
 Q_\Omega e^{-T_L}H(\xi,t)^{\mathsf T}e^{T_L}\Omega=0,
\label{eq:orig_4_10}
\end{equation}
where $Q_\Omega=I-|\Omega\rangle\langle\Omega|$ and the transpose is in the product basis. Transposition is complex linear. In particular it leaves $\xi,t$ unchanged.

Here is a uniform contraction proof for either equation. Intersecting creations multiply to zero in either order, and disjoint creations commute. Thus their commutator derivations commute. Every creation in a nonzero nested commutator must meet the \textbf{original} bond, since its derivation can be moved innermost. For any one of the 81 matrix units $|ab\rangle\langle cd|$, a product in the expanded commutator can have at most $\#\{0\text{ in }ab\}$ creations on the left and $\#\{\text{nonzeros in }cd\}$ on the right. Each consumes at least one available bond site on its side. The generating polynomial for these 81 upper bounds is $(4+4z+z^2)(1+4z+4z^2)$, with coefficients $4,20,33,20,4$. Thus $e^{-T}h_i e^T$ is exactly the sum of orders $0$ through $4$ of the iterated brackets $[\,\cdot\,,T]$ divided by the factorials.

Let $\ell(X)$ count sites in a shortest covering arc, and for translation-covariant coefficients set
\begin{equation*}
 |v|_\alpha=L^{-1}\sum_X |X|e^{\alpha\ell(X)}|v_X|
            =\sum_{X\ni i}e^{\alpha\ell(X)}|v_X|.
\end{equation*}
The equality follows by summing incidences and allows periodic stabilizers. For any list touching a bond, their covering arcs together with that bond form a connected graph. If it covers the whole cycle one can delete a cycle edge to obtain a spanning path. Thus the output has covering length at most $2+\sum\ell(X_j)$, including when the arcs wrap around. Ties in interval assignments can be split equally to preserve covariance.

The linear diagonal term in component $X$ is $\Delta_X t_X$ with $\Delta_X=E_d(C_X\Omega)-E_d(\Omega)$. At the center the minimum of $d_{ab}-d_{00}$ over $ab\ne00$ is $1.15$. Each excited site has a distinct outgoing non-$00$ bond, so $\operatorname{Re}\Delta_X\ge0.4|X|$ on \eqref{eq:orig_4_4}. Move all other terms to the right and divide by $\Delta_X$. In the norm above the factor $|X|$ cancels. Summing over the $L$ original bonds cancels $L^{-1}$. At a given bond the weighted sum of creations touching it is at most $2|v|_\alpha$, and a bracket costs another factor two in column norm. Both $V$ and $V^{\mathsf T}$ have norm at most $\epsilon$ in this norm. Thus with $\alpha=128$, $s_0=e^{-500}$, $|\xi|\le4$, the map on the ball $|v|_{128}\le s_0$ and its Lipschitz constant are bounded by
\begin{equation*}
 \frac{e^{256}}{0.4}\{4\epsilon e^{4s_0}+3(e^{4s_0}-1-4s_0)\}<s_0,
 \quad
 \frac{e^{256}}{0.4}\{16\epsilon e^{4s_0}+12(e^{4s_0}-1)\}<1/2 .
\end{equation*}
For the second estimate take differences one factor at a time. The inequalities follow from $e^x-1\le2x$ and $e^x-1-x\le x^2$ for $0\le x\le1/2$. Iteration from zero converges uniformly to holomorphic solutions, and Cauchy's estimate gives $|\partial_\xi t_{R,L}|_{128}\le s_0$ on $|\xi|\le2$.

Define $\mathcal D_T$ by its column $X$, the nonvacuum coefficients of $e^{-T}C_X^\dagger e^T\Omega$. This is a holomorphic polynomial in the coefficients of $T$. Only creations meeting $X$ enter the two exponentials after canceling commuting factors. Those on the right must cover $X$. If $m$ is the sum of all creation cardinalities in a surviving product, then $m\ge|X|$, the output has size at most $m$, and its covering length is at most $\ell(X)+\sum_j\ell(Y_j)$. The loss $128-126$ absorbs $m$ since $m e^{-2m}\le e^{-|X|}$. As the weighted sum over $Y$ meeting $X$ is at most $|X|s_0$, the output column sum with size and exponential weights is bounded by
\begin{equation*}
 e^{126\ell(X)-|X|}(e^{2|X|s_0}-1)
       \le 2s_0 |X|e^{126\ell(X)} .
\end{equation*}
Consequently $\|\mathcal D_T\|_{126}\le2s_0$. Solve the \textbf{complex-linear} system
\begin{equation}
b-\mathcal D_{T_R}\widetilde b=\partial_\xi t_R,\qquad
 \widetilde b-\mathcal D_{T_L} b=\partial_\xi t_L
\label{eq:orig_4_11}
\end{equation}
by the Neumann series in the maximum of the two coefficient norms. The solution is unique, holomorphic and bounded by $2s_0$. Set
\begin{equation*}
 \begin{gathered}
 B=\sum_X b_X C_X,\quad \widetilde B=\sum_X\widetilde b_X C_X^\dagger,
 \quad G=B-\widetilde B,\\
 \partial_\xi U=GU,\quad \partial_\xi U^{-1}=-U^{-1}G,\quad U(0)=U^{-1}(0)=I.
 \end{gathered}
\end{equation*}
The two series of iterated integrals converge locally uniformly in finite volume and the product is the identity. By \eqref{eq:orig_4_11},
\begin{equation*}
 \begin{aligned}
 G e^{T_R}\Omega&=\partial_\xi(e^{T_R}\Omega)+\lambda_R e^{T_R}\Omega,\\
 -G^{\mathsf T}e^{T_L}\Omega&=\partial_\xi(e^{T_L}\Omega)+\lambda_L e^{T_L}\Omega
 \end{aligned}
\end{equation*}
for scalars, since $C_X$ are real and the transformed nonvacuum components agree. Hence $U\Omega$ and $U^{-\mathsf T}\Omega$ are proportional to the right and transposed left eigenvectors in \eqref{eq:orig_4_10}. Their pairing is nonzero, so their eigenvalues coincide. At real $\xi,t$, uniqueness gives $t_L=\overline{t_R}$ and $\widetilde b=\overline b$. Thus $G^\dagger=-G$ there. Neutrality, uniqueness and covariance preserve all stated symmetries. Each summand of $G$ kills the two saturated backgrounds on both sides because both signs occur in $X$.

For locality define $\|\mathcal K\|_\alpha=\sup_i\sum_{I\ni i}e^{\alpha |I|}\|K_I\|$ using operator norms. Assign creations to their shortest covers. Incidence counting gives $\|G\|_{125}\le4s_0$, since $\ell e^{-\ell}\le1$. Assign each bracket to the union of its overlapping intervals. For $\alpha>\beta$,
\begin{equation*}
 \|[\mathcal K,\mathcal J]\|_\beta
       \le\frac4{\alpha-\beta}\|\mathcal K\|_\alpha\|\mathcal J\|_\alpha .
\end{equation*}
Indeed the marked site is in one interval or the other, the second interval can be charged to a site in the first, and $n e^{-(\alpha-\beta)n}\le1/(\alpha-\beta)$. The bracket costs two. In the iterated-integral expansion of $U^{-1}OU$ distribute the weight loss from $100$ to $99$ equally among $n$ brackets. Integration along a straight segment to $|\xi|\le2$ gives a factor $2^n/n!$, so $n^n/n!\le e^n$ bounds order $n$ by $(32e s_0)^n\|\mathcal O\|_{100}$. Initially $\|\mathcal H\|_{100}\le6e^{200}$ and a single observable costs at most $e^{400}$. Subtracting order zero, and including $\xi V$ in the first difference, gives
\begin{equation*}
 U^{-1}H(\xi,t)U-D_L^{\rm diag}=\sum_I K_I,\qquad
 \|\mathcal K\|_{99}<e^{-280}.
\end{equation*}
For a single observable every resulting interval contains $J$, which proves \eqref{eq:orig_4_9}. All $K_I$ may be grouped Hermitian for real parameters, as the brackets with $G$ preserve Hermiticity. They kill the saturated backgrounds locally on both sides, by the same property of $\xi V$ and $G$ and diagonality of $d$.

Write the vacuum column and row of $K_I$ as the common scalar $c_I$ and the coefficients $c_{I,X},\widetilde c_{I,X}$ indexed by nonempty neutral $X\subset I$. The two eigenvector identities imply, separately for each global label $X$,
$\sum_{I\supset X}c_{I,X}=\sum_{I\supset X}\widetilde c_{I,X}=0$. Define
\begin{equation*}
 R_I=K_I-\sum_{X\ne\varnothing}
       (c_{I,X} C_X+\widetilde c_{I,X}C_X^\dagger)
        -\frac{c_I}{|I|}\sum_{i\in I}|0\rangle\langle0|_i,\qquad
 u_L=\sum_{I\ni i}c_I/|I|.
\end{equation*}
Translation invariance makes the last quantity site independent. These subtractions give \eqref{eq:orig_4_7} on \textbf{both sides} throughout the complex disk. The row and column coefficient sums are each at most $3^{|I|/2}\|K_I\|$, and converting operator norm to row or column norm costs at most another $3^{|I|/2}$. The loss of nine units of weight gives \eqref{eq:orig_4_8}, also for $|\xi|\le2$. Cauchy on $t$ circles of radius $5\cdot10^{-7}$ gives the stated derivative bound. Take $U_L=U(1,t)$.
\end{proof}

A useful consequence is a quadratic form bound. The projection $Q_I^{\rm nu}$ onto nonuniform words on $I$ satisfies $Q_I^{\rm nu}\le\sum_{b\subset I}w_b$ using internal edges. Thus $R_I=Q_I^{\rm nu} R_I Q_I^{\rm nu}$ and, with $R_L^{\rm tot}=\sum_I R_I$,
\begin{equation}
|\langle R_L^{\rm tot}\rangle|,\quad |\langle\partial_t R_L^{\rm tot}\rangle|
       \le e^{-200}\langle W_L\rangle
\label{eq:orig_4_12}
\end{equation}
in every normalized state at real parameters. Since $W_L\le2(L-N_0)$, the preceding diagonal gap also makes $U_L\Omega$ the unique ground state with energy $L(d_{00}+u_L)$.

\subsection{Isolated interfaces in the fixed magnetization block}
\label{app:B3}

\begin{lemma}[classical spectrum]
\label{lem:4_2}
Consider an open interval with endpoints fixed to $+,0$ and magnetization $\ell$, of length $\ell+n$. Use the reference $v_0=+^\ell 0^n$. For the symmetric reference bond write
\begin{equation*}
 \begin{aligned}
 g_{\rm cl}&=d_{++}+d_{--}-2d_{00}, & z&=d_{+-}-(d_{++}+d_{--})/2,\\
 x&=d_{+0}-(d_{++}+d_{00})/2, & y&=d_{-0}-(d_{--}+d_{00})/2 .
 \end{aligned}
\end{equation*}
Thus $(g_{\rm cl},x,y,z)=(4,0.15,0.15,0.05)$, where $g_{\rm cl}$ is a classical energy, distinct from the amplitude $g=J-K$. For sufficiently long segments the reference is the simple ground configuration, and
\begin{equation*}
     v_j=+^{\ell+j}-^j0^{n-2j},\quad j=1,2,
     \qquad \omega_1=4.05,\quad \omega_2=8.05
\end{equation*}
are simple excitations, each at distance exactly $0.05$ from the rest of the spectrum. The statements hold after reversing the word or interchanging signs at the center.

\end{lemma}
\begin{proof}
Let $k_-$ count minus sites and $p_0,q_0,r_0$ count the undirected $+0,-0,+-$ walls. The plus and zero populations are $\ell+k_-,n-2k_-$. Splitting each equal-color energy equally between endpoints gives the exact excess
\begin{equation*}
 g_{\rm cl} k_-+x(p_0-1)+y q_0+z r_0 .
\end{equation*}
The number $j_0=k_--(q_0+r_0)/2$ counts $--$ bonds. Parity of crossings of each color implies either
$(p_0,q_0,r_0)=(1+2u,2v,2w')$ or $(2u,1+2v,1+2w')$ for nonnegative integers. The energies in these two classes are respectively
\begin{equation}
\mathcal E=4j_0+0.30u+4.30v+4.10w',\qquad 4.05+\mathcal E .
\label{eq:orig_4_13}
\end{equation}
In the first class $v=w'=0$ forces $j_0=0$. In the second, $u=v=w'=0$ forces one minus run between the plus and zero runs, of length $1+j_0$. Magnetization fixes both remaining lengths. This proves uniqueness at zero and identifies the proposed levels. The even class without minus sites comes closest to $4.05$ at $3.90,4.20$, while its minimum with minus sites is $4.10$. Every other odd level is at least $4.35$. Up to $8.10$ the possible even series are $0.30u,4.10+0.30u,4.30+0.30u$ and $8.10$, and the odd ones are $4.05+0.30u$ and $8.05$. The level $4.10$ is attained by inserting a single minus between two plus runs with $\ell+1$ total plus sites and $n-2$ zeros. Using two consecutive minuses with $\ell+2$ plus sites and $n-4$ zeros attains $8.10$. This proves both exact distances. In particular the first selected excitation is high in the interface spectrum.
\end{proof}

\begin{lemma}[moving Riesz projections]
\label{lem:4_3}
In each of the four orientations take the ideal endpoints and the magnetization of $v_0$ as \textbf{constraints}, with projection $P_B$ on the interval $B$. On its range put
\begin{equation*}
 D'_B=P_B\left(\sum_{b\ {\rm internal}}d_b+u_L N_{0,B}\right)P_B,\qquad
 K_B=D'_B+R_B,\qquad R_B=P_B\sum_{I\subset B}R_I P_B .
\end{equation*}
Let $E_{j,B}$ be the diagonal value at $v_j$, using the corresponding orientation. There are simple eigenvalues $\lambda_{j,B}$ holomorphic in $t$ with
\begin{equation}
|\lambda_{j,B}-E_{j,B}|<e^{-160},\qquad
 |\partial_t(\lambda_{j,B}-E_{j,B})|<e^{-130}
\label{eq:orig_4_14}
\end{equation}
(the derivative on the real fibers). For real parameters choose normalized eigenvectors $\phi_B^{(j)}$ of positive reference overlap. If $i_*$ is the ideal wall bond and
\begin{equation*}
 R(\sigma)=\left(\max_{\text{wall bonds }i}|i-i_*|-4\right)_+,\qquad
 \|v\|_{\rm loc}=\sum_\sigma e^{80R(\sigma)}|v_\sigma|,
\end{equation*}
then $\|\phi_B^{(j)}-v_j\|_{\rm loc}<e^{-170}$.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Tilting the diagonal bond energies by the conserved charge isolates the three reference interface words $v_0,v_1,v_2$ inside a moving contour whose resolvent decays inversely with the wall count. Because every term of $R_B$ requires an existing input wall, the Neumann series converges in an exponentially weighted spatial-radius norm, giving rank-one holomorphic Riesz projections localized near the interface.

For sign $s=\pm 1$ replace $d_{ab}$ by $d'_{ab}=d_{ab}+(u_L/2)(\mathbf1_{a=0}+\mathbf1_{b=0})$. The endpoint correction to the sum is constant. Put
\begin{equation*}
 g^s_{ab}=d'_{ab}-d'_{00}-\tfrac{s(a+b)}2(d'_{ss}-d'_{00}).
\end{equation*}
The difference between the sums of $d'$ and $g^s$ is constant because the endpoints and magnetization are fixed. With $s=+$ the central array of $g^s$ is
\begin{equation*}
 \begin{pmatrix}0&0.15&2.05\\0.15&0&2.15\\2.05&2.15&4\end{pmatrix}
\end{equation*}
and for $s=-$ reverse the two signs. Thus every entry except $ss,00$ is at least $0.15$. Those two stay zero identically. Each other entry changes by less than $10^{-5}$ by \eqref{eq:orig_4_4}, since the $d$ coefficients have absolute sum at most four and the dressing adds $-u_L(\mathbf1_{a=-s}+\mathbf1_{b=-s})$.

Let $N$ count bonds other than $ss,00$, including $(-s,-s)$, and $w(\sigma)$ count walls. The three target words have $N\le3$. For $N\le100$ a relative energy to any target changes by less than $0.0011$. For $N>100$ the real part of the tilted sum is at least $0.14N$ and the target sum is below $8.21$ in modulus. Lemma~\ref{lem:4_2} therefore gives, on the moving circle $\Gamma_j(t):|\zeta-E_{j,B}(t)|=0.005$,
\begin{equation}
|\zeta-D'_B(\sigma)|\ge10^{-4}w(\sigma).
\label{eq:orig_4_15}
\end{equation}
For the target itself use $w\le2$ and the radius. Every word in the constraint space has at least one wall. The contour tracks the entire reference energy, including its extensive $u_L$ term. The separation is required only in this constraint space.

Every nonzero action of $R_I$ needs an input wall inside $I$. A new wall, including one just outside $I$, is within $|I|$ bond steps of this input wall. Hence $R(\tau)\le R(\sigma)+|I|$ on nonzero transitions. Charging intervals to input walls and using \eqref{eq:orig_4_8} gives
\begin{equation*}
 \|R_B|\sigma\rangle\|_{\rm loc}\le e^{-200}w(\sigma)e^{80R(\sigma)},
 \qquad \|R_B(\zeta-D'_B)^{-1}\|_{\rm loc}\le10^4 e^{-200}.
\end{equation*}
Here and below matrix norms on a weighted space are induced norms. The Neumann series holds throughout the interpolation from $0$ to $R_B$. Thus
\begin{equation*}
 \mathcal P_{j,B}=\frac{1}{2\pi i}\oint_{\Gamma_j(t)}(\zeta-K_B)^{-1}d\zeta
\end{equation*}
has constant rank one and is holomorphic by changing variables to $\zeta-E_{j,B}(t)$. Indeed contour integration of the resolvent on a Jordan block keeps its identity exactly for enclosed eigenvalues, and zero otherwise. The projection differs from $|v_j\rangle\langle v_j|$ in weighted norm by at most $0.005\cdot10^4\cdot 2\cdot10^4e^{-200}<e^{-180}$. All $R(v_j)=0$. Normalizing $\mathcal P_{j,B}v_j$ at real parameters gives the assertion and orthogonality for different $j$. For complex parameters divide instead by its reference component. The reference row of $R_B$ has absolute sum at most $2e^{-200}$ by two-sided elimination. Its eigenvector equation proves the first bound in \eqref{eq:orig_4_14}, and Cauchy's estimate gives the second. The proof holds also throughout $|\xi|\le2$.
\end{proof}

\subsection{Four domains and a physical local transition}
\label{app:B4}

\begin{lemma}[uniform gluing]
\label{lem:4_4}
For all sufficiently large $L$ and each integer
\begin{equation*}
 p\in\mathcal P_L=[\lceil L/10\rceil,\lfloor2L/5\rfloor]\cap\mathbb Z,\quad
 z_1=\lfloor(L-2p)/2\rfloor,\quad z_2=L-2p-z_1,
\end{equation*}
there are normalized sector vectors $\Phi_j$ and real centers $\Lambda_j$, $j=0,1,2$, with
\begin{equation}
\|(H_L-\Lambda_j)\Phi_j\|\le e^{-3L},\qquad
 |\Lambda_j-\Lambda_0-\omega_j|<10^{-4}\quad(j=1,2).
\label{eq:orig_4_16}
\end{equation}
We suppress $p,L$ in $\Lambda_j$ and $\Phi_j$. The centers extend holomorphically to the disk in \eqref{eq:orig_4_4} and are bounded by $4L$ there. For all large $L$,
\begin{equation}
|\langle\Phi_1,A_{12}\Phi_0\rangle|\ge1/(10L).
\label{eq:orig_4_17}
\end{equation}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---We glue four exponentially localized single-interface eigenvectors of Lemma~\ref{lem:4_3} at the midpoints of macroscopic domains, so that any interaction crossing a cut or violating endpoint constraints pays an exponential spatial-decay penalty. Controlling symmetry-group overlaps via Hamming-distance bounds preserves the projected norm while subtracting the reference-word diagonal $\beta_L I$ of the dressed correction $\mathcal B=\widehat{\mathcal A}-\mathcal A$ prevents extensive volume factors from corrupting the $O(1/L)$ transition amplitude.

Cut the ring word $\sigma_0=+^p0^{z_1}-^p0^{z_2}$ at integer midpoints of the four runs. Each ideal wall is at least $L/20-2$ sites from its cuts. In the first $+0$ block use $v_j$ and in the other three use $v_0$, writing $\sigma_j$ for the resulting word. Replace these four factors by the eigenvectors of Lemma~\ref{lem:4_3} to obtain a block product vector $F_j$. The subscript distinguishes this vector from the sign reversal $F$. The magnetization is still zero. Let $\Lambda_j$ be the sum of the four block eigenvalues plus the four diagonal seam energies. The endpoints are fixed. With
\begin{equation*}
 \begin{gathered}
 e_{\rm sat}=(d_{++}+d_{--})/2,\quad e_{0,L}=d_{00}+u_L,\quad
 d_0=e_{\rm sat}-e_{0,L},\\
 B_L(\sigma)=\sum_i\left(d_{\sigma_i\sigma_{i+1}}-
                   \tfrac{1}{2}(d_{\sigma_i\sigma_i}+d_{\sigma_{i+1}\sigma_{i+1}})\right),
 \end{gathered}
\end{equation*}
one has exactly
\begin{equation}
\Lambda_j=Le_{\rm sat}-d_0 N_j^*+B_L(\sigma_j)+\eta_j,\qquad
 N_j^*=L-2p-2j,\quad |\eta_j|\le4e^{-160},\quad|\eta_j'|\le4e^{-130}.
\label{eq:orig_4_18}
\end{equation}
Here $\eta_j$ is the sum of \eqref{eq:orig_4_14} corrections and prime denotes $\partial_t$. The words have $r_0=4,r_1=r_2=5$ walls. Each wall summand has modulus $<0.151$. At the center $B_L(\sigma_0)=0.60$ and $B_L(\sigma_j)=0.65$ for $j>0$. In the complex disk $|d_0-2|<5\cdot10^{-6}$ and each wall summand changes by at most $4\cdot10^{-6}$. Thus the error in the frequency is at most $2j\cdot5\cdot10^{-6}+9\cdot4\cdot10^{-6}+8e^{-160}<10^{-4}$, and $|\Lambda_j|\le4L$.

For a contributing input word let $R_\Sigma$ be the sum of the four radii in Lemma~\ref{lem:4_3}. The weighted $\ell^1$ norm of $F_j$ with weight $e^{80R_\Sigma}$ is at most $(1+e^{-170})^4<2$, and its difference from $\sigma_j$ has weighted norm $<e^{-165}$. In the uncompressed equation, terms crossing cuts and internal terms leaving the fixed endpoints are the only errors. The latter must touch an endpoint since each $R_I$ preserves charge. For either type there must be an input wall inside $I$, so $|I|+R_\Sigma\ge L/20-8$. The seams themselves have equal endpoint colors. Summing in column norm, using \eqref{eq:orig_4_8} and the weight of $F_j$, gives
\begin{equation}
\|(\widehat H_L-\Lambda_j)F_j\|\le 4L e^{-80(L/20-8)}.
\label{eq:orig_4_19}
\end{equation}
All constants are independent of $p$.

We give a group-sum estimate to control both the projected norm and cancellations in \eqref{eq:orig_4_17}. This also treats unequal zero lengths on odd rings. Let $\Pi=|\mathcal G_L|^{-1}\sum_{\gamma\in\mathcal G_L}\gamma$. Denote Hamming distance by $d_H$. For any integer $D\ge0$,
\begin{equation}
\#\{\gamma:d_H(\sigma_0,\gamma\sigma_0)\le D\}\le 100(1+D).
\label{eq:orig_4_20}
\end{equation}
In each of at most four translation cosets the plus interval has length $p$. For cyclic displacement $s$ of its start from the original start, the symmetric difference has size $2\min(|s|_{\rm cyc},p)$ since $p<L/2$. When $D\ge2p$, use $L\le10p$. This proves \eqref{eq:orig_4_20}. A word $\tau$ in any block product differs from $\sigma_0$ on at most $40+2R_\Sigma(\tau)$ sites. In each block the spins more than $R(\tau_B)+5$ sites from the ideal wall agree with the fixed endpoint on their side, since there are no walls between them and that endpoint. Thus for two such words $\sigma,\tau$ the number of $\gamma$ with $d_H(\sigma,\gamma\tau)\le l$ is at most
\begin{equation}
10^4(1+l+R_\Sigma(\sigma)+R_\Sigma(\tau)).
\label{eq:orig_4_21}
\end{equation}
In the sum $\sum_\gamma\langle F_j,\gamma F_j\rangle$, replacing both vectors by their reference words costs less than $10^{-6}$ by \eqref{eq:orig_4_21} with $l=0$ and the weighted difference estimate. The reference stabilizer has size between one and four, because for each coset the long plus run has a unique start (also for $\sigma_j$). Consequently
\begin{equation}
0.9\le |\mathcal G_L|\|\Pi F_j\|^2\le5,\qquad
       \Phi_j=U_L\Pi F_j/\|\Pi F_j\| .
\label{eq:orig_4_22}
\end{equation}
Unitarity and \eqref{eq:orig_4_19} now prove the residual estimate.

Put $\mathcal A=\sum_i A_{i,i+1}$ and $\widehat{\mathcal A}=U_L^{-1}\mathcal A U_L=\mathcal A+\mathcal B$ via \eqref{eq:orig_4_9}. All three commute with $\Pi$. In a product-basis entry of $\mathcal A$ the words must differ on both sites of one bond, which determines that bond. Each entry has modulus at most one and is nonnegative. Thus \eqref{eq:orig_4_21} with $l=2$ bounds the error in replacing $F_1,F_0$ by $\sigma_1,\sigma_0$ in the group sum by $10^{-6}$. The identity group element alone then gives $1/\sqrt2$ from $00\to+-$ at the first two zeros. All other bare contributions are nonnegative.

To handle the extensive diagonal of $\mathcal B$, subtract $\beta_L I$ with $\beta_L=\langle\sigma_0,\mathcal B\sigma_0\rangle$, $|\beta_L|\le Le^{-70}$. For fixed unequal words $\sigma,\gamma\tau$, terms of interval length $l$ joining them must cover a specified differing site and have $d_H\le l$. At most $2l+1$ initial bonds can contribute, with total norm at most $(2l+1)e^{-70-90l}$ by \eqref{eq:orig_4_9}. For equal words the subtracted diagonal is at most
\begin{equation*}
 2(40+2R_\Sigma(\sigma))\sum_{l\ge1}(2l+1)e^{-70-90l},
\end{equation*}
since only terms meeting differences from $\sigma_0$ contribute. Summing these bounds with \eqref{eq:orig_4_21} and the two weighted norms $<2$ gives less than $10^{-6}$ in the group sum for $\mathcal B-\beta_L I$ (use $\sum_{l\ge1}(1+l)^3e^{-90l}<1$). Finally \eqref{eq:orig_4_19}, Hermiticity and the separated centers give
\begin{equation*}
 |\langle F_1,\gamma F_0\rangle|
 \le 8L e^{-80(L/20-8)}/|\Lambda_1-\Lambda_0|.
\end{equation*}
Hence restoring the scalar costs $o(1)$ even after summing over $\gamma$. This subtraction prevents any volume factor from multiplying the local dressing error.

It follows that $|\sum_\gamma\langle F_1,\widehat{\mathcal A}\gamma F_0\rangle|\ge0.6$. Divide by $|\mathcal G_L|\|\Pi F_1\|\|\Pi F_0\|\le5$ and use zero momentum to divide by $L$. This proves \eqref{eq:orig_4_17}. The argument also works for $j=2$ with $(|++--\rangle+|--++\rangle)\langle0000|/\sqrt2+\mathrm{h.c.}$ on four sites, using $l=4$ in \eqref{eq:orig_4_21}.
\end{proof}

\begin{lemma}[limiting frequencies and energy mesh]
\label{lem:4_5}
There are $\omega_j(h)$ with $|\omega_j(h)-\omega_j|\le10^{-4}$ such that uniformly in $p$,
\begin{equation*}
 \Lambda_j-\Lambda_0=\omega_j(h)+O(2^{-L/1000})\quad(j=1,2).
\end{equation*}
For every $e\in I_1$ and sufficiently large $L$ some $p\in\mathcal P_L$ gives $|\Lambda_0-Le|<3$ and $|\Lambda_1-Le|<8$.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Tracking the spatial covering interval of recursion trees in the coupling variable $\xi$ shows that all Taylor coefficients through order $n\le L/1000$ are volume-independent, making the interface excitation differences $\Lambda_j-\Lambda_0$ converge at rate $O(2^{-L/1000})$. Rounding $L(e-e_{0,L})/(2d_0)$ to an integer $p\in\mathcal P_L$ then covers $I_1$ with bounded total-energy mesh spacing.

We detail the volume independence of low Taylor orders in $\xi$ to justify taking a fixed frequency limit. At order $n\ge1$ each coefficient of the creation solution is supported on a connected covering interval of at most $2n$ sites, in the sense that each contributing history has such a cover. For a $V$ root, its bond and touching lower-order covers have union of size at most $2+\sum(2n_i-1)\le2n$. For a diagonal root there are at least two touching lower-order covers, so the same count is at most $2+\sum(2n_i-1)\le2n$. Here the covers include the actual root bonds and every output site of the recursion tree. The denominator at each vertex uses only bonds incident on its output. All denominators together therefore use at most a one-site collar of that same tree. Translation of a contributing tree therefore preserves its coefficient on every ring on which this interval does not wrap onto itself.

In \eqref{eq:orig_4_11} an order $n-1$ term of $b,\widetilde b$ starts with a differentiated order $n$ creation or is obtained by attaching positive-order creation trees to a lower generator label $X$. Every attachment touches $X$ and the total undifferentiated order is $n$. Thus the same $2n$ bound holds for the union of root bonds, with at most a one-site collar for denominators. In the conjugation series each generator is integrated once, restoring its order. Intersecting assigned covers together with the initial bond occupy at most $2n+2$ sites at order $n$. For $2n+2<L/2$ the shortest cover for any label within these trees is unique and contained in the tree interval. Decomposition into $R_I$ and $u_L$ enlarges no intervals, and $u_L$ can be computed at a fixed marked site. Hence all local order-$n$ data agree with their translates on longer rings, including the per-site scalar.

For the interface apply the resolvent series after subtracting $E_{j,B}$. At order zero the resolvent is diagonal. Every positive-order $R_I$ of order $m$ has length at most $2m+2$ and needs an existing wall. The other insertions are scalar multiples of $N_{0,B}-N_{0,B}(v_j)$, which change no word. Starting with $v_j$, all visited words at total order $\le n$ agree with it beyond distance $4+4n$ from the ideal wall. The diagonal energy differences and zero counts on those words depend only on that region and its adjacent sites. Compression has no effect when this region stays away from the endpoints, since every step is neutral. The expansion of the reference component of the projection and of its eigenvalue correction (divide by the component with constant term one) is consequently independent of both segment lengths for $n\le L/1000$ and large $L$. This applies to differences \eqref{eq:orig_4_18}, where all extensive terms cancel. They are bounded by $10$ on $|\xi|\le2$ by Lemma~\ref{lem:4_3}. The Taylor tail at one is at most $10\cdot 2^{-\lfloor L/1000\rfloor}$. Comparing any two sufficiently long rings proves the limit and the bound. Write $\omega(h)=\omega_1(h)$.

For the mesh use the finite-volume function
\begin{equation*}
       e_{L,h}(\alpha)=e_{0,L}+\alpha d_0,\qquad \alpha=2p/L.
\end{equation*}
By the real parameter bounds $|d_0-2|<10^{-6}$ and $|e_{0,L}+1|<4\cdot10^{-7}$. Its values at $0.20,0.80$ bracket $I_1$ with slack $>0.00099$ on both sides. Round $L(e-e_{0,L})/(2d_0)$ to the nearest integer. It lies in $\mathcal P_L$ for all sufficiently large $L$ uniformly in $e$, and costs at most $d_0$ in total energy. The remaining correction in \eqref{eq:orig_4_18} for $j=0$ is below $0.61$. This proves the claimed mesh. At the diagonal center $2p/L$ for infinite temperature tends to $127/180$. The same local coefficient argument above gives $u_L=u_\infty+O(2^{-L/1000})$. Thus with $\varepsilon_0=d_{00}+u_\infty$ and $2\ell=z_1+z_2=L-2p$, \eqref{eq:orig_4_18} yields the band center in \eqref{eq:orig_2_8},
\begin{equation*}
 \Lambda_{p,L}=\Lambda_0=2p e_{\rm sat}+2\ell\varepsilon_0+O(1).
\end{equation*}
Here $z_1=z_2=\ell$ on even rings. On odd rings the two zero lengths differ by one, and only their sum enters this formula.
\end{proof}

\subsection{Spectral flow in both parameter spaces}
\label{app:B5}

\begin{lemma}[simultaneous good lengths]
\label{lem:4_6}
Take $\mathcal D=\widetilde{\mathcal U}_1$ or $\mathcal D=\widehat\Omega_1$, with the corresponding sector $\mathcal K_L$ of Appendix~\ref{app:B1}. Put $\delta_L=e^{-2L}$. There are relatively open $O_L=O_L(\mathcal D)\subset\mathcal D$ such that
\begin{equation}
|\mathcal D\setminus O_L|\le C_{\mathcal D} L^2 e^{-(2-\log 3)L}.
\label{eq:orig_4_23}
\end{equation}
On $O_L$, for every $p\in\mathcal P_L$, $j=0,1,2$, and every unit sector eigenvector with $|E-\Lambda_j|\le\delta_L$,
\begin{equation}
|\langle W_L\rangle-\Lambda_j'|<0.01.
\label{eq:orig_4_24}
\end{equation}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Approximating the holomorphic moving centers $\Lambda_j(t)$ by degree-$2L$ Taylor polynomials $P_{p,j}(t)$ turns the shifted secular determinant into a polynomial of degree at most $2LN$ along the affine wall-coupling line $H_0+tW_L$. Integrating $|\partial_t(E_i-P_{p,j})|$ over the narrow window by monotone change of variables bounds the bad parameter measure by $O(L^2 3^L e^{-2L})$, which is summable in $L$.

Fix the transverse coordinates and a label $(p,j)$. By the bound $|\Lambda_j|\le 4L$ of Lemma~\ref{lem:4_4} on the complex disk, the Taylor polynomial $P_{p,j}$ of $\Lambda_j(t)$ at zero through degree $2L$ has uniform errors $O(L10^{-2L})$ in value and $O(10^7 L^2 10^{-2L})$ in derivative on $|t|\le10^{-7}$. These follow by summing the coefficient bounds $4L(10^6)^n$ and their differentiated series. In particular the two errors are below $\delta_L/2$ and $0.001$, respectively, for large $L$. This degree reduction is applied only to the centers. The physical sector matrix $H_0+tW_L$ is affine in a fixed basis. The centers are real for real $t$ on the nonempty fiber, so reflection across the real axis and the identity theorem give real Taylor coefficients at zero even when the fiber misses zero.

Declare the closed bad condition for this label to be existence of a unit sector eigenvector $\psi$ with eigenvalue $E$ such that
\begin{equation}
|E-P_{p,j}(t)|\le2\delta_L,\qquad
 |\langle\psi,W_L\psi\rangle-P_{p,j}'(t)|\ge0.005.
\label{eq:orig_4_25}
\end{equation}
All coefficients are jointly continuous in the real parameters, by uniform contractions and the moving contour. The witness variables range over a compact unit sphere and $|E|\le 2L$, so the condition is relatively closed. This proves the required joint measurability and will give openness without any assumption on simple levels.

For clarity we give the one-variable eigenvalue argument. A real-analytic Hermitian matrix admits locally analytic eigenvalues and orthonormal eigenvectors along a real interval. To see this, separate distinct eigenvalues at a point by small resolvent circles and apply analytic Gram--Schmidt to projections of a basis of each initial eigenspace. Recurse on the resulting smaller Hermitian matrices. If the value at the point is scalar, subtract the normalized trace times the identity and divide by the lowest nonzero power of the displacement. The value then has at least two distinct eigenvalues. If the trace-free part vanishes identically any constant basis works. This proves the assertion by dimension induction. The affine pencil extends through the closed interval $[-10^{-7},10^{-7}]$. By compactness choose a finite partition so each closed piece lies in one such neighborhood, and ignore the partition endpoints for integration. Differentiating the eigenvector equation and compressing to a possibly degenerate eigenspace $Q_E$ gives
\begin{equation*}
 Q_E W_L Q_E\psi_i=E_i'\psi_i\qquad(E_i=E).
\end{equation*}
Thus \eqref{eq:orig_4_25} implies the same inequality for at least one analytic branch derivative, even at crossings, since every Rayleigh quotient is between the extreme eigenvalues of the compression.

Write $N=\dim\mathcal K_L\le3^L$ and $f_i=E_i-P_{p,j}$. For fixed real $y$ the polynomial
\begin{equation*}
                 \det(H_0+tW_L-(P_{p,j}(t)+y)I)
\end{equation*}
has degree at most $2LN$ in $t$. At most $N$ exceptional $y$ make it identically zero, by evaluating at $t=0$. Otherwise the order at any root dominates the number of branches taking the specified value there by the local product factorization. Hence for almost every $y$, summed over all pieces and branches, the number of preimages under $f_i$ is at most $2LN$. On each nonconstant analytic branch split at critical points and substitute $y=f_i(t)$ on each monotone piece. Constant branches contribute zero to the integral. This proves the one-dimensional area estimate
\begin{equation*}
 0.005\,|\{\text{bad }t\}|
 \le \sum_i\int_{\{|f_i|\le2\delta_L\}}|f_i'|\,dt
 \le\int_{-2\delta_L}^{2\delta_L}2LN\,dy=8LN\delta_L .
\end{equation*}
The partition endpoints have measure zero. The bad length in one fiber for one label is at most $1600 LN\delta_L$. Take the complement of the union of \eqref{eq:orig_4_25} over at most $3L$ labels. It is relatively open and \eqref{eq:orig_4_24} follows there from the Taylor errors, since $1+1/2<2$ and $0.005+0.001<0.01$. Integration in the bounded transverse coordinates gives \eqref{eq:orig_4_23} by Fubini, using $N\le3^L$ and the constant Jacobians. This is a separate calculation in nineteen and in five real dimensions. For the finitely many lengths before the construction applies take $O_L=\varnothing$ and enlarge $C_{\mathcal D}$.
\end{proof}

Since $2-\log 3>0$, the measure of the union of the exceptional sets for $L\ge N$ tends to zero. Thus
\begin{equation*}
 G_{\rm m}(\mathcal D)=\bigcup_{N\ge1}\bigcap_{L\ge N}O_L
\end{equation*}
is conull. For each prescribed integer function $f(m)\ge m$ the set
\begin{equation}
\mathcal R_f(\mathcal D)=\bigcap_{N\ge1}\ \bigcup_{m\ge N}
                                  \bigcap_{L=m}^{f(m)}O_L
\label{eq:orig_4_26}
\end{equation}
is a relative $G_\delta$, contains $G_{\rm m}(\mathcal D)$ and is dense since every nonempty relatively open set has positive measure. Lemma~\ref{lem:4_5} selects $p$ \textbf{after} the finite union over all labels. These sets therefore work simultaneously for all $e\in I_1$. For example, $f(m)=\lceil e^m\rceil$ is allowed. The eventual assertion follows from the first Borel--Cantelli lemma. Summability alone cannot make this assertion residual. Indeed, open intervals centered on a sequence dense in every tail may have summable lengths, yet every tail union is open and dense, so their limsup is residual.

Apply this first with $(\mathcal D,U)=(\widehat\Omega_1,\Omega_1)$ and separately with $(\mathcal D,U)=(\widetilde{\mathcal U}_1,\mathcal U_1)$. In either case take $U\cap G_{\rm m}(\mathcal D)$ and $U\cap\mathcal R_f(\mathcal D)$. Each complement in $U$ is contained in a null complement in $\mathcal D$. The second intersection is a relative $G_\delta$ in $U$, and every nonempty relatively open subset of $U$ meets it because $U$ is open in $\mathcal D$. The same intersections result by restricting every $O_L$ to $U$ in the formulas above. For the even-length version, eventual goodness restricts immediately to even lengths. For the subsequence assertion one may use $f(m)=m+3$ to find a multiple of four in each good block, or apply \eqref{eq:orig_4_26} to the open sets $O_{4L}$ indexed by $L$.

\subsection{Removing the bulk slope and counting exact levels}
\label{app:B6}

\textbf{Quadratic dependence on the hopping.} Fix the transverse data of either \eqref{eq:orig_4_1} or \eqref{eq:orig_4_3}. Write $v=\|V_{\rm off}\|_1$ for the local hopping norm and consider the complex pencil
\begin{equation*}
 H_L(z,t)=D_L^{\rm diag}(t)+z\sum_i (V_{\rm off})_{i,i+1},
 \qquad |t|<10^{-6}.
\end{equation*}
The same complex number $z$ multiplies both orientations of every edge. Let $u_L(z,t)$ be the shift per site of the eigenvalue issuing from $\Omega=|0^L\rangle$, so that this eigenvalue is $L(d_{00}(t)+u_L(z,t))$. At $v=0$ the shift vanishes identically. If $0<v<\epsilon$, put
\begin{equation*}
 V^\circ=\frac{\epsilon}{2v}V_{\rm off},\qquad
 \xi=\frac{2v}{\epsilon}z,\qquad R=\frac{\epsilon}{v}>1 .
\end{equation*}
Both $V^\circ$ and its transpose have column norm $\epsilon/2$ since $V_{\rm off}$ is Hermitian. Apply the proof of Lemma~\ref{lem:4_1} to the fixed diagonal pencil and $V^\circ$. The contraction there uses the diagonal bounds and gap from \eqref{eq:orig_4_4}, charge preservation and the two norm bounds on the off-diagonal part. No simplicity condition on a local bond or inequality between its edge moduli is used. In particular $d(t)$ is held fixed when rescaling the hopping, even in the real family. The construction through \eqref{eq:orig_4_8} is jointly holomorphic for $|\xi|<2$ and $|t|<10^{-6}$ and gives
\begin{equation*}
         |u_L(z,t)|\le e^{-220}\qquad (|z|<R,\ |t|<10^{-6}).
\end{equation*}
Indeed $\xi V^\circ=zV_{\rm off}$, and evaluating \eqref{eq:orig_4_7} on $\Omega$ gives precisely the stated eigenvalue since $N_0\Omega=L\Omega$.

For each such complex $t$, every word with $m>0$ nonzero sites has diagonal energy with real part at least $0.4m$ above that of $\Omega$. Each nonzero site has a distinct outgoing bond different from $00$, and the reference gap per such bond is at least $1.15$, with loss less than $4\cdot10^{-6}$ by \eqref{eq:orig_4_4}. The eigenvalue at $z=0$ is therefore simple. The scaled and original constructions give the same analytic germ there, hence agree on the common disk by the identity theorem. In particular $u_L(1,t)=u_L(t)$ of \eqref{eq:orig_4_7}, including its $t$ derivative. Differentiating the right eigenvector equation at $z=0$ and multiplying by the left eigenvector $\langle\Omega|$ cancels the eigenvector derivative and gives
\begin{equation*}
 u_L(0,t)=0,\qquad
 L\partial_z u_L(0,t)
      =\left\langle\Omega\left|\sum_i(V_{\rm off})_{i,i+1}\right|\Omega\right\rangle=0 .
\end{equation*}
Both identities hold throughout the complex $t$ disk.

For real $|t_0|<10^{-7}$ take the Cauchy circle $|t-t_0|=5\cdot10^{-7}$. Uniformly in $|z|<R$,
\begin{equation*}
 G(z):=\partial_t u_L(z,t_0)
   =\frac{1}{2\pi i}\oint_{|t-t_0|=5\cdot10^{-7}}
                   \frac{u_L(z,t)}{(t-t_0)^2}\,dt,\qquad
 |G(z)|\le M_*:=2\cdot10^6 e^{-220}<e^{-200}.
\end{equation*}
The identities at zero imply $G(0)=G'(0)=0$. On each circle $|z|=\rho$ with $1<\rho<R$, $|G(z)/z^2|\le M_*/\rho^2$, and the quotient extends holomorphically across zero. The maximum principle at $z=1$, followed by $\rho\uparrow R$, proves
\begin{equation*}
 |u_L'(t_0)|\le M_*\,v^2/\epsilon^2 .
\end{equation*}
Since $\|V_{\rm off}\|_1\le\sqrt{2}\|V_{\rm off}\|$ by the column support bound, this gives $|u_L'|=O(\|V_{\rm off}\|^2)$ with $\epsilon$ fixed. The same division applied to $u_L$ itself gives $|u_L(t_0)|\le e^{-220}v^2/\epsilon^2$. These estimates are uniform in the volume and the transverse data, including points arbitrarily close to the real fiber endpoints. In particular no estimate on the spacing of many-body levels at $z=1$ enters the argument.

\begin{lemma}[narrow spectral windows]
\label{lem:4_7}
On $O_L$ the sector spectral projections $\mathcal E_j$ for $[\Lambda_j-\delta_L,\Lambda_j+\delta_L]$ have ranks
\begin{equation}
1\le D_j^{\rm nar}\le 2\cdot10^5 L^{r_j-3}.
\label{eq:orig_4_27}
\end{equation}
Every unit eigenvector in these sector windows satisfies the physical wall bound in \eqref{eq:orig_4_5}.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---On the good set $O_L$ of Lemma~\ref{lem:4_6}, we first read off the physical wall bound~\eqref{eq:orig_2_5} directly from the slope inequality~\eqref{eq:orig_4_24} and the quadratic bound $|u_L'|=O(v^2)$. Forming the dressed combination $\mathcal B_L=\partial_t\widehat H_L+(u_L'/d_0)(\widehat H_L-Le_{\rm sat})$ cancels the extensive $N_0$ bulk slope, bounding the dressed wall expectation by $r_j+0.02$ and forcing dressed mass $\ge 1/8$ on the low-wall, fixed-population subspace $Q_j$; summing over an orthonormal eigenbasis caps the window rank $D_j^{\rm nar}$ by $8\operatorname{rank}Q_j\le 2\cdot 10^5 L^{r_j-3}$.

Write $r_0=4,\ r_1=r_2=5$ and $N_j^*=L-2p-2j$ as in \eqref{eq:orig_4_18}. For $L$ sufficiently large we have $0\le N_j^*\le L$. Along the wall direction $e_{\rm sat}'=d_{00}'=0$, $d_0'=-u_L'$ and $B_L(\sigma_j)'=r_j$. Thus \eqref{eq:orig_4_18} gives
\begin{equation*}
              \Lambda_j'=r_j+N_j^*u_L'+\eta_j',\qquad
              |\eta_j'|\le4e^{-130}.
\end{equation*}
For any such unit eigenvector $\psi$, translation invariance of its state and \eqref{eq:orig_4_24} give
\begin{equation*}
 \begin{aligned}
 \langle w_{12}\rangle_\psi
   &=L^{-1}\langle W_L\rangle_\psi\\
   &\le \frac{r_j+0.01+4e^{-130}}{L}
                 +\frac{N_j^*}{L}|u_L'|
    \le \frac6L+ M_*\frac{v^2}{\epsilon^2}.
 \end{aligned}
\end{equation*}
For the chosen density norm $\|\cdot\|_{\rm dens}$ put
\begin{equation*}
 c_{\rm off}=\sup_{\|B\|_{\rm dens}=1,\ B\in\mathcal V_1}\|B_{\rm off}\|_1,
 \qquad C_1=M_*c_{\rm off}^2/\epsilon^2,\qquad C_2=6 .
\end{equation*}
The supremum is finite by finite dimensionality. For operator norm $c_{\rm off}\le\sqrt2$ by Cauchy--Schwarz in each column with at most two off-diagonal entries. Since $v\le c_{\rm off}\lambda$ and $v<\epsilon$, the last term is bounded by both $C_1\lambda^2$ and $e^{-100}$. This proves the wall estimate in \eqref{eq:orig_2_5} for the selected states, uniformly as $\lambda\to0$.

For the rank bound we need a volume-independent bound on the \textbf{total} wall number of the transformed state. On $M_L=0$, equal plus and minus populations give
\begin{equation*}
 \widehat H_L=Le_{\rm sat}-d_0 N_0+B_L+R_L^{\rm tot},\qquad
 \partial_t\widehat H_L=W_L+u_L'N_0+\partial_t R_L^{\rm tot}.
\end{equation*}
Here $\partial_t e_{\rm sat}=0$ and $\partial_t B_L=W_L$. Combine them as
\begin{equation*}
 \mathcal B_L=\partial_t\widehat H_L+
       (u_L'/d_0)(\widehat H_L-Le_{\rm sat}).
\end{equation*}
The $N_0$ terms cancel exactly. By $|B_L|\le0.151 W_L$, \eqref{eq:orig_4_12}, $|u_L'|<e^{-200}$ and $d_0>1.99$, the relative error in the quadratic form is at most $e^{-200}(1+(0.151+e^{-200})/1.99)<10^{-20}$. Thus
\begin{equation*}
      (1-10^{-20})W_L\le\mathcal B_L\le(1+10^{-20})W_L .
\end{equation*}
For the centers, cancellation leaves only $\eta_j'+(u_L'/d_0)(B_L(\sigma_j)+\eta_j)$ in excess of $r_j$. By $|B_L(\sigma_j)|\le5\cdot0.151$ and \eqref{eq:orig_4_18},
\begin{equation*}
 \left|\Lambda_j'+(u_L'/d_0)(\Lambda_j-Le_{\rm sat})-r_j\right|<10^{-20}.
\end{equation*}
For an exact eigenvector $\psi$, $\widehat\psi=U_L^\dagger\psi$, differentiation of the conjugation contributes a commutator of zero expectation, so
$\langle\partial_t\widehat H_L\rangle_{\widehat\psi}=\langle W_L\rangle_\psi$.
In particular
\begin{equation*}
 (1-10^{-20})\langle W_L\rangle_{\widehat\psi}
 \le r_j+10^{-20}+0.01+|u_L'/d_0|\delta_L
\end{equation*}
by \eqref{eq:orig_4_24} and the window width. Since $d_0>1.99$, this yields
\begin{equation*}
           \langle W_L\rangle_{\widehat\psi}\le r_j+0.02 .
\end{equation*}

Let $Q_{\le r}$ project onto words with at most $r$ walls. The dressed mass there for $r=r_j$ is at least $1-(r+0.02)/(r+1)\ge0.98/6$. Among these words those with $|N_0-N_j^*|>20$ have diagonal energy separated from $E$ by more than $18$, since $1.99\cdot20-2.01\cdot10-1>18$ by \eqref{eq:orig_4_18} and the looser bound $|B_L|\le2.01 W_L$. Also
\begin{equation*}
                  \|Q_{\le r} R_L^{\rm tot}\|\le (r+2)e^{-200}.
\end{equation*}
Indeed its absolute row sum is at most $r e^{-200}$. For an input with $w'\le r+2$ walls the column sum is at most $(r+2)e^{-200}$. For $w'>r+2$ a contributing interval needs length $\ge w'-r-1$, because only $|I|+1$ bonds can change. Its column sum is at most $w'e^{-200}e^{-90(w'-r-1)}$. Cauchy--Schwarz bounds the operator norm by the geometric mean of the row and column bounds. Projecting the eigenvector equation onto the separated diagonal entries thus gives norm $<e^{-190}$ there. Hence
\begin{equation*}
              Q_j=Q_{\le r_j}\mathbf1_{\{|N_0-N_j^*|\le20\}},
              \qquad \langle Q_j\rangle_{\widehat\psi}\ge1/8 .
\end{equation*}

For each of at most $41$ choices of $N_0$ the other populations equal $(L-N_0)/2$, and all three are macroscopic. A translation orbit with $w'$ walls gives one zero-momentum vector. List its runs from a wall with at most $3^{w'}$ color lists. For a color with $b$ runs and population $n$, its ordered compositions number $\binom{n-1}{b-1}\le L^{b-1}$. Thus $\operatorname{rank}Q_j$ in the sector is bounded by
\begin{equation*}
               41\sum_{w'=3}^{r_j}3^{w'}L^{w'-3}
                     \le15000 L^{r_j-3}.
\end{equation*}
Projection onto the $P=F=+1$ subspace in the real family can only decrease the count. Sum the mass lower bound over a dressed orthonormal eigenbasis of the window. Since $8\cdot15000<2\cdot10^5$, this gives the upper bound in \eqref{eq:orig_4_27}. The spectral theorem and \eqref{eq:orig_4_16} give $\|(1-\mathcal E_j)\Phi_j\|\le e^{-L}$, proving nonemptiness.
\end{proof}

In particular
\begin{equation*}
 |\langle\Phi_1,\mathcal E_1 A_{12}\mathcal E_0\Phi_0\rangle|
                  \ge (10L)^{-1}-2e^{-L}\ge(20L)^{-1}.
\end{equation*}
In any two orthonormal window eigenbases the coefficient $\ell^1$ norms of the projected vectors are at most $\sqrt{D_j^{\rm nar}}$. Some exact matrix element is therefore at least
\begin{equation*}
          (20L\sqrt{D_0^{\rm nar}D_1^{\rm nar}})^{-1}
                \ge (4\cdot10^6)^{-1}L^{-5/2}>10^{-7}L^{-5/2}.
\end{equation*}
The windows are disjoint. With $p$ from Lemma~\ref{lem:4_5} the two energy errors are at most $3+\delta_L$ and $8+\delta_L$, respectively. The energy difference is within $10^{-4}+2\delta_L$ of $4.05$ and converges uniformly in $e$ to $\omega(h)$. This proves \eqref{eq:orig_4_5} independently of the resolution of degeneracies. Using the second selected excitation in Lemma~\ref{lem:4_2} gives the four-site transition at limiting frequency $\omega_2(h)$.

The complex scaling also verifies the small-coupling frequency estimates. The constructions of Lemmas~\ref{lem:4_1} and~\ref{lem:4_3} agree under the substitution $\xi=(2v/\epsilon)z$ on the common disk. Indeed uniqueness in \eqref{eq:orig_4_10} identifies the creation coefficients, the chain rule in \eqref{eq:orig_4_11} multiplies the generator for $\xi$ by $d\xi/dz$ to give that for $z$, and uniqueness of the transport equation identifies $U$. With the same assignments of intervals this identifies the remainders and hence the moving projections. Therefore \eqref{eq:orig_4_14} gives $|\eta_j(z)|\le4e^{-160}$ on $|z|<R$. At zero all remainders vanish, so division by $z$ gives $|\eta_j(1)|\le4e^{-160}v/\epsilon$. Put $d_\Delta=\max_{a,b}|d_{ab}-d_{*,ab}|$. Since $|d_0-2|\le2d_\Delta+|u_L|$ and each wall summand differs from its reference by at most $2d_\Delta$, \eqref{eq:orig_4_18} gives for $j=1,2$
\begin{equation*}
 |(\Lambda_j-\Lambda_0)-\omega_j|
 \le (4j+18)d_\Delta+2j e^{-220}(v/\epsilon)^2+8e^{-160}v/\epsilon .
\end{equation*}
Here the bare $\omega_j$ are $4.05$ and $8.05$. Taking the limits from Lemma~\ref{lem:4_5} gives $\omega_j(h)=\omega_j+O(\lambda)$ with $\epsilon$ fixed.

\subsection{A fixed-width thermal shell throughout the interval}
\label{app:B7}

The reference interaction matters quantitatively here. We establish the shell estimates for the specified $D_*$, including the lower, positive-temperature end of $I_1$. The proof uses a spatial transfer matrix for a time discretization. We keep it finite-dimensional at every approximation step.

\begin{lemma}[pressure and covariance]
\label{lem:4_8}
Define
\begin{equation*}
 Z_L(u,v,r)=\operatorname{Tr} e^{uH_L+vM_L+rW_L},\qquad
 p(u,v,r)=\lim_{L\to\infty}L^{-1}\log Z_L(u,v,r).
\end{equation*}
For $-1.05\le u\le0.35$, $|v|\le0.4$, $r=0$ the pressure extends to the complex polydisk of radius $10^{-5}$ about each such point, $|p|<4$, and there
\begin{equation}
Z_L=e^{Lp}(1+O(e^{-0.01L})).
\label{eq:orig_4_28}
\end{equation}
At real base points the Hessian $\Sigma=\nabla^2_{u,v}p(u,v,0)$ is bounded below by $10^{-5}I$ and above by $10^{12}I$.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Discretizing imaginary time into $N$ steps represents $Z_L$ as the trace of a finite-dimensional spatial transfer matrix $\mathcal T_N$ whose empty-record restriction reduces to the strictly positive $3\times 3$ classical transfer matrix $D$. Lifting the classical resolvent gap isolates a simple dominant eigenvalue uniformly in $N$, while conditioning on nonadjacent sites certifies a positive-definite Hessian.

For diagonal $h=d$, the transfer matrix is
\begin{equation*}
 D_{ab}(u,v,r)=\exp\{u d_{ab}+v(a+b)/2+r w_{ab}\},\qquad
 w_{ab}=\mathbf1_{a\ne b}.
\end{equation*}
The partition function is $\operatorname{Tr}D^L$ by multiplying around the cycle. At real base points its entries lie between $0.21$ and $5$ with ratio $<25$. For a direct construction of a positive eigenvector put $\rho=\limsup_n\|D^n\mathbf1\|_\infty^{1/n}>0$ and $S(t)=\sum_{n\ge0}t^{-n-1}D^n\mathbf1$ for $t>\rho$. If these positive vectors stayed bounded as $t\downarrow\rho$, their componentwise limit $S>0$ would satisfy $DS=\rho S-\mathbf1\le(\rho-1/\|S\|_\infty)S$. Iteration contradicts the definition of $\rho$. A subsequential limit $z$ of $S(t)/\|S(t)\|_\infty$ therefore satisfies $Dz=\rho z$, and all entries are positive by strict positivity of $D$. We have $0.63<\rho<15$, $\max z/\min z<25$. The stochastic matrix $P_{ab}=D_{ab}z_b/(\rho z_a)$ dominates $(1/25)z_b/\sum_c z_c$ in every row. Subtracting this common part contracts differences of probability rows in $\ell^1$ by $24/25$. Thus powers tend to a rank-one stationary projection $\Pi_0$ with $\|P^n-\Pi_0\|_\infty\le2(24/25)^n$ in maximum row sum. This proves simplicity and the spectral gap. For $|\zeta|\ge0.98$, $|\zeta-1|\ge0.005$, summing the stationary and decaying parts of the resolvent gives a bound $200+2/(0.98-0.96)=300$. The complex polydisk changes the matrix in these normalized coordinates by row sum $<4\cdot10^{-5}$. A Neumann series and undoing the $z$ similarity give
\begin{equation}
\|(\zeta-D/\rho)^{-1}\|_\infty<10^4.
\label{eq:orig_4_29}
\end{equation}
Here $\rho$ in the normalization stays at the real base value. In particular there is one simple eigenvalue in $|\zeta-1|<0.005$ and all others are inside $|\zeta|<0.98$.

We justify passage to the quantum bond with uniform constants. Discretize time $[0,1]$ into $N$ steps. At a step choose any set of disjoint bonds, including the empty set, and on each selected bond apply $uV/N$, after the diagonal weight $\exp[(u D_L^{\rm diag}+vM_L+rW_L)/N]$. Sum over these choices. For fixed $L$ this step is $I+(uH_L+vM_L+rW_L)/N+O_L(N^{-2})$ in norm, locally uniformly in the parameters, so the trace of its $N$th power tends to $Z_L$ by the exponential series and telescoping the error.

At site $i$ record $X_i=(a_i,\omega_i)$, the initial spin and the events on its outgoing bond. A record of $n$ events lists $n$ distinct increasing steps and $n$ directed transition labels from the ten possibilities. Give it mass $(10N)^{-n}$ per choice including the initial spin. The total measure $\mu_N$ is $3(1+1/N)^N\le3e$. For three consecutive records $X,Y,Z$, the two trajectories at the sites of $Y,Z$ are determined from their initial states and incident events. Require disjointness at each step, correct incoming spin labels at each update and closure at both sites. On failure the kernel is zero. Otherwise let
\begin{equation*}
 K_N(X,Y,Z)=
 \prod_{\gamma\in\omega_Z}(10uV_\gamma)\,
 \exp\left\{\frac{1}{N}\sum_{\ell=1}^N
   [u d_{a_\ell b_\ell}+v(a_\ell+b_\ell)/2+r w_{a_\ell b_\ell}]\right\},
\end{equation*}
where $a_\ell,b_\ell$ are the two spins just before step $\ell$. In the product around the ring each bond event amplitude appears once, and each site consistency test, even if repeated, is an indicator. The masses give exactly the factors $1/N$. Consequently the discretized trace is $\operatorname{Tr}\mathcal T_N^L$ with
\begin{equation*}
          (\mathcal T_N f)(X,Y)=\sum_Z\mu_N(Z)K_N(X,Y,Z) f(Y,Z).
\end{equation*}
This identity follows by summing the cyclic sequence of pairs $(X_i,X_{i+1})$. The exponent has real part at most $1.51$ in the polydisk. Writing $\mathcal T_0$ for the same finite matrix restricted in the sum to empty $\omega_Z$ gives
\begin{equation*}
 \|\mathcal T_N/\rho\|_\infty,\ \|\mathcal T_0/\rho\|_\infty<100,\qquad
 \|(\mathcal T_N-\mathcal T_0)/\rho\|_\infty
       \le (15/0.63)(e^{20\epsilon}-1)<e^{-1090}.
\end{equation*}
After two steps $\mathcal T_0$ accesses only the empty-record pair space. On this space its action is $\mathcal D f(a,b)=\sum_c D_{bc}f(b,c)$. After one step this depends only on $b$, and on such functions it is $D$. These statements give block triangular decompositions with nilpotent complementary blocks of indices at most two and one, respectively. For precision, to solve $(\zeta-\mathcal T_0/\rho)x=y$ first solve on the pair subspace by substituting $x=\zeta^{-1}(y+\mathcal D x/\rho)$ once and applying \eqref{eq:orig_4_29} to the one-coordinate term. Its norm is bounded by $(1+10^4\cdot100)/0.98$ times $\|y\|_\infty$. On the full space substitute twice, giving the bound
\begin{equation*}
    \|(\zeta-\mathcal T_0/\rho)^{-1}\|_\infty
    \le 0.98^{-1}+100\cdot0.98^{-2}
           +10^4\cdot0.98^{-2}(1+10^6)/0.98<10^{12}.
\end{equation*}
Thus the simple root persists with the same separation by a resolvent series. On the small circle the normalized resolvents differ by at most $2\cdot10^{24}e^{-1090}$. Integrating the resolvent and $\zeta$ times the resolvent bounds the differences of the projections and of their eigenvalue multiples. Since any nonzero projection has norm at least one, the two normalized roots differ by $<e^{-1000}$. The logarithm $p_N$ of the unnormalized leading eigenvalue, continued near the positive $\rho$, therefore differs from the corresponding classical $p_{\rm cl}$ by $<e^{-990}$.

There is no dimension loss in the trace error. In $L^2(\mu_N\otimes\mu_N)$ the square of $\mathcal T_N/\rho$ has kernel $\rho^{-2}K_N(X,Y,Z)K_N(Y,Z,W)$ against the pair measure in $Z,W$. Its Hilbert--Schmidt norm is bounded by an absolute constant using $|K_N|\le5$ and $\mu_N(\mathrm{all})\le3e$. Unitary triangularization bounds the sum of fourth powers of the eigenvalue moduli of $\mathcal T_N/\rho$ by the square of this norm. Thus the relative trace error for $L\ge4$ is at most $C(0.98/0.995)^L$.

For completeness, uniform bounds on $p_N$ give convergent subsequences on every concentric polydisk $r_k\uparrow 10^{-5}$, hence a holomorphic limit on the entire open polydisk of radius $10^{-5}$, by extracting Taylor coefficients diagonally and using Cauchy bounds for the tails. Any limit gives \eqref{eq:orig_4_28} by first sending $N$ to infinity at fixed $L$. It is real on real arguments, by the trace limit or as follows. A possible imaginary part must have $e^{iL\operatorname{Im}p}\to1$ for all successive $L$ by positivity of the limiting trace. Hence it vanishes on the chosen logarithm branch. Taking $L^{-1}\log Z_L$ now proves uniqueness on the real polydisk, hence on the complex one by applying one-variable uniqueness in each coordinate. This also proves consistency on overlaps. We have $|p|<4$, $|p-p_{\rm cl}|<e^{-990}$ and the Hessians at base points differ by less than $10^{-12}$ by Cauchy's estimate.

For the classical Hessian, condition on all but $\lfloor L/2\rfloor$ nonadjacent sites. These sites are conditionally independent and each value has probability at least $\kappa=1/(3\cdot25^2)>0.0005$. For given neighbors $l,r'$ put
\begin{equation*}
 D_\pm=d_{l,\pm}+d_{\pm,r'}-d_{l,0}-d_{0,r'} .
\end{equation*}
The central single-neighbor differences lie between $0.85$ and $1.15$, so $1.69<D_\pm<2.31$. For a linear combination $aH_{\rm cl}+bM_L$ the changes from zero are $aD_++b,aD_--b$. The squared least singular value of the matrix with rows $(D_+,1),(D_-,-1)$ is at least $3.38^2/(2\cdot2.31^2+2)>0.89$ by determinant and Frobenius norm. The conditional variance is bounded below by $\kappa/3$ times the sum of the two squared changes, by minimizing the unweighted sum of three squared deviations. Summing and using total variance yields a limiting per-site variance at least $0.89\kappa/6$ times $a^2+b^2$. This equals the classical Hessian form by differentiation of the trace and its locally uniform expansion. Transfer to $p$ and use Cauchy's estimate for the upper bound.
\end{proof}

\begin{lemma}[zero magnetization and thermal wall density]
\label{lem:4_9}
Each $e\in I_1$ has a unique solution in the above rectangle of
\begin{equation*}
 p_u(u,v,0)=e,\qquad p_v(u,v,0)=0 .
\end{equation*}
With these values, $s(e)=p(u,v,0)-ue>0.59$ and
\begin{equation*}
 w_{\rm th}(e)=p_r(u,v,0)>0.299\quad(e\in I_1),\qquad
 w_{\rm th}(e)>0.30\quad(e\in[-0.598,0.599]).
\end{equation*}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Comparing the perturbed pressure against the exact $3\times 3$ reference transfer-matrix pressure $P_*$ via variational convexity and rational secants fixes the unique interior zero-magnetization saddle and entropy floor $s>0.59$. Relative-entropy (Pinsker) bounds against the reference Markov chain then control both two-site and three-site marginals uniformly, establishing the wall-density lower bounds for $w_i$ and $W_i^{(3)}$.

Let $p_*$ use the central diagonal bond. For real arguments in the rectangle and $|r|\le0.001$,
\begin{equation}
|p-p_*|\le 4\cdot10^{-7}.
\label{eq:orig_4_30}
\end{equation}
Here for $r$ outside the small analytic neighborhood the inequality may equivalently be used for the finite-volume pressures with the central finite-volume reference. Indeed the difference in exponents has norm at most $L|u|(3\cdot10^{-7}+\epsilon)$, which shifts each ordered eigenvalue by at most this norm by the variational characterization. Existence of the real pressure also follows by cutting into equal open blocks of length $n$ and a remainder. Deleting one cut changes the log trace by a fixed norm bound. For fixed $n$ the limsup and liminf per site are therefore within $O(1/n)$ of the same open-block value per site. Pressure is convex in real sources since
\begin{equation*}
 \log\operatorname{Tr} e^K
   =\sup_{\rho'\ge0,\ \operatorname{Tr}\rho'=1}
         \{-\operatorname{Tr}\rho'\log\rho'+\operatorname{Tr}\rho' K\}.
\end{equation*}
To see this, diagonalizing $\rho'$ shows that forming its diagonal in the $K$ basis increases entropy by concavity of $-x\log x$ and double stochasticity of squared overlaps. Maximizing over probabilities gives the normalized exponential by elementary differentiation.

At $v=0$ the central Perron vector is $(1,q,1)$. Put
\begin{equation*}
 \begin{gathered}
 A_u=e^u+e^{1.05u+r},\quad B_u=e^{0.15u+r},\quad C_u=e^{-u},\\
 \rho_*=\tfrac{1}{2}(A_u+C_u+\sqrt{(A_u-C_u)^2+8B_u^2}),\qquad
 q=\frac{2B_u}{\rho_*-C_u}.
 \end{gathered}
\end{equation*}
Write $P_*(u)=\log\rho_*(u,0)$, where the second argument of $\rho_*$ is $r$. The following enclosures will be used.
\begin{equation*}
\begin{array}{c|ccccc}
 u&-1.05&-1.03&-1&0.30&0.35\\ \hline
 P_*(u)\ \text{within } 0.000002\ \text{of}
    &1.222461&1.210034&1.191956&1.255698&1.287606
\end{array}
\end{equation*}
Also $-0.59109<P_*'(-1)<-0.59106$, using
\begin{equation*}
 P_*'=\frac{2(e^u+1.05 e^{1.05u})+0.60 q e^{0.15u}-q^2 e^{-u}}
                 {(2+q^2)\rho_*}\quad(r=0).
\end{equation*}
For $-0.001\le r\le0$, $1\le q<3.2$ and $\rho_*<3.4$ on $[-1.05,0]$, while $0.70<q\le1$ and $\rho_*<3.63$ on $[0,0.35]$. Indeed $2/q-q=(A_u-C_u)/B_u$ increases in $u$ by direct differentiation, and equals $1$ at zero. At either outer endpoint bound this quotient by inserting $e^{-0.001}\le e^r\le1$ in the numerator and denominator. The maximum of $\log\rho_*$ is bounded by its endpoint values at $r=0$ on each interval by convexity and monotonicity in $r$. All displayed numerical enclosures can be checked with rational arithmetic by taking $\sum_{n=0}^{20}x^n/n!$ with error $\le4|x|^{21}/21!$ for $|x|\le1.2$, bracketing square roots by squaring successive multiples of $10^{-10}$, and comparing the Perron roots with the exponentials of the proposed log endpoints (use the same series with factor $5$ for $|x|\le1.3$).

At $r=0$ test the symmetric central matrix at $v=\pm0.4$ on $(1,q,1)$. The $++$ and $--$ entries alone give an increase over $v=0$ of at least
\begin{equation*}
 \log\left(1+\frac{2e^u(\cosh(0.4)-1)}{(2+q^2)\rho_*}\right)>0.001
\end{equation*}
in log eigenvalue, since the other paired contributions have nonnegative increase. By \eqref{eq:orig_4_30} and strict convexity the minimizing $v(u)$ is interior, unique and analytic. For the real spin-flip family it equals zero. Write $\mathcal P(u)=p(u,v(u),0)$. Then
$\mathcal P'=p_u$, $\mathcal P''=p_{uu}-p_{uv}^2/p_{vv}>0$ and
$|\mathcal P-P_*|\le4\cdot10^{-7}$ by taking minima and using central flip symmetry. The table bounds the upper secant slope from $-1.05$ to $-1.03$ by $-0.62$ and the lower secant slope from $0.30$ to $0.35$ by $0.63$. Hence $\mathcal P'$ covers $I_1$ strictly. At $u=0$ the derivative is $e_\infty(h)$ by the normalized trace, so $\beta=-u$ takes both signs. The entropy for $u\ge0$ is at least $\log3-0.35\cdot0.599$ since $\mathcal P'(0)>0$. For $u\le0$ use the tangent at $-1$,
\begin{equation*}
 s(e)\ge P_*(-1)+(u+1)P_*'(-1)+0.599u-4\cdot10^{-7}>0.59.
\end{equation*}

For the wall derivative at fixed $u$ take the minimum over $|v|\le0.4$ before comparing pressures. This partial minimum is convex in $r$ by joint convexity and has derivative $p_r(u,v(u),0)$ at zero by the unique interior minimizer and the implicit equation. In the central model the minimum is at $v=0$ even for $-0.001\le r\le0$. Differentiating the Perron equation and contracting with the same eigenvector on the left gives the derivative of the minimum,
\begin{equation*}
 \frac{2e^{1.05u+r}+4qB_u}{(2+q^2)\rho_*}.
\end{equation*}
For negative $u$ this is at least $(0.66+3.4q)/(3.4(2+q^2))>0.277$ by checking the endpoints $1,3.2$ (the only positive critical point is a maximum). For nonnegative $u$ it exceeds $0.4$ by the preceding bounds. The backward secant of length $0.001$ loses at most $8\cdot10^{-4}$ by \eqref{eq:orig_4_30}. This gives a preliminary bound. We now prove the sharper estimates of Appendix~\ref{app:A}, retaining enough information about triples of spins to control $W_i^{(3)}$.

\textbf{Local probabilities at the prescribed energy.} Fix the saddle $(u,v)$ for $e$. In the central model at $(u,0,0)$ write $z=(1,q,1)^{\mathsf T}$, $\rho_*=\rho_*(u,0)$, and define
\begin{equation*}
 P^*_{ab}=\frac{e^{u d_{*,ab}}z_b}{\rho_* z_a},\qquad
 m^*_a=\frac{z_a^2}{2+q^2},\qquad
 \pi^*_{ab}=m^*_aP^*_{ab},\qquad
 \chi^*_{abc}=\pi^*_{ab}P^*_{bc}.
\end{equation*}
The Perron equation gives row sums one, and the symmetry of the reference bond gives detailed balance. These are the limiting probabilities of one, two and three consecutive spins. Indeed, for a specified word of length $j$ the ring weight is the product of its $j-1$ transfer entries times the return entry of the $(L-j+1)$st power, divided by the trace of the $L$th power. The rank-one limit in Lemma~\ref{lem:4_8} gives the displayed probabilities. The central energy and wall density are $P_*'(u)=\sum_{ab}d_{*,ab}\pi^*_{ab}$ and $w_*(u)=\sum_{a\ne b}\pi^*_{ab}$.

Let $\rho_L$ be any translation-invariant state with mean energy per site $e+o(1)$ and entropy per site at least $s(e)-o(1)$. Write $\mu$ for its diagonal distribution in the word basis and $m,\pi,\chi$ for its one-, two- and three-site marginals. In this argument $\|\cdot\|_{\ell^1}$ sums the absolute values of \textbf{all} entries. Put $b_{ab}=d_{ab}-d_{*,ab}$ and $x=\|\pi-\pi^*\|_{\ell^1}$. In the entropy variational formula for $p(u,v,0)$ take the central ring Gibbs state at $(u,0,0)$ as a trial state. Its magnetization and off-diagonal energy expectations vanish by spin reversal and diagonality, respectively. Thus
\begin{equation*}
 p(u,v,0)\ge P_*(u)+u\sum_{ab} b_{ab}\pi^*_{ab},\qquad
 \left|e-\sum_{ab}d_{ab}\pi_{ab}\right|\le\epsilon+o(1).
\end{equation*}

For distributions $\alpha,\beta$ write $D(\alpha\|\beta)=\sum_j\alpha_j\log(\alpha_j/\beta_j)$, omitting zero numerator terms. Set
\begin{equation*}
 D_2=D(\pi\| (m_aP^*_{ab})_{ab}),\qquad
 D_3=D(\chi\|(\pi_{ab}P^*_{bc})_{abc}).
\end{equation*}
Let $h_j$ be the Shannon entropy of the $j$th spin conditioned on the preceding $j-1$ spins under $\mu$. Expanding the logarithm of $P^*$ cancels the two $\log z$ terms by stationarity. Hence for $j=2,3$,
\begin{equation*}
 D_j=P_*(u)-u\sum_{ab}d_{*,ab}\pi_{ab}-h_j .
\end{equation*}
Taking the diagonal increases entropy by the concavity argument above. Factoring joint probabilities into conditional probabilities gives the entropy chain rule. Conditioning on more variables can only lower conditional entropy by concavity, so the Shannon entropy of $\mu$ is at most $(j-1)\log3+(L-j+1)h_j$. Consequently $h_j\ge s(e)-o(1)$. Using $s(e)=p(u,v,0)-ue$ and the trial estimate yields
\begin{equation*}
 D_j\le u\sum_{ab} b_{ab}(\pi_{ab}-\pi^*_{ab})+|u|\epsilon+o(1)
     \le 3.15\cdot10^{-7}x+2\epsilon+o(1).
\end{equation*}
All errors here are uniform whenever the assumed energy and entropy errors are uniform.

We use $\|\alpha-\beta\|_{\ell^1}^2\le2D(\alpha\|\beta)$. To see this, group the indices where $\alpha_j>\beta_j$ and their complement. Convexity of $t\log t$ shows that grouping decreases relative entropy. The resulting binary relative entropy at masses $a,b$ vanishes with its first derivative at $a=b$ and has second derivative $1/[a(1-a)]\ge4$ in $a$. The bound follows since $a-b=\|\alpha-\beta\|_{\ell^1}/2$, with endpoint cases by limits.

For each row of the central table the spread of $d_{*,ab}$ is at most $1.15$. Thus
\begin{equation*}
 P^*_{ab}\ge e^{-1.05\cdot1.15}\frac{z_b}{\sum_c z_c}
            \ge \frac{1}{4}\frac{z_b}{\sum_c z_c}.
\end{equation*}
Subtracting this common mass shows that right multiplication by $P^*$ contracts zero-sum rows in $\ell^1$ by a factor at most $3/4$. Taking the last marginal in $D_2$ gives $\|m-mP^*\|_{\ell^1}\le\sqrt{2D_2}$. Since $m^*P^*=m^*$, we obtain
\begin{equation*}
 \|m-m^*\|_{\ell^1}\le4\sqrt{2D_2},\qquad
 x\le5\sqrt{2D_2},\qquad
 \|\chi-\chi^*\|_{\ell^1}\le x+\sqrt{2D_3}.
\end{equation*}
In particular $x^2\le50(3.15\cdot10^{-7}x+2\epsilon)+o(1)$. Taking the positive root and then using the bound for $D_3$ gives
\begin{equation*}
 x\le1.6\cdot10^{-5}+o(1),\qquad
 \|\chi-\chi^*\|_{\ell^1}\le2\cdot10^{-5}+o(1).
\end{equation*}

Apply this comparison first to the Gibbs state $e^{uH_L+vM_L}/Z_L(u,v,0)$. Differentiation of \eqref{eq:orig_4_28} gives the energy and magnetization densities $e+o(1),o(1)$, and the Gibbs entropy per site is therefore $s(e)+o(1)$. The wall expectation tends to $p_r(u,v,0)$ by cyclicity of the trace in the derivative. The errors are uniform by Cauchy's estimate on a smaller polydisk. Since $\max|d_{*,ab}|=1.05$, we get
\begin{equation*}
 |e-P_*'(u)|\le 1.05\cdot1.6\cdot10^{-5}+3\cdot10^{-7}+\epsilon
      <2\cdot10^{-5},\qquad
 |w_{\rm th}(e)-w_*(u)|\le1.6\cdot10^{-5}.
\end{equation*}

At $r=0$ write $q(u)$ for the ratio $q$ in the central Perron vector. We have $w_*(u)=(2e^{1.05u}+4qe^{0.15u})/((2+q^2)\rho_*)$. The explicit Perron formulas give the following strict enclosures, using the same exponential series and square-root bounds as above.
\begin{equation*}
\begin{array}{c|c|c|c|c}
 u_0&P_*'(u_0)&w_*(u_0)&q(u_0)&\rho_*(u_0,0)\\ \hline
 -1.011 &(-0.59959,-0.59957)&(0.29949,0.29950)&(3.032,3.033)&(3.315,3.316)\\
 -1.0095&(-0.59844,-0.59842)&(0.30023,0.30024)&(3.026,3.027)&(3.312,3.313)
\end{array}
\end{equation*}
By monotonicity of $P_*'$, the energy error forces $u>-1.011$ for $e\ge-0.599$ and $u>-1.0095$ for $e\ge-0.598$. For either row, if $u_0\le u\le0$, then $1\le q(u)\le q(u_0)$ and $\rho_*(u,0)\le\rho_*(u_0,0)$ by convexity of $P_*$ and $\rho_*(0,0)=3$. A lower bound for $w_*(u)$ follows by evaluating the two numerator exponentials and the denominator's Perron root at $u_0$, keeping $q=q(u)$. The resulting function of $q$ has only a maximum in the positive interior, since the derivative of $(A+Bq)/(2+q^2)$ has the sign of $2B-2Aq-Bq^2$ for $A,B>0$. At $q=1$ the bound exceeds $0.40$, and at $q=q(u_0)$ it equals $w_*(u_0)$. For $u\ge0$ the earlier estimate at $r=0$ gives $w_*(u)>0.4$. Subtracting the uniform $1.6\cdot10^{-5}$ error proves both asserted thermal bounds.

Finally, for the reference chain the events that the first bond is a wall and that only the second bond is a wall are disjoint. Their combined probability is
\begin{equation*}
 \sum_{a,b,c\ \mathrm{not\ all\ equal}}\chi^*_{abc}
    = w_*(u)+\sum_a m^*_a P^*_{aa}(1-P^*_{aa})
    \ge 1.09\,w_*(u),
\end{equation*}
since $P^*_{aa}=e^{u d_{*,aa}}/\rho_*>e^{-1.05}/3.63>0.09$. The triple estimate therefore gives $\operatorname{Tr}(\rho_L W_i^{(3)})\ge1.09\cdot0.29949-2\cdot10^{-5}-o(1)>0.32$ for all sufficiently large $L$ for any states satisfying the comparison hypotheses.
\end{proof}

\begin{lemma}[resolved shells]
\label{lem:4_10}
The shell estimates in part 1 of Theorem~\ref{thm:spin_one} hold. They hold also for centers displaced from $Le$ by a bounded amount.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---We sandwich the hard microcanonical shell indicator between band-limited $\operatorname{sinc}^4$ minorants and majorants and evaluate the sector trace by two-dimensional Fourier inversion. Near the origin the saddle Hessian yields a Gaussian integral scaling as $e^{Lp}/L^2$, while large angles and nonidentity group elements decay exponentially via independent-site conditioning; Gibbs variational bounds then pin down the local wall expectations.

We first control the Fourier variables for the energy and magnetization. Use $u,v$ from Lemma~\ref{lem:4_9} and put $p=p(u,v,0)$ in this proof. The normalized identity contribution is
\begin{equation*}
 \chi_L(t,\theta)=e^{-itLe-Lp}Z_L(u+it,v+i\theta,0).
\end{equation*}
Here $t$ is a Fourier variable, independent of the wall coordinate in Appendix~\ref{app:B1}. For $m=\max(|t|,|\theta|)\le10^{-14}$, \eqref{eq:orig_4_28} and Taylor expansion give
\begin{equation}
\chi_L=\exp\{-\tfrac L2(t,\theta)\Sigma(t,\theta)^{\mathsf T}+O(Lm^3)\}
          (1+O(e^{-0.01L})),\qquad
 |\chi_L|\le2e^{-10^{-6}L(t^2+\theta^2)}.
\label{eq:orig_4_31}
\end{equation}
The first-order phase cancels by the two saddle equations. Odd terms of the pressure are imaginary along this direction, and the real remainder is bounded by $8\cdot10^{20}m^4$ by the one-variable Cauchy bound in the direction of maximum coordinate one. This proves the second estimate.

We give a uniform bound on the rest of $|t|\le0.1$, $|\theta|\le\pi$. In a classical conditional sum at one site the two phases relative to zero are $\phi_\pm=tD_\pm\pm\theta$. At least one has distance $\ge0.3m$ from $2\pi\mathbb Z$. Indeed if $|\theta|\ge5|t|$, use the distance of $\theta$ and $|D_+|\le2.31$. Otherwise their sum has distance $|t|(D_++D_-)\ge3.38|t|$ because it has modulus below $\pi$. Each conditional probability is at least $\kappa$. Expanding the squared modulus of their phase average gives deficit at least $2\kappa^2(1-\cos(0.3m))$ from one. For $m\ge10^{-14}$ the modulus is therefore at most $1-\delta_{\rm F}$ with $\delta_{\rm F}=10^{-38}$, using $1-\cos x\ge2x^2/\pi^2$ for $0\le x\le\pi$. Conditioning on the complement of $\lfloor L/2\rfloor$ nonadjacent sites multiplies the losses.

Here are details ensuring that the tiny quantum perturbation preserves the estimate. Expand the exponential with diagonal exponent $(u+it)D_L^{\rm diag}+(v+i\theta)M_L$ by ordered insertions of $(u+it)V_b$. This follows by iterating the integral equation for the exponential in interaction representation. An order $n$ term specifies the ordered times in the unit simplex, $n$ bonds and directed labels. Outside the union of the event bonds spins are constant. Delete the sites of these bonds and their immediate neighbors from the conditional set, at most $4n$ sites. The remaining independent conditional sums still have their original probabilities and phases, because no incident edge has a changing spin. All compatibility and closure tests depend only on the complementary spins. The absolute diagonal weight relative to the initial real classical weight is bounded by $e^{20n}$, since at most $3n$ bonds change their energies by at most $2.11$ and the total magnetization is conserved. Summing over at most $(10L)^n$ choices, using $|u+it|<2$, and integrating over volume $1/n!$ gives the absolute bound
\begin{equation*}
 Z_{L,\rm cl}(u,v,0)(1-\delta_{\rm F})^{\lfloor L/2\rfloor}
        \exp\{20L\epsilon e^{20}(1-\delta_{\rm F})^{-4}\}.
\end{equation*}
Since $|p-p_{\rm cl}|\le2\epsilon$, the normalized contribution on this region is $O(e^{-cL})$ for some $c>0$.

For a nonidentity $\gamma\in\mathcal G_L$, the twisted trace requires matching the final word with a permutation of the initial word, possibly with all signs reversed. A nonidentity dihedral permutation $\pi$ has at most two fixed sites. Among the rest greedily choose at least $(L-2)/5$ sites, joining neighbors and pairs $i,\pi(i)$ by conflict edges of maximum degree four. The chosen sites are nonadjacent and disjoint from their images. For pure sign flip choose nonadjacent sites directly. Delete sites touched by events and their neighbors as above. At each retained site the matching permits at most one initial spin once the complement is fixed (zero for pure flip). For an upper bound discard any additional matching requirements. Taking absolute values now costs a factor at most $1-2\kappa$ per retained site under the classical measure. The identical insertion sum with $\lfloor L/2\rfloor$ replaced by $(L-2)/5$ and $\delta_{\rm F}$ by $2\kappa$ bounds every normalized twisted trace by $O(e^{-c'L})$ throughout the Fourier rectangle. This also handles operators with a flip, since $v=0$ in that case and the zero-magnetization projection commutes with the group.

Let $\tau=1/40$, $A_0=2/\tau=80$, $\operatorname{sinc} x=\sin x/x$ with value one at zero. The functions
\begin{equation*}
 f_-(y)=(1-y^2/A_0^2)\operatorname{sinc}^4(\tau y),\qquad
 f_+(y)=2\operatorname{sinc}^4(\tau y/4)
\end{equation*}
satisfy $f_-\le\mathbf1_{[-A_0,A_0]}\le f_+$ by $|\operatorname{sinc}|\le1$ and $\operatorname{sinc} x\ge1-x^2/6$ for $|x|\le1/2$. With $\widehat f(t)=\int f(y)e^{-ity}dy$, both transforms vanish outside $[-4\tau,4\tau]$. Indeed $\operatorname{sinc} y=\frac{1}{2}\int_{-1}^1 e^{ity}dt$, and multiplication by $y^2$ differentiates the fourfold convolution twice with a minus sign. The transform of $\operatorname{sinc}^2 y$ is $\pi(1-|t|/2)_+$. Squaring this triangle or its derivative and integrating with factor $1/(2\pi)$ gives $\int\operatorname{sinc}^4 y\,dy=2\pi/3$ and $\int y^2\operatorname{sinc}^4 y\,dy=\pi/2$ by Fourier isometry. Thus $\widehat f_-(0)=13\pi/(24\tau)>0$ and $\widehat f_+(0)=16\pi/(3\tau)$.

Use Fourier inversion on $f=f_\pm$, and insert $\mathbf1_{M=0}=(2\pi)^{-1}\int_{-\pi}^{\pi}e^{i\theta M_L}d\theta$ and the average over $\mathcal G_L$ from Appendix~\ref{app:B1}. Their product projects onto $\mathcal K_L$. In particular the real-family average projects onto $P=F=+1$ also when $L$ is odd. Since $H_L$ commutes with $M_L$, \eqref{eq:orig_4_31} applies directly. The nonidentity terms are exponentially small even after summing the group. For the identity scale $(t,\theta)$ by $1/\sqrt L$. Dominated convergence, uniform by the Gaussian bound and uniform Taylor remainders, yields
\begin{equation*}
 \operatorname{Tr}_{\mathcal K_L}\big(e^{uH_L+vM_L} f(H_L-Le)\big)
   =\left(\frac{\widehat f(0)}{2\pi\nu_G\sqrt{\det\Sigma}}+o(1)\right)
      \frac{e^{Lp}}{L^2}.
\end{equation*}
The two integrations contribute $1/L$ and the group average $1/(\nu_G L)$. A bounded displacement of the center multiplies the integrand by a phase tending uniformly to one on compact sets in the scaled variables. On the shell the tilt lies between $e^{uLe-|u|A_0}$ and $e^{uLe+|u|A_0}$, up to a bounded factor for displaced centers. The two Fourier bounds give $D_L(e)\asymp e^{Ls(e)}/L^2$ with positive uniform constants.

For the normalized shell state $\rho'=Q_{L,e}/D_L(e)$ translation invariance gives $q_L=\operatorname{Tr}(\rho'W_L)/L$. The entropy variational inequality from Lemma~\ref{lem:4_9} applied to $uH_L+vM_L+rW_L$ gives
\begin{equation*}
 r q_L(e)\le p(u,v,r)-p(u,v,0)+O((1+\log L)/L)
\end{equation*}
for small real $r$, by \eqref{eq:orig_4_28} and the shell count. Use both signs $r=\pm L^{-1/3}$ and the uniform second derivative bound from analyticity. This gives $q_L(e)=p_r(u,v,0)+o(1)$ uniformly, without commuting $W_L$ through an energy projection. At $u=v=0$, $p=\log3$, $p_r=\operatorname{Tr}w/9=2/3$. The shell state has mean energy per site $e+O(1/L)$, even for a bounded displacement, and entropy per site $L^{-1}\log D_L(e)=s(e)+O((1+\log L)/L)$. It thus satisfies the hypotheses of the local probability comparison in Lemma~\ref{lem:4_9}, giving $q_L^{(3)}(e)>0.32$ uniformly for all sufficiently large $L$. This completes the thermal assertions.
\end{proof}

\textbf{Diagonal discrepancies.} The shell and both exact eigenstates from \eqref{eq:orig_4_5} lie in the same sector $\mathcal K_L$. For $\ell=n,m$, translation invariance and the commuting wall projections give
\begin{equation*}
 0\le\langle W_i^{(3)}\rangle_{\Psi_\ell}
   \le 2\langle w_i\rangle_{\Psi_\ell}
   \le 2\big(6/L+\min(e^{-100},C_1\lambda^2)\big).
\end{equation*}
Consequently, uniformly in $e\in I_1$ at every sufficiently large good length,
\begin{equation*}
 \begin{aligned}
 q_L(e)-\langle w_i\rangle_{\Psi_\ell}
    &\ge 0.299-o(1)-6/L-e^{-100}\ge0.29,\\
 q_L^{(3)}(e)-\langle W_i^{(3)}\rangle_{\Psi_\ell}
    &\ge 0.32-12/L-2e^{-100}\ge0.30 .
 \end{aligned}
\end{equation*}
The first discrepancy exceeds $0.65$ at infinite temperature. On $[-0.598,0.599]$ the second row of the numerical table in Lemma~\ref{lem:4_9} gives $w_{\rm th}(e)\ge0.30023-1.6\cdot10^{-5}>0.30$, so the first discrepancy there also exceeds $0.30$ for large good lengths. The uniform estimates prove the stated lower bounds on the limit inferior of the worst eigenstate deviation, minimized over $I_1$, at almost every fixed interaction. They hold along the common blocks in \eqref{eq:orig_4_26} as well. Multiplication of the matrix-element bound by $\exp[Ls(e)/2]$ diverges uniformly. It remains to prove the algebraic and locality assertions.

\subsection{Bond commutants and the single continuous symmetry}
\label{app:B8}

\begin{lemma}[bond algebra]
\label{lem:4_11}
For the unital algebra generated by the translates of the specified density,
\begin{equation*}
 \mathcal A_L(h)'=
 \begin{cases}
    \mathbb C[M_L],& h\in\mathcal U_1,\quad L\ge3,\\
    \operatorname{Alg}_{\mathbb C}\{M_L,C\},&
                      h\in\widehat\Omega_1,\quad L\ge4 .
 \end{cases}
\end{equation*}
Both statements are pointwise.
\end{lemma}
\begin{proof}
\textit{Proof strategy.}---On $\mathcal U_1$, local simple spectrum interpolates $Z_i+Z_{i+1}$ as a polynomial of each bond, forcing any off-diagonal commutant entry to have alternating site differences that are killed by distinct hopping moduli; connectivity of the configuration graph then collapses diagonal entries to functions of $M_L$. On $\widehat\Omega_1$, spectral separation of the six distinct bond eigenvalues generates all site swaps and pair-charge projections, isolating flip-orbit operators that reduce via pair annihilation to $\operatorname{Alg}_{\mathbb C}\{M_L,C\}$.

\textbf{Proof for $\mathcal U_1$.} Write $h_i=h_{i,i+1}$. Since $h$ has simple spectrum and commutes with $Z_1+Z_2$, each eigenline carries a single eigenvalue of $Z_1+Z_2$. Polynomial interpolation at the nine distinct eigenvalues gives a polynomial $p_h$ with $p_h(h_i)=Z_i+Z_{i+1}$. Let $X\in\mathcal A_L(h)'$. A nonzero matrix entry $X_{uv}$ in the word basis forces
\begin{equation*}
             u_i-v_i=-(u_{i+1}-v_{i+1})\qquad\text{for all }i .
\end{equation*}
On odd rings all differences vanish. On even rings they alternate, and specifying any one of them determines the whole difference vector.

Suppose on an even ring that $X_{uv}\ne0$ with $u\ne v$. Then the differences are nonzero at every site and have both signs. In particular $u$ is neither the all-plus nor the all-minus word. If it is nonconstant, exchange an adjacent unequal pair. If it is constant it is the zero word, and one can create an opposite pair. In either case this gives a word $u'$ and a bond $i$ with $(h_i)_{u'u}\ne0$. Put $v'=v+(u'-u)$ initially as a vector of integers.

In $(h_iX)_{u'v}$ every intermediate word agrees with $u$ outside the bond. At least one such outside site exists, and it fixes the alternating difference from $v$ to be $u-v$. Thus only $u$ contributes, and $(h_iX)_{u'v}=(h_i)_{u'u}X_{uv}\ne0$. In $(Xh_i)_{u'v}$ the intermediate word must agree with $v$ outside the bond, so its difference from $u'$ forces it to be $v'$. The nonzero left side implies that $v'$ is a valid word, $(h_i)_{v'v}\ne0$, and $X_{u'v'}\ne0$. The identical outside-site test at $(u,v')$ yields the second of the two equations
\begin{equation*}
 (h_i)_{u'u}X_{uv}=X_{u'v'}(h_i)_{v'v},\qquad
 (h_i)_{uu'}X_{u'v'}=X_{uv}(h_i)_{vv'} .
\end{equation*}
Multiply the first equation by $(h_i)_{uu'}$ and substitute the second. Hermiticity and $X_{uv}\ne0$ give $|(h_i)_{u'u}|^2=|(h_i)_{v'v}|^2$. In $\mathcal U_1$ this identifies the same undirected local edge. The nonzero two-site increments agree, whereas reversing that edge negates its increment. Thus the initial local words agree, contradicting the nonzero alternating difference.

Consequently $X$ is diagonal. Commutation equates its diagonal entries across every allowed move. Adjacent exchanges realize all permutations of the colors in a word. If both signs are present, bring an opposite pair together and annihilate it to $00$. Iterating reduces each word to $|M|$ spins of the sign of its magnetization $M$ and zeros elsewhere, or to the zero word if $M=0$. These representatives are unique up to permutations. The diagonal is therefore a function of $M_L$, and finite interpolation makes it a polynomial. Conversely every such polynomial commutes with all the bonds.

\textbf{Proof for $\widehat\Omega_1$.} Let $\mathsf S$ exchange two sites. Separating the swap parities in the three magnetization blocks gives the following spectrum of $\bar h$.
\begin{equation*}
\begin{array}{c|c|c|c}
 |m|&\mathsf S&\text{value}&\text{multiplicity}\\ \hline
 2&+&0&2\\
 1&+&a+J&2\\
 1&-&a-J&2\\
 0&-&b-K&1\\
 0&+&\lambda_\pm=(b+K+c\pm\sqrt{(b+K-c)^2+8g^2})/2&1\ \text{each}
\end{array}
\end{equation*}
The last two follow by using the symmetric combination of $+-,-+$ and $00$. Throughout \eqref{eq:orig_4_3},
\begin{equation*}
      \lambda_-<c<a-J<a+J<0<b-K<b+K<\lambda_+ .
\end{equation*}
The strict outer inequalities follow from $g>0$ and the middle ones from the given bounds. At the limiting point $J=K=0$ there are only four distinct values. The six-value assertion uses the strict open inequalities. Interpolating on the six values gives both $\mathsf S$ and the projections onto $|Z_i+Z_j|=0,1,2$ as polynomials of the bond. Adjacent exchanges generate all permutations, so all pair versions of these operators and $\bar h_{ij}$ belong to the generated algebra.

The pair projections are diagonal and commute, so products of them give the joint projections. For a word $s$ the data $|s_i+s_j|$ for all pairs determine the indicators $n_i=\mathbf1_{s_i\ne0}$ up to complement, since the value one detects unequal indicators. A pair with value two must be occupied at both sites. This fixes which occupancy pattern occurs, and the occupied-pair data then determine all signs up to simultaneous flip. If no pair has value two, at most two sites are occupied, since three occupied sites would contain two of the same sign. The complement can also be admissible only for $L\le4$. Thus for $L\ge5$ the joint projections are precisely the flip-orbit projections, with the zero word a singleton. For $L=4$ an ambiguity requires two opposite spins at $i,j$ and two zeros. In the four-dimensional joint subspace with projection $Q$, $Q(I-\mathsf S_{ij})Q/2$ selects the antisymmetric vector of the orbit occupied at $i,j$. The all-zero projection $Q_0$ is already available and $Q\bar h_{ij}Q_0\bar h_{ij}Q/(2g^2)$ selects the symmetric vector of that orbit. Adding recovers its orbit projection, resolving the ambiguity.

For a commutant element $X$ the orbit projections imply
\begin{equation*}
 X|s\rangle=u_s|s\rangle+v_s|Fs\rangle\quad(s\ne0^L),
 \qquad X|0^L\rangle=\gamma|0^L\rangle .
\end{equation*}
The coefficients are invariant under site permutations. Suppose $s$ has an opposite pair at $i,j$ and at least one nonzero spectator, and let $s'$ replace this pair by $00$. Compare the $s'$ and $Fs'$ components of $X\bar h_{ij}|s\rangle=\bar h_{ij}X|s\rangle$. Only annihilation gives zeros at both sites, and the spectator distinguishes the two output words. Hence $g u_{s'}=g u_s$ and $g v_{s'}=g v_s$. Here $g>0$. For $M\ne0$ one can eliminate opposite pairs until only $|M|$ equal signs and zeros remain. For $M=0$ and a nonzero word, stop at a single opposite pair. Permutations now give $u_s=u(M)$ and $v_s=v(M)$. On the zero word, commutation through creation gives $\gamma=u(0)+v(0)$, since the two orientations have the same creation amplitude $g$. Thus $X=u(M_L)+Fv(M_L)$, with $u,v$ realized by polynomials. Both generators commute with each bond and $F=(-1)^L C$, proving the reverse inclusion and the claimed formula. At zero magnetization the commutant is scalar after resolving the flip where present. Any further common reducing projection within such a sector would extend by zero to a commutant element, so none exists.
\end{proof}

\subsection{Exclusion of all extra finite-range charges}
\label{app:B9}

Fix \textbf{any} $h\in\widetilde{\mathcal U}_1\cup\widehat\Omega_1$. The proof in this and the next subsection uses only charge preservation, Hermiticity and
\begin{equation*}
 \max_{a,b}|d_{ab}-d_{*,ab}|<3\cdot10^{-7},\qquad
 \|V\|_1<\epsilon,\qquad V_1V_2V_3V_4V_5\ne0 .
\end{equation*}
It is independent of Lemma~\ref{lem:4_11}. We allow arbitrary site dependence in \eqref{eq:orig_2_1}.

We work over $\mathbb C$. Write $\mathcal M=M_3(\mathbb C)$, $\mathfrak g=\mathfrak{sl}_3(\mathbb C)$, and split
\begin{equation*}
 h=\gamma I+l\otimes I+I\otimes r'+G_2,\qquad
 G_2\in\mathfrak g\otimes\mathfrak g,\qquad u=l+r'\in\mathfrak g.
\end{equation*}
Here $l,r'$ are traceless and obtained by normalized partial traces after removing the scalar. They may differ for a directed bond. The ring Hamiltonian, apart from a scalar, is $\sum_i(G_{2,i,i+1}+u_i)$. In this subsection write $g_i=G_{2,i,i+1}$. Define exact interval spaces and their orthogonal projections by
\begin{equation*}
 \mathcal F_1=\mathfrak g,\qquad
 \mathcal F_n=\mathfrak g\otimes\mathcal M^{\otimes(n-2)}
                   \otimes\mathfrak g\ (n\ge2),\qquad \pi_n:\mathcal M^{\otimes n}\to\mathcal F_n.
\end{equation*}
Throughout this subsection $L>2r$. Products of identities and traceless basis matrices have a unique smallest containing interval for the ranges through $r+1$ when $L>2r$. Indeed the complementary gap in bond steps is at least $L-r>r$ for a nonsingleton string fitting into $r+1$ sites, and all other gaps together are at most $r$. Thus we may compare each exact interval separately. Internal identities are allowed.

\begin{lemma}[endpoint algebra including deficient Schmidt rank]
\label{lem:4_12}
For $n\ge2$ define
\begin{equation*}
 \mathsf A q=[g_1,q_{2,\ldots,n+1}],\qquad
 \mathsf B q=[q_{1,\ldots,n},g_n].
\end{equation*}
The extensions $\mathsf A_n,\mathsf B_n$ map $\mathcal F_n$ injectively into $\mathcal F_{n+1}$ and commute as extensions. For $n\ge3$,
\begin{equation}
\operatorname{im}\mathsf A_n\cap\operatorname{im}\mathsf B_n
       =\operatorname{im}(\mathsf A_n\mathsf B_{n-1}).
\label{eq:orig_4_32}
\end{equation}
For $q,q'\in\mathcal F_2$, $\mathsf A q'=\mathsf B q$ forces $q=q'=\lambda G_2$. Moreover
\begin{equation}
[G_2,X\otimes I+I\otimes Y]=0,\quad X,Y\in\mathfrak g
                    \quad\Longrightarrow\quad X=Y=\lambda Z .
\label{eq:orig_4_33}
\end{equation}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Taking a minimal tensor decomposition of the endpoint-traceless bond $G_2$ shows that both left and right factor spans have trivial centralizer in $\mathfrak g$ (even when a single-step block has deficient Schmidt rank), making the endpoint extensions $\mathsf A_n,\mathsf B_n$ injective and determining their intersection cleanly. Weight-graded intertwining equations then pin down the two-site kernel $\mathsf A q'=\mathsf B q$ to $\mathbb C G_2$ and the one-site kernel to $\mathbb C Z$.

Since every edge changes both labels, its two partial traces vanish. Thus $G_2=G_d+V$, where the table of diagonal entries of $G_d$ is the matrix
\begin{equation*}
       D_c=P_0(d_{ab})P_0,\qquad P_0=I_3-\mathbf1\mathbf1^{\mathsf T}/3,
       \qquad\mathbf1=(1,1,1)^{\mathsf T}.
\end{equation*}
At the reference point its eigenvectors $(1,0,-1)^{\mathsf T}$ and $(1,-2,1)^{\mathsf T}$ have eigenvalues $-0.05$ and $-11/60$, respectively. The perturbation of the table has Frobenius norm below $9\cdot10^{-7}$, and projection cannot increase this norm. Thus on $\mathbf1^\perp$ both $D_c$ and its transpose have least singular value greater than $0.049$. This applies also to directed bonds.

In the real family the difference vectors $e_+-e_-,e_0-e_-$ give the matrix
\begin{equation*}
       \begin{pmatrix}-2b&-b\\-b&c-2a\end{pmatrix},\qquad
       \Delta_{\rm diag}=-2b(c-2a)-b^2 .
\end{equation*}
The determinant is $0.0275$ at the central coordinates and stays above $0.0274$ in \eqref{eq:orig_4_3}. The double-step blocks there have coefficient $K$ and the single-step block determinant is $J^2-g^2=K(2J-K)>0$. The central values of $2a-c$ and $b-4a$ are $0.30$ and $3.45$, with respective deviations $<3\cdot10^{-7}$ and $<5\cdot10^{-7}$ in \eqref{eq:orig_4_3}. The following argument also covers a complex single-step block of rank one.

Take a minimal tensor decomposition $G_2=\sum_\alpha X_\alpha\otimes Y_\alpha$ with both lists independent, and write $\mathcal U,\mathcal V$ for their spans. Use indices $1,2,3$ for the three colors. Both spaces are graded by $[Z,\cdot]$, contain the full traceless diagonal space $\mathfrak h$, and contain $E_{13},E_{31}$. Each contains a vector with both coefficients nonzero in each of
\begin{equation*}
           \operatorname{span}(E_{12},E_{23}),\qquad
           \operatorname{span}(E_{21},E_{32}).
\end{equation*}
Indeed the corresponding $2$ by $2$ tensor block has all four coefficients nonzero by the two exchanges with a zero and the two pair transitions. These conclusions do not require its invertibility. The centralizer in $\mathfrak g$ of either space is zero, since commuting with $\mathfrak h$ gives diagonality and the two adjacent roots then give equality of diagonal entries. Hence
\begin{equation*}
 \ell(x)=\sum_\alpha X_\alpha\otimes[Y_\alpha,x],\qquad
 b_R(x)=\sum_\alpha[x,X_\alpha]\otimes Y_\alpha
\end{equation*}
are injective. They act on the first and last factors, respectively, in $\mathsf A,\mathsf B$. The two extensions commute because these input factors are distinct for $n\ge2$. For $n\ge3$ the first two and last two output factors are disjoint. Taking linear complements of the two images in $\mathfrak g\otimes\mathcal M$ and $\mathcal M\otimes\mathfrak g$ gives the intersection
$\ell(\mathfrak g)\otimes\mathcal M^{\otimes(n-3)}\otimes b_R(\mathfrak g)$, including just the two endpoint images tensored together at $n=3$. This proves \eqref{eq:orig_4_32}.

At $n=2$ the equality and injectivity force the last factor of $q'$ into $\mathcal V$ and the first of $q$ into $\mathcal U$ by projection on their complements. Write
$q'=\sum T_0 X_\alpha\otimes Y_\alpha$ and $q=\sum X_\alpha\otimes R_0Y_\alpha$. Independence gives
\begin{equation}
[x,T_0 y]=[R_0 x,y]\qquad(x\in\mathcal V,\ y\in\mathcal U).
\label{eq:orig_4_34}
\end{equation}
With $x=H\in\mathfrak h$, the diagonal part of $[R_0H,y]$ is zero for every $y$. Testing $E_{13},E_{31}$ kills the opposite entries of $R_0H$. Testing the two adjacent-root mixtures kills the remaining off-diagonal entries because $E_{11}-E_{22}$ and $E_{22}-E_{33}$ are independent. Thus $R_0\mathfrak h\subset\mathfrak h$, and interchanging roles gives $T_0\mathfrak h\subset\mathfrak h$. Comparing root entries in \eqref{eq:orig_4_34} shows each of $H_1-H_2,H_2-H_3,H_1-H_3$ is an eigenfunctional of $R_0|_{\mathfrak h}$. The third is the sum of the first two, so $R_0|_{\mathfrak h}=\lambda I$ and $T_0 y=\lambda y+D_y$ for nonzero-weight $y$, with $D_y$ diagonal. Similarly $T_0|_{\mathfrak h}=\mu I$, $R_0x=\mu x+D'_x$. The diagonal part at $x=E_{13},y=E_{31}$ forces $\lambda=\mu$. For any homogeneous nonzero-weight $y$, choose $x$ of a different weight containing both adjacent roots of one sign. Then $[x,D_y]=[D'_x,y]$ has different weights on its two sides and both vanish. Thus $D_y$ is scalar and traceless, hence zero. The same argument kills $D'_x$. This proves the two-site claim.

For \eqref{eq:orig_4_33} let $\Pi_1$ project onto matrix entries changing precisely one label, and put $v_0^2=\|X_{\rm off}\|_{\rm HS}^2+\|Y_{\rm off}\|_{\rm HS}^2$ in unnormalized Hilbert--Schmidt norm. Diagonal parts of $X,Y$ contribute nothing to this projection. In the $G_d$ commutator each off-diagonal entry multiplies a row or column difference of $D_c$, and distinct entries give disjoint supports. Every such difference has Euclidean norm at least $0.049\sqrt2$ by the bound on $\mathbf1^\perp$. The sum $X_{\rm off}\otimes I+I\otimes Y_{\rm off}$ has Hilbert--Schmidt norm $\sqrt3\,v_0$, by orthogonality. The $V$ commutator therefore costs at most $2\sqrt3\,\|V\|_1 v_0$. In particular
\begin{equation*}
 \|\Pi_1[G_2,X\otimes I+I\otimes Y]\|_{\rm HS}
       \ge(0.049\sqrt2-2\sqrt3\,\|V\|_1)v_0 .
\end{equation*}
The coefficient is positive. In the kernel $X,Y$ are diagonal. The three exchanges equate all differences $X_{aa}-X_{bb}=Y_{aa}-Y_{bb}$, giving $X=Y$ by tracelessness. Pair creation gives $X_{++}+X_{--}=2X_{00}$, so $X=Y=\lambda Z$. Conversely these pairs are in the kernel by charge preservation.
\end{proof}

\begin{lemma}[reduction to three sites]
\label{lem:4_13}
If there is a conserved operator of exact highest range $n\ge3$, then
\begin{equation}
\pi_3[h_{12}+h_{23},[h_{12},h_{23}]]
                       \in(\mathsf A-\mathsf B)\mathcal F_2.
\label{eq:orig_4_35}
\end{equation}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---The highest-range commutator constraint $\mathsf A q_{n,j+1}=\mathsf B q_{n,j}$ descends inductively via Lemma~\ref{lem:4_12} to force the top density to be a uniform scalar multiple of the nested commutator $\mathsf C_n$. Passing to the quotient by $\operatorname{im}(\mathsf A-\mathsf B)$, repeated Jacobi cancellation expresses the length-$n$ obstruction class $[K_n]$ as $\tfrac{n-1}{2}\mathsf J^{n-3}[K_3]$, reducing all ranges $n\ge 3$ to a single three-site condition.

Let $q_{n,j}$ denote the exact length-$n$ coefficient starting at $j$. At length $n+1$ starting at $j$ only the two exterior bonds contribute, giving $\mathsf A q_{n,j+1}-\mathsf B q_{n,j}=0$. Translation covariance separates the discrete Fourier modes. For a mode with nonzero coefficient $q_{n,j}=\zeta^j q_n$ with $\zeta^L=1$ this gives $\zeta\mathsf A q_n=\mathsf B q_n$. By \eqref{eq:orig_4_32}, $q_n=\mathsf A p$, $\zeta q_n=\mathsf B p$ for some $p\in\mathcal F_{n-1}$. Thus $\zeta\mathsf A p=\mathsf B p$ and $p\ne0$. Repeat down to two sites. Lemma~\ref{lem:4_12} forces $\zeta=1$ for a nonzero component and $q_2$ proportional to $G_2$. Thus the highest density is uniform and after scaling equals
\begin{equation*}
 \mathsf C_n=\mathsf A^{n-2}G_2=\mathsf B^{n-2}G_2
       =[[\cdots[g_1,g_2],g_3],\ldots,g_{n-1}].
\end{equation*}
Here $\mathsf A G_2=\mathsf B G_2$, and every factor of $\mathsf C_n$ is traceless. Average the operator over translations, keeping this nonzero top part. With
\begin{equation*}
 \mathsf D_n x=\pi_n\left[\sum_{i=1}^{n-1}g_i+\sum_{i=1}^n u_i,x\right],
 \quad K_n=\mathsf D_n \mathsf C_n,\quad \mathsf F_n=\mathsf A_n-\mathsf B_n,
\end{equation*}
the length-$n$ equation becomes $K_n+\mathsf F_{n-1}v=0$. Exterior brackets of the top part have exact length $n+1$, and only the next density $v$ can contribute by extension.

For $n\ge3$ take the quotient $\mathcal Q_n=\mathcal F_n/\mathsf F_{n-1}\mathcal F_{n-1}$. Both extensions induce the same map $\mathsf J:\mathcal Q_n\to\mathcal Q_{n+1}$ by commutation. It is injective. If $\mathsf A q=(\mathsf A-\mathsf B)v$, then $\mathsf B v=\mathsf A(v-q)$ is in the intersection \eqref{eq:orig_4_32}. Hence $v=\mathsf A z$, $v-q=\mathsf B z$ by injectivity and $q=\mathsf F_{n-1}z$.

We prove the exact quotient identity
\begin{equation}
[K_n]=\frac{n-1}{2}\mathsf J^{n-3}[K_3].
\label{eq:orig_4_36}
\end{equation}
Put $K_3^\ell=\pi_3[g_1,[g_1,g_2]]$, $K_3^r=\pi_3[g_2,[g_1,g_2]]$. The boundary bonds contribute $\mathsf B^{n-3}K_3^\ell$ and $\mathsf A^{n-3}K_3^r$. For $2\le i\le n-2$, put $b=g_i$, $X=\mathsf C_i$ on the left $i$ sites, $Y=\mathsf C_{n-i}$ on the right $n-i$ sites. Since $[X,Y]=0$, the derivation identity gives $\mathsf C_n=[[X,b],Y]=[X,[b,Y]]$ by passing disjoint outer bonds through the brackets. Expanding $[b,\mathsf C_n]$ in the two forms and adding cancels the opposite cross terms $\pm[[X,b],[b,Y]]$. Thus
\begin{equation*}
        2[b,\mathsf C_n]=[[b,[X,b]],Y]+[X,[b,[b,Y]]].
\end{equation*}
In the first summand the repeated bond is the right bond of the local pair, and in the second it is the left one. Moving the remaining disjoint outer bonds past the repeated bracket gives
\begin{equation*}
 \pi_n[b,\mathsf C_n]=\tfrac{1}{2}\mathsf A^{i-2}\mathsf B^{n-i-1}K_3^r
              +\tfrac{1}{2}\mathsf A^{i-1}\mathsf B^{n-i-2}K_3^\ell .
\end{equation*}
The projection may be taken before extension because a missing endpoint is either killed by a bracket there or remains missing at final projection. Each of $K_3^\ell,K_3^r$ therefore has total quotient coefficient $1+(n-3)/2$, in particular $3/2$ at $n=4$. For the field put $D_2'=[u_1+u_2,G_2]$. The derivation replaces each bond once, contributing
$\sum_{i=1}^{n-1}\mathsf A^{i-1}\mathsf B^{n-1-i}D_2'$.
At length three the two terms have equal class. Thus at length $n$ the field contribution also equals $(n-1)/2$ times the extended three-site class. This proves \eqref{eq:orig_4_36}, using quotients only from length three onward.

The length-$n$ equation gives $[K_n]=0$. By \eqref{eq:orig_4_36} and injectivity of $\mathsf J$, $[K_3]=0$. To return to the original directed bond consider the uniform current $\sum_i[h_i,h_{i+1}]$ where $h_i=h_{i,i+1}$. Its top density is $\mathsf C_3$, and its commutator with $H_L$ is $\sum_i[h_i+h_{i+1},[h_i,h_{i+1}]]$, as the two four-site contributions cancel by $[h_i,h_{i+2}]=0$ and Jacobi. Comparing length three, any lower density contributes only through $\mathsf F_2$. This proves \eqref{eq:orig_4_35}.
\end{proof}

\begin{lemma}[uniform three-site obstruction]
\label{lem:4_14}
Condition \eqref{eq:orig_4_35} fails throughout $\widetilde{\mathcal U}_1\cup\widehat\Omega_1$.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Testing the three-site obstruction equation on a largest off-diagonal transition paired with each of the three spectator spins eliminates the unknown diagonal elements of $Y$ and forces the leading commutator entries $G_t$ to be affine in the spectator diagonal difference $x_t$. Because the reference values of $x_t$ have three distinct levels, the quadratic curvature $x_t^2$ produces a chord height strictly larger than the $O(\epsilon)$ higher-order hopping error.

Write $K_{\rm raw}=[h_{12}+h_{23},[h_{12},h_{23}]]$. Condition \eqref{eq:orig_4_35} would give a two-site $Y$ with
\begin{equation}
\pi_3(K_{\rm raw}+[h_{12},Y_{23}]+[h_{23},Y_{12}])=0.
\label{eq:orig_4_37}
\end{equation}
Indeed after endpoint projection the two added terms are $\mathsf F_2Y$ for $Y\in\mathcal F_2$. Choose a largest off-diagonal amplitude $s=\langle de|h|ab\rangle$. Both sites change, and $|s|\ge v/2$ for $v=\|V\|_1$ since a column has at most two edges. For spectator $t$ let $x_t=d_{ta}-d_{td}$. In the entry from $tab$ to $tde$ the added terms divided by $s$ equal
\begin{equation*}
            -x_t\,Y_{de,ab}/s+Y_{ta,ta}-Y_{td,td}.
\end{equation*}
In the first bracket the unchanged spectator forces $h_{12}$ to act diagonally. In the second, $h_{23}$ must implement $b\to e$ on the last site and thus $a\to d$ on the middle site, since $a+b=d+e$. This proves the formula without assuming any symmetry of $Y$. The reverse entry divided by $\overline s$ equals $x_t Y_{ab,de}/\overline s+Y_{td,td}-Y_{ta,ta}$. Averaging cancels the diagonal unknowns. A tensor killed by $\pi_3$ is a sum missing the first or the last site. The last site changes, so its contribution can only be independent of the spectator. Hermiticity of $K_{\rm raw}$ now implies the necessary affine relation
\begin{equation}
G_t=\operatorname{Re}\big(\langle tde|K_{\rm raw}|tab\rangle/s\big)
                     =\alpha+\beta x_t .
\label{eq:orig_4_38}
\end{equation}
In the terms linear in $V$ only the transition on the right bond can change the last site. The inner commutator contributes $-x_t s$, and the outer diagonal difference is $-x_t+d_{de}-d_{ab}$. Hence
\begin{equation*}
        G_t=x_t^2+(d_{ab}-d_{de})x_t+e_t,\qquad
        |e_t|\le\frac{24\|d\|v^2+8v^3}{v/2}<52\epsilon .
\end{equation*}
In the expansion into two double commutators there are six terms with exactly two $V$ factors and two with three. Each costs at most four times the product of the three norms. Use $\|V\|\le v$, $\|d\|<1.051$ and $48\cdot1.051+16\epsilon<52$.

Up to overall sign the three central column differences, ordered by spectator $+,0,-$, are
\begin{equation*}
\begin{array}{c|rrr}
 +,0&0.85&1.15&0.90\\
 0,-&-0.90&-1.15&-0.85\\
 +,-&-0.05&0&0.05
\end{array}
\end{equation*}
and each entry changes by $<6\cdot10^{-7}$. If $x_1<x_2<x_3$ are the sorted values, the height of the chord of the quadratic above its middle value is $(x_2-x_1)(x_3-x_2)>0.049^2$. The chord value interpolates its endpoints with nonnegative weights summing to one. The errors therefore change the difference by at most $104\epsilon<0.049^2$. This contradicts \eqref{eq:orig_4_38} for every ratio of amplitudes.

For a direct check on the real slice one may also average \eqref{eq:orig_4_37} over magnetization and flip, take real parts and the antisymmetric transpose part of $Y$, and take its swap-odd part. Indeed $K_{\rm raw}$ is real symmetric, flip even and odd under reversing the three sites. Transposition of the added commutators introduces a minus sign, while reflection interchanges them and swaps the two arguments of the density. In the zero-magnetization bond block flip equals swap, so that block of $Y$ vanishes. The only remaining parameter is $Y|\pm0\rangle=y|0\pm\rangle$ with the reverse action of opposite sign. Write $G'$ for the unprojected sum in \eqref{eq:orig_4_37}. Multiplication of the displayed bond blocks gives
\begin{equation*}
\begin{aligned}
 \langle0++|G'|+0+\rangle&=-J^3-Ja^2-ay,\\
 \langle0+0|G'|+00\rangle&=-J^3-J(a-c)^2+(a-c)y,\\
 \langle-++|G'|0+0\rangle&=g(-JK-4Ja+Jb+Jc+y).
\end{aligned}
\end{equation*}
For example these entries follow by expanding with $A'=\bar h_{12},B'=\bar h_{23}$ as
$A'^2B'-2A'B'A'+B'A'^2+2B'A'B'-B'^2A'-A'B'^2$ and adding the two single brackets. The first two must agree since the first site changes and the last is a spectator. Thus $(2a-c)(y+Jc)=0$. The last entry changes both ends and must vanish, giving $gJ(b-4a-K)=0$ since $2a-c>0$. This is impossible by $b-4a=3.45$ at the center and the strict bounds of \eqref{eq:orig_4_3}.
\end{proof}

\textbf{Conclusion of \eqref{eq:orig_2_1}.} Lemmas~\ref{lem:4_13} and~\ref{lem:4_14} exclude any highest range $n\ge3$. For highest range two, the same exterior equation is $\mathsf A q_{2,j+1}=\mathsf B q_{2,j}$ on every three-site interval. Lemma~\ref{lem:4_12} makes both neighbors the same multiple of $G_2$, hence the multiple is common to the entire ring. Subtract that multiple of $H_L$. For a remaining one-site sum with traceless coefficients $X_j$, the exact length-two equations are
\begin{equation*}
 [G_2,X_j\otimes I+I\otimes X_{j+1}]=0 \qquad\text{for every }j.
\end{equation*}
By \eqref{eq:orig_4_33} all $X_j$ are a common multiple of $Z$. This argument also covers $r=1$ directly, including $L=3$. Scalars, $M_L$ and $H_L$ commute with $H_L$, and $G_2\ne0$ makes the Hamiltonian have exact range two. Hence for every $L>2r$ the kernel is precisely
\begin{equation*}
       \mathcal Q_{r,L}\cap\operatorname{span}_{\mathbb C}\{I,M_L,H_L\}.
\end{equation*}
The Lie algebra of uniform on-site symmetries modulo phases is obtained by differentiating the tensor powers of one-site unitaries. Its only direction is generated by $Z$, which indeed generates a symmetry. This proves the connected symmetry assertion.

\subsection{Fixed-body-number quasi-local non-integrability}
\label{app:B10}

Fix $h\in\widetilde{\mathcal U}_1\cup\widehat\Omega_1$ as in Appendix~\ref{app:B9}. We prove Theorem~\ref{thm:B_fixed_body} with constants depending only on $h$. A density is put in the endpoint-traceless convention of Appendix~\ref{app:B9} by collecting each product string on its smallest interval and translating the left endpoint to one. This removes repetitions and differences of translates. Write $\|X\|_2^2=\langle X,X\rangle_n$ on $n$ sites, where $\langle X,Y\rangle_n=3^{-n}\operatorname{Tr}(X^\dagger Y)$. For $X_L=\sum_{j=1}^L\sum_{n=1}^r\tau_j x_n$ for $x_n\in\mathcal F_n$, orthogonality of distinct exact intervals gives
\begin{equation}
\|X_L\|_{\rm ext}^2=(L3^L)^{-1}\operatorname{Tr}X_L^\dagger X_L
                      =\sum_{n=1}^r\|x_n\|_2^2,\qquad L>2r.
\label{eq:orig_4_39}
\end{equation}
Here $\tau_j$ places the density at the translated interval. Scalars are removed first. The infinite-chain norm is the same direct-sum norm. Orthogonality to $H,M$ uses their scalar-free densities. In these coordinates $\mathcal L=\operatorname{ad}_H$ satisfies
\begin{equation}
(\mathcal L x)_n=\mathsf F_{n-1}x_{n-1}+\mathsf D_n x_n+
                               \mathsf F_n^\dagger x_{n+1}.
\label{eq:orig_4_40}
\end{equation}
At one site the absent term is omitted, $\mathsf D_1=[u,\cdot]$ and $\mathsf F_1 x=[G_2,x\otimes I+I\otimes x]$. Exterior bonds give the upward block, and the internal terms give the diagonal block. The commutator with a Hermitian operator is self-adjoint in Hilbert--Schmidt inner product by cyclicity. Since a bracket increases range by at most one this proves the formula for all downward blocks. For an input of range at most $r$ these formulas also compute the commutator norm on every ring with $L>2r$. Indeed all output terms fit in $r+1$ sites, and the complementary gap argument of Appendix~\ref{app:B9} gives a unique shortest interval through that length, even for $L=2r+1$. Every bracket is obtained by overlapping the input with a single bond or site, giving the same coefficients as on the line. Thus the output norm is the direct sum through $r+1$. In \eqref{eq:orig_4_39}--\eqref{eq:orig_4_40}, $\|\mathsf F_n\|\le C_h$ and $\|\mathsf D_n\|\le C_h n$ by the operator norm bracket inequality. We enlarge constants denoted $C_h$ as needed. They never depend on range, body number or volume.

\textbf{The one-body estimate.} For any $r\ge1$ a translation sum of body number at most one, with its scalar removed, is of the form $Q_L=\sum_i x_i$, where $x_i$ places a single $x\in\mathfrak g$ at site $i$. Indeed translating the single nonidentity factor anywhere within a density gives the same translation sum. Orthogonality to $M_L$ gives $\operatorname{Tr}(Zx)=0$. We shall obtain a bound without imposing any further orthogonality on $x$. By \eqref{eq:orig_4_39}--\eqref{eq:orig_4_40},
\begin{equation*}
 \|Q\|_{\rm ext}=\|x\|_2,\qquad
 \|[H,Q]\|_{\rm ext}^2=\|[u,x]\|_2^2+\|\mathsf F_1x\|_2^2 .
\end{equation*}
In particular \eqref{eq:orig_4_33} makes $\mathsf F_1$ injective on $\mathfrak g\cap Z^\perp$. The unit sphere of this fixed finite-dimensional space is compact, so the minimum there is strictly positive.

An explicit lower bound follows by writing $x=x_d+x_o$ in diagonal and off-diagonal parts. The two trace constraints imply $x_d=b_0\operatorname{diag}(1,-2,1)$ with $b_0\in\mathbb C$. The map $\mathsf F_1$ intertwines $\operatorname{ad}_Z$ and $\operatorname{ad}_{Z_1+Z_2}$ by charge preservation and Jacobi. These operators are self-adjoint in the respective Hilbert--Schmidt inner products. Thus the images of $x_d$ and $x_o$ are orthogonal, since all off-diagonal matrix units have nonzero weight. The exchanges give zero on $x_d$ and each pair transition has diagonal difference of modulus $6|b_0|$. Counting both directions and dividing the squared two-site norm by $9$ gives
\begin{equation*}
 \|x_d\|_2^2=2|b_0|^2,\qquad
 \|\mathsf F_1 x_d\|_2^2
   =8|b_0|^2(|V_4|^2+|V_5|^2)
   =4(|V_4|^2+|V_5|^2)\|x_d\|_2^2 .
\end{equation*}
In the projected estimate of Lemma~\ref{lem:4_12} take $X=Y=x_o$. Dividing the output Hilbert--Schmidt norm by $3$ and the input norm by $\sqrt3$ gives
\begin{equation*}
 \|\mathsf F_1 x_o\|_2
 \ge\frac{0.098-2\sqrt6\,\|V\|_1}{\sqrt3}\|x_o\|_2
 \ge0.05\|x_o\|_2 .
\end{equation*}
Consequently, uniformly in $r$ and in $L>2r$,
\begin{equation*}
 \Delta_{r,1}(h)\ \ge\ c_h^{(1)}
 :=\min\{0.05,\,2\sqrt{|V_4|^2+|V_5|^2}\}>0 .
\end{equation*}
The bound applies also after imposing orthogonality to the Hamiltonian. Its dependence on $h$ allows the pair amplitudes to tend to zero.

\begin{lemma}[simultaneous endpoint isometries]
\label{lem:4_15}
There exist positive definite $P_L,P_R$ on the single-site traceless space and $s_h>0$ such that for $n\ge2$ the inner products
\begin{equation*}
 \langle x,y\rangle_*=
 \langle x,(P_L\otimes I^{\otimes(n-2)}\otimes P_R)y\rangle_n
\end{equation*}
are uniformly equivalent to the original ones and
\begin{equation*}
 a_n=\mathsf A_n/s_h,\qquad b_n=\mathsf B_n/s_h
\end{equation*}
are commuting isometries, with $a_n^* b_n=b_{n-1} a_{n-1}^*$ for $n\ge3$. Here $*$ refers to these new inner products.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---We extract weight-invariant positive semidefinite eigenmatrices $P_L,P_R$ of the completely positive endpoint maps $\Phi_L,\Phi_R$ via resolvent limits, and rule out any nontrivial kernel using the weight-graded root brackets from Lemma~\ref{lem:4_12}. Rescaling the left and right extensions in the resulting uniformly equivalent endpoint metric turns them into commuting isometries with a shared scale $s_h$.

We include the positivity argument because either Schmidt support can be proper. Expand $\ell x=\sum_\alpha M_\alpha x\otimes e_\alpha$ in an orthonormal basis of the old site and define
$\Phi_L(P)=\ell^\dagger(P\otimes I)\ell=\sum_\alpha M_\alpha^\dagger P M_\alpha$.
The right endpoint gives $\Phi_R(P)=b_R^\dagger(I\otimes P)b_R$ in the same way. Both are positive maps. We first find a nonzero positive semidefinite eigenmatrix with positive eigenvalue that commutes with the weight action $x\mapsto e^{i\theta Z}x e^{-i\theta Z}$. Indeed the maps are covariant since $G_2$ is neutral, and injectivity of the endpoint gives $\Phi(I)\ge cI$ for some $c>0$. For a direct existence proof put
\begin{equation*}
      \rho=\limsup_{n\to\infty}\|\Phi^n(I)\|^{1/n}\ge c,\qquad
      S(t)=\sum_{n\ge0} t^{-n-1}\Phi^n(I)\quad(t>\rho).
\end{equation*}
These are invariant positive matrices and $tS-\Phi S=I$. If their norms stayed bounded as $t\downarrow\rho$, a limiting $S>0$ would obey $\Phi S=\rho S-I\le(\rho-\|S\|^{-1})S$. Iteration and $I\le\|S^{-1}\|S$ contradict the defining growth rate. Normalize by trace and take a convergent subsequence. Its limit $P$ has trace one, $\Phi P=\rho P$, and is weight invariant.

For the left map a kernel $E=\ker P$ would be graded by weight and invariant under all $M_\alpha$, by the sum of squares defining $\Phi_L$. The span of their actions on $x$ is
\begin{equation*}
       \{\,\mathcal G([x,y]):y\in\mathfrak g\,\},\qquad
       \mathcal G(z)=\sum_\alpha X_\alpha\,\operatorname{Tr}(Y_\alpha z)/3 .
\end{equation*}
This follows by contracting the second factor in $\ell x$ and cycling the trace. The analogous right formula uses the transposed tensor with an immaterial sign. Both coefficient maps preserve weight, are invertible on $\mathfrak h$ and on the two double-step lines, and send \textbf{each} adjacent matrix unit to a vector with both entries of that weight nonzero. These facts were verified in Lemma~\ref{lem:4_12}. If $E$ contains a nonzero element, it contains a nonzero homogeneous one. A double-step element produces a nonzero adjacent-weight vector by bracketing with an opposite adjacent unit and applying $\mathcal G$. An adjacent-weight vector produces a nonzero diagonal by bracketing with a unit opposite one of its nonzero entries. From any nonzero traceless diagonal at least one simple-root difference is nonzero. Bracketing with that unit and applying $\mathcal G$ produces a mixture with both adjacent entries nonzero. Bracketing this mixture separately with the two opposite units and applying $\mathcal G$ gives two independent diagonals. Hence $\mathfrak h\subset E$. Now bracketing all diagonals with all root units gives the whole off-diagonal image of $\mathcal G$ in $E$. Thus $\operatorname{im}\mathcal G\subset E$. This would give $\Phi_L(P)=0$, contradicting $\rho P\ne0$. The same kernel argument for the transposed tensor proves positive definiteness on the right. In particular no inverse of a deficient Schmidt matrix was used.

Since $\Phi_L(P_L)=\rho_L P_L$ and $\Phi_R(P_R)=\rho_R P_R$, the two eigenmatrix identities scale left and right extension norms by $\sqrt{\rho_L},\sqrt{\rho_R}$ respectively in the displayed endpoint metric. Since $\mathsf A G_2=\mathsf B G_2\ne0$, the factors coincide, giving $s_h$. Only two factors of the metric change, so the equivalence constants are uniform in $n$. Extensions on opposite ends commute. For $n\ge3$ contracting the first two sites after extending the last site is the same as doing those operations in reverse order, including their endpoint metrics. This is the asserted mixed adjoint identity.
\end{proof}

\begin{lemma}[quantitative control at a fixed range]
\label{lem:4_16}
For $n\ge2$ and $x\in\mathcal F_n$, with $\mathsf C_2=G_2$ in the notation for nested commutators,
\begin{equation}
\operatorname{dist}_2(x,\mathbb C \mathsf C_n)\le C_h n\|\mathsf F_n x\|_2 .
\label{eq:orig_4_41}
\end{equation}
For $n\ge3$ and $c_n=\mathsf C_n/(s_h^{n-2}\|G_2\|_*)$,
\begin{equation}
\operatorname{dist}_2(\mathsf D_n c_n,\operatorname{im}\mathsf F_{n-1})
                        \ge c_h\sqrt n,\qquad c_h>0 .
\label{eq:orig_4_42}
\end{equation}
Consequently on the orthogonal complement of the trivial charges, for every finite range $R\ge2$,
\begin{equation}
\|x\|_{\rm ext}\le (C_h R)^{4R}
                                              \|\mathcal L x\|_{\rm ext}.
\label{eq:orig_4_43}
\end{equation}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Using the commuting endpoint isometries of Lemma~\ref{lem:4_15}, we telescope $I-a_n^*b_n$ down to two sites to bound the distance from $\mathbb C\mathsf C_n$, and recursively construct dual witnesses $y_n\perp\operatorname{im}\mathsf F_{n-1}$ of norm $O(\sqrt{n})$ pairing nontrivially with $\mathsf D_n c_n$. Iterating these two bounds downward from range $R$ to range $2$ gives the quantitative fixed-range inverse commutator estimate~\eqref{eq:orig_4_43}.

Suppress indices on compositions with matching degrees. Put $T_n=a_n^* b_n$, a contraction. By the mixed adjoint identity,
\begin{equation*}
       T_n^{n-2}=b^{n-2}(a^*)^{n-2},\qquad
       a_{n-1}^* T_n=T_{n-1}a_{n-1}^*\quad(n\ge3).
\end{equation*}
For the first equality commute one contraction past each opposite extension until reaching degree two, or induct using $T_n^j=b_{n-1}T_{n-1}^{j-1}a_{n-1}^*$ for $j\ge1$. With $y=(a^*)^{n-2}x$, $d=\|(a-b)x\|_*$, one has $\|(I-T_n)x\|_*\le d$, so
\begin{equation*}
       \|x-b^{n-2}y\|_*\le(n-2)d,\qquad \|(I-T_2)y\|_*\le d.
\end{equation*}
The fixed vectors of $T_2$ satisfy $ay=by$ by equality of isometric norms and their inner product. Lemma~\ref{lem:4_12} makes this space $\mathbb C G_2$. On its orthogonal complement $I-T_2$ has a positive minimum singular value by compactness. Since $b^{n-2}G_2$ is a nonzero multiple of $\mathsf C_n$, this proves \eqref{eq:orig_4_41}.

By Lemma~\ref{lem:4_14} and the current comparison in Lemma~\ref{lem:4_13}, $\mathsf D_3 c_3$ is outside $\operatorname{im}\mathsf F_2$. Choose $y_3$ orthogonal to that image in the new metric with $\langle y_3,\mathsf D_3 c_3\rangle_*\ne0$. For $n\ge3$ put
\begin{equation*}
 v_{n-1}=a^*y_n=b^*y_n,\qquad y_{n+1}=a y_n+b y_n-ab v_{n-1}.
\end{equation*}
Applying $a^*$ and $b^*$ using Lemma~\ref{lem:4_15} gives $a^*y_{n+1}=b^*y_{n+1}=y_n$. Also $\langle a y_n,b y_n\rangle_*=\|v_{n-1}\|_*^2$, and each summand before subtraction has this same inner product with $ab v_{n-1}$. Thus
\begin{equation*}
        \|y_{n+1}\|_*^2=2\|y_n\|_*^2-\|v_{n-1}\|_*^2 .
\end{equation*}
After the first step $v_{n-1}=y_{n-1}$, so $\|y_n\|_*\le C_h\sqrt n$. Pair \eqref{eq:orig_4_36} with $y_n$, which annihilates the quotient denominator. The factors $s_h$ from extension cancel those in $c_n$, giving
\begin{equation*}
 \langle y_n,\mathsf D_n c_n\rangle_*=
             \tfrac{n-1}2\langle y_3,\mathsf D_3 c_3\rangle_* .
\end{equation*}
Cauchy--Schwarz and uniform norm equivalence prove \eqref{eq:orig_4_42}.

For \eqref{eq:orig_4_43} set $\sigma=\|\mathcal Lx\|_{\rm ext}$ and write $x_n=\alpha_n c_n+z_n$ with $z_n$ orthogonal to $c_n$ in the original norm. Equations \eqref{eq:orig_4_40} at $n+1$ and $n$, respectively, give for $n\ge3$
\begin{equation*}
\begin{aligned}
 \|z_n\|_2&\le C_h n(\sigma+(n+1)\|x_{n+1}\|_2+\|x_{n+2}\|_2),\\
 c_h\sqrt n|\alpha_n|&\le\sigma+C_h\|x_{n+1}\|_2+C_h n\|z_n\|_2 .
\end{aligned}
\end{equation*}
The second line takes distance to the upward image from below. Therefore
$\|x_n\|_2\le C_h n^3(\sigma+\|x_{n+1}\|_2+\|x_{n+2}\|_2)$. Starting with zero above $R$, at most $R$ iterations cost at most $(1+3C_h R^3)^R$. The remaining first two layers are orthogonal to the trivial charges, supported there. On that fixed finite-dimensional complement the commutator has a positive minimum singular value by \eqref{eq:orig_2_1} proved in Appendix~\ref{app:B9} (apply it at $r=2$ on a ring of length at least five). The already bounded tail contributes at most $C_h R$ times its norm by \eqref{eq:orig_4_40}. Enlarging $C_h$ proves \eqref{eq:orig_4_43}.
\end{proof}

The dependence on $R$ in \eqref{eq:orig_4_43} is too large to use directly with a general exponential tail. To obtain \eqref{eq:orig_4_6} we exploit the empty sites between a bounded number of traceless factors.

\begin{lemma}[half-line and gap estimates]
\label{lem:4_17}
Use an orthonormal one-site basis consisting of $I$ and traceless elements. A string with exactly $m$ traceless sites at $x_1<\cdots<x_m$ carries a tensor in $\mathfrak g^{\otimes m}$. The commutator splits into $\mathcal L^+,\mathcal L^0,\mathcal L^-$ according as body number changes by $1,0,-1$. Write $S_m$ for the raising part on $m$-body strings. On a line let $p$ be an array of such tensors in $[B-r+1,B]$, with the ordinary square-sum norm over positions and labels. Retaining all outputs with rightmost position at most $B$ gives
\begin{equation}
\|p\|\le H_m(r)\|S_m^{\le B}p\|,\qquad
      H_m(r)\le C_h^{2^m} r^{2^{m-1}}.
\label{eq:orig_4_44}
\end{equation}
For translation-invariant densities of range at most $r$, fix the rightmost position at zero. For integers $m\ge2$, $D\ge2$,
\begin{equation}
\left\|p_m\big|_{\exists j:\ x_{j+1}-x_j\ge D}\right\|
       \le C_h^{2^m}r^{2^{m-1}-1}
                \left\|(S_m p_m)\big|_{\rm range>D}\right\|.
\label{eq:orig_4_45}
\end{equation}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Decomposing $\mathcal L$ by body-number change isolates the raising map $S_m$, whose action on strings containing an internal empty gap splits cleanly into independent raising steps on the left and right clusters. Inducting on body number $m$ via telescoping across consecutive strings and the endpoint isometry norm bounds both the half-line arrays and gapped translation-invariant densities polynomially in $r$.

A commutator on two occupied sites has zero scalar component on that pair. On one occupied and one empty site the two traceless bond factors give two occupied sites, with the old factor replaced by a commutator. Thus the stated grading is exhaustive, and a raising output comes only from deleting one member of an adjacent occupied pair in the output to recover the input. Each such transition has tensor operator norm at most $C_h$. For each input or output at most $C_h(m+1)$ local choices contribute, including fields and adjacent occupied pairs for the other two parts. These counts remain true modulo translations by anchoring a representative, since deletion or insertion determines the new anchor uniquely. For the lowering part use also adjointness to the raising part. Row and column counting or Cauchy--Schwarz therefore bounds the norms of each block, and any selection of these local transitions, by $C_h(m+1)$. Also raising preserves range or increases it by one, the body-preserving part cannot increase range, and lowering cannot increase range.

For the half-line estimate with $m=1$, the adjacent output is $[G_2,v_i\otimes I+I\otimes v_{i+1}]$. By \eqref{eq:orig_4_33} the difference $v_i-v_{i+1}$ vanishes on the kernel of this finite-dimensional map. Hence its norm is bounded by $C_h$ times the output norm, using the least positive singular value. Begin with zero at $B-r$. A sequence $z_i$ on $r$ sites with zero just before it satisfies $\|z\|_{\ell^2}\le r\|\nabla z\|_{\ell^2}$ by telescoping and Cauchy--Schwarz. This gives $H_1(r)\le C_h r$.

We detail the induction since it controls the power of $r$. Let $E_s$ be the norm of the input restricted to $x_{s+1}-x_s\ge D$, $1\le s<m$, and put $E_m=0$. First use $D=2$ on the line. For fixed last $m-s$ positions with first one $y=x_{s+1}$, regard the first $s$ positions as an array ending at most at $y-D$. Its support fits in $r$ sites ending there and the right tensor factors are passive. Apply \eqref{eq:orig_4_44} at order $s$ (tensoring by an identity preserves the inequality). Its retained outputs have $s+1$ positions on the left and the same right positions, separated by at least $D$. In the full output, deletion in the left group gives exactly this partial raising map, because an adjacent pair cannot cross the gap. Deletion within the right group gives an input with $s+1$ left positions and gap at least $D$ after them. When the right group has only one site there is no such deletion. Summing squares over the fixed right positions counts each selected output once at this $s$. Thus with $Y=\|S_m^{\le B}p\|$,
\begin{equation}
E_s\le H_s(r)(Y+C_h m E_{s+1}).
\label{eq:orig_4_46}
\end{equation}
For the translation-invariant version use any $D\ge2$ and fix the last position at zero. The same argument uses the input arrays on $[1-r,0]$ for this anchor. A right deletion that changes the anchor simply translates the recovered input, preserving its gap, and the preceding transition count applies. All selected outputs have range $>D$ since they contain the two separated groups. Thus \eqref{eq:orig_4_46} holds there with $Y=\|(S_mp_m)|_{\rm range>D}\|$.

For \eqref{eq:orig_4_44} it remains to bound inputs with all positions consecutive. Write $v_i$ for the tensor on $[i,i+m-1]$ with zero just before the first allowed start. On an output $[i,i+m]$ the two endpoint deletions give $\mathsf A v_{i+1}-\mathsf B v_i$. Deletions of internal sites yield inputs with a gap, of combined norm at most $C_h m\sum_{s<m}E_s$. For $r\ge m$ use $i=B-r,\ldots,B-m$, so these outputs end at most at $B$ and compare all allowed input starts with the zero boundary. For $r<m$ there are no inputs. By the common scale in Lemma~\ref{lem:4_15},
\begin{equation*}
       \big|\|v_{i+1}\|_*-\|v_i\|_*\big|
               \le s_h^{-1}\|\mathsf A v_{i+1}-\mathsf B v_i\|_* .
\end{equation*}
Telescoping the scalar norms as above costs at most $C_h r$ times $Y+C_h m\sum E_s$. This finishes the half-line induction.

Choose $H_s\ge1$ and iterate \eqref{eq:orig_4_46} in descending order to obtain
\begin{equation*}
    \sum_{s<m}E_s\le (C_h m)^{2m}\left(\prod_{s<m}H_s(r)\right)Y.
\end{equation*}
After increasing $C_h$ once we can use the half-line majorant
\begin{equation*}
 H_m(r)=(C_h m)^{3m}r\prod_{s<m} H_s(r).
\end{equation*}
The power $a_m$ of $r$ and the logarithm $b_m$ of the prefactor satisfy
\begin{equation*}
 a_1=1,\qquad a_m=1+\sum_{s<m}a_s=2^{m-1},\qquad
 b_m\le 3m\log(C_hm)+\sum_{s<m} b_s.
\end{equation*}
Indeed, writing $B_m'=\sum_{s\le m}b_s$, one has $B_m'/2^m\le B_{m-1}'/2^{m-1}+3m\log(C_hm)/2^m$. The increments on the right are summable, so $b_m=O_h(2^m)$. For \eqref{eq:orig_4_45} the consecutive step is omitted, giving $\sum_{s<m}a_s=2^{m-1}-1$. This proves both estimates.
\end{proof}

\textbf{Completion of the proof of Theorem~\ref{thm:B_fixed_body}.} First assume $2\le k\le r$. Let $x$ be orthogonal to the trivial charges and have range at most $r$ and body number at most $k$. Write $p_m$ for its $m$-body part and $\sigma=\|\mathcal L x\|_{\rm ext}$. Set $T_m=\|p_m|_{\rm range>k}\|$, taking absent parts to be zero. Descend from $m=k$ to $2$. The output of body number $m+1$ is
\begin{equation*}
         S_m p_m+\mathcal L^0 p_{m+1}+\mathcal L^- p_{m+2}.
\end{equation*}
Since the other two parts cannot increase range,
\begin{equation}
Y_m:=\|(S_m p_m)|_{\rm range>k}\|
                \le\sigma+C_h(k+2)(T_{m+1}+T_{m+2}).
\label{eq:orig_4_47}
\end{equation}
Use \eqref{eq:orig_4_45} with $D=k$. All words of range greater than $N_k=1+(k-1)^2$ have such a gap, because $m\le k$. Their norm is at most $C_h^{2^m}r^{2^{m-1}-1}Y_m$.

It remains to control the intermediate ranges $k<n\le N_k$ \textbf{at the same body number}. Write $p_{m,n}$ for the part of exact range $n$. Every string in it has an internal identity and is orthogonal to $\mathsf C_n$. The output of $S_m$ at length $n+1$ comes from the endpoint extension $\mathsf F_n p_{m,n}$ and internal additions at length $n+1$ only. Thus \eqref{eq:orig_4_41} gives
\begin{equation*}
         \|p_{m,n}\|_2\le C_h n\big(Y_m+C_h m\|p_{m,n+1}\|_2\big).
\end{equation*}
This descends from $N_k$ to $k+1$ with zero layers above $r$ understood. It uses at most $k^2$ steps. Combining with \eqref{eq:orig_4_47} yields
\begin{equation*}
 T_m\le \exp\{C_h(2^m+k^2\log(2k))\}\,r^{2^{m-1}-1}
                  (\sigma+T_{m+1}+T_{m+2}).
\end{equation*}
Denote the multiplier of the last parenthesis by $A_m\ge1$. Then $\sigma+\sum_{i\ge m}T_i\le(1+A_m)(\sigma+\sum_{i>m}T_i)$. The total exponent of $r$ is
\begin{equation*}
             \sum_{m=2}^k(2^{m-1}-1)=2^k-k-1,
\end{equation*}
and the logarithm of the prefactor is $O_h(2^k+k^3\log(2k))=O_h(2^k)$. The range-$\le k$ remainder stays orthogonal to the trivial charges. Apply \eqref{eq:orig_4_43} at $R=k$ to it, bounding the commutator of the removed part by $C_h(k+1)\sum_{m=2}^k T_m$ by the body estimates of Lemma~\ref{lem:4_17}. This adds only $O_h(k\log(2k))$ to the logarithm of the prefactor. Absorbing the constants gives
\begin{equation*}
                 \|x\|_{\rm ext}\le (B_h^{(0)})^{2^k}r^{2^k-k-1}\sigma .
\end{equation*}
Here $B_h^{(0)}>1$ is independent of $k,r$ and volume. Choose once and for all
\begin{equation*}
          B_h=\max\{B_h^{(0)},(c_h^{(1)})^{-1/2}\}.
\end{equation*}
This proves \eqref{eq:orig_4_6} for $2\le k\le r$. At $k=1$ its right side is $B_h^{-2}$ because $2^1-1-1=0$, so the one-body estimate proves it for every $r\ge1$, including $r=1$. For $k>r$ each range-$r$ string has at most $r$ nonidentity factors. The admissible spaces and their orthogonality constraints coincide for $(r,k)$ and $(r,r)$. With $a(j)=2^j-j-1$ one has $a(j+1)-a(j)=2^j-1>0$ for $j\ge1$. Hence
\begin{equation*}
 \Delta_{r,k}(h)=\Delta_{r,r}(h)
       \ge B_h^{-2^r}r^{-a(r)}\ge B_h^{-2^k}r^{-a(k)} .
\end{equation*}
The convention $\inf\varnothing=+\infty$ is consistent throughout. This proves \eqref{eq:orig_2_34} and \eqref{eq:orig_4_6} for every pair of positive integers with the same $B_h$.

Finally let $q=(q_n)$ be an extensive translation-invariant conserved density with $\|q_n\|_2\le C e^{-\mu n}$ for some $\mu>0$, and body number bounded by a fixed $k$. One may increase $k$ to at least two. Remove the scalar and subtract the orthogonal projection onto the span of the scalar-free $H,M$. Conservation means \eqref{eq:orig_4_40} vanishes at every degree, well defined by the exponential bound. The truncation $q_{\le r}$ remains orthogonal to the trivial charges for $r\ge2$. Its only commutator components are $-\mathsf F_r^\dagger q_{r+1}$ and $\mathsf F_r q_r$ at lengths $r,r+1$. Hence
\begin{equation*}
 \|q_{\le r}\|_{\rm ext}
 \le C_h B_h^{2^k}r^{2^k-k-1}(\|q_r\|_2+\|q_{r+1}\|_2)
                   \longrightarrow0 .
\end{equation*}
Every component therefore vanishes after the subtraction. The same argument works if the maximum body number $k(r)$ up to range $r$ satisfies $2^{k(r)}\log r=o(r)$. The exclusion proved here concerns these extensive densities. It leaves open unrestricted exponentially decaying charges of unbounded body number. $\square$

\section{Spin-$\tfrac{1}{2}$ Open-Set Refutation and Simultaneous Parity Resolution}
\label{app:C}

\noindent\textbf{Restatement and proof setup (Theorem~\ref{thm:spin_half}).} The diagonal and uniform off-diagonal forms of the strong eigenstate thermalization hypothesis (ETH) both fail at every energy density in
\begin{equation*}
 I_{1/2}=[-2,1],\qquad e_\infty=0\in\operatorname{int} I_{1/2},
\end{equation*}
for almost every point of a twenty-dimensional open set of three-site Hermitian $U(1)$ densities and, independently, for almost every point of a four-dimensional open set of real $J_1$--$J_2$ XXZ couplings. The two states witnessing off-diagonal failure lie in the same symmetry sector. A nearest-neighbor exchange has a matrix element of modulus at least $\tfrac14 L^{-4}$ between them at a limiting frequency in $(16,18)$. The construction uses a localized excitation at one of four interfaces. Its isolation on the line and a bound on the number of exact levels in each of two narrow windows on the ring suffice even when several orientations have the same frequency.

\subsection{Energy convention, parameter sets and statements}
\label{app:C1}

Sites form $\mathbb Z/L\mathbb Z$. Let $Z=\operatorname{diag}(1,-1)$, $S^+=|+\rangle\langle-|$, $S^-=(S^+)^\dagger$, and write
\begin{equation*}
 \begin{aligned}
 M_L&=\sum_i Z_i,& X_{i,r}&=S_i^+S_{i+r}^-+S_i^-S_{i+r}^+,&
 Y_{i,r}&=\mathrm i(S_i^+S_{i+r}^--S_i^-S_{i+r}^+),\\
 V_r&=\sum_i X_{i,r},& B_r&=\sum_i Z_iZ_{i+r},&
 A&=B_1,\quad B=B_2,\quad B_i^{\rm loc}=Z_iZ_{i+2}.
 \end{aligned}
\end{equation*}
The second index on a hop is the distance. Let $\mathsf T$ shift words one site to the left, $P$ reverse them and $C=\prod_i\sigma_i^x$ flip all spins linearly. We use
\begin{equation*}
 \mathcal S_L=\ker M_L\cap\ker(\mathsf T-I),\qquad
 \mathcal S_L^{++}=\mathcal S_L\cap\ker(P-I)\cap\ker(C-I).
\end{equation*}
Our density space and norm are
\begin{equation*}
 Q_{\rm loc}=Z_1+Z_2+Z_3,\qquad
 \mathcal V_{1/2}=\{h=h^\dagger:[h,Q_{\rm loc}]=0\},\qquad
 m(h)=\max(\|h\|_1,\|h\|_\infty),
\end{equation*}
using the induced column and row norms in the spin basis. The local charge multiplicities give real dimension $1^2+3^2+3^2+1^2=20$. We retain the scalar, field and telescoping directions in the parameter space. Operator algebras are complex and unital.

\textbf{Energy origin.} With $\tau_i$ placing the density on $i,i+1,i+2$, set
\begin{equation*}
 \begin{aligned}
 \mathscr H_L(h)&=\sum_i\tau_i h,\qquad
 \mu(h)=\tfrac18\operatorname{tr}h,\qquad h^\circ=h-\mu(h)I,\\
 H_L(h)&=\mathscr H_L(h^\circ)
 =\sum_i\tau_i\!\left(h-\tfrac18\operatorname{tr}(h)I\right)
 =\mathscr H_L(h)-L\mu(h)I .
 \end{aligned}
\end{equation*}
We count periodic interactions with $\mathscr H_L$ and use $H_L$ for all energies, shells, pressures and dynamics. In \eqref{eq:orig_3_1} the input density here is $h^\circ$. The infinite-temperature normalized trace of $H_L$ is zero, and the sector means per site tend to zero by the counting argument in Appendix~\ref{app:C7}.

Write $e^{\rm raw}=e+\mu(h)$ and $E^{\rm raw}=E+L\mu(h)$. For every Borel function $F$ and offset $d$, functional calculus gives
\begin{equation*}
 F(\mathscr H_L-Le^{\rm raw} I-dI)=F(H_L-LeI-dI).
\end{equation*}
Thus projectors and fluctuations at corresponding centers coincide exactly, and the raw target interval is $I_{1/2}+\mu(h)$. Time evolution of vectors acquires just the phase $e^{-\mathrm i t L\mu(h)}$. For arbitrary insertions $G,D$ and source $S$, even with complex Fourier variables,
\begin{equation*}
 \operatorname{Tr}\!\left(G e^{z\mathscr H_L+wM_L+S}D\right)
 =e^{zL\mu(h)}\operatorname{Tr}\!\left(G e^{zH_L+wM_L+S}D\right).
\end{equation*}
No commutation assumption on the insertions is needed. Continuing logarithms from real pressures gives, in the $xH_L$ and $-\beta H_L$ conventions respectively,
\begin{equation*}
 \begin{aligned}
 p^{\rm raw}(x,\gamma)&=p(x,\gamma)+x\mu(h),&
 p^{\rm raw}(\beta,\gamma,s)&=p(\beta,\gamma,s)-\beta\mu(h),\\
 s^{\rm raw}(e+\mu(h))&=s(e),&
 q_O^{\rm raw}(e+\mu(h))&=q_O(e).
 \end{aligned}
\end{equation*}
Here $s(e)$ denotes entropy density and $q_O$ a thermal expectation. The affine term cancels in the Legendre transform and in the normalized characteristic function after removal of the central energy phase. The normalized Gibbs state, charge saddle, Hessian, conditional variance and ordered moments are unchanged. The charge of \eqref{eq:orig_3_1} is $M_L/2$, so its source is $2\gamma$ for our $\gamma M_L$. To obtain the covariance in our convention multiply on both sides by $\operatorname{diag}(1,2)$. The zero-charge projector is the same and the Pauli charge lattice spacing is two.

For a density direction $k$, $D H_L[k]=\mathscr H_L(k)-L\mu(k)I$. In particular the $J_2$ direction $Z_1Z_3$ is traceless and $\partial_{J_2} H_L=B$. Subtracting $\mu(h)I$ from each bond $h_i=\tau_i h$ preserves its generated unital algebra and every commutator. Telescoping changes preserve the periodic sum but can change the bond algebra. The vacuum subtraction in Appendices~\ref{app:C9}--\ref{app:C10} satisfies $H_L-E_\Omega I=\mathscr H_L-E_\Omega^{\rm raw}I$, so the space of additive charges and its description by a span containing $I$ are independent of the energy origin.

\textbf{The ambient region.} Take $a,-b$ to be the coefficients of $Z_1Z_2,Z_1Z_3$ in the Pauli expansion and write
\begin{equation*}
 h=aZ_1Z_2-bZ_1Z_3+v,\qquad v_c=v-\mu(h)I,\qquad
 |\mu(h)|\le \max_x |v_{xx}|\le m(v),\qquad m(v_c)\le 2m(v).
\end{equation*}
Our reference is $h_*=\tfrac{13}4 Z_1Z_2-Z_1Z_3$, $H_*=\tfrac{13}4 A-B$. For a minus spin moving one site to the right the two contributing triples give the total amplitude
\begin{equation*}
 \mathcal A(l,r)=\langle l,+,-|h|l,-,+\rangle+
             \langle +,-,r|h|-,+,r\rangle,\qquad l,r=\pm1.
\end{equation*}
Let $t_d^{\rm vac}$ multiply $f(j+d)$ in the one-minus Hamiltonian at $j$. In particular $t_1^{\rm vac}=\overline{\mathcal A(+,+)}$ and $t_2^{\rm vac}=\langle -,+,+|h|+,+,-\rangle$. Define
\begin{equation}
\begin{aligned}
 \widetilde{\mathcal U}_{1/2}:\quad
 & |a-13/4|<0.002,\quad |b-1|<0.002,\quad m(v)<e^{-900000},\\
 &t_1^{\rm vac}t_2^{\rm vac}\ne0,\qquad \prod_{l,r=\pm1}\mathcal A(l,r)\ne0 .
 \end{aligned}
\label{eq:orig_5_1}
\end{equation}
Within this open region let $\mathcal U_{1/2}^{\rm irr}$ consist of densities with eight distinct eigenvalues and all off-diagonal entries nonzero in each of the two three-dimensional local charge blocks. Proposition~\ref{prop:C_comm_full} proves that it is open, dense and of full measure relative to \eqref{eq:orig_5_1}, with one commutant identity for all $L\ge6$.

\textbf{The real family.} Both bonds start at site 1 in the density
\begin{equation*}
 h_0=J_1Z_1Z_2+J_2Z_1Z_3+t_1X_{1,1}+t_2X_{1,2},\qquad
 H_L=J_1 A+J_2 B+t_1 V_1+t_2 V_2.
\end{equation*}
It is traceless and $(a,b)=(J_1,-J_2)$. Use the box
\begin{equation}
\begin{aligned}
 \Omega_{\rm XXZ}:\quad
 &|J_1-3.25|<10^{-3},\qquad |J_2+1|<10^{-3},\\
 &0<t_2<e^{-1000000},\qquad t_2^3<t_1<2t_2^3 .
 \end{aligned}
\label{eq:orig_5_2}
\end{equation}
Its coordinates $(a,b,t,\zeta)=(J_1,-J_2,t_2,t_1/t_2^3)$ have $1<\zeta<2$, with absolute Jacobian $t^3$ back to the four couplings. In particular the family is open in those couplings.

\textbf{The twenty-dimensional region for transitions.} Set $t=\operatorname{tr}(X_{1,2}h)/4$. For $t>0$ write
\begin{equation*}
 h=aZ_1Z_2-bZ_1Z_3+tX_{1,2}+t^3Q,\qquad
 Q\perp\{Z_1Z_2,Z_1Z_3,X_{1,2}\}
\end{equation*}
in the trace inner product. Define
\begin{equation*}
 \begin{aligned}
 \mathcal U_{1/2}^{\rm off}:\quad
 &|a-3.25|<0.0015,\quad |b-1|<0.0015,\quad 0<t<2e^{-1000000},\\
 &\min_{1\le\zeta\le2} m(Q-\zeta X_{1,1})<1/8 ,
 \end{aligned}
 \qquad
 \mathcal U_{1/2}=\mathcal U_{1/2}^{\rm off}\cap\mathcal U_{1/2}^{\rm irr}.
\end{equation*}
The allowed set of $Q$ is the sum of a line segment and an open norm ball in the seventeen-dimensional complement. Thus $\mathcal U_{1/2}^{\rm off}$ is connected, open and nonempty. Using an orthonormal basis of that complement for $\operatorname{tr}(D^\dagger E)/8$, Lebesgue measure in $(a,b,t,t^3Q)$ has Jacobian $t^{51}$ in $(a,b,t,Q)$. These conventions fix an inessential constant in the volume measure.

In fact every $h_0$ in \eqref{eq:orig_5_2} and every Hermitian charge-preserving $w$ with $m(w)<t_2^3/100$ give $h_0+w\in\mathcal U_{1/2}^{\rm off}$. Each of the first three coefficients changes by at most $m(w)$, since $X_{1,2}$ has trace norm four. The unscaled remainder changes by at most $4m(w)$. Hence $ |t/t_2-1|<t_2^2/100$ and for $\zeta=t_1/t_2^3$
\begin{equation*}
 m(Q-\zeta X_{1,1})\le 4m(w)/t^3+2|(t_2/t)^3-1|<1/8 .
\end{equation*}
For any density in $\mathcal U_{1/2}^{\rm off}$, a minimizing $\zeta$ in its definition gives $m(Q)<17/8$ and $m(v)\le t+(17/8)t^3<e^{-900000}$. The four nearest-neighbor amplitudes differ from $\zeta t^3$ by less than $t^3/4$, and $t_2^{\rm vac}$ differs from $t$ by less than $t^3/8$. This proves $\mathcal U_{1/2}^{\rm off}\subset\widetilde{\mathcal U}_{1/2}$. The main set $\mathcal U_{1/2}$ is therefore nonempty and open of dimension twenty. The real family lies in $\mathcal U_{1/2}^{\rm off}$. Its opposite local charge blocks have equal spectra by spin reversal. We prove its four-dimensional assertion with its own symmetry resolution and measure.

\textbf{Quantifiers and observables.} Take $4\mid L$. Use $\mathcal S_L$ in the twenty-dimensional assertions and $\mathcal S_L^{++}$ in the separate four-dimensional assertions. In each parameter space the following spectral conclusions hold for Lebesgue almost every fixed parameter, for \textbf{all sufficiently large} such $L$, simultaneously for \textbf{every} $e\in I_{1/2}$. There is also a dense full-measure $G_\delta$ giving infinitely many sizes common to the whole interval. The bounds are uniform in $e$ and the admissible integer $p$ below. One may take $L_0=10^{6000}$ for the deterministic large-size estimates. The almost-everywhere assertion also requires passing the last exceptional size for the fixed parameter.

1. Throughout the ambient family \eqref{eq:orig_5_1} and separately in \eqref{eq:orig_5_2}, there is an exact normalized sector eigenstate $\Psi_n$ satisfying
\begin{equation}
|E_n-Le|\le 32,\qquad
    \langle B_i^{\rm loc}\rangle_n-\langle B_i^{\rm loc}\rangle_{\rm mc}\ge0.55.
\label{eq:orig_5_3}
\end{equation}
   The microcanonical state is the normalized sector projector of half-width $R=16\cdot10^{600}$ centered at $Le$ or at the eigenvalue. More generally centers within 40 of $Le$ give rank $\exp(Ls(e)+O(\log L))$, with $s(e)>0.550$, $s(0)=\log2$, and limiting correlation $|b_{\rm th}(e)|<0.340$. The large fixed width permits an elementary Fourier minorant. The eigenstate bound in \eqref{eq:orig_2_11} is proved in Appendix~\ref{app:C6}.
2. On $\mathcal U_{1/2}^{\rm off}$, in particular on $\mathcal U_{1/2}$, and independently in \eqref{eq:orig_5_2}, one may choose the lower state in \eqref{eq:orig_5_3} and another orthogonal exact eigenstate in the same sector so that
\begin{equation}
\begin{aligned}
    |E_n-Le|&\le20,\qquad |E_m-Le|\le38,\\
    |E_m-E_n-\omega_j(h)|&\le2e^{-L},\qquad
       |\omega_j(h)-4(a+b)|\le2e^{620000}t^3,\qquad 16<\omega_j(h)<18,\\
    |\langle\Psi_m|X_{i,1}|\Psi_n\rangle|&\ge\tfrac14 L^{-4}
                   \qquad\text{for every }i .
    \end{aligned}
\label{eq:orig_5_4}
\end{equation}
   In twenty dimensions the assertion holds for each prescribed orientation $j$, with the pair allowed to depend on it. In \eqref{eq:orig_5_2} the four frequencies agree and $\omega_\sharp=4(J_1-J_2)+O(t_2^3)$. The states can be chosen from any preassigned orthonormal sector eigenbasis. In particular both energies are $O(1)$ at infinite temperature.
3. At \textbf{every} point of \eqref{eq:orig_5_1}, including \eqref{eq:orig_5_2}, the configuration graph is connected at fixed magnetization for every $L\ge4$. The strictly finite-range additive conserved operators lie in $\operatorname{span}_{\mathbb C}\{I,M_L,H_L\}$, allowing inhomogeneous and charge-changing terms. This is the non-integrability criterion here. Appendices~\ref{app:C9}--\ref{app:C10} specify the size condition and classify the exceptional couplings in the entire real family. Nonlocal charges and charges with infinite tails are outside this criterion. Appendix~\ref{app:C8} treats the separate question of the commutant of the individual bonds.

Strong diagonal ETH would require the local discrepancy to tend to zero along every eigenstate sequence in the sector with the given limiting density. Equation \eqref{eq:orig_5_3} also contradicts the formulation using the maximum over a shell centered at $Le$. Equation \eqref{eq:orig_5_4} rules out a uniform exponential off-diagonal bound at positive entropy and fixed nonzero limiting frequency. Neither statement concerns the distribution of typical matrix elements.

\subsection{Parity resolution and accidental common eigenvectors}
\label{app:C2}

\begin{proposition}[Simultaneous parity resolution]
\label{prop:C_parity}
For every even $L\ge128$ and every $h\in\mathcal V_{1/2}$, the space $\mathcal S_L$ is invariant. The following conditions are equivalent.

1. $H_L(h)\mathcal S_L^{++}\subseteq\mathcal S_L^{++}$.
2. For some real $c$, $\mathscr H_L(h)-cM_L$ commutes with both $P$ and $C$.
3. In the periodic quotient, $\mathscr H_L(h)$ belongs to the seven-dimensional real span
\begin{equation*}
    I,\quad M_L,\quad B_1,\quad B_2,\quad V_1,\quad V_2,\quad
    \sum_i(Z_{i-1}-Z_{i+2})Y_{i,1}.
\end{equation*}

The inverse image of this span in $\mathcal V_{1/2}$ has dimension twelve and codimension eight.

\end{proposition}
\begin{proof}
\textit{Proof strategy.}---We decompose the 15-dimensional space of periodic three-site Hamiltonians into the four joint $(P,C)$ parity characters and show that $\mathcal S_L^{++}$-invariance forces all three odd components to annihilate $\mathcal S_L^{++}$. Counting balanced words separated by Hamming distance $>4$ from every nontrivial dihedral/flip image isolates individual local hopping entries, while a single explicit balanced test word kills the remaining odd diagonal term $T_3$.

Charge conservation and translation invariance give the assertion about $\mathcal S_L$. Adding a scalar has no effect on any invariance assertion, so we may work with $K=\mathscr H_L(h)$.

\textbf{The periodic quotient.} For $R=X,Y$, define
\begin{equation*}
 R_1^0=\sum_i R_{i,1},\quad
 R_1^\ell=\sum_i Z_{i-1}R_{i,1},\quad
 R_1^r=\sum_i Z_{i+2}R_{i,1},\quad
 R_2^0=\sum_i R_{i,2},\quad
 R_2^m=\sum_i Z_{i+1}R_{i,2}.
\end{equation*}
Here the superscript $r$ means the right spectator. A basis, before subtracting the trace, is
\begin{equation*}
 \begin{array}{lllll}
 I&M_L&B_1&B_2&T_3=\displaystyle\sum_i Z_{i-1}Z_iZ_{i+1}\\
 X_1^0&X_1^\ell&X_1^r&X_2^0&X_2^m\\
 Y_1^0&Y_1^\ell&Y_1^r&Y_2^0&Y_2^m .
 \end{array}
\end{equation*}
Indeed the eight diagonal monomials in $I,Z$ give the first row after summation, with the scalar generator rescaled by $1/L$. Two distinct three-spin strings of equal charge differ by exchanging two opposite spins. For a specified pair, the two real Hermitian directions are $X,Y$, each multiplied by a real function of the spectator spin, hence a linear combination of $1,Z$. The three possible pairs give the two remaining rows after summation.

For $L\ge6$ the five diagonal sums have disjoint sets of monomials in the product basis made of $I,Z$. To see independence in the other two rows, take a matrix element from $-,+$ to $+,-$ at a specified pair, leaving all other spins unchanged. Its value is
\begin{equation*}
 c_0+c_\ell l+c_r r\quad\text{at distance one},\qquad
 d_0+d_m s\quad\text{at distance two},
\end{equation*}
where $l,r$ are the outside neighbors and $s$ the middle spin. Each complex coefficient is the coefficient of $X$ plus $\mathrm i$ times that of $Y$ with the same spectator. The changed sites determine the pair and its positive orientation uniquely for these lengths. Testing all signs recovers all coefficients by averaging against the functions $1,l,r$ or $1,s$. This proves independence.

The charge multiplicities $1,3,3,1$ give dimension $20$, so the kernel of $\mathscr H_L$ has dimension five. It contains the differences $D\otimes I-I\otimes D$ with $D$ a charge-preserving Hermitian two-site matrix. Their dimension is $1^2+2^2+1^2-1=5$. Indeed $D\otimes I=I\otimes D$ implies, by tracing out the last site, $2D=I\otimes\operatorname{tr}_2D$. Thus $D=I\otimes D_1$ for a one-site $D_1$, and substitution gives $D_1\otimes I=I\otimes D_1$, forcing $D_1$ scalar. This identifies the kernel exactly.

\textbf{Parity components.} On translation sums conjugation by $P$ and by $C$ gives two commuting involutions. For $\sigma,\eta\in\{+1,-1\}$ let
\begin{equation*}
 K_{\sigma\eta}=\tfrac14(1+\sigma\operatorname{Ad}_P)
                         (1+\eta\operatorname{Ad}_C)K,\qquad
 K_{\rm odd}=K-K_{++}.
\end{equation*}
Each component preserves $\mathcal S_L$. The images $K_{\sigma\eta}\mathcal S_L^{++}$ lie in mutually orthogonal character spaces there. Thus invariance is equivalent to $K_{\rm odd}$ vanishing on $\mathcal S_L^{++}$, equivalently to the separate vanishing there of its three components. With $R_1^\pm=R_1^\ell\pm R_1^r$ the basis splits as follows.
\begin{equation*}
 \begin{array}{c|l}
 (P,C)&\text{generators}\\ \hline
 (+,+)& I,\ B_1,\ B_2,\ X_1^0,\ X_2^0,\ Y_1^-\\
 (+,-)& M_L,\ T_3,\ X_1^+,\ X_2^m\\
 (-,+)& Y_1^+,\ Y_2^m\\
 (-,-)& Y_1^0,\ Y_2^0,\ X_1^-
 \end{array}
\end{equation*}
In fact reflection exchanges the two outside spectators and reverses the orientation of the hop, preserving $X$ and negating $Y$. Spin reversal negates $Z,Y$ and preserves $X$. The table proves the equivalence of 2 and 3, and $M_L=0$ on $\mathcal S_L$ gives sufficiency.

\textbf{Balanced words with separated images.} Let $G$ be the group of $2L$ spatial dihedral operations times the independent spin reversal. For every even $L\ge128$ and every prescription on at most four sites there is a balanced word $w$ satisfying the prescription and
\begin{equation*}
 d_H(w,gw)>4\qquad (g\in G,\ g\ne1).
\end{equation*}
To count completions, extend the prescription arbitrarily to four sites and put their opposite signs on four further sites. The remaining $L-8$ sites give at least
\begin{equation*}
 \binom{L-8}{(L-8)/2}\ \ge\ \frac{2^{L-8}}{L-7}
\end{equation*}
balanced completions, by maximality of the middle binomial coefficient. A nonidentity rotation has at most $L/2$ cycles. A reflection has at most two fixed sites and at most $L/2+1$ cycles. For a spatial permutation $\pi$ of either kind and a global sign $\delta=\pm1$, prescribe the mismatch set $F$ of $w$ with $gw$. Then
\begin{equation*}
 w_j=\delta(-1)^{\mathbf1_F(j)}w_{\pi^{-1}j}.
\end{equation*}
One choice of sign per cycle determines the entire word, possibly inconsistently. Pure spin reversal has distance $L$. Thus even without the balance and prescription constraints the total number excluded is at most
\begin{equation*}
 4L\,2^{L/2+1}\sum_{k=0}^4\binom Lk
 \ \le\ 40 L^5 2^{L/2}.
\end{equation*}
This is strictly smaller than the completion count since $2^{L/2}>10240L^6$ at $L=128$, and the ratio $2^{L/2}/L^6$ increases at each subsequent step of two by the factor $2(L/(L+2))^6>1$.

\textbf{Reading the hopping coefficients.} Assume invariance. Fix the initial ordered pair $-,+$ and either of the local environments above. Use the preceding count to complete it to $w$, and write $w'$ for the result of the exchange. The vector
\begin{equation*}
 |\Omega_w\rangle=\sum_{g\in G}|gw\rangle
\end{equation*}
is in $\mathcal S_L^{++}$. For $g\ne1$ the distance from $gw$ to $w'$ is greater than two. Each term of $K_{\rm odd}$ changes at most two letters. Consequently
\begin{equation*}
 0=\langle w'|K_{\rm odd}|\Omega_w\rangle
  =\langle w'|K_{\rm odd}|w\rangle .
\end{equation*}
In the parity table write the nearest-neighbor part of $K_{\rm odd}$ as
$\alpha X_1^++\beta X_1^-+\gamma Y_1^0+\delta Y_1^+$
and the distance-two part as
$\alpha' X_2^m+\gamma'Y_2^0+\delta'Y_2^m$.
The equations read
\begin{equation*}
 \begin{aligned}
 0&=\alpha(l+r)+\beta(l-r)+\mathrm i[\gamma+\delta(l+r)]
                         &&(l,r=\pm1),\\
 0&=\alpha's+\mathrm i(\gamma'+\delta's)&& (s=\pm1).
 \end{aligned}
\end{equation*}
At $(+,+),(-,-)$ the first equation gives $\alpha=\gamma=\delta=0$, and at $(+,-)$ it gives $\beta=0$. The two middle signs force all three primed coefficients to vanish. Both overlapping translates of a nearest-neighbor exchange are included in this computation.

\textbf{The odd diagonal part.} Only $cM_L+dT_3$ remains. For $n=L/2\ge4$ use the balanced cyclic word
\begin{equation*}
 w=+^1-^2+^{n-1}-^{n-2}.
\end{equation*}
Compare each summand $w_{i-1}w_iw_{i+1}$ with $w_i$. In a run of sign $s$ and length at least two the two endpoints each contribute a difference $-2s$, and all other sites in the run contribute zero. A singleton contributes zero because both neighbors are opposite to it. The nonsingleton runs have signs $-,+,-$. Thus $T_3(w)=M_L(w)-4(-1+1-1)=4$. In the even orbit sum the coefficient at $|w\rangle$ is a positive integer, even if the stabilizer is nontrivial. The coefficient there after applying $cM_L+dT_3$ is four times that integer times $d$. Hence $d=0$. This proves necessity.

There are six even-even directions and the field. The inverse image has dimension $7+5=12$, giving $20-12=15-7=8$. If one takes the image of the centered map instead, both dimensions drop by one and the codimension is $14-6=8$.
\end{proof}

Proposition~\ref{prop:C_parity} determines when the whole sector can be used at every sufficiently large even length. Outside the linear subspace it identifies, individual eigenvectors in that sector may still exist. The next result controls such vectors on the sequence of lengths used for the four-interface construction.

\begin{proposition}[accidental even eigenvectors]
\label{prop:C_accidental}
For Lebesgue almost every $h\in\mathcal V_{1/2}$, simultaneously for all $4\mid L,\ L\ge8$, every unit eigenvector of $H_L(h)$ lying in $\mathcal S_L^{++}$ satisfies
\begin{equation}
|\langle B\rangle|\le8,\qquad \langle A\rangle\le8 .
\label{eq:orig_5_5}
\end{equation}
In \eqref{eq:orig_5_1} its energy therefore satisfies $E/L\le 2m(v)+8(a+b)/L$.

\end{proposition}
\begin{proof}
\textit{Proof strategy.}---Via the Jordan--Wigner transformation on the half-filled sector, we exhibit a single explicit odd-parity perturbation whose kernel forces any $\mathcal S_L^{++}$ eigenstate to satisfy $|\langle B\rangle|\le 8$ and $\langle A\rangle\le 8$ through momentum-conservation selection rules. Splitting a generic density into its even-even part $g$ and odd part $u$, analytic scalar compression on generic eigenspaces of $H_L(g)$ transfers these bounds to every accidental even eigenvector at almost every $h\in\mathcal V_{1/2}$.

Fix $L$ in the indicated sequence. We first exhibit one choice of the three odd components which forces \eqref{eq:orig_5_5}, independently of the even-even component. In this proof use occupation $n_j=(1+Z_j)/2$ and fermions $c_j=(\prod_{i<j}(1-2n_i))S_j^-$. The strings give one minus sign on interchanging distinct fermionic endpoints, and the same-site relations follow from the spin matrices. There are $N=L/2$ particles, with $N$ even. The cyclic permutation of an occupied endpoint past the other $N-1$ particles has sign $-1$, canceled by the antiperiodic boundary sign. Thus antiperiodic one-particle translation induces spin translation on this sector. With $k=(2j+1)\pi/L$ modulo $2\pi$ and $c_j=L^{-1/2}\sum_k e^{\mathrm i k j}c_k$ in Fourier notation,
\begin{equation*}
 K_r=\sum_j c_j^\dagger c_{j+r}=\sum_k e^{\mathrm i r k}n_k,\qquad
 K_1=\sum_j S_j^+S_{j+1}^-,\qquad
 K_2=-\sum_j S_j^+ Z_{j+1}S_{j+2}^- .
\end{equation*}
Indeed the intermediate string for distance two is $1-2n_{j+1}=-Z_{j+1}$, and translation gives the same identities across the seam.

Take the sum of
\begin{equation*}
 (K_1-K_1^\dagger)/(2\mathrm i),\quad
 (K_2+K_2^\dagger)/2,\quad (K_2-K_2^\dagger)/(2\mathrm i).
\end{equation*}
Their parities are respectively $(-,-),(+,-),(-,+)$. Each is the periodic sum of a three-site density of the indicated parity, by averaging a representative with the corresponding signed reflections and flips. If their sum kills $\psi\in\mathcal S_L^{++}$, so does each term. In particular $K_2\psi=0$, and $\psi$ has zero eigenvalue for the first term. These operators are diagonal in momentum occupations.

A nonzero expectation of $c_a^\dagger c_b^\dagger c_c c_d$ consequently requires
\begin{equation*}
 a+b=c+d\pmod{2\pi},\quad
 e^{2\mathrm i a}+e^{2\mathrm i b}=e^{2\mathrm i c}+e^{2\mathrm i d},\quad
 \sin a+\sin b=\sin c+\sin d .
\end{equation*}
The first condition follows from translation, and the other two by taking expectations of commutators, using normality of $K_2$. The doubled phases have equal sum and product on the two sides. After reordering, either the momenta are unchanged or both shift by $\pi$ since the total momentum is fixed. In the latter case $\sin a+\sin b=0$. The option $b=a+\pi$ just permutes the pair, leaving only $b=-a$ for genuinely different pairs. There are at most $2L$ such ordered quadruples.

Using $Z_j=2n_j-1$ and $N=L/2$, for $r=1,2$ one has
\begin{equation*}
 \frac{B_r}{L}=-1+\frac4{L^2}
 \sum_{a+b=c+d\bmod 2\pi} e^{\mathrm i r(c-b)}
 c_a^\dagger c_b^\dagger c_c c_d .
\end{equation*}
Indeed $n_jn_{j+r}=c_j^\dagger c_{j+r}^\dagger c_{j+r}c_j$. The direct and exchanged terms give $N^2-K_r^\dagger K_r$ in the sum, since for $a\ne b$ their contributions are $n_an_b$ and $-e^{\mathrm i r(a-b)}n_an_b$, and for $a=b$ these expressions cancel. Each remaining expectation has modulus at most one. It follows that
\begin{equation*}
 \left|\frac{\langle B_r\rangle}{L}+
       \frac4{L^2}\langle K_r^\dagger K_r\rangle\right|\le8/L.
\end{equation*}
Positivity for $r=1$ and $K_2\psi=0$ for $r=2$ give \eqref{eq:orig_5_5}.

For the genericity argument split the \textit{density} as $g+u$ into its even-even part and its other three components, using reversal of the three sites and simultaneous flip. Translation summation intertwines these involutions with chain conjugations. Write $K(g)$ for the restriction of $H_L(g)$ to $\mathcal S_L^{++}$. For any eigenspace $D$ of $K(g)$, a vector in $D$ is a full eigenvector exactly when it belongs to $\ker(H_L(u)|_D)$, since the odd image lies in the orthogonal characters. Conversely any full eigenvector in $\mathcal S_L^{++}$ arises this way.

For almost every $g$, both $A$ and $B$ compress to scalars on every $D$. In fact, with $d=\dim\mathcal S_L^{++}$, the rank of
\begin{equation*}
 (\operatorname{tr} K(g)^{i+j})_{0\le i,j<d}
\end{equation*}
is the number of distinct eigenvalues by the Vandermonde factorization with positive multiplicities. It has its maximal value away from the zero set of a nonzero polynomial minor. Such a zero set is null by induction on the number of real coordinates and Fubini's theorem. In a neighborhood of a point of maximal rank, disjoint circles isolating the distinct eigenvalues continue to enclose just one distinct eigenvalue each, with constant multiplicity. The spectral projections $Q_D$ are analytic there by the resolvent integral, as are the eigenvalues $E_D=\operatorname{tr}(K Q_D)/\operatorname{rank}Q_D$. Differentiating $KQ_D=E_D Q_D$ gives $Q_D K' Q_D=E_D' Q_D$. Both $A$ and $B$ occur as even-even variations, using a reflection average for the nearest bond.

Fix such a $g$. For each $D$, the map $H_L(u)|_D$ is either injective for almost every $u$ by a nonzero full-column minor, or has a kernel for every $u$. In the latter case the particular perturbation above supplies a unit vector in $D$ satisfying \eqref{eq:orig_5_5}. The scalar compressions transfer the bounds to every unit vector in $D$. There are finitely many $D$. The exceptional event is measurable, since a strict violation can be written as a countable union of violations with positive closed margins, each closed by compactness of the unit sphere and the equation $H_L\psi=\langle H_L\rangle_\psi\psi$. Fubini's theorem and the countable union over $L$ prove the assertion. For $H_L=H_*+V$ with $\|V\|\le\epsilon L$, \eqref{eq:orig_5_5} gives $E/L\le\epsilon+34/L$ since $H_*=(13/4)A-B$. The bound in \eqref{eq:orig_5_1} follows from $H_L=aA-bB+\sum_i\tau_i v_c$ and $\|\sum_i\tau_i v_c\|\le 2Lm(v)$.
\end{proof}

Proposition~\ref{prop:C_parity} classifies invariance of the entire block pointwise. Proposition~\ref{prop:C_accidental} bounds each common eigenvector when one exists for a generic density. In particular $|\langle B\rangle|/L\le8/L$ is incompatible with the near-unit local correlation of the ground window at large sizes. The scalar-compression argument of Proposition~\ref{prop:C_accidental} also applies on the one-parameter lines of Lemma~\ref{lem:5_4}.

In the real family complex conjugation $\mathcal K$ preserves the chosen sector. Spin time reversal $(i\sigma^y)^{\otimes L}\mathcal K$ there coincides with $(-1)^{L/2}C\mathcal K=\mathcal K$. One can take real eigenbases, with no further complex-linear parity furnished by this antiunitary.

\subsection{A uniform local KAM normal form}
\label{app:C3}

Let $\tau_i^z=Z_i Z_{i+1}$ and write $D=N_{++}+N_{--}$ for the number of equal bonds, $N_{ss}=\sum_i P_{i,ss}$ with $P_{i,ss}=(1+sZ_i)(1+sZ_{i+1})/4$. Let $T=\#\{i:\tau_i^z\ne\tau_{i+1}^z\}$ count changes of bond type. These are diagonal operators. The classical energy above the alternating background is
\begin{equation}
K_0=aA-bB+(a+b)L=2aD+2bT.
\label{eq:orig_5_6}
\end{equation}
A nonempty finite change of an infinite alternating word has at least two equal bonds, since the relative sign must return to its initial value. At the center $K_0=6.5D+2T\ge13$ on these changes.

\begin{lemma}[uniform normal form]
\label{lem:5_1}
Put $\kappa=600,\ \beta_{\rm loc}=3\kappa=1800,\ \nu=512$. Allow complex $|a-13/4|,|b-1|<0.02$, and a centered charge-preserving perturbing density $v_c$ with $m(v_c)<e^{-100000}$. There are holomorphic bulk coefficients and interactions, independent of $L,p,q$, such that for real Hermitian data a unitary $U_L$ gives
\begin{equation}
\begin{aligned}
 U_LH_L U_L^\dagger&=\widetilde H_L+R_L,\qquad m_L=\lceil L/8\rceil ,\\
 \widetilde H_L&=e_A L+\sum_{s=\pm}(2a+d_s)N_{ss}+2bT+
                 \sum_{r<m_L}\sum_i W_{r,i},
 \end{aligned}
\label{eq:orig_5_7}
\end{equation}
where $\|R_L\|\le e^{100000} L e^{-\kappa L/4}$. Each $W_r$ kills both constant and both alternating words from either side. For $M_c(Y)=\sum_r r e^{cr}m(Y_r)$,
\begin{equation}
|e_A+a+b|+|d_+|+|d_-|+M_{1800}(W)\le e^{35000}m(v_c).
\label{eq:orig_5_8}
\end{equation}

The unitary preserves translation and charge, and in \eqref{eq:orig_5_2} also $P,C$. Put $\mathcal T_m J=\sum_{r<m,i}\tau_i J_r$. For the scaled perturbation
\begin{equation*}
 v_c=tX_{1,2}+t^3 Q^\circ,\qquad Q^\circ=Q-\tfrac18\operatorname{tr}(Q)I,
 \qquad |t|\le r_0=e^{-200000},\quad m(Q)<3
\end{equation*}
we allow complex charge-preserving $Q$ in the complement of Appendix~\ref{app:C1}. Then
\begin{equation}
\begin{aligned}
 W&=tX_{1,2}+W',&
 |e_A+a+b|+|d_+|+|d_-|+M_{1800}(W')&\le e^{36000}|t|^3,\\
 U_L V_1 U_L^\dagger&=V_1+\mathcal T_{m_L}Y+R'_L,&
 M_{600}(Y)&\le e^{36000}|t|^3,\\
 &&\|R_L\|+\|R'_L\|&\le e^{100000}L e^{-150L}.
 \end{aligned}
\label{eq:orig_5_9}
\end{equation}
The interaction $W'$ has the same four kernels on both sides. This scaling covers $\mathcal U_{1/2}^{\rm off}$ and the real family $Q=\zeta X_{1,1}$, including its closed shape interval $1\le\zeta\le2$. Estimates involving unitaries and finite-ring remainders refer to Hermitian data.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---We construct a convergent sequence of local anti-Hermitian generators that iteratively remove off-diagonal transitions out of the alternating spin-$\tfrac{1}{2}$ background. Because every finite defect of the alternating phase costs a diagonal energy proportional to its number of equal bonds, the homological equation inverts with uniform exponential locality bounds, yielding a KAM normal form.

We fix a linear convention for the initial representative. In $v_c$ replace its $X_{1,1}$ component by the same coefficient times $(X_{1,1}+X_{2,1})/2$. Its coefficient is $\operatorname{tr}(X_{1,1}v_c)/4$. The periodic sum is unchanged, and this makes the real input reflection invariant when the classical part is written as \eqref{eq:orig_5_6}. In the scaled family this operation on $Q$, followed by centering, gives norm at most $3m(Q)<10$. Leave the $X_{1,2}$ component, which already kills both alternating words on both sides, in the initial remainder at length three. Both conventions apply linearly on the full complex domain of the lemma.

\textbf{Interval estimates.} Represent interactions by anchored interval matrices of length $r\ge2$, padding shorter terms with identities. Constants per site are tracked separately. Write $\|X\|_c=\sum_r e^{cr}m(X_r)$. Products on overlapping intervals are padded to their union. For $0<h\le1$,
\begin{equation}
\begin{aligned}
 M_{c-h}(X)&\le h^{-1}\|X\|_c,\qquad
 \|[X,Y]\|_{c-h}\le4h^{-1}\|X\|_c\|Y\|_c,\\
 \frac{\|\operatorname{ad}_S^k X\|_{c-h}}{k!}
 &\le(12\|S\|_c/h)^k\|X\|_c.
 \end{aligned}
\label{eq:orig_5_10}
\end{equation}
Indeed there are $r+s-1$ overlapping placements, each commutator costs a factor two in $m$, and $u e^{-hu}\le1/(eh)$. Divide the loss into $k$ equal parts and use $k!\ge(k/e)^k$. We retain the union support throughout each nested commutator.

\textbf{Local decomposition.} For a matrix $h$ on $r$ sites let $a_\pm$ be the two alternating strings starting with $\pm$, and $h_\pm=h_{a_\pm,a_\pm}$. Subtract
\begin{equation*}
 \alpha_h I+c_h(Z_1-Z_2),\qquad
 \alpha_h=(h_++h_-)/2,\quad c_h=(h_+-h_-)/4 .
\end{equation*}
The two remaining diagonal entries vanish. The bias sums to zero exactly on every ring. For each column element $h_{y,a_\sigma}$, $y\ne a_\sigma$, let $I$ be the smallest interval of changed sites. Extend the background alternately outside the original matrix, and adjoin one unchanged protection site at \textbf{each} end of $I$. On this enlarged interval define the matrix unit $C_x$ from the alternating word to the changed word, with $x$ recording the changes and the background phase at the first change. Its output contains an equal bond at each end, hence cannot itself be an alternating input. Extract $h_{y,a_\sigma} C_x$ and independently $h_{a_\sigma,y} C_x^{\mathsf T}$. On the common interval of length $r+2$ define the remainder $\mathcal D_h$ by subtracting all these padded units from the padded bias-corrected matrix. This exact subtraction retains their compensating action on every nonalternating input. Both alternating rows and columns of $\mathcal D_h$ vanish. In particular a matrix element between opposite alternating strings causes no double action on a vacuum, because the two extensions impose different protection spins.

Sum the extracted units after reanchoring, adding coefficients with identical $x$ and orientation. Denote this interaction by $\mathcal F$. We have $h=\alpha I+\mathcal D+\mathcal F$ under translation summation, with the displayed zero-sum bias understood. Vanishing of all total vacuum excitation rows and columns is exactly $\mathcal F=0$. We use the weighted sum of absolute coefficients of the canonical units to measure $\mathcal F$, denoted $f_c$, which dominates its interaction norm. The two rows and two columns cost at most $4m(h)$ in total and lengths grow by at most two. Hence for $1800\le c\le1801$,
\begin{equation}
|\alpha|+\|\mathcal D\|_c+f_c(\mathcal F)
 \le 16e^{2c}\|h\|_c\le e^{3700}\|h\|_c.
\label{eq:orig_5_11}
\end{equation}

Explicitly, if the combined coefficients of $C_x,C_x^{\mathsf T}$ are $f_R(x),f_L(x)$ and the span of the changed sites has length $\ell(x)$, then
\begin{equation*}
 f_c(\mathcal F)=\sum_x e^{c(\ell(x)+2)}\big(|f_R(x)|+|f_L(x)|\big).
\end{equation*}
The two protection sites account for the extra length. The decomposition preserves charge and Hermiticity. To make the map equivariant, average it with the maps obtained by reflecting or flipping its input and applying the inverse operation to its output, over the four choices. The units are permuted, and every summand still represents the translation sum of the original input. In particular all its odd components are retained. Subsequent operations respect these symmetries.

\textbf{The homological equations.} Suppress the scalar and write the current interaction as $K_0+D_n+F_n$, reserving $D_n$ for a vacuum-annihilating interaction, distinct from the bond count $D$. On finite changes modulo translation, anchored at the first change with the background phase retained, use the norm
\begin{equation*}
 \|s\|_{\mathcal X_c}=\sum_x e^{c\ell(x)}|s_x|
\end{equation*}
where $\ell(x)$ is the length of the smallest changed interval. Let $\widehat D_n$ act by summing the allowed placements on the changed infinite word and reanchoring outputs. A placement must contain an equal bond, giving at most $(r-1)D(x)$ placements. The changed interval grows by at most $r$, and the vacuum row vanishes. Summing over output classes only decreases absolute sums. Since $\operatorname{Re}K_0(x)\ge6D(x)$,
\begin{equation*}
 \|\widehat D_n K_0^{-1}\|_{\mathcal X_c\to\mathcal X_c}
 \le M_c(D_n)/6.
\end{equation*}
The same estimate holds when we transpose \textbf{before} reanchoring. For the column and row amplitudes $f_R,f_L$ solve
\begin{equation}
(K_0+\widehat D_n)s_R=f_R,\qquad
 (K_0+\widehat{D_n^{\mathsf T}})s_L=-f_L.
\label{eq:orig_5_12}
\end{equation}
For $M_c(D_n)<1$ use $K_0^{-1}(I+\widehat D_n K_0^{-1})^{-1}$ and its transpose-data counterpart, expanded geometrically. Lift the solutions as $S_n=\sum_x((s_R)_x C_x+(s_L)_x C_x^{\mathsf T})$ with translates understood. Then $\|S_n\|_c\le e^{3700} f_c(F_n)$. Acting on the vacuum from the right and left gives respectively the negative column action and positive row action of $K_0+D_n$ in $[S_n,K_0+D_n]$. Thus
\begin{equation*}
 \mathcal F\big(F_n+[S_n,K_0+D_n]\big)=0.
\end{equation*}
More explicitly, the resulting column coefficients are $f_R-(K_0+\widehat D_n)s_R$, while the row coefficients are $f_L+(K_0+\widehat{D_n^{\mathsf T}})s_L$. In the former equation the term with $K_0+D_n$ acting first on an alternating input vanishes, and the latter follows by transposing the commutator. These calculations hold coefficientwise on each finite change with absolute convergence by the preceding bound. For Hermitian data uniqueness gives $s_L=-\overline{s_R}$, so $S_n^\dagger=-S_n$. For complex data the two equations are holomorphic with no conjugation of parameters.

\textbf{Quadratic iteration with a first length moment.} Put
\begin{equation*}
 \delta_n=\frac6{\pi^2(n+1)^2},\quad c_n=1800+\sum_{j\ge n}\delta_j,\quad
 b_n=c_n-\delta_n/2,\quad f_n=f_{c_n}(F_n).
\end{equation*}
At initialization \eqref{eq:orig_5_11} and the maximum length five give
\begin{equation*}
 M_{c_0}(D_0)+f_0+|\alpha_0|\le e^{9300}m(v_c),\qquad
 M_{c_0}(D_0-tX_{1,2})+f_0+|\alpha_0|\le e^{9400}|t|^3
\end{equation*}
in the general and scaled cases respectively, with $\alpha_n$ the accumulated scalar correction. Assuming $M_{c_n}(D_n)<1$, $f_n<1$, we have $\|X_n\|_{c_n}\le e^{5500}$ for $X_n=K_0+D_n+F_n$. Set
\begin{equation*}
 u_n=24 e^{3700} f_n/\delta_n,\quad
 Y_n'=F_n+(e^{\operatorname{ad}S_n}-1)X_n,\quad
 Z_n'=F_n+[S_n,K_0+D_n].
\end{equation*}
For $u_n<1/2$, \eqref{eq:orig_5_10} gives
\begin{equation*}
 \|Y_n'\|_{b_n}\le f_n+2u_n e^{5500},\qquad
 \|Y_n'-Z_n'\|_{b_n}\le u_n f_n+2u_n^2 e^{5500}.
\end{equation*}
Decompose only $Y_n'$, adding its scalar and $\mathcal D$ to the accumulated terms. Use $\mathcal F(Z_n')=0$ and spend the remaining $\delta_n/2$ on the length moment. By \eqref{eq:orig_5_11} and $\delta_n^{-1}<2(n+1)^2$, with $K=e^{21000}$,
\begin{equation}
\begin{aligned}
 f_{n+1}&\le K(n+1)^4 f_n^2,\\
 M_{c_{n+1}}(D_{n+1}-D_n)+|\alpha_{n+1}-\alpha_n|
 &\le K(n+1)^4 f_n .
 \end{aligned}
\label{eq:orig_5_13}
\end{equation}

Indeed $16K(n+2)^4 f_{n+1}\le(16K(n+1)^4 f_n)^2$. The initial scaled quantity is below $1/4$, so $\sum_n(n+1)^4 f_n\le2f_0$, $u_n<1/2$ throughout and the accumulated moment stays below one. This closes the induction with power four. All series converge normally on the complex domains stated, giving holomorphic coefficients. Since $M_{c_0}(tX_{1,2})=3e^{5403}|t|$, the limiting estimates are
\begin{equation*}
 M_{1800}(D_\infty)+|\alpha_\infty|\le e^{31000}m(v_c),\qquad
 M_{1800}(D_\infty-tX_{1,2})+|\alpha_\infty|\le e^{31000}|t|^3
\end{equation*}
in the two cases.

\textbf{Rings.} Use $\mathcal T_m$ with $m=m_L$, retaining all scalars per site. We take $m>5$, so initialization is exact on the ring. (For $m_L\le 5$, i.e. $L\le 40$, taking $U_L=I$ trivially satisfies \eqref{eq:orig_5_7} and \eqref{eq:orig_5_9} since $e^{100000}Le^{-150L}\ge e^{94000}L$ dominates $\|H_L-\widetilde H_L\|+\|\mathcal T_{m_L}Y\|$.) Use $U_L=\cdots e^{\mathcal T_m S_1}e^{\mathcal T_m S_0}$, convergent for each $L$ by summability. For $A_n(s)=e^{s\operatorname{ad}S_n}X_n,\ 0\le s\le1$, the $b_n$ norm is at most $2e^{5500}$. Two intersecting short intervals have a unique joint lift up to a common period because $r+s'-1< L/4$ for lengths $r,s'<m$. In comparing $\mathcal T_m[S_n,A_n]$ with $[\mathcal T_m S_n,\mathcal T_m A_n]$ only unions of length at least $m$ contribute. Their total operator norm is bounded by
\begin{equation*}
 2L\!\!\sum_{r+s'-1\ge m}(r+s'-1)m(S_{n,r})m(A_{n,s'})
 \le e^{10000}L e^{-1800m}\delta_n^{-1} f_n .
\end{equation*}
Integrate the differential equation for the truncated conjugation, using real-parameter unitarity to propagate this error. Redecomposition can affect the truncation only from original lengths at least $m-2$, including long inputs producing short units or scalars. Its cost is at most $32L e^{-1800(m-2)}\|Y_n'\|_{b_n}$, by the unweighted local construction. Subsequent conjugations preserve operator norm. Summing these bounds using \eqref{eq:orig_5_13} costs at most $e^{50000}L e^{-1800m}$, with $1800m\ge225L$. These norm comparisons use real parameters only. For \eqref{eq:orig_5_9} evolve the initial interaction $X_{1,1}$ through the same steps without redecomposition. Its norm grows by at most $\prod_n(1+2u_n)\le2$ and its change in the final norm is at most $4 e^{3602}\sum_n u_n$. The commutator comparison applies verbatim to this evolution. Spending one more unit of weight for the length moment gives the asserted $M_{600}$ bound, since $\sum_n u_n\le96e^{3700}f_0$.

The two extreme charge spaces on each interval have dimension one. Write $d_{s,r}$ for the eigenvalue of $D_{\infty,r}$ on the all-$s$ word and put
\begin{equation*}
 W_r=D_{\infty,r}-\sum_{s=\pm}\frac{d_{s,r}}{r-1}\sum_{i=1}^{r-1}P_{i,ss},
 \qquad d_s=\sum_r d_{s,r},\qquad e_A=-a-b+\alpha_\infty.
\end{equation*}
This preserves the alternating kernels and gives both saturated kernels. The term $tX_{1,2}$ vanishes on the extreme charges. Translation summation produces $d_s N_{ss}$, with a discarded tail of norm at most $2L e^{-1800m} M_{1800}(D_\infty)$. Together the estimates give \eqref{eq:orig_5_7}--\eqref{eq:orig_5_9}. In particular, with
\begin{equation*}
 u=2a+(d_++d_-)/2,\qquad e_F=e_A+u,
\end{equation*}
the equal-bond terms combine to $uD$ on $M_L=0$, because $N_{++}-N_{--}=M_L$. On the two saturated rings $U_L$ acts by phases. Taking $L\to\infty$ identifies $e_A+2a+d_\pm$ with the two saturated energies per site, and $e_F$ with their arithmetic mean. Thus $\partial_{J_2}e_F=1$ at fixed perturbation. For instance a term proportional to $Z_1Z_2Z_3$ contributes opposite saturated energies, which cancel in this mean. Adding a scalar to the input changes only its initial alternating average. It follows directly that $e_A^{\rm raw}=e_A+\mu(h)$, $e_F^{\rm raw}=e_F+\mu(h)$, and $u$, all relative line energies and all conjugations are unchanged.
\end{proof}

\textbf{Quadratic dependence of the alternating energy slope.} To control \eqref{eq:orig_2_11} we distinguish the off-diagonal norm from the size of the whole perturbation. Put
\begin{equation*}
 d=\operatorname{diag}(v)-\mu(h)I,\quad V_{\rm off}=v-\operatorname{diag}(v),
 \qquad \epsilon=m(V_{\rm off}),\qquad \lambda=J_2=-b.
\end{equation*}
Here $m(d)\le 2m(v)$ and $\epsilon\le m(v)$. We claim, uniformly in the diagonal part and the direction of the hopping, that
\begin{equation*}
 |\partial_{J_2}e_A-1|\le C_1\epsilon^2,\qquad C_1=200e^{200002}.
\end{equation*}

Scale only the off-diagonal part. On a ring the family is
\begin{equation*}
 H_L(\lambda,z)=D_L(\lambda)+z\sum_i\tau_i V_{\rm off},\qquad
 D_L(\lambda)=aA+\lambda B+\sum_i\tau_i d .
\end{equation*}
The trace is zero for the entire complex family. Both conjugate entries of a Hermitian hopping at the physical point are multiplied by the same $z$, so the family is holomorphic. Lemma~\ref{lem:5_1} constructs $e_A(\lambda,z)$ holomorphically for $|\lambda+1|<0.02$ and $m(d+zV_{\rm off})<e^{-100000}$, with
\begin{equation*}
 |e_A(\lambda,z)+a-\lambda|\le e^{35000}m(d+zV_{\rm off}) .
\end{equation*}
Only holomorphy of the bulk coefficients is needed. We use the general complex domain and the same linear representative as in Lemma~\ref{lem:5_1} throughout, including for \eqref{eq:orig_5_2}. The scaled line need not satisfy the inequalities on $t_1/t_2^3$ away from $z=1$.

Let $d_{\rm alt}=(d_{+-+,+-+}+d_{-+-, -+-})/2$. We first prove the two identities
\begin{equation*}
 e_A(\lambda,0)=-a+\lambda+d_{\rm alt},\qquad
 \partial_z e_A(\lambda,0)=0
 \quad (|\lambda+1|<0.02).
\end{equation*}
At $z=0$ the local decomposition in Lemma~\ref{lem:5_1} extracts the alternating diagonal average $d_{\rm alt}$, a telescoping bias, a diagonal remainder and no excitations. In the notation of \eqref{eq:orig_5_12}--\eqref{eq:orig_5_13}, at every step $F_n(\lambda,0)=S_n(\lambda,0)=0$ and $K_0+D_n(\lambda,0)$ is diagonal. This follows by induction from the linear homological equations with zero right side. The initial scalar has zero $z$-derivative because $V_{\rm off}$ has zero diagonal.

For the subsequent scalar increments, let $\alpha$ average the diagonal entries on the two alternating words of each interaction and sum these averages over lengths, as in \eqref{eq:orig_5_11}. At each step the scalar increment is $\alpha(Y'_n)$, where
\begin{equation*}
 Y'_n=F_n+(e^{\operatorname{ad} S_n}-1)(K_0+D_n+F_n).
\end{equation*}
Differentiation at zero gives
\begin{equation*}
 \partial_zY'_n(\lambda,0)=\partial_z F_n(\lambda,0)
       +[\partial_zS_n(\lambda,0),K_0+D_n(\lambda,0)] .
\end{equation*}
Every $F_n$ is a sum of matrix units between distinct words, and the commutator with a diagonal matrix has zero diagonal on each common padded support. Both terms therefore have zero $\alpha$. The representative change preserves diagonality and zero diagonal separately. The locally normal convergence in \eqref{eq:orig_5_13} permits differentiation of the scalar series, for instance by integrating its partial sums on a smaller circle. The final subtraction of the saturated terms changes only $d_\pm,W$. This proves both identities, including when the two alternating phases have the same finite-volume energy.

For $\epsilon>0$ put
\begin{equation*}
 r=e^{-100001},\qquad R=r/\epsilon>1,\qquad \rho=0.005.
\end{equation*}
For every physical $\lambda_0$ the closed bidisk $|\lambda-\lambda_0|\le\rho,\ |z|\le R$ lies strictly in the preceding domain, since
\begin{equation*}
 |\lambda+1|<0.007,\qquad
 m(d+zV_{\rm off})\le 2e^{-900000}+r<e^{-100000}.
\end{equation*}
The function
\begin{equation*}
 F(\lambda,z)=e_A(\lambda,z)+a-\lambda-d_{\rm alt}
\end{equation*}
vanishes to order at least two at $z=0$ for every $\lambda$ and satisfies
\begin{equation*}
 |F|\le e^{35000}(2e^{-900000}+r)+2e^{-900000}<1 .
\end{equation*}
Applying the maximum principle to the removable quotient $F(\lambda,z)/z^2$ on the scaling disk gives $|F(\lambda,1)|\le R^{-2}$. The Cauchy derivative formula on the other circle yields
\begin{equation*}
 \left|\partial_\lambda e_A(\lambda_0,1)-1\right|
 =\left|\frac{1}{2\pi\mathrm i}
       \oint_{|\lambda-\lambda_0|=\rho}
       \frac{F(\lambda,1)}{(\lambda-\lambda_0)^2}\,d\lambda\right|
 \le \rho^{-1}r^{-2}\epsilon^2 .
\end{equation*}
If $\epsilon=0$, the first identity at zero gives the exact derivative one. Thus $C_1=200e^{200002}$ suffices for the specified norm. $\square$

\subsection{Single interfaces, the isolated edge level and orientation splitting}
\label{app:C4}

Write $F_\sigma$ for the saturated phase of sign $\sigma=\pm1$ and $\mathrm{Alt}$ for an alternating phase. Label an interface by $j=(\sigma,\varepsilon)$, where $\varepsilon=+1$ places the saturated region on the left and $\varepsilon=-1$ on the right. In $F_+\mid\mathrm{Alt}$ the reference $g$ has minus spins at $0,2,4,\ldots$. Reflect or flip this reference and its coordinates to define the other $g_j$. In each coordinate system $x_j^\sharp$ is the word obtained by exchanging the spins corresponding to sites 0 and 1. The local operator is expressed in the same coordinates, with no symmetry assumption on $h$.

\begin{lemma}[interface energies]
\label{lem:5_2}
For every orientation take finite changes of zero relative magnetization on the line. Subtract the reference value of the diagonal counting terms in \eqref{eq:orig_5_7} and include all translates of all lengths of $W$, retaining its reference diagonal entry. On \eqref{eq:orig_5_1} the resulting operator has a simple isolated eigenvalue $\lambda_{g,j}$ near zero. In the scaled family of Lemma~\ref{lem:5_1} a second simple eigenvalue $\lambda_{\sharp,j}$ is isolated for $0<|t|\le2e^{-1000000}$. With $\Delta=4(a+b)$, both branches extend holomorphically through $t=0$ and satisfy
\begin{equation}
\begin{aligned}
 |\lambda_{g,j}+t^2/(4b)|,\quad
 |\lambda_{\sharp,j}-\Delta+t^2/(4b)|&\le e^{620000}|t|^3,\\
 \|\phi_{g,j}-g_j\|_\nu,\quad \|\phi_{\sharp,j}-x_j^\sharp\|_\nu
   &\le e^{620000}t \qquad (t>0).
 \end{aligned}
\label{eq:orig_5_14}
\end{equation}
The first bound holds on the complex $a,b,Q$ domain of Lemma~\ref{lem:5_1}. The second concerns Hilbert-normalized eigenvectors on the Hermitian slice, with positive reference coordinates, in the weighted norm below. For real $t>0$ there the distance from $\lambda_{\sharp,j}$ to the remaining spectrum of its own line operator is at least $t^2/20$, hence $t_2^2/20$ in \eqref{eq:orig_5_2}. At zero the excited cluster is infinitely degenerate.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---On the half-line joining a saturated ferromagnetic domain to the alternating background, fixed relative charge pins the $N_1=K=1$ interface excitation cluster at $\Delta=4(a+b)$ separated from the rest of the diagonal spectrum. Evaluating the second-order effective matrix splits the boundary level from the cluster continuum by $t^2/[2(a+b)]$ (equal to $2t^2/17$ at the reference $a+b=17/4$, i.e.\ $2t_2^2/17$ in $\Omega_{\rm XXZ}$), isolating it for the same-sector transition.

Use the $F_+\mid\mathrm{Alt}$ coordinates first and suppress $j$. Order the minority positions $x_n$ from the left. Neutrality gives $x_n=2(n-1)$ for all sufficiently large $n$. Thus the gaps $x_{n+1}-x_n$ form a sequence of positive integers eventually equal to 2. Conversely any such sequence fixes the positions by backward recursion from the prescribed tail, and the unchanged enumeration of the tail implies neutrality. Let $N_1$ count gaps of length 1 and $K$ count their maximal runs plus the number of gaps at least 3. Each run gives one additional constant-bond interval of minus type, and each large gap one of plus type. The original semi-infinite plus interval remains. Hence $T=1+2K$. The identity
\begin{equation*}
 N_{++}([l,r])-N_{--}([l,r])
 =\sum_{i=l}^r Z_i-(Z_l+Z_r)/2
\end{equation*}
for bonds inside the interval shows that the changes in both equal-bond counts are $N_1$. This proves the diagonal cost formula
\begin{equation}
D_{\rm cl}(x)=4aN_1+4bK,\qquad D_{\rm eff}(x)=2uN_1+4bK.
\label{eq:orig_5_15}
\end{equation}
Reflection or flip gives the same counting with minority signs interchanged as needed. Only $g$ has zero cost. This also describes the four-cut finite problem. Freeze at least two spins on either side of each cut in a pure region and keep the magnetization between successive cuts fixed. Extend each piece by its pure ends. If $M_{\rm w}$ counts all equal bonds of the wrong sign in the four pieces, the exact difference of the diagonal counting terms from the four reference pieces is
\begin{equation*}
 (4a+d_++d_-) M_{\rm w}+2b(T-4).
\end{equation*}
Equality to zero requires the reference on every piece. We will truncate infinite-interface vectors, so no assumption on an excited level at an artificial endpoint is needed.

\textbf{Weighted resolvents.} Let $\rho(x)$ be the largest absolute site coordinate where the spin differs from the reference, with $\rho(g)=0$, and use $\|v\|_\nu=\sum_x e^{\nu\rho(x)}|v_x|$. A nonzero placement of $W_r$ must contain a change of bond type. Thus at most $rT(x)$ placements act and $\rho(y)\le\rho(x)+r+2$ for a resulting word $y$. Consequently
\begin{equation}
\sum_y e^{\nu(\rho(y)-\rho(x))}|W_{yx}|
 \le e^{2\nu}M_\nu(W)T(x).
\label{eq:orig_5_16}
\end{equation}
The same unweighted estimate applies to rows on the real slice. Take the diagonal operator $D_{\rm cl}$ on the domain with extra weight $1+N_1+K$ in this sequence space. Write $\mathcal H_{\rm int}=D_{\rm cl}+V$ where $V=(2u-4a)N_1+W$. On $|z|=1/5$,
\begin{equation*}
 \sup_x\frac{1+N_1+K+T}{|z-D_{\rm cl}(x)|}<200 .
\end{equation*}
The same estimate holds on $|z-4(a+b)|=1/5$. Indeed the excited cluster requires $N_1=K=1$. At $N_1=0$ the closest integer multiples have $K=4,5$, with separation before subtracting the radius at least $4(0.25-4\cdot0.02)=0.68$. For $N_1=1,K>1$ the difference is $4b(K-1)$, and $N_1\ge2$ makes the real part larger by at least $4\operatorname{Re}a$. For large counts the real part grows at least as $3.92(N_1+K)$. These inequalities give the stated ratio directly.

By \eqref{eq:orig_5_8}, \eqref{eq:orig_5_16} the norm of $V(z-D_{\rm cl})^{-1}$ is at most $e^{37000}m(v_c)$. By \eqref{eq:orig_5_9} in the scaled family it is at most $e^{40000}|t|$ on the complex disk $|t|\le r_0=e^{-200000}$. Explicitly,
\begin{equation*}
 (z-\mathcal H_{\rm int})^{-1}=(z-D_{\rm cl})^{-1}
  \sum_{n\ge0}\big[V(z-D_{\rm cl})^{-1}\big]^n .
\end{equation*}
The outer diagonal inverse maps into the common domain with its graph norm by the same ratio estimate.

These conclusions also hold in ordinary $\ell^2$ on the domain $(1+N_1+K)v\in\ell^2$. Indeed the column sums of $V(z-D_{\rm cl})^{-1}$ have the preceding unweighted bound. For a row $y$, at length $r$ at most $rT(y)$ intervals contribute since the pure rows vanish. At an input $x$ linked by that interval, $T(y)\le T(x)+r+2$, since only triples meeting it can change. Hence the absolute row sum for $W(z-D_{\rm cl})^{-1}$ is at most
\begin{equation*}
 200\sum_r r(r+3)m(W_r)\le 200 M_\nu(W).
\end{equation*}
The extra diagonal term is bounded directly by the ratio estimate. The norm on $\ell^2$ is at most the geometric mean of the row and column bounds, by applying Cauchy--Schwarz in each row and summing. This proves the same small bounds in both spaces. Finite sequences are dense in the diagonal graph norm by truncation. On the real slice $\mathcal H_{\rm int}$ is symmetric there and on its domain by the relative bound, and is self-adjoint since both $z=\pm i/5$ are in its resolvent. Indeed for any $v$ in the adjoint domain solve $(\mathcal H_{\rm int}-z)u=(\mathcal H_{\rm int}^\dagger-z)v$. The difference $v-u$ is orthogonal to the range of $\mathcal H_{\rm int}-\bar z$, so vanishes. The convergent inverses and all subsequent projection and transport series agree on the weighted space under its continuous inclusion in $\ell^2$. In particular the isolation proved below is also isolation in Hilbert space.

For either circle write $P_0$ for the unperturbed coordinate projection. With the dependence on the perturbation indicated by $t$, put
\begin{equation*}
 P(t)=\frac1{2\pi i}\oint(z-\mathcal H_{\rm int})^{-1}dz .
\end{equation*}
The resolvent identity expresses the product of two resolvents as their difference divided by the difference of the spectral parameters. Integrating on two slightly nested circles gives $P^2=P$, with disjoint circles giving zero product. Multiplying by $\mathcal H_{\rm int}$ gives the same integral with numerator $z$, and $P$ commutes with $\mathcal H_{\rm int}$ on its domain. The complementary part has an inverse for $w-\mathcal H_{\rm int}$ inside the circle, obtained by integrating $(z-\mathcal H_{\rm int})^{-1}/(z-w)$ there and restricting to the complement. Projections within distance less than one have isomorphic ranges here, since $PP_0+(1-P)(1-P_0)$ differs from the identity by $(P-P_0)(2P_0-1)$ with $P_0$ a coordinate projection. At zero the ground projection has rank one. Applying the perturbed projection to $g$ and dividing by its $g$-coordinate gives the claimed analytic vector and scalar, with
\begin{equation}
|\lambda_g|+\|\phi_g-g\|_\nu\le e^{39000}m(v_c).
\label{eq:orig_5_17}
\end{equation}
For Hermitian data the eigenvalue is real by self-adjointness, and we may use Hilbert-normalized vectors with positive reference coefficient, at cost at most a factor three in vector estimates. All sums for their inner products with $\mathcal H_{\rm int}$ converge absolutely by the domain bound.

\textbf{Excited cluster in the scaled family.} The states at $\Delta=4(a+b)$ have gap words $2^{n-1}1\,2^\infty,\ n\ge1$, denoted $|n\rangle_\sharp$. Their first $n$ positions move one step right from $g$. In particular $|1\rangle_\sharp=X_{0,1}|g\rangle$. To order two the only perturbation is $tV_2$, by Lemma~\ref{lem:5_1}. It preserves odd-sublattice occupation, equal to $n$ on these states, and has zero diagonal. Thus $P_0 V_2 P_0=0$, and the second-order matrix is diagonal.

To obtain a uniform remainder on this infinite cluster, solve Kato's transport equation
\begin{equation*}
 \dot{\mathcal U}=[\dot P,P]\mathcal U,\qquad \mathcal U(0)=I .
\end{equation*}
On $|t|\le r_0$ the resolvent expansion gives $\|P(t)-P_0\|\le e^{41000}|t|$ in both spaces. Cauchy's estimate on this disk gives $\|P'(t)\|\le4e^{41000}$ on $|t|\le r_0/2$. Iterating the integral equation along a radius bounds the series by the exponential of the integrated coefficient norm, by the ordered simplex volumes. The same argument for the inverse gives $\|\mathcal U^{\pm1}\|\le2$ and $\|\mathcal U-I\|\le e^{42000}|t|$. The transport is unitary in Hilbert space for Hermitian data because its generator is skew-adjoint. Differentiating $P^2=P$ yields $P\dot P P=0$ and $[[\dot P,P],P]=\dot P$. Thus $P\mathcal U=\mathcal U P_0$. On $P_0$ the transported operator
\begin{equation*}
 K(t)=P_0\mathcal U^{-1}\mathcal H_{\rm int} P(t)\mathcal U P_0
\end{equation*}
has norm below $10^4$, by the contour bound for $\mathcal H_{\rm int} P$. Its series is
\begin{equation}
\begin{aligned}
 K(t)&=\Delta I+t^2 K_2+t^3 K_3(t),\qquad \|K_3(t)\|_\nu\le e^{610000},\\
 K_2&=P_0 V_2(1-P_0)(\Delta-D_{\rm cl})^{-1}_{\perp}(1-P_0)V_2P_0
 \end{aligned}
\label{eq:orig_5_18}
\end{equation}
on $|t|\le r_0/4$, since the Cauchy tail after division by $t^3$ is bounded by $2\cdot10^4(2/r_0)^3$ in both spaces. To see the coefficient, expand $\mathcal H_{\rm int}\mathcal U P_0=\mathcal U P_0 K$. The first-order term within the cluster is zero and the external component of $\dot{\mathcal U}(0)P_0$ is $(\Delta-D_{\rm cl})^{-1}_\perp(1-P_0)V_2P_0$. Projecting the next order gives \eqref{eq:orig_5_18}. The same argument applies to the ground circle with $\Delta=0$.

The ground word permits only the exchange $0\to-2$, of cost $4b$. At $n=1$ the positions start $1,2,4,\ldots$, and the three moves, new gap prefixes and costs relative to the excited word are
\begin{equation*}
 \begin{array}{c|c|r}
 1\to-1&3,2,\ldots&-4a\\
 1\to3&1,1,2,\ldots&4a\\
 2\to0&1,3,2,\ldots&4b
 \end{array}
\end{equation*}
by \eqref{eq:orig_5_15}. At $n\ge2$ the leftmost particle moves two steps left, changing a 2 to a 4, or either particle of the adjacent pair jumps across the other. These last moves replace the local $2,1,2$ by $3,1,1$ or $1,1,3$. The costs are $4b,4(a+b),4(a+b)$. These lists exhaust the $T=3$ unlike distance-two pairs. Hence the coefficients of $t^2$ are
\begin{equation}
v^\sharp_{\rm edge}=-\frac1{4b},\quad
 v^\sharp_{\rm bulk}=-\frac1{4b}-\frac1{2(a+b)},\quad
 v^\sharp_{\rm edge}-v^\sharp_{\rm bulk}=\frac1{2(a+b)}.
\label{eq:orig_5_19}
\end{equation}

In particular the ground and edge coefficients coincide. Put $G=1/[2(a+b)]$, so that the second-order edge separation is $Gt^2$, equal to $2t^2/17$ at the center. The quotient $(K-\Delta I)/t^2$ has a removable singularity. On the circle of radius $1/25$ about the edge coefficient the unperturbed inverse has norm at most 25 since $|G|>0.116$. For $|t|\le2e^{-1000000}$, $25e^{610000}|t|<1/4$, so the new projection differs from the old one by at most $50e^{610000}|t|$ and has rank one. The geometric inverse also excludes spectrum outside the two disks of radius $2e^{610000}|t|$ about the two coefficients. The real gap within the cluster is at least $t^2(G-4e^{610000}t)>t^2/20$. The spectrum outside the original circle is farther away.

Apply the new projection to $|1\rangle_\sharp$, of initial weighted norm $e^{512}$, and transport by $\mathcal U$. On the ground circle project $g$ directly. Taking the ratio of a reference coordinate of the image under the operator to the same coordinate of the vector gives the holomorphic eigenvalue before Hilbert normalization. On the Hermitian slice the change in Hilbert norm is at most the unnormalized vector error. These estimates, including the initial weight and phase normalization, give \eqref{eq:orig_5_14}. Distinct line eigenvalues give orthogonal Hilbert eigenvectors. In each of the other three coordinates the counting and the $V_2$ moves are identical, and the conjugated higher-order terms satisfy exactly the same norm and kernel bounds. This proves the lemma for all four orientations.
\end{proof}

\textbf{Dependence on the original density.} Write $\omega_j=\lambda_{\sharp,j}-\lambda_{g,j}$. For $h=h_0+w$ as in Appendix~\ref{app:C1},
\begin{equation*}
 |\omega_j(h)-\omega_j(h_0)|\le e^{621000} m(w).
\end{equation*}
Indeed \eqref{eq:orig_5_14} gives $\omega_j=4(a+b)+t^3 F_j(a,b,t,Q)$ with $|F_j|\le2e^{620000}$, holomorphic also for complex $m(Q)<3$. Along $h_0+s w$, $0\le s\le1$, we have $t<1.01e^{-1000000}$, $m(Q)<17/8$, and
\begin{equation*}
 |a'|,|b'|,|t'|\le m(w),\qquad
 t^3m(Q')\le(4+3t^2m(Q))m(w)\le5m(w).
\end{equation*}
Use Cauchy's estimate in $a,b,t,Q$ at radii $0.005,0.005,e^{-1000000}/2,1/2$, respectively, taking any unit direction in the last variable. The chain rule bounds the derivative by
\begin{equation*}
 \left[8+2e^{620000}\{3t^2+t^3(400+2e^{1000000})+10\}\right]m(w).
\end{equation*}
Integration gives the claim. The same reasoning applies to each branch and to the bulk coefficients in \eqref{eq:orig_5_9}. Reflection and spin flip in \eqref{eq:orig_5_2} give equal frequencies there, so any two frequencies at $h_0+w$ differ by at most $2e^{621000}m(w)$, independently of the volume.

\textbf{Generic splitting of the four frequencies.} We now show that on $\mathcal U_{1/2}^{\rm off}$ these frequencies are pairwise distinct almost everywhere. The transition estimate \eqref{eq:orig_5_4} will use only the isolation for each individual orientation.

First take
\begin{equation*}
 Q=\zeta X_{1,1}+z Z_1Z_2Z_3,\qquad 1<\zeta<2,\qquad |z|<1/100
\end{equation*}
with real $z$. At third order the new diagonal term contributes its difference between the unperturbed edge and ground words. In fact its linearization creates no vacuum excitation and hence no generator. The subtracted bias telescopes in a difference of finite changes. For the nearest-neighbor exchange the first-order diagonal vanishes, including the commutator with the classical diagonal arising from conjugation. Pure $V_2$ gives no cubic contribution either. Conjugation by the parity of the change in $\sum_i\lfloor i/2\rfloor n_i$ from the reference, where $n_i$ is minority occupation, reverses every distance-two hop. For the pure distance-two perturbation the normal form has no generators, so this makes both distinguished branches even in $t$. After division by $t^2$ the first correction to the simple edge eigenvalue is its diagonal matrix element. Exchanging 0 and 1 in $F_+\mid\mathrm{Alt}$ changes just the triple products starting at $-2,1$, both from $-1$ to $+1$. Reflection preserves the difference, and flip reverses it. Thus
\begin{equation}
 \omega_{\sigma,\varepsilon}=4(a+b)+4\sigma z t^3+O(t^4).
 \label{eq:orig_5_19a}
\end{equation}
Cancellation of the two saturated bulk contributions is compatible with this local splitting.

To separate the two ends of equal sign take the real shape
\begin{equation*}
 Q=\zeta X_{1,1}+\eta(Z_1X_{2,1}-X_{1,1}Z_3),\qquad
 1<\zeta<2,\qquad 0<|\eta|<1/300.
\end{equation*}
The second summand translates to $\eta J$ with
\begin{equation*}
 J=\sum_i(Z_{i-1}-Z_{i+2})X_{i,1}.
\end{equation*}
Both reflection and spin flip reverse $J$. Work in the $F_+\mid\mathrm{Alt}$ coordinates, write $F=\zeta V_1+\eta J$, and temporarily replace $t^3F$ by $\ell F$ with $t,\ell$ independent. The scaled initial bound in Lemma~\ref{lem:5_1} holds with $e^{9400}|\ell|$ in place of $e^{9400}|t|^3$, so the construction converges for $|t|,|\ell|\le e^{-200000}$. Both original circle projections are analytic. Transport on the radial paths $s\mapsto(st,s\ell)$ gives an analytic compressed operator in both variables by the convergent integral series. On setting $\ell=t^3$, the spectrum on each transported range is independent of the choice of path.

We derive the mixed coefficient using only well-defined matrix elements, since the bare $V_1$ can act arbitrarily far into the alternating region. Put $D_c=D_{\rm cl}$, $V=V_2$, and for $E_0=0$ or $\Delta$ let
\begin{equation*}
 R_0=(1-P_0)(E_0-D_c)^{-1}_{\perp}(1-P_0).
\end{equation*}
At $\ell=0$ the conjugation is the identity. Write the generator of its first variation in $\ell$ as $S^{[0]}+tS^{[1]}+\cdots$. Each coefficient has finite range. Indeed \eqref{eq:orig_5_13} makes all subsequent generators $O(\ell^2)$, and each fixed power of $t$ in the first geometric inverse uses finitely many distance-two actions.

Conjugation by the parity of the relative number of minority spins on the odd sublattice preserves $D_c,V$ and reverses $F$. It multiplies each charge-preserving matrix unit by the sign of the change in odd-sublattice occupation. Translation through one site uses the change on the even sublattice, which has the same parity by charge conservation. Protection sites do not affect the sign. The vacuum decomposition, transposed equations and commutators are therefore equivariant. All terms linear in $\ell$ are odd, including those after radial transport. Their diagonal entries, scalar parts and saturated corrections vanish. Decomposition and reanchoring leave total off-diagonal matrix elements between finite changes unchanged.

The coefficients of $\ell,t\ell$ in the line operator are consequently, entry by entry,
\begin{equation*}
 A_0=F+[S^{[0]},D_c],\qquad
 A_1=[S^{[0]},V]+[S^{[1]},D_c].
\end{equation*}
Here $F,S^{[0]},S^{[1]}$ individually denote only matrix elements between finite changes. Diagonal differences are given by \eqref{eq:orig_5_15}, and products with $V$ use finitely many intermediate words in each specified row or column since $V$ annihilates pure regions. The first derivatives of transport compressed to $P_0$ vanish and the external derivatives are $R_0VP_0,R_0A_0P_0$. Expanding the intertwining equation as in \eqref{eq:orig_5_18} gives the two compressed coefficients
\begin{equation}
 \begin{aligned}
 P_0 A_0P_0&=P_0FP_0,\\
 P_0(A_1+V R_0 A_0+A_0 R_0 V)P_0
   &=P_0(V R_0 F+F R_0 V)P_0 .
 \end{aligned}
 \label{eq:orig_5_19b}
\end{equation}
Indeed $P_0[S^{[1]},D_c]P_0=0$ and $P_0VP_0=0$. The commutators in the two resolvent terms yield $P_0V(1-P_0)S^{[0]}P_0$ and $-P_0S^{[0]}(1-P_0)VP_0$, canceling the direct commutator. This calculation requires no bounded infinite-line operator for $F$ alone.

The pure $t$ compression is diagonal by odd-sublattice occupation conservation. Within the excited cluster one adjacent exchange can connect only $n,n+1$, since the two words must differ by moving just one particle. The two outside spins of this exchange are both minus, so the $J$ entry vanishes. Thus $P_0 F P_0$ is the half-line matrix with nearest-neighbor entries $\zeta$ and all other entries zero. Consider the coefficient of $J$ in the $1\to2$ entry of the second line of \eqref{eq:orig_5_19b}. The initial minority positions are $1,2,4,6,\ldots$ and the final ones $1,3,4,6,\ldots$. The two swaps must share an intermediate site, since only sites 2 and 3 change. The distances one and two allow only site 1 or 4. The two paths are
\begin{equation*}
 \begin{array}{c|c|r|r}
 \text{first move}&\text{second move}&J\text{ factor}&
                   \Delta-D_c(\text{intermediate word})\\ \hline
 4\to3&2\to4&-2&-4(a+b)\\
 1\to3&2\to1& 2&-4a
 \end{array}
\end{equation*}
and the resulting mixed entry is
\begin{equation*}
 \kappa_J=\frac1{2(a+b)}-\frac1{2a}=-\frac{bG}{a}.
\end{equation*}

Set $\ell=t^3$ and write the transported excited compression after subtraction of $\Delta I$ and division by $t^2$ as
\begin{equation*}
 D_2+tL_1+t^2L_2+t^3L_3+\cdots ,
\end{equation*}
where $D_2$ has the entries in \eqref{eq:orig_5_19}. Write $|n\rangle=|n\rangle_\sharp$. The matrix $L_1$ is independent of $\eta$ and the component of $L_1|1\rangle$ outside the edge is $\zeta|2\rangle$. The $\eta$-dependent part of $L_2$ comes from the second line of \eqref{eq:orig_5_19b}. The $11$ entry of $L_3$ is independent of $\eta$, since the only possible contribution involving it is $t^2\ell$, odd under the sublattice parity. Put $R_e=(I-|1\rangle\langle1|)/G$. With edge coordinate fixed at one, the first two external eigenvector coefficients obtained by comparing successive powers are
\begin{equation*}
 R_e L_1|1\rangle,\qquad
 R_e\big[L_2+(L_1-(L_1)_{11}I)R_eL_1\big]|1\rangle .
\end{equation*}
The second eigenvalue coefficient is independent of $\eta$ since the mixed matrix has zero diagonal. In the third coefficient the entire $\eta$-dependent part therefore comes from
\begin{equation*}
 (L_1R_eL_2+L_2R_eL_1)_{11}\big|_{\text{linear in }\eta}
 =2\zeta\eta\kappa_J/G=-2\zeta\eta b/a .
\end{equation*}
The ground branch has no $\eta$-dependent term through order five since the diagonal terms linear in $\ell$ vanish and $\ell^2=t^6$. Reflection and flip each change the sign of $\eta$, so
\begin{equation}
 \omega_{\sigma,+}-\omega_{\sigma,-}
    =-4\sigma\zeta\eta (b/a)t^5+O(t^6).
 \label{eq:orig_5_19c}
\end{equation}
For generic splitting it suffices to show that the frequency differences are nonzero as analytic functions. For example, at the specified shapes \eqref{eq:orig_5_14} bounds each frequency by 20 on $|t|=e^{-1000000}$. Inside half this radius, the tails in \eqref{eq:orig_5_19a} and \eqref{eq:orig_5_19c} from orders $k=4,6$, respectively, are bounded by $80(e^{1000000}|t|)^k$ by Cauchy's formula.

Equation~\eqref{eq:orig_5_19a} separates each opposite-sign pair as analytic functions, and \eqref{eq:orig_5_19c} separates each same-sign pair. Each difference is real analytic and nontrivial on the connected open set $\mathcal U_{1/2}^{\rm off}$. Its zero set has measure zero. Indeed a point where all derivatives vanished would imply identical vanishing by analyticity and connectedness. Classify the remaining zeros by a first nonzero derivative of minimal order and its multi-index. Locally each class lies in the regular zero hypersurface of a derivative of one lower order. The implicit function theorem and a countable cover give the assertion. Special parameters can retain symmetries combining complex conjugation with spatial operations. Breaking a unitary symmetry alone need not split the frequencies. The argument below applies both to split and to coincident frequencies.

\subsection{Four interfaces on a ring}
\label{app:C5}

\begin{lemma}[simultaneous quasimodes]
\label{lem:5_3}
Write
\begin{equation}
w=w_{p,q}=+^{2p}(-+)^q-^{2p}(+-)^q,\qquad p+q=L/4,\qquad
 1/8\le f=4p/L\le63/64 .
\label{eq:orig_5_20}
\end{equation}
For all sufficiently large multiples $L$ of four, simultaneously for every such $p$, there is a normalized sector quasimode $\Phi_g$ on \eqref{eq:orig_5_1}. In $\mathcal U_{1/2}^{\rm off}$ there is also one $\Phi_{\sharp,j}$ for each prescribed orientation. In the separate $++$ assertion on \eqref{eq:orig_5_2} there is a common projected excitation $\Phi_\sharp$. The residuals are at most $e^{-1.5L}$ and the centers are
\begin{equation}
\begin{aligned}
 E_g&=e_A L+(4p-2)u+8b+\sum_{j=1}^4\lambda_{g,j},\\
 E_{\sharp,j}&=E_g+\omega_j,\qquad \omega_j=\lambda_{\sharp,j}-\lambda_{g,j}.
 \end{aligned}
\label{eq:orig_5_21}
\end{equation}
We enumerate the four orientations by $1,\ldots,4$ and drop $j$ for the common frequency in \eqref{eq:orig_5_2}. The respective matrix elements satisfy
\begin{equation*}
 \begin{aligned}
 |\langle\Phi_{\sharp,j}|V_1|\Phi_g\rangle|&\ge3/4,&
 |\langle\Phi_{\sharp,j}|X_{i,1}|\Phi_g\rangle|&\ge3/(4L)
                       &&\text{in }\mathcal S_L,\\
 |\langle\Phi_\sharp|V_1|\Phi_g\rangle|&\ge1,&
 |\langle\Phi_\sharp|X_{i,1}|\Phi_g\rangle|&\ge1/L
                       &&\text{in }\mathcal S_L^{++}.
 \end{aligned}
\end{equation*}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Cutting the four-domain word $w_{p,q}$ at the midpoints of its macroscopic ferromagnetic and alternating runs, we truncate the four exponentially localized half-line eigenvectors of Lemma~\ref{lem:5_2} and tensor them together. Exponential decay of the normal-form remainder controls cut-crossing residuals to $e^{-1.5L}$, while separation of translates (via symmetric difference of $++$ intervals, alternating parity, and piece magnetizations) prevents cancellation of the $O(1/L)$ nearest-neighbor exchange amplitude under symmetry projection.

The four magnetizations are $2p,0,-2p,0$. Reading the symbols in reverse order gives
\begin{equation*}
 Pw=(-+)^q-^{2p}(+-)^q+^{2p}=\mathsf T^{2p}w,\qquad Cw=\mathsf T^{L/2}w.
\end{equation*}
The $++$ bonds form one proper nonempty interval, so no nonidentity translation fixes the word. If $\Pi$ is either sector projection, then exactly
\begin{equation*}
 \Pi w=L^{-1}\sum_{j=0}^{L-1}\mathsf T^j w,\quad
 \|\Pi w\|=L^{-1/2},\quad N_{++}=N_{--}=2p-1,\quad T=4 .
\end{equation*}
In particular $A(w)=8p-4-L,\ B(w)=L-8$ and
\begin{equation}
H_*(w)=-17L/4+26p-5.
\label{eq:orig_5_22}
\end{equation}
The four runs of bond types alternate in lengths $2p-1,2q+1,2p-1,2q+1$. Place cuts at their central bonds and freeze the two nearest sites on either side. The distance from an interface origin to a cut is at least $d-2$, $d=\min(p,q)\ge L/256$.

Take the corresponding line eigenvector on each piece, restrict it to $\rho\le d-8$, and normalize. The retained configurations have the prescribed piece magnetizations and agree with the pure ends. Denote the product of four ground factors by $\psi_g$. Replacing just the factor at $j$ by its excited vector gives $\psi_{\sharp,j}$. The equal-bond and $T$ increments add exactly by \eqref{eq:orig_5_15}. The reference counts above and the relative line eigenvalues therefore give \eqref{eq:orig_5_21}.

\textbf{Residual before projection.} In the scaled family put $\varepsilon_0=e^{620000}t$. In the general ground construction use $3e^{39000}m(v_c)$ in its place. By \eqref{eq:orig_5_14} and \eqref{eq:orig_5_17} each normalized line vector has weighted norm at most $e^{513}$, and its unweighted $\ell^1$ tail outside any radius $k\ge1$ is at most $\varepsilon_0e^{-512k}$, since the bare words differ from the reference only within radius one. A normalized truncation has weighted norm at most $2e^{513}$. Counting bonds gives
\begin{equation*}
 1+N_1+K+T\le20(1+\rho).
\end{equation*}
By \eqref{eq:orig_5_15}--\eqref{eq:orig_5_16} the absolute column sum of the line operator plus the modulus of its eigenvalue is at most $10^4(1+\rho)$. Thus applying the line equation to one truncated factor costs at most
\begin{equation*}
 10^5(1+d)e^{513}e^{-512(d-8)}
\end{equation*}
in residual norm, by monotonicity of $(1+x)e^{-512x}$ for $x\ge0$.

Project the line equations onto the retained outputs. A term of length $r$ that acts on a retained input and produces a discarded output, touches a frozen end or crosses a cut must satisfy
\begin{equation*}
 \rho+r+2\ge d-8
\end{equation*}
on some incident piece. For a discarded output use the growth bound preceding \eqref{eq:orig_5_16}. In the other cases a nonzero term encounters a current change of bond type within $\rho+2$ of a piece origin, at least $d-2$ from its nearest cut before allowing for this displacement. This also covers terms spanning several pieces. There are at most $L$ starting positions per ring length and $rT\le20r(1+d)$ on the line. Bound the indicator of the displayed inequality by $e^{-512(d-10)}e^{512(\rho+r)}$ and sum absolute input coefficients and column norms. The total cost is at most
\begin{equation*}
 10^4L(2e^{513})^4 e^{-512(d-10)} M_{512}(W).
\end{equation*}
Omitting line lengths $r\ge m_L$ costs at most
$10^4 L(2e^{513})^4e^{-1800m_L}M_{1800}(W)$.
There are no boundary constants from $W$, since it kills pure strings. The full unprojected residual for $\widetilde H_L$ is bounded by
\begin{equation*}
 e^{20000}L(e^{-512d}+e^{-1800m_L}).
\end{equation*}

\textbf{Separation of translates.} For the projection norms and matrix elements only, shrink the four cutoff radii to $h_{\rm cut}=\lfloor d/100\rfloor$. Write $\psi_\alpha^0$ for these shorter products. Removal of the tails and renormalization change each product in Hilbert norm by at most $32\varepsilon_0 e^{-512h_{\rm cut}}$. Consider any two shorter products, with relative translation $k$, $|k|\le L/2$. A nonzero matrix element of an interval operator of length at most $h_{\rm cut}$, including the identity, requires two supporting words agreeing outside its interval. The symmetric difference of the $++$ bond intervals of the two bare translates of $w$ then satisfies
\begin{equation*}
 2\min(|k|,2p-1,L-2p+1)\le8(2h_{\rm cut}+4)+h_{\rm cut}+2.
\end{equation*}
The left side is the exact difference obtained by sliding an interval on a circle. The right side counts the bonds touched by eight change neighborhoods and the operator. Thus $|k|\le12h_{\rm cut}$ for large $L$. For odd $k$ the alternating regions have opposite spins on an overlapping interval longer than $h_{\rm cut}$ away from the change neighborhoods. For nonzero even $k$, use the original four cuts for both words. Each shifted modification stays in its corresponding piece and has zero relative magnetization there. Sliding changes the reference magnetization of each piece by $\pm k$, since the saturated end contributes a strip of magnetization $\pm k$ with the appropriate orientation and the even alternating strip contributes zero. An interval of length $h_{\rm cut}$ meets at most two pieces. This excludes every nonzero shift.

The four bare excited translation orbits are therefore distinct and each has size $L$, since at zero shift the changed sites are different. Write $\Pi_{\mathsf T}=L^{-1}\sum_k\mathsf T^k$ on zero magnetization. The shorter products satisfy $\|\Pi_{\mathsf T}\psi_\alpha^0\|=1/\sqrt L$ exactly. The original products have projected norm at least $1/(2\sqrt L)$. For different excited positions even the zero-shift overlap is bounded by the removed tails, by exact orthogonality of the ground and excited line factors.

In \eqref{eq:orig_5_2} the stabilizer of $w$ in the dihedral group times flip has order four, since the entire orbit has size $L$. Reflection about the plus run exchanges its ends, and half translation followed by flip exchanges the two saturated runs. The symmetric cuts, the equivariance of Lemma~\ref{lem:5_1} and the positive reference phases of the line factors imply, for both cutoffs,
\begin{equation*}
 \Pi_{++}\psi_g=\Pi_{\mathsf T}\psi_g,\qquad
 \Pi_{++}\psi_{\sharp,1}=\tfrac14\sum_{j=1}^4\Pi_{\mathsf T}\psi_{\sharp,j}.
\end{equation*}
Here $\Pi_{++}$ denotes the full sector projection. For the shorter products the four summands have squared norms $1/L$ and pairwise inner products $O(\varepsilon_0 e^{-512h_{\rm cut}}/L)$, by translation separation and the zero-shift overlap estimate. Thus the projected excitation has norm $(1+O(\varepsilon_0e^{-512h_{\rm cut}}))/(2\sqrt L)$. In either sector the original projected norms are at least $1/(3\sqrt L)$ for large $L$. With $\Pi$ the appropriate projection define
\begin{equation*}
 \Phi_\alpha=U_L^\dagger\,\Pi\psi_\alpha/\|\Pi\psi_\alpha\|.
\end{equation*}
The effective Hamiltonian commutes with the indicated projection. The unprojected residual bound, \eqref{eq:orig_5_7}, \eqref{eq:orig_5_9} and $512d\ge2L$ bound the normalized residual by
\begin{equation*}
 3 e^{20000}L^{3/2}(e^{-2L}+e^{-225L})+e^{100000}L e^{-150L}
 \le e^{-1.5L}\qquad (L\ge L_0).
\end{equation*}

\textbf{The transition after projection.} Let $O=U_L V_1 U_L^\dagger$ and retain lengths at most $h_{\rm cut}$ of $V_1+\mathcal T_{m_L}Y$ as $O_{\rm short}$. By \eqref{eq:orig_5_9},
\begin{equation*}
 \|O-O_{\rm short}\|\le e^{100000}L e^{-150L}
                       +L e^{-600h_{\rm cut}}M_{600}(Y).
\end{equation*}
For $\Pi_{\mathsf T}$ the change of the normalized projection under the shorter cutoff is at most $128\sqrt L\,\varepsilon_0e^{-512h_{\rm cut}}$ by the lower norm bound and the triangle inequality. The $++$ estimate holds with $192$ in place of $128$. Since $\|O\|\le L$, these replacements together cost at most $e^{-L/100}$ for $L\ge L_0$. Indeed $512h_{\rm cut}\ge L/50-512$, and $e^{100000}L^2 e^{-L/50}\le e^{-L/100}$ there. For the shorter normalized translation projections only zero relative shift contributes. Translation invariance then makes their matrix element exactly
$\langle\psi_{\sharp,j}^0|O_{\rm short}|\psi_g^0\rangle$.
The corresponding bare $V_1$ entry is one, since exactly one adjacent exchange produces that specified excitation.

For a term $O_I$ of length $r\le h_{\rm cut}$, let $s$ be the ring distance from its support to the selected origin. At $s<4$ the deviation from the bare entry is at most $40\varepsilon_0m(O_I)$ by summing the norm errors of the eight normalized factors. For $s\ge4$ truncate the two factors in the selected piece further to radius $k=\min(h_{\rm cut},\lfloor s/2\rfloor)$. The operator is the identity on the variable spins of this inner region. Outside it the selected piece has the same fixed background in both factors, so the inner overlap factors out even if the operator meets those fixed spins. Orthogonality on the line and the two tail estimates bound the original matrix element by
\begin{equation*}
 20\varepsilon_0 m(O_I)
   \big(e^{-512\lfloor s/2\rfloor}+e^{-512h_{\rm cut}}\big).
\end{equation*}
The bare element is zero there. At most $r+8$ placements are near, and at most two occur at each positive distance. Sum first over placements and then over $V_1$ and the lengths of $Y$, bounding a near bare $Y_r$ entry by $m(Y_r)$. For one translation-projected orientation the absolute deviation from one is at most
\begin{equation*}
 10^4\big(\varepsilon_0+M_{600}(Y)\big)(1+L e^{-512h_{\rm cut}})+e^{-L/100}<1/4 .
\end{equation*}
This avoids multiplying a fixed vector error by the extensive exchange norm. In \eqref{eq:orig_5_2} the four translation-projected contributions have identical phases and values by the stabilizer action. The normalized $++$ sum therefore gives twice the single contribution up to an exponentially small error, with bare entry $4L/\sqrt{4L^2}=2$. This gives both asserted bounds for $V_1$. Zero momentum divides these entries by $L$ for every $X_{i,1}$.
\end{proof}

\textbf{Energy matching.} Write $E_g=L(e_A+fu)+\xi$ where
$\xi=-2u+8b+\sum_j\lambda_{g,j}$.
By \eqref{eq:orig_5_8}, \eqref{eq:orig_5_14} and \eqref{eq:orig_5_17}, $|\xi|<6$ and $|e_A+a+b|,|u-2a|<10^{-10}$ in the respective domains. Thus
\begin{equation}
f(e)=\frac{e-e_A}{u}\in(0.33,0.82),\qquad
 p_L(e)=\operatorname{round}\big(Lf(e)/4\big),\qquad
 |E_g-Le|\le2u+6<19.1 .
\label{eq:orig_5_23}
\end{equation}
Choose the smaller integer in a tie. This lies strictly inside \eqref{eq:orig_5_20} for large $L$. On $\mathcal U_{1/2}^{\rm off}$ and $\Omega_{\rm XXZ}$ one has $|\omega_j|<17.02$ (and $|\omega_j|<17.17$ on the full analytic domain of Lemma~\ref{lem:5_2}). Both centers acquire exactly $L\mu(h)$ in raw coordinates, and $(e^{\rm raw}-e_A^{\rm raw})/u=f(e)$.

Fix the integer $p$ before differentiating and put $\lambda=J_2=-b$. At fixed remaining coordinates the centers are holomorphic on $|\lambda+1|<0.02$ and bounded by $10L$ there for large $L$. Define the thresholds $k_g=4$, $k_{\sharp,j}=6$. Cauchy's estimate at radius $0.005$ applied to the corrections in \eqref{eq:orig_5_8}, \eqref{eq:orig_5_9}, \eqref{eq:orig_5_14} and \eqref{eq:orig_5_17} gives
\begin{equation}
\begin{aligned}
 \left|L^{-1}\partial_\lambda E_\alpha-(1-2k_\alpha/L)\right|&<10^{-10},\\
 \left|L^{-1}\partial_\lambda E_\alpha-
       [(1-f)\partial_\lambda e_A+f]\right|&\le13/L .
 \end{aligned}
\label{eq:orig_5_24}
\end{equation}
Indeed $E_g=L[(1-f)e_A+f e_F]+\xi$, with $\partial_\lambda e_F=1$, $\partial_\lambda\xi$ within $10^{-5}$ of $-8$, and $\partial_\lambda\omega_j$ within $10^{-5}$ of $-4$. Only the bulk coefficients and the relative line eigenvalues have been differentiated.

\subsection{Spectral flow, exact defect counts and sector eigenstates}
\label{app:C6}

Set $\delta_L=e^{-L}$. For each center let $\mathcal P_\alpha$ be the sector spectral projection of $H_L$ onto its closed $\delta_L$-window. By expansion in an orthonormal eigenbasis,
\begin{equation}
\|(1-\mathcal P_\alpha)\Phi_\alpha\|\le e^{-L/2}.
\label{eq:orig_5_25}
\end{equation}
Thus every such window is occupied.

\begin{lemma}[slope selection]
\label{lem:5_4}
Outside relatively closed bad sets of summable measure, for every allowed $p$ and every unit eigenvector $\psi$ in any applicable window,
\begin{equation}
|\langle B\rangle_\psi-\partial_\lambda E_\alpha|<1.
\label{eq:orig_5_26}
\end{equation}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Along the affine next-nearest-neighbor coupling line $\lambda=J_2$ with derivative $B$, we approximate each holomorphic center $E_\alpha(\lambda)$ by its degree-$2L$ Taylor polynomial $P_L(\lambda)$. Bounding level crossings of $E_j-P_L$ by the polynomial degree $2L\mathfrak d_L$ of the shifted secular determinant integrates the bad parameter length to $O(L^2 2^L e^{-L})$, which is summable in $L$.

The bad event for a fixed $p,\alpha,L$ is existence of a unit eigenvector in the closed window with discrepancy at least one. This event is relatively closed by compactness of the sphere and continuity. Along the line $\lambda=J_2$ the Hamiltonian is affine with derivative $B$, including in the full space where the other 19 density coordinates are kept fixed. Work on the entire interval $|\lambda+1|<0.002$ before restriction. The Taylor polynomial $P_L$ of degree $2L$ of the given center at $-1$ has both value and derivative errors at most $e^{-2L}$ for large $L$. Indeed on radius $0.015$ the bound is $10L$, and summing the differentiated geometric tail costs at most $10^5 L^2(2/15)^{2L}$.

Apply the rank argument of Proposition~\ref{prop:C_accidental} on this one-dimensional affine line. A maximal nonzero minor of the sector trace matrix $(\operatorname{tr}H_L^{i+j})_{0\le i,j<\mathfrak d_L}$, with $\mathfrak d_L$ the sector dimension, is a polynomial with at most finitely many roots. Between these points the distinct eigenvalues have constant multiplicities, analytic projections and scalar compressed derivatives. Index the eigenvalues with multiplicities on the intervening intervals by $E_j(\lambda)$. At almost every bad point at least one $F_j=E_j-P_L$ satisfies $|F_j|\le2\delta_L,\ |F_j'|\ge1/2$. For almost every level $y$, the polynomial
\begin{equation*}
 \det\nolimits_{\rm sector}\big(H_L(\lambda)-(P_L(\lambda)+y)I\big)
\end{equation*}
is nonzero as a polynomial in $\lambda$ and has degree at most $2L\,\mathfrak d_L$, where $\mathfrak d_L\le2^L$ is the sector dimension. Exceptional identical zeros require $y$ in the finite shifted spectrum at one fixed point. Each root counts at least the number of branches there, by factoring the determinant locally or expanding in a basis of its kernel. On each open interval where $F_j'\ne0$ integrate $|F_j'|$ by monotone substitution. Summing these integrals counts level preimages, while the zero-derivative set contributes zero. Hence the bad length is at most
\begin{equation*}
 2\sum_j\int_{|F_j|\le2\delta_L}|F_j'|\,d\lambda
 \le 2\int_{-2\delta_L}^{2\delta_L}2L\,\mathfrak d_L\,dy
 \le16 L\,2^L e^{-L}.
\end{equation*}
This bound includes persistent degeneracies, since $Q_D B Q_D=E_D' Q_D$ for the full spectral projection of each distinct branch. A scalar change of origin adds the same constant on this line to each level, center and Taylor polynomial. It cancels from the determinant. Taking the union over at most $L$ integers and five centers and integrating over bounded transverse coordinates gives a summable $O(L^2e^{-(1-\log 2)L})$ estimate in each family.
\end{proof}

\begin{lemma}[window ranks]
\label{lem:5_5}
Outside further relatively closed sets of summable measure, simultaneously for all admissible $p$ and all applicable centers, put $m=L/2$. Then
\begin{equation}
\begin{aligned}
 1\le r_g:=\operatorname{rank}\mathcal P_g
      &\le 1+\binom m2\le L^2,\\
 1\le r_{\sharp,j}:=\operatorname{rank}\mathcal P_{\sharp,j}
      &\le 1+\binom m2+2\binom m4\le L^4 .
 \end{aligned}
\label{eq:orig_5_27}
\end{equation}
Here $r_\sharp$ denotes the rank in the common excited window for \eqref{eq:orig_5_2}. The combinatorial expressions are the exact dimensions of the corresponding low-defect spaces in $\mathcal S_L$. They are upper bounds for window ranks and for the dimensions after further parity projection.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Compressing the dressed Hamiltonian minus $E_\alpha$ to the high-defect subspace $\{T>k_\alpha\}$ yields a strictly positive uniform spectral velocity ($\ge 3$ along the $b=-J_2$ flow at fixed $u$, and $\ge 3/7$ after dividing by $u$ along a straight coordinate line in $b$), excluding compressed eigenvalues from $[-2\delta_L,2\delta_L]$ off a summable bad parameter set. Cauchy interlacing then caps the full window rank by the exact combinatorial dimension of the low-defect subspace $\{T\le k_\alpha\}$ in $\mathcal S_L$.

Work in the specified sector. Define the parameter-independent projection $Q_\alpha^>=\mathbf1_{\{T>k_\alpha\}}$ with $k_g=4,\ k_{\sharp,j}=6$. We exclude the event that the compression of $\widetilde H_L-E_\alpha$ to its range has an eigenvalue in $[-2\delta_L,2\delta_L]$. This event is relatively closed by continuity. We give two independent bounds on its measure, both involving derivatives of the truncated operator alone.

\textbf{Flow at fixed $u$.} First take coordinates $(u,b,t,Q)$ in $\mathcal U_{1/2}^{\rm off}$ or $(u,b,t,\zeta)$ in \eqref{eq:orig_5_2}. On $|a-3.25|\le0.004,\ |b-1|\le0.002$, Cauchy's estimate in \eqref{eq:orig_5_9} yields
\begin{equation*}
 |\partial_a u-2|+|(\partial_b u)_a|\le e^{37000}t^3 .
\end{equation*}
The values at $a=3.25\pm0.004$ uniformly bracket every required $u$ for the whole $b$ interval. Thus $a$ is uniquely determined there with $|da/db|\le e^{37000}t^3$ at fixed $u$. The volume Jacobian back to the original coordinates is $t^{51}/|\partial_a u|$ or $t^3/|\partial_a u|$, respectively. Write a dot for this derivative at fixed shape, $u,t$. On $M_L=0$,
\begin{equation}
\begin{aligned}
 \frac{d}{db}(\widetilde H_L-e_A L)&=2T+\mathcal T_{m_L}\dot W',\\
 M_{1800}(\dot W')&\le e^{38000}t^3,\qquad
 \left|\frac{d}{db}(E_\alpha-e_A L)-2k_\alpha\right|<10^{-3},\\
 |\langle v,\mathcal T_{m_L}\dot W'v\rangle|
   &\le10^{-3}\langle v,Tv\rangle .
 \end{aligned}
\label{eq:orig_5_28}
\end{equation}
Indeed $tV_2$ is constant, $(4p-2)u$ has zero derivative, $8b$ contributes 8 and an excitation adds $4(1+\dot a)$ to leading order. The remaining derivatives obey the bounds by \eqref{eq:orig_5_9}, \eqref{eq:orig_5_14} and Cauchy's formula. The derivative retains all pure rows and columns as kernels. The unweighted ring version of \eqref{eq:orig_5_16} bounds the absolute column and row sums at $x$ by $M_{1800}(\dot W')T(x)$. The last inequality follows from $2|v_xv_y|\le|v_x|^2+|v_y|^2$.

Periodicity makes $T$ even. Consequently
\begin{equation*}
 \frac{d}{db}\big\{Q_\alpha^>(\widetilde H_L-E_\alpha)Q_\alpha^>\big\}
 \ge\big[(2-10^{-3})(k_\alpha+2)-2k_\alpha-10^{-3}\big]Q_\alpha^>
 \ge3Q_\alpha^>.
\end{equation*}
Integration and the min--max principle make each ordered eigenvalue of the compression increase at speed at least three in the difference-quotient sense. Indeed the $k$-th smallest eigenvalue is the minimum over $k$-dimensional subspaces of the maximum Rayleigh quotient. The first $k$ eigenvectors attain the upper bound, and every such subspace meets the span of eigenvectors from $k$ through the last. Thus the total length on a curve for which some compressed eigenvalue lies in the doubled window is at most $4\cdot2^L\delta_L/3$.

\textbf{Direct flow with the other nineteen original coordinates fixed.} Fix $a,t,Q$, equivalently $a,t,t^3Q$, so that only the coefficient of $Z_1Z_3$ varies. In the real box fix $a,t,\zeta$. Directly differentiating the unscaled difference at fixed $a$ would leave
$(\partial_bu)_a(D-(4p-2)I)$, whose norm estimate grows with $L$. Instead put
\begin{equation*}
 s_\alpha=8b+\sum_l\lambda_{g,l}+
  \begin{cases}0&\alpha=g,\\ \omega_j&\alpha=(\sharp,j),\end{cases}
 \qquad \chi=(\partial_b u)/u .
\end{equation*}
The same complex disks give $6<u<7$, $|\chi|\le e^{37000}t^3$, $|s_\alpha|<27$, and $|\partial_b s_\alpha-2k_\alpha|<10^{-5}$ on the real interval. Exactly on the zero-charge space,
\begin{equation*}
 \begin{aligned}
 \frac{\widetilde H_L-E_\alpha}{u}
   &=D-(4p-2)I+\frac{2bT+\mathcal T_{m_L}W-s_\alpha I}{u},\\
 u\,\partial_b\!\left(\frac{\widetilde H_L-E_\alpha}{u}\right)
   &=2(1-b\chi)T+\mathcal T_{m_L}(\partial_b W-\chi W)
                -(\partial_b s_\alpha-\chi s_\alpha)I .
 \end{aligned}
\end{equation*}
Now $M_{1800}(W)\le3e^{5400}t+e^{36000}t^3<1$, so
$M_{1800}(\partial_b W-\chi W)\le e^{38000}t^3$.
All pure kernels persist. Using the row and column argument of \eqref{eq:orig_5_28}, the compressed right side is bounded below by
$[(2-10^{-3})(k_\alpha+2)-2k_\alpha-10^{-3}]I\ge3I$.
The scaled ordered eigenvalues increase at speed at least $3/7$. An eigenvalue of the unscaled compression in the doubled window gives one in $[-\delta_L/3,\delta_L/3]$ after division by $u$. This bounds the same bad length directly on the original straight line by $(14/9)2^L\delta_L$. Both flows are invariant under simultaneous scalar shifts of the Hamiltonian and center.

For the ground window on the whole ambient set use $(a,b,v)$ with $v$ fixed. The same two arguments apply with $W$ in place of $W'$ and $m(v_c)$ in place of $t^3$ in the small bounds. Indeed \eqref{eq:orig_5_8} and \eqref{eq:orig_5_17} on the same disks give the displayed coefficient and derivative bounds with these replacements, and the fixed-$u$ Jacobian is $1/|\partial_a u|$. In all cases the union over $p,\alpha$, integrated over bounded transverse coordinates, has summable measure.

\textbf{Exact defect counts.} Let $\mathcal L_k=\operatorname{Ran}\mathbf1_{\{T\le k\}}$ in $\mathcal S_L$. Each translation orbit contributes exactly one vector, including an orbit with shorter period. At $T=0$ only the alternating orbit survives. When $T=2j>0$, encode the word by the successive lengths $c_i\ge1$ and signs $s_i$ of the runs of equal bonds and the lengths $a_i\ge1$ of the following runs of unequal bonds. Then
\begin{equation*}
 \sum_{i=1}^j(c_i+a_i)=L,\qquad \sum_{i=1}^j s_i c_i=0,\qquad
 s_{i+1}=(-1)^{a_i}s_i
\end{equation*}
cyclically. The signed sum follows from $N_{++}-N_{--}=M_L$. These conditions suffice by reconstructing spins along the bonds. There is no solution for $j=1$. For $j=2$ one run is positive and one negative, with common length $c$. Start at the positive run. The two following unequal-bond lengths are odd with sum $2(m-c)$, giving $m-c$ choices. Summing gives $\binom m2$.

For $j=3$ start with the run whose sign occurs only once. There are two choices of that sign, and its length $s$ equals the sum of the other two equal-bond lengths, with $s-1$ ordered decompositions. The three intervening unequal-bond lengths have two odd and one even entry in prescribed positions. Their minimum sum is four and their total is $2(m-s)$. Distributing the excess in units of two gives $\binom{m-s}{2}$ choices. Hence the count is
\begin{equation*}
 2\sum_{s=2}^{m-2}(s-1)\binom{m-s}{2}=2\binom m4 ,
\end{equation*}
by classifying four-element subsets by their second smallest element. Both starting runs are uniquely distinguished in their respective counts, so there is no further rotation factor. Reflection and flip have not been quotiented out. We have proved
\begin{equation*}
 \dim\mathcal L_4=1+\binom m2,\qquad
 \dim\mathcal L_6=1+\binom m2+2\binom m4.
\end{equation*}

For a compression of codimension $r$, the min--max formula gives $\lambda_i\le\mu_i\le\lambda_{i+r}$ for the full and compressed ordered eigenvalues. For the upper inequality intersect the span of the first $i+r$ eigenvectors with the compressed space. A gap of the compressed spectrum can therefore contain at most $r$ full eigenvalues counting multiplicities. The same formula bounds the displacement of every ordered eigenvalue under $R_L$ by $\|R_L\|<\delta_L$ at large sizes. Unitary equivalence in the sector and the doubled compression gap prove \eqref{eq:orig_5_27}. Coincident excited centers require just one compression for their common window. The rank for the union of all four excited windows is at most four times the individual bound.
\end{proof}

\textbf{Good sizes and simultaneous energy selection.} In each parameter space let $G_L$ be the complement of the applicable bad events, using just the ground tests for \eqref{eq:orig_5_1}, all five centers for $\mathcal U_{1/2}^{\rm off}$ and $\mathcal U_{1/2}$, and the two distinct centers in the $++$ proof for \eqref{eq:orig_5_2}. Each $G_L$ is relatively open. For example, in the volume convention of Appendix~\ref{app:C1}, each shape coordinate has modulus below three, both Jacobians are at most one, and the needed $a$ or $u$ and $t$ intervals have lengths below one. Thus
\begin{equation*}
 |\mathcal U_{1/2}^{\rm off}\setminus G_L|
 \le 10^{18}L^2e^{-(1-\log2)L}
\end{equation*}
by the line bounds and at most $5L$ tests. In \eqref{eq:orig_5_2} integration uses the four-dimensional Jacobian directly. In each case the measure of $\bigcup_{L\ge N}G_L^c$ is bounded by the tail of a convergent series, so almost every parameter lies in all sufficiently large $G_L$ (the summable case of Borel--Cantelli). Moreover
\begin{equation}
G_*=\bigcap_{N=1}^\infty\ \bigcup_{\substack{L\ge N\\4\mid L}}G_L
\label{eq:orig_5_29}
\end{equation}
is a full-measure $G_\delta$, dense because every nonempty relatively open subset has positive measure. This latter statement supplies infinitely many good sizes. At each such size the finitely many tests already cover every real $e\in I_{1/2}$ by \eqref{eq:orig_5_23}. No exceptional set depends on the choice of $e$.

\textbf{Eigenstate correlations and \eqref{eq:orig_2_11}.} At fixed admissible $p$ the identity $u=e_F-e_A$ gives
\begin{equation*}
 E_g=(L-4p+2)e_A+(4p-2)e_F+8b+\sum_{j=1}^4\lambda_{g,j}.
\end{equation*}
By \eqref{eq:orig_5_17} and Cauchy's formula at radius $\rho=0.005$,
\begin{equation*}
 \sum_j|\partial_\lambda\lambda_{g,j}|
 \le4\rho^{-1}e^{39000}m(v_c)<1.
\end{equation*}
Consequently
\begin{equation*}
 \partial_\lambda E_g=L-8+(L-4p+2)(\partial_\lambda e_A-1)
                          +\sum_j\partial_\lambda\lambda_{g,j}.
\end{equation*}
At large sizes $0\le L-4p+2\le L$. Lemma~\ref{lem:5_4} and the quadratic slope estimate of Appendix~\ref{app:C3} now apply to every unit eigenvector of the ground window. Only now choose $p=p_L(e)$. By \eqref{eq:orig_5_23} and \eqref{eq:orig_5_25} this is an occupied window with $|E_n-Le|\le19.1+e^{-L}<20$. Zero momentum and $(B_i^{\rm loc})^2=I$ give
\begin{equation}
\begin{aligned}
 1-C_1\epsilon^2-10/L &\le \langle B_i^{\rm loc}\rangle_n
                       =\langle B\rangle_n/L\le1,\\
 \langle B\rangle_n/L &\ge 1-10^{-10}-9/L,\\
 \left|\langle B\rangle_n/L-
       [(1-f(e))\partial_{J_2}e_A+f(e)]\right|&\le15/L .
 \end{aligned}
\label{eq:orig_5_30}
\end{equation}
The last two bounds use \eqref{eq:orig_5_24}, \eqref{eq:orig_5_26}, $|f-f(e)|\le2/L$ and the quadratic slope bound. This proves \eqref{eq:orig_2_11}, also for any larger upper bound on the local off-diagonal norm. No derivative of a rounded integer enters the proof.

\textbf{Exact transition.} Normalize $\mathcal P_\alpha\Phi_\alpha$ to $\widehat\Phi_\alpha$. The norm change is at most $2e^{-L/2}$ by \eqref{eq:orig_5_25}. Lemma~\ref{lem:5_3} and $\|X_{i,1}\|=1$ give a matrix element between the normalized projections of modulus at least $1/(2L)$ in either sector. Expand them in any prescribed orthonormal eigenbases of the two windows. The absolute coefficient sums are bounded by the square roots of the ranks by Cauchy--Schwarz. Thus for each selected orientation, with $j$ suppressed in \eqref{eq:orig_5_2},
\begin{equation*}
 \max_{m,n}|\langle\Psi_m|X_{i,1}|\Psi_n\rangle|
 \ge \frac1{2L\sqrt{r_g r_{\sharp,j}}}
 \ge \tfrac12 L^{-4}\ge\tfrac14 L^{-4}.
\end{equation*}
In particular one can take $c(h)=1/4$ in the lower bound $c(h)L^{-4}$ throughout the asserted good sizes in both families. The same pair works for every $i$ by zero momentum. The two windows are disjoint, with center difference exactly $\omega_j$, independent of $p,L,e$. Their radii give frequency error at most $2e^{-L}$, and \eqref{eq:orig_5_23} gives the two energy bounds in \eqref{eq:orig_5_4}. This proves the spectral assertions without a many-body gap assumption or a separation hypothesis between excited orientations.

\subsection{Fixed-width thermal shells on the full energy interval}
\label{app:C7}

We give a self-contained thermal estimate for the same sectors as in Theorem~\ref{thm:spin_half}. We allow the classical reference to vary over the entire rectangle
\begin{equation*}
 \mathcal R=[3.248,3.252]\times[0.998,1.002]
\end{equation*}
of diagonal couplings. Only the centered remainder $v_c$, with $m(v_c)\le2e^{-900000}$, is treated as a perturbation. This distinction also makes the estimates compatible with Appendix~\ref{app:A}. A variance bound at infinite temperature alone would give insufficient control of the exponentially smaller shells away from zero.

\begin{lemma}[pressure and thermal curve]
\label{lem:5_6}
Let $\gamma$ denote the Pauli magnetization source and set
\begin{equation*}
 p(\beta,\gamma,s)=\lim_{L\to\infty}L^{-1}
       \log\operatorname{Tr}e^{-\beta H_L+\gamma M_L+sB}.
\end{equation*}
For every $e\in[-2,1]$ there are real $-0.13<\beta<0.13543$, $|\gamma|<e^{-9000}$ such that, at $s=0$,
\begin{equation*}
 -p_\beta=e,\quad p_\gamma=0,\quad \nabla^2_{\beta,\gamma}p\ge10^{-52}I,
 \qquad |b_{\rm th}(e)|=|p_s|<0.340,\qquad
 s(e):=p+\beta e>0.550,\qquad s(0)=\log2 .
\end{equation*}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Expanding the finite-temperature partition function in connected Duhamel clusters over two-site blocks isolates the simple Perron pole via the argument principle, transferring classical monotonicity and $4\times 4$ interval bounds uniformly across the full coupling rectangle.

First keep $a,b$ throughout the whole closed rectangle of \eqref{eq:orig_5_1} and omit $v_c$. At zero field the bond variables $\tau_i^z$ have product one and determine the spins up to a global sign. The two-by-two transfer matrix has entries $\exp[-\beta a(\tau+\tau')/2+\beta b\tau\tau']$. Its unconstrained pressure agrees with the constrained spin pressure, since flipping one bond bijects the two product parities with bounded energy change and the spin multiplicity is two. Let
\begin{equation*}
 S=\sinh(a\beta),\quad U=\cosh(a\beta),\quad
 D_\beta=\sqrt{S^2+e^{-4b\beta}}.
\end{equation*}
The larger root is $e^{b\beta}(U+D_\beta)$, and the second root has smaller modulus by the quadratic formula. Thus
\begin{equation}
p_{\rm cl}=\beta b+\log(U+D_\beta),\quad
 b_{\rm cl}=1-\frac{2e^{-4b\beta}}{D_\beta(U+D_\beta)},\qquad
 e_{\rm cl}=-aS/D_\beta-b b_{\rm cl}.
\label{eq:orig_5_31}
\end{equation}
The correlation follows by replacing $\beta b$ by $\beta b+s$ and differentiating, and the energy by $-\partial_\beta$. The analyticity of the limiting spin trace with sources is also established below.

Here are elementary interval bounds for the chosen rectangle. At $|\beta|=0.14$, $|S|\in(0.4705,0.4712)$, $U\in(1.1051,1.1055)$. For positive and negative endpoints respectively $e^{-4b\beta}\in(0.5705,0.5719)$ and $(1.7487,1.7527)$. These bounds follow by using $\sum_{j=0}^{12}x^j/j!$ with error at most $3|x|^{13}/13!$ for $|x|\le1$ at the extrema. Substitution gives $e_{\rm cl}(0.14)<-2.06$, $e_{\rm cl}(-0.14)>1.07$, $0<b_{\rm cl}(0.14)<0.36$. To bound the interior put $v'=e^{2b\beta}U,\ w'=e^{2b\beta}D_\beta$. Then $b_{\rm cl}=1-2/[w'(v'+w')]$. Both factors increase on the positive half. For $\beta=-x\le0$,
\begin{equation*}
 v'=(e^{(a-2b)x}+e^{-(a+2b)x})/2,\qquad
 (w')^2=1+(e^{(a-2b)x}-e^{-(a+2b)x})^2/4 .
\end{equation*}
On $0\le x\le0.14$, $0.73<v'\le1$ by the endpoint bounds and convexity for the upper bound, and $1\le w'<1.07$. These give $|b_{\rm cl}|<0.36$ throughout.

\textbf{Analytic control with a quantum perturbation.} Around each real $\beta_c\in[-0.14,0.14]$ take the complex polydisk
\begin{equation*}
 |\beta-\beta_c|,\ |\gamma|,\ |s|<d_0=10^{-50}.
\end{equation*}
Let $G_0=-\beta(aA-bB)+\gamma M_L+sB$. Its four-state matrix on consecutive spin pairs is
\begin{equation*}
 T_{xy,yz}=\exp[-\beta(axy-bxz)+\gamma x+sxz],\qquad x,y,z=\pm1 ,
\end{equation*}
with other entries zero. At the real center all allowed entries are between $1/2$ and 2 and all entries of $T^2$ between $1/4$ and 4. There is a positive right eigenvector $r$ with eigenvalue $\lambda_0\in[1,4]$. To see this, normalize $(qI-T)^{-1}\mathbf1$ as $q$ decreases to the spectral radius. Its nonnegative geometric series diverges in norm there since $T^n\mathbf1$ dominates the modulus of $T^n$ on a normalized peripheral eigenvector. A subsequential normalized limit is a nonnegative eigenvector, strictly positive since $T^2>0$. The row sums bound its eigenvalue by evaluating the equation at minimum and maximum coordinates. The eigenvector equation for $T^2$ gives $\max r/\min r\le16$. Thus the stochastic matrix
\begin{equation*}
 K=\lambda_0^{-1}\operatorname{diag}(r)^{-1}T\operatorname{diag}(r)
\end{equation*}
at the center has $(K^2)_{ij}\ge10^{-4}$. Subtracting the common mass $10^{-4}$ in each column shows that right multiplication by $K^2$ contracts differences of probability rows in $\ell^1$ by $1-4\cdot10^{-4}$. Iterating gives a unique stationary row $\pi$ and
$\|K^n-\mathbf1\pi\|_\infty\le2(1-4\cdot10^{-4})^{\lfloor n/2\rfloor}$.
This proves simplicity and the needed uniform spectral gap.

Expand the perturbed exponential as $e^{G_0}$ times the ordered integral series of insertions
\begin{equation*}
 W_i(v)=e^{-vG_0}(-\beta\,\tau_i v_c)e^{vG_0},\quad 0\le v\le1 .
\end{equation*}
Indeed differentiating $e^{-vG_0}e^{v(G_0-\beta\sum\tau_i v_c)}$ and iterating gives the series with latest times on the left. Since $G_0$ is diagonal, only its terms meeting the original three sites affect this expression. The enlarged support lies in seven consecutive sites and $m(W_i(v))\le e^{60}m(v_c)$, by bounding the difference of the two diagonal exponents on the at most five meeting starting positions. Use the whole length-seven interval as support. Merge intersecting intervals into components. Disjoint components commute, their ordered time shuffles fill the product of their simplexes, and their diagonal elements factor. For a specified proper component interval of length $r$, sum these diagonal elements over all connected insertion lists with precisely that union. The resulting function $a_r$ of its $r$ spins satisfies
\begin{equation}
|a_r|\le \sum_{n\ge r/7}\frac{(r e^{60}m(v_c))^n}{n!}
 \le e^{-20000 r}\qquad(r\ge7),
\label{eq:orig_5_32}
\end{equation}
since $m(v_c)\le2e^{-900000}$, $n!\ge(n/e)^n$. The same estimate with $r=L$ bounds a component covering the whole ring, even when there is no distinguished starting edge.

Normalize the complex one-step matrix by the same similarity and $\lambda_0$, denoting it by $W_1$. Let $W_r$ for $r\ge7$ sum the products of $r$ such steps along pair paths times $a_r$ on the first $r$ emitted spins, keeping the initial and final pairs fixed. Thus $\|W_1-K\|_\infty<10^{-47}$ and $\|W_r\|_\infty\le e^{-19000r}$ by the absolute row sums. Set
\begin{equation*}
 \mathcal W(z)=zW_1+\sum_{r\ge7}z^rW_r,\qquad F(z)=\det(I-\mathcal W(z)).
\end{equation*}
The coefficient of $z^L$ in $-z F'/F$ equals $\lambda_0^{-L}$ times the periodic trace up to $O(e^{-18000L})$. In fact expand $-\log F=\sum_{k\ge1}\operatorname{tr}\mathcal W^k/k$, obtained by integrating the geometric inverse. Each tiling by singleton steps and component intervals has $k$ marked starts and $L$ possible positions for the starting label, giving the factor $L/k$ on differentiation. Cyclic pair paths enforce spin consistency across every seam. For a single full-ring component both the line-tile count and the true cyclic weight are bounded by \eqref{eq:orig_5_32} times at most $4L(1+10^{-47})^L$. This accounts for the error.

Put $\eta=10^{-20}$. For $|z|\le1+\eta,\ |1-z|\ge\eta/4$,
\begin{equation*}
 (I-zK)^{-1}=\frac{\mathbf1\pi}{1-z}+
 \sum_{n\ge0}z^n(K^n-\mathbf1\pi),\qquad
 \|(I-zK)^{-1}\|_\infty<10^{22}.
\end{equation*}
The series for the second term converges by the contraction estimate. The perturbation $\|\mathcal W(z)-zK\|_\infty<10^{-46}$ leaves the inverse on this region by geometric inversion throughout linear interpolation. The zero count inside the outer circle stays one by the argument principle, so $F$ has a single simple zero $z_0$ with $|1-z_0|<\eta/4$. It depends holomorphically on the parameters, for instance by integrating $zF'/F$ around the circle. On $|z|=1+\eta$ the perturbed inverse has norm at most $2\cdot10^{22}$, and $\|\mathcal W'\|_\infty\le2$. Subtract the pole term $z/(z_0-z)$ from $-zF'/F$. Since $F'/F=-\operatorname{tr}[(I-\mathcal W)^{-1}\mathcal W']$, the remaining coefficient at $L$ has modulus at most $10^{25}(1+\eta)^{-L}$. Thus for all sufficiently large $L$
\begin{equation}
\operatorname{Tr}e^{-\beta H_L+\gamma M_L+sB}
 =\exp(Lp(\beta,\gamma,s))(1+\varepsilon_L),\quad |\varepsilon_L|\le e^{-10^{-22}L},\quad
 p=\log\lambda_0-\log z_0 .
\label{eq:orig_5_33}
\end{equation}
The logarithm near one gives the real pressure on the real slice by positivity of the trace and uniqueness of the dominant root. To estimate the quantum correction, omit $W_{r\ge7}$ in the same construction. On the outer circle both inverses are bounded by $2\cdot10^{22}$, and the difference of the two series and their first $z$ derivatives is below $e^{-120000}$. Using $F'/F=-\operatorname{tr}[(I-\mathcal W)^{-1}\mathcal W']$ in the integral for $z_0$ gives a pressure difference below $e^{-110000}$. Cauchy on half-sized disks therefore gives, there,
\begin{equation}
\max_{|\mu|\le3}|\partial^\mu(p-p_{\rm cl})|< e^{-10000},\qquad
 \max_{1\le|\mu|\le3}|\partial^\mu p|<10^{160}.
\label{eq:orig_5_34}
\end{equation}
Here $p_{\rm cl}$ includes the same sources. These estimates justify differentiation of \eqref{eq:orig_5_31} for the spin trace. In this transfer expansion $T,W_r$ denote only transfer matrices and their insertion weights.

\textbf{Charge constraint.} In the classical Gibbs measure at the real center, even conditional on all other spins, either sign has probability at least $a_0=10^{-10}$, since the absolute local field is at most $0.14(2a+2b)$. Choose every fourth site, which are independent conditional on the rest. In $x(aA-bB)+yM_L$ the coefficient of a chosen spin is
\begin{equation*}
 y+x[a(Z_{i-1}+Z_{i+1})-b(Z_{i-2}+Z_{i+2})].
\end{equation*}
The four neighbors all positive or all negative have probabilities at least $a_0^4$ each, by successive conditioning. The conditional spin variance is at least $2a_0$. Taking the mean conditional variance and dividing by $L$ bounds the variance density below by
\begin{equation*}
 \tfrac14(2a_0)a_0^4[(y+2(a-b)x)^2+(y-2(a-b)x)^2]
 \ge 10^{-50}(x^2+y^2).
\end{equation*}
Passing to the pressure Hessian is valid by \eqref{eq:orig_5_33}. The energy sign change for the $\beta$ coordinate preserves this bound. By \eqref{eq:orig_5_34} the change of each Hessian entry from the real classical center is bounded on real $|\gamma|\le e^{-9000}$ by $e^{-10000}+10^{160}e^{-9000}$. The quantum Hessian is therefore at least $10^{-52}I$. At $\gamma=0$ the classical magnetization is zero by flip symmetry. Thus $|p_\gamma(\beta,0,0)|<e^{-10000}$. Since $10^{-52}e^{-9000}>e^{-10000}$, strict monotonicity and opposite signs at the endpoints give a unique root $\gamma(\beta)$ in the stated interval. In the real family the root is zero by spin flip. Along this root
\begin{equation*}
 \frac{d}{d\beta}(-p_\beta)=-p_{\beta\beta}+p_{\beta \gamma}^2/p_{\gamma\gamma}<0 .
\end{equation*}
Thus the constrained energy is strictly decreasing. At each such $\beta$, \eqref{eq:orig_5_34} bounds the changes of the pressure, energy and correlation from the classical zero-field values by $e^{-10000}+10^{160}e^{-9000}<10^{-10}$. The corresponding entropy changes by less than $2\cdot10^{-10}$. In particular the coarse endpoint estimates already give a solution for the whole energy interval, with $|p_s|<0.37$. Convexity of the exponential on the eigenvalues and centering of $H_L,M_L$ give $p\ge\log2$, so $s(e)\ge\log2-0.28$. At $\beta=\gamma=0$ the energy and magnetization vanish, giving $s(0)=\log2$.

\textbf{Sharper bounds at the constrained temperature.} At zero classical field put $D=D_\beta$, $q=S/D$, $c=b_{\rm cl}$. By \eqref{eq:orig_5_31} the classical pressure, energy and entropy are
\begin{equation*}
 p_0=b\beta+\log(U+D),\qquad e_0=-a q-b c,\qquad s_0=p_0+\beta e_0.
\end{equation*}

For $\beta>0$, $q,c$ are positive and increasing in each of $a,b,\beta$. Indeed $q=y/\sqrt{1+y^2}$ with $y=e^{2b\beta}S$, and
\begin{equation*}
 c=1-\frac{2}{w(v+w)},\qquad v=e^{2b\beta}U,\quad w=\sqrt{1+y^2}.
\end{equation*}
Thus $e_0$ is largest at the lower corner. Also $\partial_a p_0=\beta q,\ \partial_b p_0=\beta c$, whence
$\partial_a s_0=-\beta^2\partial_\beta q,\ \partial_b s_0=-\beta^2\partial_\beta c$. The minimum entropy and maximum correlation occur at the upper corner. Denote these two corners by $l=(3.248,0.998)$, $u=(3.252,1.002)$. The following bounds are strict.
\begin{equation*}
 \begin{array}{c|ccc}
 \beta & e_0(l) & c(u) & s_0(u)\\ \hline
 0.12    & <-1.754   &<0.2848 &>0.5815\\
 0.13543 & <-2.0002  &<0.34081&>0.55004
 \end{array}
\end{equation*}
At $\beta=-0.13$, uniformly over the rectangle,
\begin{equation*}
 0.4348<|S|<0.4355,\quad 1.0904<U<1.0908,\quad
 1.6802< e^{-4b\beta}<1.6839,\quad 1.3671<D<1.3689.
\end{equation*}
These imply $|c|<0.004,\ 1.02<e_0<1.05,\ p_0>0.76$, so $s_0>0.62$. Throughout $[-0.13,0]$ we have $0.76<v\le1,\ 1\le w<1.1$. For $t=-\beta$, the logarithmic derivative of $v$ in $t$ is $-2b+a\tanh(at)<0$, and $w\le\cosh(at)$. Hence $|c|<0.14$ there. All endpoint inequalities above can be checked by rational substitution. For each exponential with $|x|\le1$ use $\sum_{j=0}^{20}x^j/j!\pm3/21!$. Form $S,U$ by the half-difference and half-sum, and round each square-root endpoint down to $10^{-12}\lfloor10^{12}\sqrt{x}\rfloor$ for a lower bound and up by one unit from this value for an upper bound. Use interval endpoints in products and quotients. For $s_0>s_*$ compare the lower bound on $U+D$ with an upper bound on $\exp(s_*-\beta(b+e_0))$. This avoids a logarithmic approximation.

The classical entropy has its minimum at an endpoint of either temperature bracket, since $s_0'(\beta)=\beta e_0'(\beta)$ and $e_0'\le0$ by pressure convexity. The quantum corrections just bounded and the strict decrease of energy locate the solutions for $[-2,1]$ inside $(-0.13,0.13543)$, and those for $[-1.75,1]$ inside $(-0.13,0.12)$. The entropy estimates follow from the table.

For the correlation on the positive half of the longer bracket we impose the energy constraint separately on sixteen subrectangles. Let
\begin{equation*}
 a_i=3.248+0.001i,\qquad b_j=0.998+0.001j,\qquad
 \beta_{ij}=10^{-6}(135417-64i-53j),\qquad 0\le i,j\le3,
\end{equation*}
with $a_4=3.252,\ b_4=1.002$. Rational interval evaluation of \eqref{eq:orig_5_31} at the two opposite corners of each cell gives the following strict upper bounds, taking the maximum over $j$ in each row.
\begin{equation*}
 \begin{array}{c|rr}
 i & e_0(a_i,b_j,\beta_{ij}) & c(a_{i+1},b_{j+1},\beta_{ij})\\\hline
 0&-2.000015&0.33996\\
 1&-2.000022&0.33982\\
 2&-2.000028&0.33969\\
 3&-2.000032&0.33956
 \end{array}
\end{equation*}
For an explicit calculation let subscripts $-,+$ denote lower and upper endpoints, let $E=e^{-4b\beta}$, and form $S,U,E$ with the degree-twenty bounds above. For each of the indicated positive temperatures take
\begin{equation*}
 \begin{aligned}
 D_-&=10^{-12}\lfloor10^{12}\sqrt{S_-^2+E_-}\rfloor,\qquad
 D_+=10^{-12}(1+\lfloor10^{12}\sqrt{S_+^2+E_+}\rfloor),\\
 c_-&=1-\frac{2E_+}{D_-(U_-+D_-)},\qquad
 c_+=1-\frac{2E_-}{D_+(U_++D_+)},\qquad
 (e_0)_+=-aS_-/D_+-b c_- .
 \end{aligned}
\end{equation*}
The entries bound $(e_0)_+$ at the lower corner and $c_+$ at the upper corner. For example the largest bounds in the first row before rounding upward are below $-2.0000162$ and $0.3399518$. By monotonicity in $a,b$, the quantum constrained energy at $\beta_{ij}$ is below $-2$ throughout its cell. Hence any positive solution for $e\ge-2$ has $\beta<\beta_{ij}$. Monotonicity of $c$ now bounds it throughout the cell by the last column of the table, with at most $10^{-10}$ added for the quantum correction. Together with the negative-temperature bound this gives
\begin{equation*}
 \begin{array}{c|cc}
 e&s(e)&|b_{\rm th}(e)|\\\hline
 {[-2,1]}&>0.550&<0.340\\
 {[-1.75,1]}&>0.58&<0.29
 \end{array}
\end{equation*}
uniformly on $\mathcal R$.
\end{proof}

\textbf{Relation to Appendix~\ref{app:A}.} Equation \eqref{eq:orig_3_11} and Proposition~\ref{prop:3_16} already treat the classical couplings throughout $\mathcal R=[3.248,3.252]\times[0.998,1.002]$. Only the remainder is subject to $m(v)<e^{-100}$, which gives $m(v_c)<2e^{-100}$ after centering. We record the uniform contraction, resolvent and Fourier bounds from Lemmas~\ref{lem:3_9}--\ref{lem:3_12}. With the charge of \eqref{eq:orig_3_1}, the real exponent in \eqref{eq:orig_3_34} has absolute value at most $0.16(4.254)+0.2=0.88064$, so its exponential is below $2.5$. The complex change in the prescribed polydisk is at most $5.754\cdot10^{-5}$, with exponential minus one below $0.00006$. Thus the two-step ratio is still below $2.5^4<49$, and the one-step bound $7$ in \eqref{eq:orig_3_39} still holds since $2.5^2 e^{0.00005754}<7$. The record counts and support lengths in the remaining resolvent and insertion bounds are unchanged. A spin flip costs at most $17.016$ in absolute energy, so either conditional probability is at least
\begin{equation*}
 (1+\exp(0.16\cdot17.016+0.4))^{-1}>0.04 .
\end{equation*}
The two constant environments in Lemma~\ref{lem:3_11} have coefficients $\pm2(a-b)$ of absolute value at least $4.492$, which still gives the lower bound $(0.04)^5/4$ before the Hessian error. The angular separation in Lemma~\ref{lem:3_12} is at least $10^{-13}-17.016(4\cdot10^{-15})>3.19\cdot10^{-14}$. The conditional loss is still greater than $5\cdot10^{-32}$ since $0.04(3.19\cdot10^{-14})^2/16>5\cdot10^{-32}$. The propagation cost uses $5(2\cdot0.88064)<16$. Thus the bounds used in \eqref{eq:orig_3_35}--\eqref{eq:orig_3_45}, \eqref{eq:orig_3_47} and \eqref{eq:orig_3_48} for spin one half remain valid.

\begin{lemma}[resolved shells]
\label{lem:5_7}
Put $R=16\cdot10^{600}$, $C_R=10^{602}$. In either specified sector let $N_L$ be the rank of the shell $|H_L-E_c|\le R$ and $\rho$ its normalized projector. Uniformly for $e\in I_{1/2}$, $|E_c-Le|\le40$, and all sufficiently large $4\mid L$,
\begin{equation}
\begin{aligned}
 e^{-C_R} e^{Ls(e)}/L^2&\le N_L\le e^{C_R}e^{Ls(e)},\\
 \big|\operatorname{tr}(\rho Z_iZ_{i+2})-b_{\rm th}(e)\big|
 &\le10^{160}L^{-1/3}+(2C_R+2\log L)L^{-2/3}.
 \end{aligned}
\label{eq:orig_5_35}
\end{equation}
The same asymptotic rank and convergence estimates hold with any fixed bound on $|E_c-Le|$, adjusting $C_R$ if necessary.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---We evaluate the symmetry-resolved trace against a band-limited $\operatorname{sinc}^4$ minorant $F_R(H_L-E_c)$ via two-dimensional Fourier inversion, where the central saddle Hessian yields the $e^{Lp}/L^2$ asymptotics while large charge angles and nontrivial group elements decay exponentially under independent-site conditioning. Combining the resulting shell rank bounds with the Gibbs entropy variational inequality pins down $\operatorname{tr}(\rho Z_i Z_{i+2})$ to $b_{\rm th}(e)+O(L^{-1/3})$.

At the parameters of Lemma~\ref{lem:5_6} write $p=p(\beta,\gamma,0)$ and
\begin{equation*}
 \chi_L(t,\theta)=\operatorname{Tr}e^{-(\beta-it)H_L+(\gamma+i\theta)M_L}.
\end{equation*}
Here $t$ denotes Fourier time only. With the pressure at $s=0$, the energy convention of Appendix~\ref{app:C1} gives the exact identity
\begin{equation*}
 e^{-\mathrm i t Le^{\rm raw}-Lp^{\rm raw}}\chi_L^{\rm raw}(t,\theta)
 =e^{-\mathrm i t Le-Lp}\chi_L(t,\theta).
\end{equation*}

Magnetization is even, so the projector at zero is exactly
$\pi^{-1}\int_{-\pi/2}^{\pi/2}e^{(\gamma+i\theta)M_L}d\theta$. The other projection averages a group $\mathcal G_L$ of size $L$ for translations or $4L$ for translations, reflection and flip. It preserves the zero-charge projection. Equation \eqref{eq:orig_5_33} near the origin gives
\begin{equation*}
 e^{-itLe-Lp}\chi_L(t,\theta)=
 \exp\!\left(-\tfrac L2(t,\theta)\Sigma(t,\theta)^{\mathsf T}
 +\mathcal E_L\right)(1+\varepsilon_L),\qquad
 |\mathcal E_L|\le10^{161}L(|t|+|\theta|)^3,
\end{equation*}
with $\Sigma$ the Hessian conjugated by $\operatorname{diag}(-1,1)$, so $10^{-52}I\le\Sigma\le2\cdot10^{160}I$. For $|t|+|\theta|\le10^{-250}$ the modulus is at most $2e^{-10^{-53}L(t^2+\theta^2)}$. The identity for the change of energy origin also holds with each group insertion.

We give details controlling the rest of the inversion. Use $|t|\le t_0=10^{-600}$. Expand about the real diagonal $G_{\rm cl}=-\beta(aA-bB)+\gamma M_L$, moving $e^{i\theta M_L}$ outside since charge commutes. Treat $it(aA-bB)$ and $(-\beta+it)\sum_i\tau_i v_c$ as insertions. The same seven-site estimate bounds each interaction-picture insertion by
$q_0=e^{60}(5t_0+2m(v_c))<10^{-570}$.
At order $n$ their product has support $S$ of size at most $7n$, and there are $L^n$ choices with time volume $1/n!$. In the untwisted spatial trace condition on the complement of the every-fourth sites outside $S$. The inserted diagonal element is then independent of the remaining spins. For each such spin,
\begin{equation*}
 |p_+ e^{i\theta}+p_-e^{-i\theta}|^2=1-4p_+p_-\sin^2\theta .
\end{equation*}
The same conditional lower bound $a_0$ holds at the tiny real field. For $10^{-250}/2\le|\theta|\le\pi/2$ the modulus is at most $e^{-10^{-513}}$, using $\sin|\theta|\ge2|\theta|/\pi$ and $p_+p_-\ge a_0/2$. The trace relative to the real classical partition function is bounded by
\begin{equation*}
 \sum_n\frac{(Lq_0)^n}{n!}\exp[-10^{-513}(L/4-7n)] .
\end{equation*}
The bound remains valid when the count in parentheses is negative. By \eqref{eq:orig_5_33}--\eqref{eq:orig_5_34}, for sufficiently large $L$ this gives $|\chi_L|\le\exp(Lp-10^{-520}L)$.

For a nonidentity $g\in\mathcal G_L$, cycle the trace so the Gibbs weight is diagonal in the summed word $x$. The inserted matrix element requires $x_i=(gx)_i$ outside $S$. A nontrivial rotation or a reflection moves all but at most two sites. From the moved sites outside $S$ select at least $(L-2-7n)/7$ by successively removing the chosen site, its four neighbors at distances one and two, and its permutation image and preimage. After conditioning on the others each chosen spin is prescribed, possibly with a sign reversal, and the chosen spins are independent. Bound the matrix element by the product norm, leaving probability at most $(1-a_0)^{(L-2-7n)/7}$. Pure flip requires $7n\ge L$, so the same upper estimate holds. Summing as above gives, uniformly for all $\theta$,
\begin{equation*}
 |\operatorname{Tr}g e^{-(\beta-it)H_L+(\gamma+i\theta)M_L}|
 \le \exp(Lp-10^{-13}L).
\end{equation*}

In particular the nonidentity terms are negligible at infinite temperature. Direct counting gives sector dimension
\begin{equation*}
 (1+o(1))\binom{L}{L/2}/|\mathcal G_L| ,
\end{equation*}
since nonidentity spatial permutations have at most $L/2+1$ cycles and pure flip fixes no word. The sector mean energy per site tends to zero. In the identity contribution at half filling the probability of each specified triple with $k$ pluses is
\begin{equation*}
 \binom{L-3}{L/2-k}\Big/\binom{L}{L/2}=2^{-3}+O(1/L)
\end{equation*}
by sampling without replacement. In a trace with one local density a nonidentity spatial permutation, possibly composed with flip, requires agreement off three sites. Deleting three cycle constraints leaves at most $2^{L/2+4}$ choices of signs, and pure flip is impossible off the triple. These terms are negligible even after summing over placements and the group.

Put $\xi=t_0/8,\ R=2/\xi$ and take the minorant
\begin{equation*}
 F_R(x)=(1-x^2/R^2)\left(\frac{\sin\xi x}{\xi x}\right)^4
 \le\mathbf1_{[-R,R]}(x).
\end{equation*}
For $\widehat F(t)=\int e^{-itx}F(x)\,dx$, its support lies in $[-4\xi,4\xi]$ and $\widehat F_R(0)=13\pi/(24\xi)>0$. Indeed the sinc factor is the characteristic function of the uniform law on $[-\xi,\xi]$. The convolution of two such laws has triangular density $q(y)=(2\xi-|y|)_+/(4\xi^2)$. At zero $q*q$ equals $\int q^2=1/(3\xi)$ and its second derivative equals $-\int(q')^2=-1/(4\xi^3)$. Multiplication by $1-x^2/R^2$ applies $1+R^{-2}\partial_t^2$ to the transform, giving the stated value.
Also $\|\widehat F_R\|_\infty\le20/\xi$ and its Lipschitz constant is at most $100/\xi^2$. Indeed
$\widehat F_R=2\pi(1+R^{-2}\partial_t^2)(q*q)$, with
$\|q'\|_\infty=1/(4\xi^2)$ and the total variation of the measure $q''$ equal to $1/\xi^2$. These bounds follow by distributing the derivatives over the two convolution factors.

Joint Fourier inversion with the two projectors now yields
\begin{equation*}
 \operatorname{Tr}_{\rm sector}e^{-\beta H_L} F_R(H_L-E_c)
 =\frac{e^{Lp}\widehat F_R(0)}
 {|\mathcal G_L|\pi L\sqrt{\det\Sigma}}\,(1+\eta_L),\qquad |\eta_L|\le1/2,\qquad \eta_L\longrightarrow0 .
\end{equation*}

Indeed the inversion prefactor is $1/(2\pi^2|\mathcal G_L|)$. In the identity term put $y=\sqrt L(t,\theta)$. The central Gaussian integral is $2\pi/\sqrt{\det\Sigma}$. On $|y|\le L^{1/12}$ the exponent error is at most $10^{162}L^{-1/4}$, the offset phase differs from one by at most $40L^{-5/12}$, and the relative variation of $\widehat F_R$ is at most $100\xi^{-1}L^{-5/12}$. For $L\ge10^{6000}$ the ball lies inside the Fourier support and $|\theta|<10^{-250}/2$. The rest of this small-angle region lies within the Taylor domain on the support of the transform. Integrating the Gaussian bound radially gives a relative tail at most $10^{220}\exp(-10^{-53}L^{1/6})$, using the eigenvalue bounds on $\Sigma$. The large-angle and nonidentity contributions above have relative size at most $10^{170}L^2e^{-10^{-520}L}$, including the group sum. These bounds and \eqref{eq:orig_5_33} justify the uniform error.

The minorant may be negative off the shell. Multiplication by the positive commuting tilt and taking the sector trace nevertheless gives a lower bound on the weighted shell rank. The full tilted trace bounds it from above, since $e^{\gamma M_L}=1$ at zero charge. Extracting $e^{\beta Le}$ when removing the energy tilt costs at most $e^{|\beta|(R+40)}$ in either direction. The bounds on $\Sigma$ and the group order show that the stated $C_R$ suffices.

Finally let $\rho$ be the normalized shell projector, $S(\rho)=\log N_L$. For Hermitian $G$,
$S(\rho)+\operatorname{tr}\rho G\le\log\operatorname{Tr}e^G$.
To see it, use an eigenbasis of $\rho$ with probabilities $p_j$, apply scalar Jensen to the diagonal entries of $e^G$, and then apply concavity of $\log$ with weights $p_j>0$ to $e^{G_{jj}}/p_j$. Take $G=-\beta H_L+\gamma M_L+sB$ and both signs of a small real $s$. Since $\rho M_L=0$ and $|\operatorname{tr}(\rho H_L)-Le|\le R+40$, \eqref{eq:orig_5_33}--\eqref{eq:orig_5_34} and the entropy lower bound give
\begin{equation*}
 \left|\operatorname{tr}(\rho B)/L-b_{\rm th}(e)\right|
 \le10^{160}|s|+\frac{2C_R+2\log L}{L|s|}.
\end{equation*}
Use $s=L^{-1/3}$ for sufficiently large $L$. Translation invariance proves \eqref{eq:orig_5_35}.
\end{proof}

\textbf{The four-site thermal observable.} With the notation of Sec.~\ref{sec:models} and Appendix~\ref{app:A} put
\begin{equation*}
 F_i=\tfrac14(I+B_i^{\rm loc})(I+B_{i+1}^{\rm loc}),\qquad
 O_i^{(4)}=2F_i-I.
\end{equation*}
The thermodynamic expectation of $F_i$ also exists in these sectors. For completeness, add a complex source $z\sum_i F_i$ with $|z|<e^{-900000}$ to the transfer expansion above. Group both sorts of insertions by their starting sites and enlarge each support to eight sites. The insertion norm is at most $e^{60}(m(v_c)+|z|)$, and \eqref{eq:orig_5_32} holds with $r/8$ in place of $r/7$ by the same factorial estimate. The determinant and Cauchy argument gives an analytic pressure at zero source. Its derivative equals the limiting Gibbs expectation by cyclicity of the trace and \eqref{eq:orig_5_33} with this source. Applying the entropy inequality in Lemma~\ref{lem:5_7} at the two signs of a small fixed source, then sending the source to zero, gives the same limit in the resolved shells.

In the classical bond variables $F_i$ tests three successive equal letters. If $P$ is the stochastic normalization of the two-state transfer in \eqref{eq:orig_5_31}, then
\begin{equation*}
 P_{ss}\le e^{4.254\cdot0.13543}/2<0.89.
\end{equation*}
Indeed the Perron root is at least two by Jensen's inequality for the spin trace, and diagonal entries are divided by this root in the stochastic normalization. In the stationary bond chain the probability of two successive equal letters is $(1+c)/2$. Thus the three-letter probability $f_*$ is at most $0.89(1+c)/2$.

For an explicit bound after perturbation let $t=10^{-9}$, $K_{rs,su}=P_{su}$ on ordered pairs with other entries zero, and $K_t$ the same matrix with entries multiplied by $\exp(t\mathbf1_{\{r=s=u\}})$. Every entry of the two-state transfer is between $1/2$ and $2$, so the positive eigenvector ratio is at most four and the Perron root is at most four. Therefore $P_{su}\ge1/32$ and each entry of $K^2$ is at least $1/1024$. Put $f_{rs}=\sum_u P_{su}\mathbf1_{\{r=s=u\}}$. Subtracting the common mass $1/1024$ in each column of $K^2$ contracts the oscillation of real functions by $1-4/1024$. Since the stationary mean of $f$ is $f_*$,
\begin{equation*}
 g=\sum_{j\ge0}(K^j f-f_*\mathbf1),\qquad
 \|g\|_\infty\le512,\qquad (I-K)g=f-f_*\mathbf1 .
\end{equation*}
Using $e^t\le1+t+t^2$ gives
\begin{equation*}
 K_t(\mathbf1+t g)\le \mathbf1+t(g+f_*\mathbf1)+1025t^2\mathbf1
 \le (1+t f_*+5000t^2)(\mathbf1+t g).
\end{equation*}
The first remainder is bounded by $t^2(1+512+512t)$, and the last comparison uses $5000(1-512t)-512>1025$. The positive test vector bounds the spectral radius by the last scalar, by diagonal conjugation and the row norm. The classical spin trace with source $t\sum_i F_i$ is at most twice the unconstrained periodic bond trace, since admissible bonds have two spin lifts. Without the source the two pressures agree by \eqref{eq:orig_5_31}. Hence the classical pressure increment is at most $t f_*+5000t^2$.

For this comparison $t$ need only be a real test source. The variational inequality works at finite volume even outside the small disk used to prove differentiability at zero. At either source value $0,t$, the normalized logarithm of the quantum trace differs from the classical zero-field one by at most $\eta=0.14m(v_c)+e^{-9000}$, by the operator norm bound on the exponent difference and eigenvalue monotonicity. The source increment divided by $t$ bounds the expectation at zero from above. In finite volume this follows by applying the Gibbs variational inequality of Lemma~\ref{lem:5_7} with the zero-source state. Passing to the limit yields
\begin{equation*}
 \langle F_i\rangle_{\rm th}
 \le f_*+5000t+2\eta/t<0.60 .
\end{equation*}
In particular $\langle O_i^{(4)}\rangle_{\rm th}<0.20$ on the full rectangle.

Combining \eqref{eq:orig_5_30} and \eqref{eq:orig_5_35} gives a uniform limiting lower bound of $1-10^{-10}-0.340>0.65>0.55$ for the signed discrepancy in \eqref{eq:orig_5_3}. Both states of \eqref{eq:orig_5_4} have positive-entropy shells in the same sector. The lower bound $\tfrac14 L^{-4}$ is exponentially larger than $e^{-Ls(e)/2+o(L)}$ at the fixed nonzero limiting frequency. This proves the thermal and spectral parts of Theorem~\ref{thm:spin_half}.

\subsection{Configuration connectivity and the local bond algebra}
\label{app:C8}

For $L\ge4$ and every density in \eqref{eq:orig_5_1}, the noncancellation conditions on $\mathcal A(l,r)$ allow every adjacent opposite-spin exchange in the configuration graph of $H_L$. Sorting a binary string by adjacent transpositions proves connectivity at fixed magnetization. Both contributing triples matter. For example the periodic sum of the exchange on sites $1,2$ minus the exchange on $2,3$ vanishes. We next study simultaneous commutation with each individual translate $h_i$.

Let $\mathcal H_m=\ker(M_L-mI)$ and $h^{(q)}=h|_{\ker(Q_{\rm loc}-qI)}$ for $q=-3,-1,1,3$.

\begin{proposition}[the full three-site commutant]
\label{prop:C_comm_full}
Let $\mathcal U_{1/2}^{\rm irr}$ be the set of $h$ in \eqref{eq:orig_5_1} with eight distinct eigenvalues and with every off-diagonal entry of each of $h^{(1)},h^{(-1)}$ nonzero in the spin basis. This set is open in $\mathcal V_{1/2}$, nonempty, dense and of full Lebesgue measure relative to $\widetilde{\mathcal U}_{1/2}$. For every $h$ in this one set and \textbf{every integer $L\ge6$},
\begin{equation*}
 \begin{gathered}
 \mathcal A_L(h)=\operatorname{Alg}_{\mathbb C}\{I,h_i:i\in\mathbb Z/L\mathbb Z\},\\
 \mathcal A_L(h)'=\mathbb C[M_L]
   =\bigoplus_{m=-L,-L+2,\ldots,L}\mathbb C\,\mathbf1_{\{m\}}(M_L) .
 \end{gathered}
\end{equation*}
The same conclusion holds throughout the possibly larger subset of \eqref{eq:orig_5_1} where distinct local charge blocks have disjoint spectra. In particular, the commutant on every nonempty fixed-charge sector is scalar, including $m=0$ for even $L$.

\end{proposition}
\begin{proof}
\textit{Proof strategy.}---Disjointness of local charge-block spectra expresses each three-site charge $Q_i$ as a polynomial in $h_i$, forcing any off-diagonal entry of $X\in\mathcal A_L(h)'$ to carry a three-periodic site difference vector. For $L\ge 6$, swapping a pair of oppositely shifted spins inside a single window while the complement fixes the three-periodic pattern yields an impossible spin value, forcing $X$ to be diagonal and hence a polynomial in $M_L$ by configuration-graph connectivity.

The ambient set \eqref{eq:orig_5_1} is open and nonempty. The discriminant of the local characteristic polynomial and the squared moduli of the six independent upper off-diagonal entries of the two three-dimensional blocks are real polynomials in the twenty density coordinates. The discriminant is nonzero as a polynomial by testing a diagonal matrix with distinct entries. Each entry polynomial is nonzero by independent variation within its block. Their product is a nonzero polynomial. Its nonvanishing locus is open, dense and conull. Intersecting with \eqref{eq:orig_5_1} proves the asserted size of the set. Pairwise spectral disjointness alone is open as well, by continuity of Hermitian eigenvalues.

\textbf{Local spectral interpolation.} If the spectra of distinct blocks are disjoint, each distinct eigenvalue $\theta$ of $h$ belongs to exactly one block, of charge $q(\theta)$. Indeed the charge components of an eigenvector are eigenvectors with the same eigenvalue whenever nonzero. Consequently $Q_{\rm loc}$ acts on the \textit{whole} $\theta$-eigenspace as $q(\theta)I$. The polynomial
\begin{equation*}
 p(t)=\sum_{\theta\in\operatorname{spec}h}q(\theta)
       \prod_{\substack{\eta\in\operatorname{spec}h\\\eta\ne\theta}}
       \frac{t-\eta}{\theta-\eta}
\end{equation*}
satisfies $p(h)=Q_{\rm loc}$. The sums and products use distinct spectral values. Conversely, any common eigenvalue of different blocks rules out this polynomial identity, since a polynomial must be scalar on its eigenspace. Thus block separation is precisely the hypothesis for this interpolation. Local simple spectrum suffices. Tensoring with the identity and translating gives
\begin{equation*}
 p(h_i)=Q_i=Z_i+Z_{i+1}+Z_{i+2}.
\end{equation*}
In particular the degeneracies coming from spins outside the window cause no difficulty.

\textbf{Joint charge constraints.} Take an arbitrary complex linear operator $X\in\mathcal A_L(h)'$. No condition on its charge, adjoint or translation behavior is imposed. Since $X$ commutes with every $Q_i$, a nonzero matrix element $X_{uv}$ between computational words implies
\begin{equation*}
 D_j=u_j-v_j\in\{-2,0,2\},\qquad
 D_i+D_{i+1}+D_{i+2}=0\quad\text{for all }i .
\end{equation*}
Subtracting consecutive equations gives $D_{i+3}=D_i$. If $3\nmid L$, the step three generates the ring, so $D$ is constant and the three-term sum makes it zero. If $3\mid L$, the three residue-class values add to zero. Unless all are zero there must be both a $2$ and a $-2$, and the remaining value must be zero.

Suppose this last nonzero pattern occurs. Choose a three-site window $W$ and let $j,k$ be its sites with $D_j=2,\ D_k=-2$. Thus
\begin{equation*}
 (u_j,u_k)=(+1,-1),\qquad(v_j,v_k)=(-1,+1).
\end{equation*}
Swapping these spins in $u$ gives $u'$ with $u'_j=-1,\ u'_k=+1$. The third spin is unchanged, and the two local words are distinct in the same charge $1$ or $-1$ block. On $\mathcal U_{1/2}^{\rm irr}$ the bond $h_i$ on $W$ has $(h_i)_{u'u}\ne0$.

For the extension using only spectral disjointness in \eqref{eq:orig_5_1}, choose the sites $j,k$ of opposite nonzero differences to be neighbors. Such neighbors always occur since consecutive periods of length three include all cyclic adjacencies of the three residue classes. Of the two windows containing this pair, at least one has $(h_i)_{u'u}\ne0$ since the sum is $\mathcal A(l,r)$ or its conjugate. Use this window for $W$. In both versions the following argument applies.

The complement of $W$ contains $L-3\ge3$ consecutive sites, hence a representative of every residue class. At $L=6$ it contains exactly one from each class. A three-periodic difference agreeing with $D$ there must agree with $D$ everywhere. Apply this fact separately to both products in
\begin{equation*}
 \sum_w(h_i)_{u'w}X_{wv}=\sum_z X_{u'z}(h_i)_{zv}.
\end{equation*}
On the left a nonzero summand requires $w=u'=u$ off $W$ by locality. Then $w-v$ is three-periodic by $X_{wv}\ne0$ and equals $D$ off $W$, so $w=v+D=u$ on the whole ring. There is exactly one nonzero summand, equal to $(h_i)_{u'u}X_{uv}\ne0$. On the right a nonzero summand requires $z=v$ off $W$. The difference $u'-z$ is three-periodic by $X_{u'z}\ne0$ and equals $D$ off $W$, whence $z_j=u'_j-D_j=-3$ and $z_k=u'_k-D_k=3$. Both are impossible. This contradiction proves that $X$ is diagonal for all the stated sizes.

\textbf{Within and between sectors.} Write $X_{uu}=x_u$. For any adjacent unlike spins, choose a three-site window containing them. With all local off-diagonal entries nonzero the associated swap $u\mapsto u'$ has nonzero matrix element in that window, regardless of its third spin. Under the weaker hypothesis one again uses at least one of the two contributing windows. The commutator equation gives
\begin{equation*}
 (x_{u'}-x_u)(h_i)_{u'u}=0 .
\end{equation*}
Adjacent interchanges along a linear ordering of the sites suffice to sort any word with a given number of minus spins. This includes moving one minority spin to any site in the sectors $m=\pm(L-2)$. The sectors $m=\pm L$ are singletons. All other sectors, including $m=0$ when present, obey the same sorting argument. Thus $x_u$ depends only on $m=\sum_j u_j$. Every such function is a polynomial on the $L+1$ distinct values of $M_L$, by finite interpolation. Conversely every $h_i$ commutes with $M_L$, proving equality and dimension $L+1$. Each $\mathcal H_m$ reduces all generators, so a commuting operator on it extends by zero to a commuting operator on the full space. This proves the sector assertion.
\end{proof}

The commutant here concerns individual bonds in the specified representative. Spectral projections of their sum need not commute with each of them. In the real family spin flip intertwines opposite local charges, so those blocks have identical spectra. We prove its commutant statement separately below.

\textbf{Finite-dimensional examples.} Use the two explicit 20-dimensional densities verified in Appendix~\ref{app:F3}. Order the three-spin words lexicographically with $+$ first and index them by $k=0,\ldots,7$. Set
\begin{equation*}
 h=h_*+4^{-900000}W,\qquad W_{kk}=16k.
\end{equation*}
For $k<l$ in the same charge block take $W_{kl}=1+\mathrm i$ in the first example and $W_{kl}=2-\mathrm i$ in the second. Complete by Hermiticity and set all interblock entries to zero. In both cases $m(W)<120$, so even after removing the two indicated Pauli coefficients the remainder has norm at most $360\cdot4^{-900000}<e^{-900000}$. All required hopping amplitudes have positive real part. Within a reference energy the diagonal spacings in units of $4^{-900000}$ are at least 16 and the two Gershgorin radii sum to at most $4\sqrt5$. Distinct reference energies are separated by at least two before perturbation. Scaling the off-diagonal entries from zero to their final values thus keeps one eigenvalue in each disk. Both examples belong to $\mathcal U_{1/2}^{\rm irr}$.

Reduce $\mathbb Z[\mathrm i,1/2]$ to $\mathbb F_{1009}$ by $\mathrm i\mapsto469$, since $469^2\equiv-1\pmod{1009}$ and trial division through 31 proves primality. Flattening matrices as columns gives in each example
\begin{equation*}
 \operatorname{rank}[I,h,\ldots,h^7]
 =\operatorname{rank}[I,h,\ldots,h^7,Q_{\rm loc}]=8.
\end{equation*}
Thus the equations $[Q_i,X]=0$ follow from the modular system. Retain just the matrix units $E_{xy}$ with identical vectors of local charges for $x,y$. For each retained column take every output row of
\begin{equation*}
 [h_i,E_{xy}]=\sum_z (h_i)_{zx}E_{zy}-\sum_z (h_i)_{yz}E_{xz}
\end{equation*}
for every $i$, including rows outside the retained pairs. Eliminate in lexicographic order of $(i,\text{row word},\text{column word})$, subtracting existing unit pivots from the first nonzero entry of a column and normalizing each new pivot. The rank of the full system equals the rank on retained columns plus the number of deleted columns, since every solution has zero deleted coordinates. Both choices give

\begin{equation*}
 \begin{array}{c|r|r|r|r|r}
 L&4^L&\text{retained columns}&\text{rank on retained columns}
    &\text{full rank}&\dim\mathcal A_L'\\ \hline
 6&4096&88&81&4089&7\\
 7&16384&128&120&16376&8\\
 8&65536&256&247&65527&9
 \end{array}
\end{equation*}
At $L=6$ the computation retains 24 off-diagonal unknowns before elimination. A second elimination at this length uses all 4096 matrix units directly and verifies rank 4089 without local interpolation. A nonzero modular minor of the full system lifts to a nonzero minor over $\mathbb C$, while the $L+1$ independent exact magnetization projections supply the matching lower bound on nullity. The computed dimensions are therefore exact over $\mathbb C$.

\begin{lemma}[real bond algebra]
\label{lem:5_8}
For $L\ge4$, every fixed-magnetization configuration graph in \eqref{eq:orig_5_1} or \eqref{eq:orig_5_2} is connected. In \eqref{eq:orig_5_2}, for
\begin{equation*}
 h_i=aZ_iZ_{i+1}-bZ_iZ_{i+2}+t_1 X_{i,1}+t X_{i,2}
\end{equation*}
the commutant of all $h_i$ on $M_L=0$ is exactly $\operatorname{span}\{I,C\}$ on every even ring with $L\ge4$. It becomes scalar on either $C$ eigenspace.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Because spin reversal forces opposite local charge blocks to share eigenvalues, we determine the four-site commutant $\{h_1,h_2\}'$ directly by separating diagonal energies modulo spin flip and exploiting the parity hierarchy between distance-1 and distance-2 hoppings. Expanding any global commutant operator on four consecutive sites then forces commutation with every individual bond $Z_iZ_{i+1}$ and $X_{i,1}$, reducing the commutant on $M_L=0$ to $\operatorname{span}\{I,C\}$.

Connectivity was proved above. We prove the local algebra assertion throughout the box. On four sites let $P_n$ project onto words with $n$ minus spins and $C_4$ complement a word. We claim
\begin{equation}
\{h_1,h_2\}'=\operatorname{span}\{P_n,C_4 P_n:0\le n\le4\}.
\label{eq:orig_5_36}
\end{equation}
Inclusion from right to left is immediate. For the reverse direction write $h_j=D_j+F_j$ with $D_j$ diagonal. The four values $\pm a\pm b$ are separated by more than one, since $2b>1$ and $2(a-b)>1$. The pair $D_1(x),D_2(x)$ determines all four spins up to complement, by determining the two products in each triple. Let $K$ commute with $h_1,h_2$ and write
\begin{equation*}
 a_x=K_{x,x},\quad b_x=K_{x,C_4x},\qquad K=K^0+E
\end{equation*}
where $K^0$ retains just these entries. Subtract an element of the right side of \eqref{eq:orig_5_36} so that both entries vanish at one chosen word of each occupation number. This is possible using $P_n,P_n C_4$. If the remainder is nonzero, normalize its largest entry to modulus one and keep the notation $K$.

For $y\ne x,C_4x$ some diagonal difference has modulus greater than one, so $[K,h_j]=0$ gives $|E_{xy}|\le2(t+t_1)\le4t$. Call an entry odd when the parities of the numbers of minus spins on sites $2,4$ differ. Such entries all belong to $E$. A distance-two hop preserves this parity, an adjacent hop reverses it. Thus the maximal odd modulus $m_o$ satisfies $m_o\le2t_1+2t m_o$, giving $m_o\le3t_1$. Accordingly
\begin{equation}
|[E,F_j]_{xy}|\le16tt_1\ \text{on odd entries},\qquad
 |[E,F_j]_{xy}|\le16t^2\ \text{on all entries}.
\label{eq:orig_5_37}
\end{equation}

Write $\Delta_j=D_j(x)-D_j(y)$. In the $xy$ entry of
$\Delta_2[K,h_1]-\Delta_1[K,h_2]=0$ the diagonal commutators cancel. If $x,y$ differ by swapping unlike spins on $1,2$ or $2,3$, only the corresponding $F_j$ connects them and neither connects $x$ to $C_4 y$. Indeed the complementary swaps would be on $3,4$ or $1,4$. The other diagonal difference is nonzero, of modulus greater than one. For $1,2$ this flips the first spin of the second triple, and for $2,3$ both products of the first triple change sign. Thus \eqref{eq:orig_5_37}, $|\Delta_j|\le9$ and division by $t_1$ give
\begin{equation*}
 |a_x-a_y|\le300t,\qquad |b_x-b_y|\le300t .
\end{equation*}
The second inequality follows by applying the first to $K C_4$. The same bounds apply to the $2,4$ swap for $n=1,3$, using the second bound of \eqref{eq:orig_5_37} and dividing by $t$. The complementary word then has different occupation and $D_1$ changes. These edges connect the words for $n=1,3$.

For $n=2$ adjacent swaps on the first three sites connect each of the two classes with last spin fixed. To link them take $x=--++$, $y=+--+$. Here $\Delta_1=-\Delta_2=2a$. In $[K,h_1+h_2]_{xy}$ the distance-two swap on $1,3$ connects $x,y$ and that on $2,4$ connects $x,C_4 y$. Thus
\begin{equation*}
 |a_x-a_y+b_x-b_{C_4y}|\le32t.
\end{equation*}
The same relation holds with $a,b$ entries exchanged by $K C_4$. Since $x,y$ have the same last spin, this links the two classes for both entries. There are at most six words per occupation number, so the preceding path estimates and the chosen zeros give $\max_x(|a_x|,|b_x|)\le10^4t$. Together with $\max|E_{xy}|\le4t$ this contradicts normalization, proving \eqref{eq:orig_5_36}.

A chain operator commuting on $M_L=0$ extends by zero to a commuting operator. Expand in a basis of matrices on the complement of any four consecutive sites. By \eqref{eq:orig_5_36} every local coefficient commutes with $Z_i Z_{i+1}$ and $X_{i,1}$ on the first two sites. Hence the chain operator commutes with each of these for every $i$. The joint bond products determine a word up to flip, so the operator sends $|x\rangle$ to $a_x|x\rangle+b_x|Cx\rangle$. Commuting with the adjacent swaps forces both coefficients constant along the connected graph. Extension by zero from either flip eigenspace proves the last assertion.
\end{proof}

\begin{corollary}[full chain]
\label{cor:C_comm_real}
For the individual translated bonds of \eqref{eq:orig_2_9} in $\Omega_{\rm XXZ}$ and $L\ge4$, $\mathcal A_L(h)'=\operatorname{Alg}_{\mathbb C}\{M_L,C\}$.
Indeed, applying \eqref{eq:orig_5_36} directly on the full chain and using adjacent exchanges in each magnetization sector gives $X|x\rangle=a(M_x)|x\rangle+b(M_x)|Cx\rangle$, where $M_L|x\rangle=M_x|x\rangle$.
Interpolation on the spectrum gives $X=a(M_L)+C b(M_L)$, and both generators commute with every bond. On $M_L=0$ for even $L$ this reduces to $\operatorname{span}_{\mathbb C}\{I,C\}$. $\square$

\end{corollary}

\subsection{Pointwise classification of finite-range additive conservation}
\label{app:C9}

A finite-range additive operator is a sum of arbitrary local matrices supported in intervals of diameter at most $R<\infty$. Coefficients can vary from site to site. On the integer line use coefficientwise local identities, separating the scalar part and subtracting the vacuum energy. On a ring require $L>2(R+2)$ and use circular intervals of that diameter. A classification by a span is understood intersected with the permitted range. In particular it applies to coefficients depending on $L$. We use down spins as particles here,
\begin{equation*}
 n_j=(1-Z_j)/2,\quad b_j^\dagger=S_j^-,\quad b_j=S_j^+,\quad
 N=\sum_j n_j,\quad |\Omega\rangle=|+\cdots+\rangle .
\end{equation*}

\begin{proposition}[Finite-range conservation in the full spin-$\tfrac{1}{2}$ density space]
\label{prop:C_cons_full}
Even for $h=(13/4)Z_1Z_2-Z_1Z_3+v'$ with $m(v')<1/6$ and both vacuum hoppings nonzero, the only finite-range additive operators commuting with $H$ are $\operatorname{span}_{\mathbb C}\{I,N,H\}$. This hypothesis on the original density covers \eqref{eq:orig_5_1}. Since $M_L=LI-2N$ on a ring, it gives the span in Theorem~\ref{thm:spin_half}.

\end{proposition}

\begin{proposition}[Finite-range conservation in the real $J_1$--$J_2$ XXZ family]
\label{prop:C_cons_real}
For $t_1t_2\ne0$ the same span is exact except on
\begin{equation}
2J_1=\eta t_1,\qquad 2J_2=t_2,\qquad \eta=\pm1.
\label{eq:orig_5_38}
\end{equation}
There one adds exactly the two generators $S_\eta^+=\sum_j\eta^j b_j^\dagger$ and $S_\eta^-=(S_\eta^+)^\dagger$, with the staggered case requiring compatible even rings. For $t_1\ne0,\ t_2=0,\ J_2\ne0$ the three-dimensional span is again exact. On the remaining loci $t_1=0$ or $t_2=J_2=0$ there are extra charges on the line and sufficiently large even rings. These alternatives decide existence of extra strictly finite-range charges at every point of $\mathbb R^4$.
\end{proposition}

\textit{Proof of Propositions~\ref{prop:C_cons_full} and~\ref{prop:C_cons_real}.} \textit{Proof strategy.}---Lifting finite-range local commutators to the infinite line and grading by down-spin particle number reduces any conserved operator via a maximal-output-diameter argument (Lemma~\ref{lem:5_9}) to its one-particle neutral symbol or its vacuum creation image. Solving the inhomogeneous one-particle recurrence forces translation invariance, two-body formal scattering symmetry~\eqref{eq:orig_5_42} collapses neutral charges to $\operatorname{span}\{I,N,H\}$, and finite-diameter induction eliminates all charge-changing components off the $SU(2)$ loci~\eqref{eq:orig_5_38}.

We give the common argument first. At a site $I,b^\dagger,b,n$ form a basis. For finite sets $P,Q$ use the normal monomials
\begin{equation*}
 E_{P,Q}=\prod_{i\in P\setminus Q}b_i^\dagger
          \prod_{i\in Q\setminus P}b_i
          \prod_{i\in P\cap Q}n_i .
\end{equation*}
Their supports are $P\cup Q$. Expansion in this basis also justifies the passage from rings to the line. Lift each nonscalar coefficient periodically to the line. Each nonzero commutator of two overlapping terms has support within diameter $R+2<L/2$, so every nonempty output support has a unique lift of that diameter up to a common period. Indeed relative distances from a fixed site have unique representatives of absolute value below $L/2$. The lifted coefficient equations therefore agree exactly with the ring equations. A commutator with the vacuum-subtracted $H$ has zero scalar coefficient by vacuum expectation, also locally since each Hamiltonian term has the vacuum as an eigenvector. Conversely periodic local identities descend on sufficiently large compatible rings. We can therefore use infinite coordinates and later choose compatible periods.

Resolve a commuting operator $Q'$ into charges $k=|P|-|Q|$ under $[N,\cdot]$. Each component commutes separately since $H$ preserves $N$. Take $k\ge0$ by adjunction. With vacuum scalars removed all the equations on finite-particle configurations make coefficientwise sense. In particular $H_m$, the vacuum-subtracted $m$-particle matrix, has finite rows and columns because only terms meeting particles act. A positive-charge vacuum image may be an infinite formal sum of translates. Each fixed output word receives only finitely many contributions to that image because a nonempty set of created sites fixes the support of a pure creation monomial.

\begin{lemma}[maximal output diameter]
\label{lem:5_9}
If the first nonzero input particle number of a component is $m$, its matrix $M:\mathcal H^{[m]}\to\mathcal H^{[n]}$ between the particle-number sectors $\mathcal H^{[r]}=\ker(N-rI)$ ($n=m+k$) satisfies
\begin{equation}
M_{Y,X}\ne0\quad\Longrightarrow\quad\operatorname{diam}(X\cup Y)\le R.
\label{eq:orig_5_39}
\end{equation}
For $m\ge1,\ n\ge2$ such a nonzero matrix cannot intertwine $H_m,H_n$ whenever the largest hop length $d$ is available with fixed nonzero amplitude outwards from the leftmost particle into empty space.
\end{lemma}
\begin{proof}
Indeed vanishing on smaller inputs kills all coefficients with $|Q|<m$ by induction. With lower coefficients zero, on the input $Q$ of size $m$ every surviving monomial must consume the whole input, so the coefficient of $E_{P,Q}$ is the matrix element to $P$. This proves \eqref{eq:orig_5_39}. Let
\begin{equation*}
 D_*=\max_{X,Y:M_{Y,X}\ne0}\operatorname{diam}Y
\end{equation*}
over \textbf{all} columns. Fix a column $X_0$ attaining it, and in that finite column a maximizing output $Y=(j,y_2,\ldots,j+D_*)$ with smallest left endpoint. Move $j$ to $j-d$, giving $Z'$. Its diameter is $D_*+d$, hence $(MH_m)_{Z',X_0}=0$ for every possible intermediate input. Each off-diagonal Hamiltonian element moves just one particle, since distinct binary triples of equal occupation differ by one move. To get back to diameter at most $D_*$ from $Z'$, the left endpoint must move right by $d$, giving $Y$, or the right endpoint must move left by $d$. In the latter case an admissible predecessor still has diameter $D_*$ and smaller left endpoint, excluded in this column. Thus $(H_nM)_{Z',X_0}$ equals the nonzero outward hopping amplitude times $M_{Y,X_0}$. This proves the lemma. The outward amplitude for $d=2$ sees an empty middle site, and for $d=1$ below it is the ordinary nearest-neighbor amplitude. The proof also applies to a purely leftward hop.
\end{proof}

It follows that a neutral conserved operator is determined by its vacuum scalar and one-particle action, and a positive-charge conserved operator by its vacuum image. Indeed the difference of two candidates with the stated data would have first nonzero input $m\ge2$ in the neutral case or $m\ge1$ in the positive case, so the lemma would apply. Existence of a first nonzero input follows from the same induction on the normal monomials.

\textbf{Inhomogeneous neutral coefficients.} Write the one-particle Hamiltonian as $(hf)_j=\sum_{r=-d}^d t_r f_{j+r}$, $t_{-r}=\overline{t_r}$, using the vacuum amplitudes, $t_0=h_0$. In this argument $t_1 t_d\ne0$. For a general density the $t_r$ here are $t_r^{\rm vac}$, independent of the real scaling coordinate $t$ used earlier. A commuting band matrix has symbol at site $j$ given by $P_j(z)=\sum_{r=-R}^R c_r(j)z^r$. Evaluating on $z^j$ gives
\begin{equation}
\sum_{\ell=-d}^d t_\ell z^\ell(P_{j+\ell}(z)-P_j(z))=0 .
\label{eq:orig_5_40}
\end{equation}
The solution space of fixed width is finite dimensional. The highest coefficient gives $c_R(j+d)=c_R(j)$, and descending through powers $r+d$ determines $t_d(c_r(j+d)-c_r(j))$ from higher coefficients, leaving at most $d$ initial values at each step. Shift is invertible. For a shift eigenvector $P_j=\lambda^j P$, \eqref{eq:orig_5_40} gives $P(z)\sum_\ell t_\ell(\lambda^\ell-1)z^\ell=0$. The Laurent ring has no zero divisors, and $t_1\ne0$ forces $\lambda=1$. A nontrivial Jordan chain would give $P_j=P+jQ,\ Q\ne0$, forcing $Q(z)\sum_\ell\ell t_\ell z^\ell=0$, impossible. Thus the one-particle matrix is translation invariant. Its translate minus itself vanishes, so the same is true of the whole neutral operator by Lemma~\ref{lem:5_9}.

\textbf{Two-body mixing for $d=2$.} Write
\begin{equation*}
 h(p)=h_0+t_1e^{ip}+\bar t_1e^{-ip}+t_2e^{2ip}+\bar t_2e^{-2ip},
 \qquad q(p)=\sum_{\ell=-M}^M q_\ell e^{i\ell p}
\end{equation*}
for the Hamiltonian and vacuum-subtracted charge symbols. No reality condition on $q$ is assumed. For a two-particle formal wave $e^{is(2j+r)}u_r$ at $(j,j+r)$, define
\begin{equation*}
 A_s=t_1e^{is}+\bar t_1e^{-is},\qquad B_s=t_2e^{2is}+\bar t_2e^{-2is}.
\end{equation*}
For this calculation abbreviate these by $A',B'$. When $r\ge3$, no triple meets both particles, and the left and right changes of separation give
\begin{equation*}
 (E-2h_0)u_r=A'(u_{r+1}+u_{r-1})+B'(u_{r+2}+u_{r-2}).
\end{equation*}
Hermiticity for real $s$ puts all changes to this truncated half-line matrix in the first two rows and columns, since the other rows already agree. Thus
\begin{equation*}
 \begin{aligned}
 (E-2h_0)u_1&=A'u_2+B'u_3+Uu_1+Wu_2,\\
 (E-2h_0)u_2&=A'(u_1+u_3)+B'u_4+\bar W u_1+Vu_2 .
 \end{aligned}
\end{equation*}
For real XXZ, $U=4J_1+B', V=4J_2,W=0$. This follows by expanding $Z=1-2n$, with the crossing of the adjacent pair by a length-two hop contributing $B'$ to $U$. In Proposition~\ref{prop:C_cons_full},
$V=-4+v'_{101}-v'_{100}-v'_{001}+v'_{000}$, using diagonal entries on occupation strings. Only the triple containing both endpoints contributes to this mixed difference, so $V\ne0$.

Set $x=z+z^{-1}$ for the geometric solution $z^r$. The free equation reads
\begin{equation*}
 E-2h_0=A'x+B'(x^2-2),\qquad x'=-A'/B'-x .
\end{equation*}
A pure $x$ channel satisfies $u_0=xu_1-u_2,\ u_{-1}=(x^2-1)u_1-xu_2$. Comparing the free extension with the boundary gives the matrix
\begin{equation}
\begin{pmatrix}
 U+B'-A'x-B'x^2&W+A'+B'x\\
 \bar W-B'x&V+B'
 \end{pmatrix}.
\label{eq:orig_5_41}
\end{equation}
Its determinant has quadratic coefficient $-B'V$. In the real family it is
$(4J_1+2B')(4J_2+B')-4J_2(A'x+B'x^2)$, nonzero as a polynomial for generic $s$ even at $J_2=0$, since $B'$ is nonconstant.

Fix $s$ with $B'\ne0$ and determinant polynomial nonzero. Off finitely many exceptional complex energies the two channels are distinct, avoid $\pm2$, and both boundary determinants are nonzero. There are four independent geometric solutions by their distinct roots and the Vandermonde determinant. The two boundary equations leave dimension at least two. Every nonzero solution contains both channels. A solution vanishing on a tail vanishes everywhere by backward recursion using $B'\ne0$, down to the row $r=3$ which determines $u_1$. All these assertions are about formal sequences, so neither propagating channels nor square summability is necessary.

At sufficiently large separation a neutral local operator with vacuum scalar removed acts as the sum of its one-particle actions, since its support cannot meet both particles. Thus the $x$ channel has multiplier $G_s(x)=q(s+k)+q(s-k)$, $z=e^{ik}$. This is polynomial in $x$. If the two multipliers differed, applying the commuting two-particle charge minus $G_s(x')I$ to a nonzero formal solution would give a solution with a nonzero pure $x$ tail. Finite bandwidth makes the operation well-defined on formal waves. Translation invariance preserves the total momentum, and backward recursion extends the pure tail to the boundary, contradicting \eqref{eq:orig_5_41}. Consequently
\begin{equation}
G_s(x)=G_s(-A_s/B_s-x).
\label{eq:orig_5_42}
\end{equation}
This holds as a polynomial identity in $x$. Clearing denominators extends the coefficient identities in $e^{is}$ through all exceptional $s$, including zeros of $B_s$.

Indeed $G_s=2q_0+\sum_{\ell=1}^M Q_\ell(s)P_\ell(x)$, with $Q_\ell=q_\ell e^{i\ell s}+q_{-\ell}e^{-i\ell s}$ and $P_\ell(z+z^{-1})=z^\ell+z^{-\ell}$. The recurrence $P_{\ell+1}=xP_\ell-P_{\ell-1}$, $P_0=2,P_1=x$, shows monicity for $\ell>0$ and no term of degree $\ell-1$. For a nonconstant symbol take the actual top degree $M$. Comparing the top powers in \eqref{eq:orig_5_42} forces $M$ even and
\begin{equation*}
 2B_s Q_{M-1}=M A_s Q_M .
\end{equation*}
For $M\ge4$ the left side has no harmonics $\pm(M-1)$, while the right gives $M\bar t_1 q_M,Mt_1 q_{-M}$, impossible. For $M=2$, comparing $3,1,-1,-3$ gives
\begin{equation*}
 q_1/t_1=q_{-1}/\bar t_1=q_2/t_2=q_{-2}/\bar t_2 .
\end{equation*}
Hence $q=c_0+c_1 h$. Subtract the corresponding combination of $N,H,I$ and use Lemma~\ref{lem:5_9}. This finishes neutral conservation for $d=2$.

\textbf{Charge-changing components.} For $k>0$ write the conserved component as $Q$ and its nonzero vacuum image as $\psi$. This formal zero-energy solution of $H_k\psi=0$ has bounded configuration diameter, but its left endpoint need not be bounded. For $k\ge3$, choose a nonzero configuration of maximum diameter and, among these, maximum first gap $y_2-y_1$. Moving the leftmost particle outward by $d$ gives the same predecessor alternatives as in Lemma~\ref{lem:5_9}. The other possible predecessor has its left endpoint moved out by $d$ and its right endpoint moved inward by $d$, while the second particle remains in place if the diameter bound is respected. It has strictly larger first gap. This is impossible, leaving a single nonzero contribution to $H_k\psi$. This argument works for both $d=1,2$.

For $k=2$, put $\psi_r(j)=\psi(j,j+r)$, zero for $r>R$. When $d=2$, the row at separation $r+2$ gives
\begin{equation*}
 t_2\psi_r(j+2)+\bar t_2\psi_r(j)=\text{terms at larger separations}.
\end{equation*}
Descending in $r$ gives a shift-invariant solution space of dimension at most $2R$. If nonzero, it contains a shift eigenvector $\psi_r(j)=\lambda^j a_r$. At its highest nonzero separation $D'$, $t_2\lambda^2+\bar t_2=0$, so $|\lambda|=1$. It suffices, therefore, to exclude bounded solutions in Proposition~\ref{prop:C_cons_full}. At the unified center
\begin{equation*}
 H_*-E_\Omega=-9N+13\sum_j n_j n_{j+1}-4\sum_j n_j n_{j+2}.
\end{equation*}
The two-particle energies are $-5,-22,-18$ at separations $1,2,\ge3$. At most six triples meet two particles and the vacuum-subtracted row norm per triple is at most $2m(v')$, so the perturbation has row norm at most $12m(v')<2$. Taking the supremum norm in the zero-energy equation gives $5\|\psi\|_\infty\le12m(v')\|\psi\|_\infty$, excluding any bounded nonzero solution. In the real family write $\lambda=e^{2is}$ and absorb $e^{isr}$ in the coefficients. The top row requires $B_s=2t_2\cos2s=0$, hence $A_s=2t_1\cos s\ne0$. The row $D'+1$ then gives $A_s a_{D'}=0$, also for $D'=1$ since $W=0$ in the boundary equations. This excludes $k=2$ for $d=2$.

For $k=1$, write $\psi=\sum f_j|j\rangle$, $Q_0=\sum f_j b_j^\dagger$, $D'=Q-Q_0$. If $D'\ne0$ its first nonzero input has $m\ge1$. Now $[H,D']=-[H,Q_0]$ vanishes on all lower inputs and the right side has support diameter at most two. The proof of Lemma~\ref{lem:5_9} exhibits a nonzero commutator entry of output diameter at least $1+d$, whereas the coefficient induction in \eqref{eq:orig_5_39} applied to the right side bounds this by two, since that commutator vanishes on every smaller input. For $d=2$ this forces $Q=Q_0$. Project onto the part with exact Pauli support $\{j,j+1\}$. Commutation with one site preserves exact support of any surviving Pauli product since the single-site commutator is traceless. For the bond $JZ_jZ_{j+1}+\tau b_j^\dagger b_{j+1}+\bar\tau b_{j+1}^\dagger b_j$, using $[Z,b^\dagger]=-2b^\dagger,\ [b,b^\dagger]=Z$, the equations are
\begin{equation*}
 -2J f_j+\tau f_{j+1}=0,\qquad -2J f_{j+1}+\bar\tau f_j=0 .
\end{equation*}
In Proposition~\ref{prop:C_cons_full}, $|J-13/4|,|\tau|\le2m(v')$ because at most two translates contribute and averaging the spectator spin bounds each coefficient by $m(v')$. Thus $4J^2>|\tau|^2$ and all $f_j$ vanish. This proves Proposition~\ref{prop:C_cons_full}.

For the real family take $J=J_r,\tau=t_r$ and replace $j+1$ by $j+r$ for each distance. The first distance forces $f_j=f_0\eta^j$, $2J_1=\eta t_1$ with $\eta=\pm1$ for a nonzero solution. The second forces $2J_2=t_2$. Conversely these conditions solve every bond equation, giving precisely \eqref{eq:orig_5_38} and the adjoints. Their commutator gives $2N-L$ with the particle-raising convention, the ordinary or staggered $SU(2)$ algebra. This completes Proposition~\ref{prop:C_cons_real} when both hoppings are nonzero.

\subsection{The real boundary $t_2=0,\ t_1J_2\ne0$}
\label{app:C10}

Here write $t=t_1,\ V_1'=4J_1,\ V_2'=4J_2$, with primes to distinguish potentials from exchange sums. The largest hop has length one. Lemma~\ref{lem:5_9} and \eqref{eq:orig_5_40} still give uniqueness from one-particle data and translation invariance for neutral charges.

\textbf{Neutral operators.} Use the Jordan--Wigner fermions $c_j$ for down spins, obtained by multiplying $b_j$ by the string of $1-2n_i$ to the left. Neutral products have an even number of endpoints, so the exterior strings cancel and the correspondence preserves interval locality. Put
\begin{equation*}
 F_d=\sum_j c_j^\dagger c_{j+d},\qquad
 D'=\sum_j\sum_{r=1}^2 V_r' n_j n_{j+r},\qquad
 H=t(F_1+F_{-1})+D'+\mu N+\text{scalar}.
\end{equation*}
Indeed for adjacent sites the intervening string is empty. Grade a normal-ordered neutral fermion monomial by the sum of annihilation positions minus the sum of creation positions. This is bounded at fixed range, invariant under translations and additive in products since a contraction removes equal positions. Write $Q=\sum_g Q_g$ and assume its top grade is $M\ge2$. Then $[F_1,Q_M]=0$. The purely leftward version of Lemma~\ref{lem:5_9} and translation invariance give $Q_M=c F_M$, $c\ne0$, since $F_M$ commutes with $F_1$ (their one-body shifts commute and quadratic commutation is the one-body commutator). Comparing grade $M$ gives
\begin{equation}
t[F_1,Q_{M-1}]=c[F_M,D'] .
\label{eq:orig_5_43}
\end{equation}
A quadratic commutator preserves the number of creators and annihilators in a normal product, by acting on one factor at a time. The right side is purely two-body. Every higher body component on the left must thus commute with $F_1$ and vanish by Lemma~\ref{lem:5_9}. Hence $Q_{M-1}=c'F_{M-1}+\mathcal W$, with $\mathcal W$ purely two-body.

Use variables $z$ for geometric one-particle waves $z^j$, $P_m(Z)=\sum_i z_i^m$. On a Slater determinant $F_m$ has eigenvalue $P_m$ by linearity in the factors. Suppress the common total momentum constraint. At $xy=uv$ the two-body kernel of $D'$ is
\begin{equation*}
 \mathcal V(x,y;u,v)=\sum_{r=1}^2 V_r'(y^{-r}-x^{-r})(v^r-u^r).
\end{equation*}
Indeed the two antisymmetric waves evaluated on $j,j+r$ give the factors $(xy)^{-j}(y^{-r}-x^{-r})$ and $(uv)^j(v^r-u^r)$. Thus \eqref{eq:orig_5_43} determines
\begin{equation}
\mathcal W(x,y;u,v)=\frac ct
 \frac{x^M+y^M-u^M-v^M}{x+y-u-v}\,\mathcal V(x,y;u,v) .
\label{eq:orig_5_44}
\end{equation}
The quotient is polynomial on the constraint because $x^m+y^m$ obeys the recursion with coefficients $x+y,-xy$. At fixed product the numerator is a difference of values of the same polynomial in the sum, hence divisible by the difference of the sums. Cancellation is valid in the Laurent ring after eliminating $v=xy/u$.

For clarity, these kernels can first be computed on arbitrarily large periodic \textbf{fermion} rings. A local even fermion identity on the line periodizes there by the same support-lifting argument, with the canonical anticommutation signs in local order. For normalized waves each two-body kernel has an extra factor $1/L$ and each genuine three-body kernel $1/L^2$, from the free sum over a translated position. Matrix identities for ordered distinct momenta with no shared spectator, after removing these factors, are Laurent polynomial identities on the product constraint. Indeed the allowed unit phases on arbitrarily large rings are dense there after eliminating the last variable, and a Laurent polynomial vanishing on a product of circles has all Fourier coefficients zero. Thus extension to nonzero complex variables is justified \textbf{before} imposing any further resonance.

In grade $M-1$ one has
\begin{equation*}
 t[F_1,Q_{M-2}]+[D',Q_{M-1}]+t[F_{-1},Q_M]=0 .
\end{equation*}
Take disjoint triples $Z,W$ with the same product $\mathcal P$ and $P_1(Z)=P_1(W)$. The first kernel vanishes by the latter identity, the last commutator vanishes identically, and $[D',c'F_{M-1}]$ cannot connect triples without a common momentum. For $[D',\mathcal W]$ each intermediate triple must contain an output spectator $z_i$, an input spectator $w_j$, and $b_{ij}=\mathcal P/(z_iw_j)$. Order the intermediate triple as $(z_i,w_j,b_{ij})$. Deleting the spectators in the two determinants gives sign $(-1)^{i+1+j+2}$, the same up to a common minus for all terms. Repeated intermediate momenta give zero by antisymmetry. Inserting \eqref{eq:orig_5_44}, let $Y=(z_i,w_j,b_{ij})$. The denominator for the input pair is $P_1(Y)-P_1(W)$, and for the output pair it is $P_1(Z)-P_1(Y)$. They are opposite on the chosen resonance. Subtraction in the commutator therefore cancels the intermediate $P_M(Y)$ in the two numerators. Up to an overall sign the necessary identity is
\begin{equation}
\begin{aligned}
 0&=\frac ct [P_M(Z)-P_M(W)]\,\mathcal S(Z,W),\\
 \mathcal S(Z,W)&=\sum_{i,j=1}^3
 \frac{(-1)^{i+j}\mathcal V(Z_{\hat i};w_j,b_{ij})
                   \mathcal V(z_i,b_{ij};W_{\hat j})}
 {z_i+w_j+b_{ij}-P_1(W)} .
 \end{aligned}
\label{eq:orig_5_45}
\end{equation}
Here deletion retains the order in each pair. The spectator calculation holds at generic variables before specialization with the polynomial quotients of \eqref{eq:orig_5_44}, so \eqref{eq:orig_5_45} is valid wherever its displayed denominators are nonzero.

Take $Z=(-2,2,6),\ W=(-3,1,8)$. Their sums are 6, products $-24$. For this choice all nine denominators are nonzero and equal to the entries of
\begin{equation*}
 \begin{pmatrix}
 -15&5&3/2\\ -3&-15&5/2\\ -5/3&-3&15/2
 \end{pmatrix}.
\end{equation*}
For an exact arithmetic check, use
$\mathcal V=(y^{-1}-x^{-1})(v-u)[V_1'+V_2'(y^{-1}+x^{-1})(v+u)]$.
Summing the three products in each row of \eqref{eq:orig_5_45} gives
\begin{equation*}
 \begin{array}{c|rrr}
 i&(V_1')^2&V_1' V_2'&(V_2')^2\\\hline
 1&308/27&1078/15&-244013/2430\\
 2&-2464/135&-154/9&-33187/2430\\
 3&308/45&-2464/45&0\\\hline
 \text{sum}&0&0&-3080/27
 \end{array}
\end{equation*}
Thus $\mathcal S(Z,W)=-\frac{3080}{27}(V_2')^2\ne0$, with $V_2'=4J_2$. Also $8^M>6^M+2\cdot2^M+3^M+1$ at $M=2$ and for every higher $M$ by division by $8^M$. The two power sums differ. This contradicts \eqref{eq:orig_5_45}.

Applying the same argument to the adjoint leaves only grades $0,\pm1$. The extreme equations give $Q_1=c F_1,\ Q_{-1}=c'' F_{-1}$, allowing zero coefficients. Grade one gives $[F_1,Q_0-(c/t)D']=0$, so $Q_0=(c/t)D'+c_0N+c_1 I$ by grade zero and Lemma~\ref{lem:5_9}. Grade minus one forces $c''=c$ since $[F_{-1},D']\ne0$, as seen by increasing a pair separation from two to three. This finishes the neutral case.

\textbf{Charge two.} Charges $k\ge3$ were excluded by the first-gap argument. For charge two the top separation equation is now $t(\psi_{D'}(j+1)+\psi_{D'}(j))=0$. The same descending recurrence from row $r+1$ leaves at most one initial value per separation. The space of conserved components of a fixed range injects equivariantly into this finite-dimensional shift space by its vacuum image. If nonzero, choose a shift eigenoperator $Q$. Its top separation forces eigenvalue $-1$. The antilinear involution $Q\mapsto C Q^\dagger C$ preserves this space and eigenvalue, so a nonzero fixed vector is obtained by taking the real or imaginary part with respect to that involution. Then $[Q^\dagger,Q]$ is a neutral finite-range conserved operator, odd under $C$. By the neutral classification, on any sufficiently large compatible even ring it equals $b_0(L/2-N)$. Indeed the fixed-vector relation gives $C Q C=Q^\dagger$, and flip fixes $H$ and sends $N$ to $L-N$. Commutators of additive operators are additive of finite range, since disjoint terms commute. Periodization is possible because the coefficients have period two. The vacuum expectation gives $b_0 L/2=\|Q|\Omega\rangle\|^2>0$. Since $Q^\dagger|\Omega\rangle=0$, commuting $Q^\dagger$ past the $r$ factors of $Q^r$ and using $[N,Q]=2Q$ gives a coefficient $b_0\sum_{j=0}^{r-1}(L/2-2j)$. Thus
\begin{equation*}
 Q^\dagger Q^r|\Omega\rangle
 =b_0 r(L/2-r+1)Q^{r-1}|\Omega\rangle .
\end{equation*}
It follows successively that $Q^{L/2}|\Omega\rangle\ne0$. We are free to periodize the line identity at arbitrarily large $L\equiv2\bmod4$. Then $L/2$ is odd and this would be a fully occupied vector of shift eigenvalue $-1$, although the fully occupied word has eigenvalue $+1$. This contradiction excludes charge two.

\textbf{Charge one.} Again write $Q=Q_0+D''$ with $Q_0=\sum f_j b_j^\dagger$, $D''|\Omega\rangle=0$. On a one-particle input, the maximal output diameter of $D''$, if nonzero there, is at most one. Indeed the extreme entry of $[H,D'']$ would otherwise have diameter greater than two by Lemma~\ref{lem:5_9}, contradicting $-[H,Q_0]$ as before. Set $g_j(x)=\langle j,j+1|D''|x\rangle$. The $(j,j+2),x$ entry of the commutator is
\begin{equation*}
 t(g_j(x)+g_{j+1}(x))+
 V_2'(f_{j+2}\delta_{x,j}+f_j\delta_{x,j+2})=0 .
\end{equation*}
Indeed the first two terms come from hopping out of an adjacent pair. The free single-creation part of $[H,Q_0]$ is zero by $H_1 f=0$, and the occupation corrections from the nearest hop and nearest potential create adjacent pairs only. The distance-two density interaction gives exactly the displayed Kronecker terms. For fixed $x$, $g_j(x)$ is finitely supported by \eqref{eq:orig_5_39}. Multiplication by $(-1)^j$ and summation gives $f_{x-2}+f_{x+2}=0$. Thus $f_{j+4}=-f_j$ and vacuum uniqueness gives the same shift law for $Q$. Take a nonzero eigencomponent with shift eigenvalue $\lambda^4=-1$.

All the coefficients of this eigencomponent have period dividing eight. The real Hamiltonian also conserves the entrywise conjugate $\bar Q$. Then $[Q,\bar Q]=0$ by charge two, and $[Q^\dagger,\bar Q]=0$ by neutrality with shift eigenvalue $\bar\lambda^2\ne1$. Jacobi implies $[[Q^\dagger,Q],\bar Q]=0$. But the neutral classification gives $[Q^\dagger,Q]=a_0 H+b_0 N+c_0 I$. On sufficiently large rings divisible by eight let $M=N-L/2$. Spin flip gives $\operatorname{Tr}MH=\operatorname{Tr}M=0$, and cyclicity gives
\begin{equation*}
 b_0\operatorname{Tr}(M^2)=\operatorname{Tr}(M[Q^\dagger,Q])
 =-\operatorname{Tr}(Q^\dagger Q)<0 .
\end{equation*}
Here $M Q=Q(M+I)$, and $Q$ is nonzero on every sufficiently large compatible ring because its vacuum image survives there. The double commutator is therefore $b_0\bar Q\ne0$, a contradiction. Adjunction deals with negative charges.

\textbf{Remaining real loci.} At $t_1=0$ the even and odd sublattice occupations are separately conserved on the line or even rings, giving an extra staggered sum. With both hoppings zero every local diagonal operator commutes. At $t_1\ne0,\ t_2=J_2=0$ put
$h_{12}=\sum_{\alpha=x,y,z}j_\alpha\sigma_1^\alpha\sigma_2^\alpha$
with $j_x=j_y=t_1/2,\ j_z=J_1$. Then $\mathrm i\sum_i[h_{i,i+1},h_{i+1,i+2}]$ is an extra charge. To verify it, in the commutator with the chain the four-site contributions cancel in pairs by Jacobi and disjointness of the outside bonds. For the remaining terms,
\begin{equation*}
 [h_{12}+h_{23},[h_{12},h_{23}]]
 =4\sum_\alpha j_\alpha\!\sum_{\gamma\ne\alpha} j_\gamma^2
 (\sigma_2^\alpha\sigma_3^\alpha-\sigma_1^\alpha\sigma_2^\alpha).
\end{equation*}
Indeed the inner bracket has terms $2i j_\alpha j_\gamma\epsilon_{\alpha\gamma\delta}\sigma_1^\alpha\sigma_2^\delta\sigma_3^\gamma$. In the outer bracket the Pauli products with equal first or last index give the two displayed bonds, and equal middle index gives opposite $1,3$ terms by $\sigma^\alpha\sigma^\gamma=\delta_{\alpha\gamma}I+i\sum_\delta\epsilon_{\alpha\gamma\delta}\sigma^\delta$. The sum telescopes. The three-site $x,z,y$ coefficient is nonzero, proving independence. This completes Propositions~\ref{prop:C_cons_full} and~\ref{prop:C_cons_real}. Since $m(h-h_*)<0.004+e^{-900000}<1/6$ on \eqref{eq:orig_5_1} before centering, and \eqref{eq:orig_5_2} avoids \eqref{eq:orig_5_38}, the additive classification holds pointwise on all the stated open sets. Together with Propositions~\ref{prop:C_parity}--\ref{prop:C_comm_full}, Lemma~\ref{lem:5_8}, \eqref{eq:orig_5_3}--\eqref{eq:orig_5_4} and the simultaneous size assertions of Appendix~\ref{app:C6}, this proves Theorem~\ref{thm:spin_half}. $\square$

\section{Whole-Window Convex-Trace Compression, All-Time Dynamics, and Entanglement Dichotomy}
\label{app:D}

\subsection{Parameters and conventions}
\label{app:D1}

A quadratic-form bound on an entire spectral window controls every coherent superposition in it for all real times. For almost every fixed interaction considered below, the two unitarily dressed single-charge spin words have enough weight in such windows to retain a positive gap from the thermal defect density, whereas bare single-charge words have exponentially small weight in their own windows when their active bulk can fluctuate. We prove Theorem~\ref{thm:dynamics}.

All logarithms are natural. Use periodic boundary conditions, with every translate of a density counted once. A word denotes its normalized computational ket. Write $\mathsf T$ for translation by one site and $\mathscr H_L(h)$ for the sum of translates of a local density $h$. In the spin chains the charge is $M=\sum_i Z_i$, with $Z$ diagonal in the order $+,0,-$ or $+,-$ and eigenvalues $1,0,-1$ or $1,-1$, respectively. Averaging a local term over the charge rotations preserves a charge-invariant translation sum. All projections include the indicated endpoints and full multiplicities unless a partition assigns a common endpoint to just one adjacent piece. Set
\begin{equation*}
 \Pi_k=L^{-1}\sum_{j=0}^{L-1} e^{-ikj}\mathsf T^j,\quad
 k\in(2\pi/L)\mathbb Z_L,\qquad
 P_p=\mathbf1_{\{|H_L-\Lambda_{p,L}|\le w_L\}},\quad P_{p,k}=\Pi_kP_p
\end{equation*}
in the stated charge sector. Write $y(t)=e^{-itH_L}y$, $\langle O\rangle_y=\langle y,Oy\rangle$, $\langle O\rangle_\rho=\operatorname{Tr}(\rho O)$, and $S(\rho)=-\operatorname{Tr}\rho\log\rho$. Unless specified otherwise, state vectors have norm one. A bar denotes the Ces\`aro limit of the average over $[0,T]$ as $T\to\infty$ at fixed $L$. For a thermal center $E_L$ and total-energy half-width $\Delta$, let $\Pi_{\rm mc}$ be the projection onto $[E_L-\Delta,E_L+\Delta]$ in the stated sector and $\rho_{\rm mc}=\Pi_{\rm mc}/\operatorname{Tr}\Pi_{\rm mc}$.

In both spin chains take $4\mid L$, $M=0$, and $w_L=e^{-3L/2}$ about the center \eqref{eq:orig_7_12}. The estimates also hold for each fixed choice $w_L=e^{-\beta L}$, $\log d<\beta<4$, with $d$ the local dimension. Use the words and integer lengths
\begin{equation*}
 \begin{array}{c|l|l}
 S & c & \text{lengths}\\ \hline
 1 & c_1=+^p0^z-^p0^z & p+z=L/2,\quad p,z\in2\mathbb N,\quad L/10\le p,z\le2L/5\\
 1/2 & c_{1/2}=+^{2p}(-+)^q-^{2p}(+-)^q
   & p+q=L/4,\quad p\ge L/16,\quad q\ge3L/64 .
 \end{array}
\end{equation*}
The local tests and their sums are
\begin{equation*}
 \begin{array}{c|c|c}
 S&a_i&N=\sum_i a_i\\ \hline
 1 & w_i=I-\sum_{s\in\{+,0,-\}}|ss\rangle\langle ss|_{i,i+1}& W\\
 1/2 &(I-Z_iZ_{i+2})/2&B_{\rm def}.
 \end{array}
 \qquad A_L=D_L^{\rm def}=N/L .
\end{equation*}
The preparation is $y=D_Lc$, with the unitary of Lemma~\ref{lem:7_6}. In the conventions for the two spins this means $y_1=U_Lc_1$ and $y_{1/2}=U_L^\dagger c_{1/2}$. The thermal comparison uses $E_L=\mu_y=\langle H_L\rangle_y$ unless another center is given. The target density intervals are $I_1=[-0.599,0.599]$ and $I_{1/2}=[-2,1]$.

For a matrix $h$ let $|h|_*$ be the larger of its maximum absolute row and column sums. Use these two open neighborhoods in the real spaces of Hermitian charge-preserving densities, before any quotient by telescoping terms.
\begin{equation*}
\begin{array}{ll}
 S=1:& h=\operatorname{diag}(d_{ab})+V,\qquad
 d_*=\begin{pmatrix}1&3/20&21/20\\3/20&-1&3/20\\21/20&3/20&1\end{pmatrix},
 \\
 & \max|d_{ab}-d_{*,ab}|<10^{-4},\quad
             \operatorname{diag}V=0,\quad |V|_*<e^{-1100},\\
 S=1/2:& h=J Z_1Z_2-K Z_1 Z_3+V,\qquad
 |J-13/4|,\ |K-1|<0.002,\quad |V|_*<e^{-1300}.
\end{array}
\end{equation*}
In particular $D_*=\operatorname{diag}_{ab}(d_{*,ab})$ is the spin-one \textbf{bond} operator, and the binary reference Hamiltonian is
\begin{equation*}
                  H_*=\frac{13}{4}\sum_i Z_iZ_{i+1}-\sum_i Z_iZ_{i+2}.
\end{equation*}
For spin one-half take $J,-K$ to be the indicated Pauli coefficients, leaving the other coordinates in $V$. The three-site density may include shorter interactions. Use $g=|\operatorname{offdiag}h|_*$. We abbreviate $H_L,\Lambda_{p,L}$ by $H,\Lambda_p$ at fixed size and put $\|F\|_{\rm HS}^2=\operatorname{Tr}F^\dagger F$. The neighborhoods include the boxes \eqref{eq:orig_4_1}, \eqref{eq:orig_4_3}, \eqref{eq:orig_5_1} and \eqref{eq:orig_5_2}. For the real families \eqref{eq:orig_2_2} and \eqref{eq:orig_2_9} take their intersections with these Appendix~\ref{app:D1} neighborhoods, as in Sec.~\ref{sec:dynamics}. In \eqref{eq:orig_2_2} require both $\max_{ab}|d_{ab}-d_{*,ab}|<10^{-4}$ about $D_*$ and $|V|_*<e^{-1100}$. In \eqref{eq:orig_2_9} require both $\max\{|J_1-13/4|,|J_2+1|\}<0.002$ and $|t_1 X_{1,1}+t_2 X_{1,2}|_*<e^{-1300}$. A uniform magnetic field contributes only its exact sector shift.

\textbf{Energy convention.} In spin one use $H_L(h)=\mathscr H_L(h)$ and $e_\infty(h)=\operatorname{Tr}h/9$. In spin one-half the coordinates above describe the input density. Throughout we use the centered convention of Sec.~\ref{sec:models} and Appendices~\ref{app:C} and~\ref{app:E},
\begin{equation*}
 \mu(h)=2^{-3}\operatorname{Tr}h,\qquad h^\circ=h-\mu(h)I,\qquad
 H_L(h)=\mathscr H_L(h^\circ)=\mathscr H_L(h)-L\mu(h)I .
\end{equation*}
Here $e_\infty(h)$ denotes the tracial energy per site \textbf{of the Hamiltonian in use}, so it is identically zero for the centered binary chain. If a tilde denotes an uncentered quantity, then
\begin{equation*}
 \begin{aligned}
 e_j&=\widetilde e_j-\mu(h),& e&=\widetilde e-\mu(h),\\
 \Lambda_{p,L}&=\widetilde\Lambda_{p,L}-L\mu(h),&
 \mu_y&=\widetilde\mu_y-L\mu(h),& E_L&=\widetilde E_L-L\mu(h).
 \end{aligned}
\end{equation*}
The same rule holds for every total energy, including the bare mean. For every Borel set $B$,
\begin{equation*}
 \mathbf1_{B-L\mu(h)}(H_L(h))=\mathbf1_B(\mathscr H_L(h)).
\end{equation*}
The surface sum $\Gamma$, bulk energy differences, length selection at the shifted target, residuals, and all spectral projections are unchanged under this identification. The scalar cancels from every commutator and relative energy used to build $D_L$. Evolution acquires only the phase $e^{itL\mu(h)}$, so the dressing and every defect expectation are unchanged. Varying $J_2=-K$ leaves $\mu(h)$ fixed since $Z_1 Z_3$ is traceless. This gives the same slope operator in both conventions.

Almost-everywhere statements use Lebesgue measure in real coupling coordinates in each of these spaces separately, including the real families with their own coordinates. We prove the estimates on the neighborhoods before imposing any open restrictions on transition amplitudes. The parameter $s$ in the spin chains adds $sW$ or $s\sum_i Z_iZ_{i+2}$ to the Hamiltonian. Both are independent diagonal directions. The first is available in the spin-one real family because
\begin{equation*}
 w=Z_1^2+Z_2^2-\tfrac12 Z_1Z_2-\tfrac{3}{2}Z_1^2Z_2^2 .
\end{equation*}
Thus adding $sW$ changes $(J_z,K_2,D)$ by $(-s/2,-3s/2,2s)$. In the binary real family we vary $J_2=-K$. The projection $P_{p,k}$ includes the full window at momentum $k$ and zero magnetization. Any further invariant subspace inherits a quadratic-form upper bound by restriction.

\subsection{Convex traces and coherence}
\label{app:D2}

\begin{lemma}[convex-trace second derivative]
\label{lem:7_1}
On a bounded interval $J$, let $H(s)=H_0+sX$ be Hermitian of dimension $N$, $\Lambda$ real $C^2$, $K=H-\Lambda I$, and $P=\mathbf1_{[-w,w]}(K)$, $w>0$. If
$\|X\|+\sup_J(|\Lambda'|+|\Lambda''|)\le C L$, then
\begin{equation}
\int_J\|P(X-\Lambda'I)P\|_{\rm HS}^2\,ds\le C_J NLw .
\label{eq:orig_7_1}
\end{equation}

\end{lemma}
\begin{proof}
Choose $f''(u)=w^{-1}\chi(u/w)$ with $0\le\chi\le1$ smooth, even, equal to one on $[-1,1]$ and zero outside $[-2,2]$, and $f'(0)=0$. Then $|f'|\le2$. For $G=\operatorname{Tr} f(K)$, in any eigenbasis of $K$ with eigenvalues $e_i$,
\begin{equation*}
 \begin{split}
 G'&=\operatorname{Tr} f'(K)K',\\
 G''&=\sum_{i,j}(f')^{[1]}(e_i,e_j)|K'_{ij}|^2+
                     \operatorname{Tr} f'(K)K'' .
 \end{split}
\end{equation*}
The divided difference is $(f'(u)-f'(v))/(u-v)$ off the diagonal and $f''(u)$ on it. For polynomials the formulas follow by differentiating each factor of a power and using trace cyclicity. Uniform polynomial approximation of $f''$ on a compact spectral interval and two integrations give the formulas for $f$, since the divided differences converge uniformly by their integral representation. Every coefficient is nonnegative and the entire window square has coefficient $1/w$, including repeated eigenvalues. Hence
\begin{equation*}
 w^{-1}\|PK'P\|_{\rm HS}^2\le G''+2N|\Lambda''|,\qquad
 |G'|\le2N\|K'\|.
\end{equation*}
Integration proves \eqref{eq:orig_7_1}, by exhaustion if necessary.
\end{proof}

The set on which the compressed norm exceeds $u>0$ has length at most $C_J NLw/u^2$. In particular outside the exceptional set for $u=1$,
\begin{equation}
-P\le P(X-\Lambda'I)P\le P.
\label{eq:orig_7_2}
\end{equation}
We may integrate in bounded coordinate boxes and sum over momenta using $\sum_k N_k\le D^L$ for local dimension $D$. For $O(L)$ centers and $w=e^{-1.5L}$ the exceptional volume is at most $CL^2e^{-(1.5-\log D)L}$. Its tail sum tends to zero for $D=2,3$. Since $P(h)=\mathbf 1_{[-w,w]}(H(h)-\Lambda(h)I)$ projects onto a closed spectral interval, any limit $Q$ of $P(h_k)$ as $h_k\to h$ satisfies $Q\le P(h)$ and hence $\|Q(X-\Lambda'(h)I)Q\|_{\rm HS}\le \|P(h)(X-\Lambda'(h)I)P(h)\|_{\rm HS}$; thus the map is upper semicontinuous and the exceptional set $\{h:\|P(h)(X-\Lambda'(h)I)P(h)\|_{\rm HS}>1\}$ is $F_\sigma$ (Borel measurable). Fubini and the union bound on all sizes beyond any cutoff prove the stated almost-everywhere quantifier. This proof uses no minimum level spacing.

\begin{lemma}[all-time transfer]
\label{lem:7_2}
Let $P$ be an orthogonal projection commuting with $H$ and let $y$ be a unit vector. If $0\le A\le I$, $PAP\le\beta P$, $\beta\ge0$ and $\alpha=\|Py\|^2$, then
\begin{equation}
\sup_t\langle A\rangle_{y(t)}
          \le(\sqrt{\alpha\beta}+\sqrt{1-\alpha})^2 .
\label{eq:orig_7_3}
\end{equation}

\end{lemma}
\begin{proof}
Apply $A^{1/2}$ separately to the two evolved components. The triangle inequality gives
\begin{equation*}
 \|A^{1/2}y(t)\|\le \sqrt\beta\,\|Py(t)\|+\|(I-P)y(t)\|
 =\sqrt{\alpha\beta}+\sqrt{1-\alpha}.
\end{equation*}
For a spectral window $P=\mathbf1_{[-w,w]}(H-\Lambda I)$ and a normalized quasimode $\phi$ of residual $\varepsilon=\|(H-\Lambda I)\phi\|$, $\|(1-P)\phi\|\le\varepsilon/w$ by the spectral theorem. Thus $\sqrt{1-\alpha}\le\|y-\phi\|+\varepsilon/w$.
\end{proof}

Writing $P_{E,k}$ for exact joint projections, direct integration of the finitely many frequencies gives
\begin{equation}
\overline{\langle A\rangle}_y
          =\sum_E\sum_{k,k'}\langle y,P_{E,k} A P_{E,k'}y\rangle .
\label{eq:orig_7_4}
\end{equation}
For example in a diagonal translation-invariant chain all translates of $c_1$ have one energy. Each normalized momentum sum of those translates has wall expectation $4/L$ at a given bond. The word itself has expectation one permanently at an initial interface. Dropping $k\ne k'$ in \eqref{eq:orig_7_4} would give a false answer. For $A_L$ translation invariance kills these terms even before taking the time average, so the compressed inequalities in the momentum blocks add exactly.

We also record two general tools used in the dressing, thermal comparison, and entanglement estimates below: a finite-speed local truncation bound and the ring entropy chain-rule inequality.

\begin{lemma}[local truncation]
\label{lem:7_4}
For a possibly time-dependent Hermitian interaction $K(t)=\sum_X K_X(t)$ let
\begin{equation*}
 j_\mu(t)=\sup_i\sum_{X\ni i}|X|e^{\mu\operatorname{diam}X}\|K_X(t)\|,
 \qquad J_\mu=\int j_\mu(t)\,dt .
\end{equation*}
Over the given time interval, evolution of an observable on $S$ can be restricted to the radius $R$ neighborhood of $S$ at cost at most
$C |S|\|A\|(1+J_\mu)e^{2J_\mu-\mu R/2}$ in norm.

\end{lemma}
\begin{proof}
For an observable $B$ on $Y$, take the supremum of $\|[\alpha_t(A),B]\|/\|A\|$ over $A$ on $S$, denoted by $C_B(S,t)$. Differentiate the commutator. Only terms meeting $S$ enter the derivative of $\alpha_t(A)$. Jacobi's identity puts the commutator with their evolved sum into a homogeneous unitary evolution. Variation of constants bounds the remainder by
\begin{equation*}
 C_B(S,0)+2\sum_{X\cap S\ne\varnothing}\int_0^t\|K_X(u)\|C_B(X,u)\,du .
\end{equation*}
Iterate, using $C_B(X,0)\le2\|B\|\mathbf1_{X\cap Y\ne\varnothing}$. Each chain of intersecting sets covers the distance to $Y$, and summing choices of an overlap site costs at most $|X|$ per step. More precisely the resulting bound is $2\|B\|\sum_{i\in S,l\in Y}M_{il}$, where $M$ is the ordered exponential series of the nonnegative kernels $2\sum_{X\ni i,l}\|K_X(u)\|$, including the identity. Its row sums weighted by $e^{\mu\,{\rm dist}(i,l)}$ are at most $e^{2J_\mu}$ by the triangle inequality and time ordering. This iteration converges by the same exponential bound. Compare full and restricted evolutions by differentiating their composition with one run backwards. The difference is bounded by the integrated commutators of the restricted evolution with omitted terms. For each $l$ in an omitted term either its distance from $S$ exceeds $R/2$ or that term has diameter at least $R/2$. Summing first at $l$ and using the weighted row bound proves the estimate. Reversing time changes none of the bounds. In particular finite-range dynamics on increasing boxes has a norm limit on local observables at every fixed time.
\end{proof}

For any translation-invariant state on $D$ letters, computational measurement has Shannon entropy at least the von Neumann entropy (the diagonal mixes the eigenvalues by squared unitary entries). With $u=\langle d_i\rangle$, reveal the first letter and then at each step whether the letter changed and, if so, which of $D-1$ alternatives occurred. The entropy chain rule gives
\begin{equation}
S(\rho)\le\log D+L[h_2(u)+u\log(D-1)],\qquad
 h_2(u)=-u\log u-(1-u)\log(1-u).
\label{eq:orig_7_7}
\end{equation}

\subsection{A unitary bulk dressing and four localized interfaces}
\label{app:D3}

Write $H_{\rm d}$ for the translation sum of the displayed diagonal part in Appendix~\ref{app:D1}, including the scalar $-L\mu(h)I$ for spin one-half. The remaining perturbation is the sum of the original $V$, so the bounds on $|V|_*$ need no change. In particular $J,K$ belong to $H_{\rm d}$. We can drop the scalar when estimating commutators and restore it in the diagonal energy. The all-zero word in spin one and the two translates of the alternating word in spin one-half are the active backgrounds. The two constant signs are the saturated backgrounds.

\begin{lemma}[unitary removal of bulk transitions]
\label{lem:7_6}
There are translation-invariant, charge-preserving unitaries $D_L$ with
\begin{equation}
\begin{split}
 D_L^\dagger H_L D_L&=J_L+\mathcal E_L,\qquad
 J_L=H_{\rm d}+R^{(L)},\\
 \|\mathcal E_L\|+\|\partial_s\mathcal E_L\|&\le CL e^{-10L},
 \qquad \|\partial_s D_L\|\le CL .                                  
 \end{split}
\label{eq:orig_7_8}
\end{equation}
Here $s$ is the diagonal parameter of Appendix~\ref{app:D1}, and $R^{(L)}$ periodizes terms of length $<L/4$ of an analytic line interaction $R$. Every term acts diagonally on the restrictions of all its ideal backgrounds, on the left and the right. Its off-diagonal part is $O(g)$ in the exponential norm below. The dressing is an ordered product of exponentials of anti-Hermitian interactions whose exponential norms sum to $O(\sqrt a)$, with $a=a_S$ defined in Appendix~\ref{app:D4}. We denote the spin-one dressing by $U_L$ and the binary dressing by $U_L^\dagger$. Thus $D_Lc$ in both cases is a unit vector without any renormalization.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Using the same exponential locality norm as in the holomorphic normal form, we iteratively remove outgoing and incoming transitions from the active bulk phase by unitary exponentials of anti-Hermitian local generators, yielding a translation-invariant unitary $D_L$ with uniformly bounded parameter derivative $\|\partial_s D_L\|\le CL$.

Work first on the line. Represent a translation sum by interval terms $F_l$ of length $l$. Multiple terms of the same length may be counted separately in the norm
\begin{equation*}
 \|F\|_\kappa=\sum_l l e^{\kappa l}|F_l|_* .
\end{equation*}
The matrix norm is submultiplicative, dominates the operator norm and is invariant under padding with identities. Assign brackets of overlapping terms to the union of their intervals. For $0<\delta\le1$,
\begin{equation}
\|[G,F]\|_{\kappa-\delta}\le4\delta^{-1}\|G\|_\kappa\|F\|_\kappa,\qquad
 \frac{\|\operatorname{ad}_G^n F\|_{\kappa-\delta}}{n!}
       \le (4e\|G\|_\kappa/\delta)^n\|F\|_\kappa .
\label{eq:orig_7_9}
\end{equation}
Indeed there are at most $l+m$ relative placements, the union length is at most $l+m$, and $(l+m)^2/(lm)\le 2(l+m)$. The weight loss absorbs $l+m$. Divide the loss equally in the iterated estimate and use $n!\ge(n/e)^n$.

We give bounds on complex neighborhoods to control derivatives. Allow the diagonal deviations in Appendix~\ref{app:D1} to be $<0.0002$ and $<0.003$, respectively, and the bounds on $|V|_*$ to be $e^{-1080}$ and $e^{-1280}$. Complexify the Hermitian density coordinates, so the two opposite matrix entries continue independently. Transpose below means ordinary transpose in the word basis.

\textbf{Sources and local representatives.} A label $u$ is a nonempty finite change of zero relative charge from an active infinite word, modulo simultaneous translation. Place the first change at zero and record the background sign there in the alternating case. If $l(u)$ is the length of the changed span, give coefficient arrays the norm
\begin{equation*}
 |z|_\kappa=\sum_u e^{\kappa l(u)}|z_u|.
\end{equation*}
Let $S_R(F)_u$ be the sum over translates of matrix entries from that background to this particular change, and let $S_L(F)=S_R(F^{\mathsf T})$. Anchoring each output of a local background column at the first changed site gives
$\sigma_\kappa(F):=|S_R(F)|_\kappa+|S_L(F)|_\kappa\le4\|F\|_\kappa$.
The sum is absolute. For $B(z)$ use the matrix unit from the background to the changed word on its span padded with one unchanged site at each end, weighted by $z_u$ and summed over translates. Its input fixes the phase, and its output is never an active input. In the alternating case the first changed spin creates equality with the preceding protection spin. Thus $S_R(B(z))=z,\ S_L(B(z))=0$. With
\begin{equation*}
 C_F=B(S_R(F))+B(S_L(F))^{\mathsf T},\qquad N_F=F-C_F
\end{equation*}
we have $\|C_F\|_{\kappa-\delta}\le 3e^{2\kappa}\sigma_\kappa(F)/\delta$ by $(l+2)e^{-\delta l}\le3/\delta$.

There is a representation of $N_F$ of norm at most $15e^{2\kappa}\|F\|_\kappa$ with each active row and column diagonal. Pad each original term on both sides and subtract each off-diagonal background entry via its one-site-padded changed-span $B$-unit lifted by identities to this common interval. The absolute sum subtracted costs at most four times the matrix norm. On an active input the padded unit for the other phase cannot act, and the reverse units all kill that input. The row statement follows by transposition. Translation summation collects precisely the two sources. The charge extreme of an interval is one dimensional, so the saturated rows and columns are diagonal as well. Padded and unpadded representations here agree as sums over translations.

\textbf{Solving the linear equations.} In spin one let $n(u)$ be the number of nonzero sites. Each has a distinct outgoing bond costing at least $1.15$ over $00$ at the reference point, and at least $1.15-0.0004$ in real part on the complex neighborhood. For the binary chain put $D=\#\{i:Z_i=Z_{i+1}\}$, $T=\#\{i:Z_i\ne Z_{i+2}\}$ on a changed alternating word, and $n(u)=D$. With bond variables $\tau_i=Z_iZ_{i+1}$, $T$ counts switches of $\tau$, so
\begin{equation*}
 K_0=2JD+2KT,\qquad K_{0,*}=6.5D+2T\ge13 .
\end{equation*}
The relative spin sign returns to its original value, hence a nonempty finite change has even $D\ge2$. In both cases the diagonal difference $d(u)$ of $H_{\rm d}$ obeys $\operatorname{Re}d(u)\ge n(u)$.

Define $\mathcal L_F$ by acting on changes with $H_{\rm d}+N_F$, subtracting the background eigenvalue term by term, and reanchoring each output. Equivalently one sums over translates of an input and reads the coefficient of one anchored output. Translation covariance gives this equality by shifting the first changed site of the output back to zero. No vacuum row survives. We have
\begin{equation}
|(\mathcal L_F-d)z|_\kappa\le 4\|N_F\|_\kappa |nz|_\kappa .
\label{eq:orig_7_10}
\end{equation}
Indeed for each length-$l$ term subtract its active diagonal value as a function of the first site, extended by zero on unused letters. The remainder kills every locally active interval. At most $l n(u)$ placements act, each meeting a change and enlarging its span by at most $l$, with column norm at most twice the original one. The subtracted one-site sum relative to the background costs at most $2n(u)| (N_F)_l|_*$ in spin one and vanishes for binary spins by charge neutrality, since every one-site diagonal function is affine in $Z$. This accounts even for long segments translated by one site in the alternating phase.

For $4\|N_F\|_\kappa\le1/2$ invert by the geometric series for $I+(\mathcal L_F-d)d^{-1}$. Solve
\begin{equation*}
 z_R=\mathcal L_F^{-1}S_R(F),\quad
 z_L=-\mathcal L_{F^{\mathsf T}}^{-1}S_L(F),\qquad
 G=B(z_R)+B(z_L)^{\mathsf T}.
\end{equation*}
The transpose is taken \textbf{before} reanchoring. Then $|nz_R|_\kappa+|nz_L|_\kappa\le2\sigma_\kappa(F)$. For Hermitian data $z_L=-\overline{z_R}$, so $G^\dagger=-G$. Acting on the background, the outgoing source of $[G,H_{\rm d}+N_F]$ is $-\mathcal L_F z_R$, by cancellation of the background scalar in the two orders. Transposition reverses the commutator and gives the incoming cancellation. All these identities hold coefficientwise by \eqref{eq:orig_7_10}. Each generator kills the saturated words, since a nonempty neutral change in a span with protection sites has neither a saturated input nor a saturated output.

\textbf{Convergence.} Start at $\kappa_0=106$, put $\delta_j=2^{-j-1}$, $\kappa_{j+1}=\kappa_j-2\delta_j$, and use
\begin{equation*}
 H_{\rm d}+F_{j+1}=e^{\operatorname{ad}G_j}(H_{\rm d}+F_j),\qquad
 F_0=V,\qquad \sigma_j=\sigma_{\kappa_j}(F_j).
\end{equation*}
Keep the commutator representatives in this recursion. The padded decomposition is used to solve the equations and estimate the first commutator. With $\delta=\delta_j,\ \kappa=\kappa_j$,
\begin{equation}
\|F_{j+1}-F_j\|_{\kappa-2\delta}\le e^{545}\delta^{-2}\sigma_j,
 \qquad \sigma_{j+1}\le e^{770}\delta^{-4}\sigma_j^2 .
\label{eq:orig_7_11}
\end{equation}
Here are explicit majorants. For $\|F_j\|_\kappa\le e^{-300}$ one has
$\|N_{F_j}\|_\kappa\le e^{215}\|F_j\|_\kappa$,
$\|H_{\rm d}+F_j\|_\kappa\le e^{323}$, and each of $\|G_j\|_{\kappa-\delta},\|C_{F_j}\|_{\kappa-\delta}$ is at most $e^{216}\delta^{-1}\sigma_j$. The conjugation ratio is bounded by $u=e^{219}\delta^{-2}\sigma_j$. For $u\le1/2$ the increment costs at most $2u e^{323}$. After cancellation the remaining first bracket is $[G_j,C_{F_j}]$ in the source. Its norm is at most $4e^{432}\delta^{-3}\sigma_j^2$. Higher orders cost at most $2u^2 e^{323}$. Multiplication by four for the sources gives \eqref{eq:orig_7_11}.

Initially $\|F_0\|_{106},\sigma_0\le e^{-864}$, using $4l e^{106l}|V|_*$ for $l=2,3$. For $B=e^{774}$, $B16^{j+1}\sigma_j\le(16B\sigma_0)^{2^j}$ by induction. In particular $\sum_j\delta_j^{-2}\sigma_j\le8\sigma_0$. Thus the bounds on $u$ and $\|F_j\|$ close by induction, and $\|F_\infty\|_{104}\le e^{-316}$. The source tends to zero at exponent 104. Take $R=N_{F_\infty}$ in the padded representation. It obeys $\|R\|_{104}\le e^{-101}$. These norm limits are holomorphic by locally uniform convergence. On diagonal data the generators vanish, and the remaining perturbation is simply the diagonal $V$ in padded form. Analyticity on a larger box therefore gives $O(g)$ for the off-diagonal part, including its $s$-derivative. The initial sources are precisely the two amplitudes in the respective definition of $a$, together with their reverse entries. Hence $\sum_j\|G_j\|_{104}\le C\sqrt a$. The construction is translation and charge covariant, and respects reflection and sign reversal when using invariant representatives in the symmetric families. Reflection just reverses the padded interval and reanchors the label.

We record a smaller weight estimate for Taylor bounds. The same iteration with starting weight $6$ and final weight $4$ works for $|V|_*<e^{-200}$ with the same diagonal ranges. In the preceding estimates replace $215,323,216,219,545,770$ by $15,23,16,19,45,70$, respectively. Indeed $15e^{12}<e^{15}$, $6e^{12}<e^{16}$, $3\cdot5e^{18}+1<e^{23}$, and the same two geometric sums suffice. Now $\sigma_0,\|F_0\|_6\le e^{-178}$, the bootstrap bound can be $e^{-120}$, and $B=e^{74}$ works. In particular $\|R\|_4<1$ and $\sum_j\|G_j\|_4\le e^{40}\sqrt a$ on the real slice, using $\sigma_0\le 8e^{12}\sqrt a$ for the length-two outputs. The equations and their Neumann series are independent of the chosen weight. The two constructions coincide where both apply.

\textbf{Passage to a ring.} Truncate each generator to lengths $<L/4$ and form the ordered conjugating product $V_L=\cdots e^{G_1^{(L)}}e^{G_0^{(L)}}$. Take $D_L=V_L^\dagger$ on the real slice. For complex parameters use $V_L^{-1}$. The product and its inverse converge at each $L$. Before regrouping, the sum of absolute commutator majorants at exponent 102 is finite. Indeed distribute a loss of one from 103 equally over $n$ insertions and sum their ordered multiplicities with factorials. The order-$n$ majorant for $n\ge1$ is at most
\begin{equation*}
 \|H_{\rm d}+V\|_{103}(4n)^n
             \Big(\sum_j\|G_j\|_{103}\Big)^n/n! .
\end{equation*}
This is summable by \eqref{eq:orig_7_11}. The same bound applies to the ring, with union lengths capped at $L$ and at most $l+m$ relative placements even when the union fills the ring. A connected term of length $<L/4$ lifts uniquely to the line up to a common translation. Discarded generators and discrepancies have union length at least $L/4$, since supports are never shortened in a bracket. Their total operator norm costs $O(Le^{-102L/4})$. Replacing $F_\infty$ by $N_{F_\infty}$ before truncation costs at most $CL\sum_{l\ge L/4-2}|(F_\infty)_l|_*$ in the comparison, since the full lifted coefficients cancel and only such original terms can be cut off differently. This proves the error bound of \eqref{eq:orig_7_8} on a complex neighborhood. Cauchy's estimate gives its derivative bound on the real boxes.

The generator derivatives have summable norms by the same argument applied to the majorants. Differentiating each real unitary exponential inserts its derivative generator between unitaries in an integral over $[0,1]$, so $\|\partial_sD_L\|\le CL$. This proves the lemma.
\end{proof}

Let $e_{\rm sat}$ or $e_F$ be the mean of the positive and negative saturated densities of $H_{\rm d}+R$, and let $\varepsilon_0$ or $e_A$ be its active density, averaged over one period. Saturated densities are exactly those of the original Hamiltonian, by \eqref{eq:orig_7_8} and the action of the generators on those words.

\begin{lemma}[fixed exterior and gluing]
\label{lem:7_7}
There is a real analytic surface sum $\Gamma$, independent of the lengths in each model, such that
\begin{equation}
\Lambda_{p,L}=
 \begin{cases}
  2p e_{\rm sat}+2z\varepsilon_0+\Gamma,&S=1,\\
  4p e_F+4q e_A+\Gamma,&S=1/2 .
 \end{cases}
\label{eq:orig_7_12}
\end{equation}
At the two reference interactions these energies are $4p-L+3/5$ and $26p-17L/4-5=9p-17q-5$, respectively. There is a neutral vector $f=c+r$ with reference amplitude one and
\begin{equation}
\sum_v e^{100\rho(v)}|r(v)|\le Cg,\qquad
 \|(H_L-\Lambda_{p,L})D_L f\|\le C L e^{-(75/16)L}.
\label{eq:orig_7_13}
\end{equation}
Here the four boxes are formed by cutting each domain at its midpoint, and $\rho$ is the sum of the four maximal distances of changes from the respective steps, counting adjacent sites as distance one and an unchanged box as zero.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Tilting the diagonal Hamiltonian by a charge-proportional chemical potential isolates each single infinite interface step with a strict neutral energy gap, so inverting the dressed off-diagonal perturbation in an exponentially weighted spatial-radius norm produces an analytic, exponentially localized interface eigenvector and surface shift $\xi$. Truncating the four interface states to domain-midpoint boxes and tensoring them cancels all interior bulk transitions, leaving cut-crossing residuals bounded by $O(L e^{-(75/16)L})$.

Work with a single infinite step $\sigma$ from the word in question, including the actual phase of its alternating side. Allow finite modifications $v$ with total charge change zero. Write $d_\sigma(v)$ for the diagonal difference of $H_{\rm d}$. The following comparisons apply to both orientations and either saturated sign $s_0$.

For spin one use the adjusted bond
\begin{equation*}
 d_{ab}-d_{00}-\frac{s_0(a+b)}2(d_{s_0s_0}-d_{00}).
\end{equation*}
Its difference from the step energy is unchanged, since the linear term sums to a multiple of the conserved charge difference. At $D_*$ the costs of $00,s_0s_0$ are zero, those of $s_0\,0,0\,s_0$ are $0.15$, those of $(-s_0)0,0(-s_0)$ are $2.15$, those between opposite signs are $2.05$, and that of $(-s_0)(-s_0)$ is $4$. Let $N_\sigma$ count bonds other than $00,s_0s_0$. A single transition between the two ideal halves fixes a translate of $\sigma$, and neutrality fixes the translate. With only the two ideal letters a different word requires at least three changes of letter, hence excess at least $0.30$. Swapping the last saturated and first zero letters attains it. A third letter entails a bond of cost at least $2.05$. Thus the exact neutral gap is $0.30$, and off the step the excess is at least $0.075(1+N_\sigma)$ (use $0.15(N_\sigma-1)$ for $N_\sigma\ge3$). An entry perturbation of modulus $\eta$ changes each adjusted cost by at most $4\eta$, while both ideal costs stay zero. On the enlarged box the real part of the excess is at least $0.07(1+N_\sigma)$.

For binary spins the identity
\begin{equation*}
 J Z_i Z_{i+1}-Js_0(Z_i+Z_{i+1})+J
        =4J\mathbf1_{\{Z_i=Z_{i+1}=-s_0\}}
\end{equation*}
and the distance-two term give
\begin{equation*}
 d_\sigma=4J N_{-s_0,-s_0}+2K(T-1),\qquad
 N_\sigma=N_{-s_0,-s_0}+T .
\end{equation*}
The chemical potential at the center is $2Js_0=6.5s_0$, with constant $J+K=17/4$ per site. One parity subchain has opposite end signs, the other has equal end signs, so $T$ is odd. For $T=1$ the equal-end subchain is constant $s_0$ and the other has a single switch. Moving that switch by one subchain site changes the charge by two in absolute value, giving uniqueness. Otherwise $T\ge3$, so the excess at the center is at least $4$. It is attained by moving the first spin of sign $-s_0$ two sites into the saturated half, leaving $T=3$ and no adjacent pair of sign $-s_0$. Throughout the enlarged box $\operatorname{Re}d_\sigma\ge0.99(1+N_\sigma)$ off $\sigma$, since $2(0.997)(T-1)\ge0.997(1+T)$ for $T\ge3$.

On the span of the changes subtract the reference diagonal expectation of each translated term, obtaining $d_\sigma+K_\sigma$. With $r_\sigma$ the largest distance changed,
\begin{equation}
\sum_u e^{100(r_\sigma(u)-r_\sigma(v))}
             |(K_\sigma)_{uv}|
         \le 10^3\|R\|_{104}(1+N_\sigma(v)).
\label{eq:orig_7_14}
\end{equation}
To see this, mark the sites of every counted bond or triple. Off them, a run is constant $s_0$ or zero in spin one. In the binary case its distance-two recurrence and absence of a wrong constant pair make it alternating or constant $s_0$, with singletons extendible to an ideal run. At most $3lN_\sigma$ translates of length $l$ hit marked sites. The same count with $N_\sigma=1$ applies to the step. Every term within an ideal run acts diagonally. An off-diagonal term must meet a changed site or straddle the original step, so the radius increases by at most $l$.

For the diagonal sum subtract, at each left endpoint, the affine function of the first letter taking at $s_0$ the saturated diagonal value and at zero the active period average. Its modulus on the alphabet is at most three times the term norm. These affine contributions cancel between the words by neutrality. On ideal runs the remainder is zero or an alternating sequence of mean zero, with sum at most twice the term norm on each uninterrupted sequence of starts. There are at most $3N_\sigma+1$ unmarked runs, with the analogous bound for the step. Take a common finite interval of starts containing the entire difference so the infinite ends cancel. The marked translates, run ends and off-diagonal actions now give \eqref{eq:orig_7_14} by summation. In the reference column the diagonal vanishes, so only $O(g)$ remains in weighted norm. The off-diagonal reference row has the same unweighted bound by transposition.

On $\ell^1(e^{100r_\sigma})$ let $Q$ delete the reference coordinate. For $|\xi|\le0.05$, $Q(d_\sigma+K_\sigma-\xi)Q$ on the complement has inverse $R_\xi$ by factoring out $d_\sigma-\xi$ on the right and summing the geometric series. Indeed $(1+N_\sigma)/|d_\sigma-\xi|\le50$ off the step and $50\cdot10^3e^{-101}<1/2$. The inverse maps into the domain with extra weight $1+N_\sigma$, with norm at most 100. The eigenvector and shift satisfy
\begin{equation*}
 u=-R_\xi QK_\sigma\sigma,\qquad
 \xi=\langle\sigma,K_\sigma u\rangle,\qquad v_\sigma=\sigma+u .
\end{equation*}
The right side of the scalar equation and its derivative are $O(g^2)$, using $\partial_\xi R_\xi=R_\xi^2$. Even on the complex box their moduli are bounded by $10^4(2\cdot10^3 e^{-101})^2$. Iteration therefore yields an analytic solution with $\|u\|_{\ell^1(e^{100r_\sigma})}\le Cg$. For real parameters its eigenvalue is real by Hermiticity and absolute convergence of the quadratic form.

Assign each line term to its left endpoint. Its reference surface contribution is its diagonal value on the step minus the value on the ideal phase continued from that endpoint, with the actual phase of the period retained. Only crossing terms contribute, so the sum converges normally. Add $\xi$ for each step and sum over the four orientations to get $\Gamma$. The lengths in either active phase are whole periods. The only errors in adding the four surface contributions to the periodic reference expectation come from lengths discarded or reaching two steps. At $D_*$ the two saturated-to-zero steps contribute $0.15-1$ each in the left-endpoint convention, and the two reverse types contribute $0.15+1$ each, giving $3/5$ in total. More explicitly there are $2p-2$ equal saturated bonds, $2z-2$ zero bonds and four unlike bonds. In the binary word $N_{++}=N_{--}=2p-1,\ T=4$, so
\begin{equation*}
 \sum_i Z_iZ_{i+1}=8p-4-L,\quad
 \sum_i Z_iZ_{i+2}=L-8,\quad
 \Gamma_{\rm d}=-4J+8K .
\end{equation*}
This gives the stated reference energies. In particular, the reference value of $N$ is four in both models.

Restrict each $v_\sigma$ to changes contained in its box by fixing the exterior to $\sigma$. Tensor the four restrictions without normalizing. Each changes the box charge by zero and keeps reference amplitude one. The product norm with additive weight proves the first estimate in \eqref{eq:orig_7_13}. Write $h$ for the minimum half-domain length. The respective lower bounds are $L/20$ and $3L/64$. The missing input tail in a fixed-exterior equation costs at most $C(1+h)e^{-100h}$ in unweighted norm, using \eqref{eq:orig_7_14}, $|d_\sigma|\le C(1+N_\sigma)$ and $N_\sigma\le C(1+r_\sigma)$. Compare the periodic equation after subtracting the reference expectation with the sum of the four compressed relative equations. Terms of length $l<h-3$ inside one box agree. A term of such length crossing a cut and its compressed versions kill the unchanged local word after the diagonal subtraction. A discrepancy requires a change at distance at least $h-l-3$ in a neighboring box, so its norm on the product costs at most
\begin{equation*}
 C |(H_{\rm d}+R)_l|_* e^{-100(h-l-3)}
\end{equation*}
per placement. This argument retains the actual parity at alternating cuts. Longer terms, including those contributing to reference errors, cost $CL e^{-104(h-3)}$ in total, using the first length moment also for placements meeting a box from the exterior. Equation \eqref{eq:orig_7_8} supplies the remaining $CL e^{-10L}$. Summation gives $CL e^{-100h}$ after absorbing fixed shifts. Since $100(3/64)=75/16<5=100/20$, this proves \eqref{eq:orig_7_13}.
\end{proof}

Both words have full period by uniqueness of their longest plus run. Thus $c_k=\sqrt L\Pi_k c$ has norm one and coefficients bounded by $1/\sqrt L$. In particular
$\|\Pi_k f\|\ge|\langle c_k,f\rangle|\ge(1-Cg)/\sqrt L$.
For the stronger vector comparison, every word changed only within distance $L/100$ of the interfaces retains a unique longest plus run. Its length is at least $L/10-2L/100-O(1)$, whereas any other has length at most $2L/100+O(1)$. The untouched domain cores separate the four changed neighborhoods. Such words all have full period, hence projection norm $1/\sqrt L$. The complementary $\ell^1$ tail is $O(g e^{-L})$ by \eqref{eq:orig_7_13}. Consequently $\sqrt L\|\Pi_k(f-c)\|\le Cg$. Put
\begin{equation*}
 \phi=D_Lf/\|f\|,\qquad
 \phi_k=D_L\Pi_k f/\|\Pi_k f\| .
\end{equation*}
Both residuals are at most $CL^{3/2}e^{-75L/16}\le Ce^{-4L}$, and
$\|\phi-D_Lc\|+\|\phi_k-D_Lc_k\|\le Cg$.
The spectral theorem yields
\begin{equation}
\operatorname{rank}P_{p,k}\ge1,\quad
 \|(1-P_p)D_Lc\|+\|(1-P_{p,k})D_Lc_k\|
       \le Cg+Ce^{-5L/2}.
\label{eq:orig_7_15}
\end{equation}
Here $4>3/2>\log3>\log2$. A different fixed $\beta<4$ gives leakage exponent $4-\beta$.

Only terms crossing one of four steps act off-diagonally on $c$ in $J_L$. Their norm sum is bounded by four times an interaction first moment. The diagonal shift relative to \eqref{eq:orig_7_12} is bounded as well. Hence $\|(H_L-\Lambda_{p,L})D_Lc\|\le C$. The same estimate holds for $D_Lc_k$. Indeed for crossing terms of length $<L/100$ use the full-period argument term by term in the absolute column sum, and for the exponentially small tail and \eqref{eq:orig_7_8} absorb $\sqrt L$. In particular the energies of both preparations have variance $O(1)$.

\subsection{The bare-state orthogonality catastrophe}
\label{app:D4}

Let $H_{\rm diag}$ include the small diagonal perturbation. In spin one put
\begin{equation*}
 u=\langle+-|h|00\rangle,\quad v=\langle-+|h|00\rangle,\quad
 a=|u|^2+|v|^2,\qquad
 \Delta_\pm=d_{0,\pm}+d_{\pm,\mp}+d_{\mp,0}-3d_{00},
\end{equation*}
where $d$ denotes the perturbed diagonal bond energies. In spin one-half let $b_+,b_-$ be the matrix elements of the \textbf{sum} of all local terms for exchanging an adjacent pair in the alternating background starting with $+$ or $-$, respectively. Set $a=(|b_+|^2+|b_-|^2)/2$. The two pair creations in spin one and these adjacent exchanges in spin one half exhaust the possible bulk changes. Indeed two equal spins at distance two cannot exchange, and any nontrivial charge-preserving change of three binary spins interchanges an unlike pair. Write $e_{\rm act}^{\rm cl}$ for the diagonal active energy per site and $e_{\rm act}=\varepsilon_0$ or $e_A$ for its dressed counterpart.

\begin{lemma}[extensive displacement]
\label{lem:7_8}
Uniformly in the indicated length ranges,
\begin{equation}
\begin{split}
 c_0 a&\le e_{\rm act}^{\rm cl}-e_{\rm act}\le C_0 a,\\
 \mu_c-\Lambda_p&=n_{\rm act}(e_{\rm act}^{\rm cl}-e_{\rm act})+O(1),\\
 \operatorname{Var}_c H&=n_{\rm act}a+O(g^2),
 \qquad \mu_c=\langle c,Hc\rangle,\quad
 n_{\rm act}=2z\ \text{or}\ 4q .
 \end{split}
\label{eq:orig_7_16}
\end{equation}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Evaluating the leading second-order perturbation in the unitary dressing of Lemma~\ref{lem:7_6} gives the exact active-phase energy lowering $|b|^2/\Delta$ per bulk transition output, so subtracting $\Lambda_p$ shifts the bare product mean upward by $\Theta(aL)$. To ensure the $O(ga)$ remainder remains uniform even when distinct exchange amplitudes nearly cancel, we construct a bounded right inverse from the outgoing amplitude vector to the off-diagonal space and apply Cauchy estimates along transverse slices from the kernel.

For the variance, distinct changed pairs are orthogonal. There are $2z-2$ internal $00$ bonds in spin one, and in spin one-half each alternating environment occurs $2q+O(1)$ times away from boundaries. Only boundedly many boundary terms remain. For the mean, subtract \eqref{eq:orig_7_12} using the identical saturated energies.

For the bulk displacement use the analytic construction of Lemma~\ref{lem:7_6}. In the first conjugation the linearized generator from the active vacuum to an output of matrix element $b$ and classical cost $\Delta$ has coefficient $b/\Delta$, since the source of its commutator with the diagonal Hamiltonian is $-b$. Later generators start at order two. In the vacuum diagonal of the conjugated Hamiltonian a commutator with the diagonal alone has zero expectation. The contributions from $[G,H_{\rm off}]$ and $[G,[G,H_{\rm diag}]]/2$ are respectively $-2|b|^2/\Delta$ and $+|b|^2/\Delta$ per output. This calculation may be made on an even ring larger than the supports involved at order two, then divided by its length. Equivalently it computes the local commutators on the line. In the real spin-one family the transverse bond operator takes $00$ to $+-$ and $-+$ with unit coefficients, and the square of the dot product has coefficient $-1$ for each of these transitions. Thus $u=v=J_{xy}-K_1$ in that family. In \eqref{eq:orig_2_9} the distance-two exchange kills the alternating background and $b_\pm=t_1$.

At $D_*$, in either orientation,
$\Delta_\pm=0.15+1.05+0.15+3=4.35$.
In the binary chain an adjacent exchange in the interior changes two nearest-neighbor bonds and four distance-two bonds, for cost $4J+8K=21$ at the center. Creating $+-$ on the first $00$ to the right of a positive saturated region costs $1+1.05+0.15-(0.15-2)=4.05$. In the binary chain exchanging the first alternating pair there costs $4J+4K=17$. These interface costs do not enter the active bulk correction. At the actual diagonal, let $\Delta_{A,\pm}$ denote the two costs computed by summing all changed diagonal terms. We obtain
\begin{equation}
e_{\rm act}^{\rm cl}-e_{\rm act}=
 \begin{cases}
 |u|^2/\Delta_+ + |v|^2/\Delta_- + O(ga), & S=1,\\
 \tfrac12\big(|b_+|^2/\Delta_{A,+}+|b_-|^2/\Delta_{A,-}\big)+O(ga), & S=1/2.
 \end{cases}
\label{eq:orig_7_17}
\end{equation}
The spin-one denominators differ from $4.35$ by at most $6\cdot10^{-4}$. In the binary case the deviations from $21$ are bounded by $12(0.002)+8e^{-1300}<0.025$, counting at most four affected three-site translates. With diagonal deviations included in a total perturbation size $\epsilon$, the leading terms can equivalently be written $a/4.35+O(\epsilon a)$ and $a/21+O(\epsilon a)$.

Here are details ensuring uniformity even when the two contributions to an exchange nearly cancel. Regard the outgoing amplitudes as a real-linear function of the off-diagonal entries. On its kernel all generators vanish and the active energy correction is zero. Its differential in every hopping direction also vanishes there. The direct hopping derivative has zero diagonal, and the commutator from differentiating the conjugation has zero expectation in the active eigenword. This last computation can be done on even rings, divided by length and passed to the limit by normal convergence and \eqref{eq:orig_7_8}. For a transverse complement in spin one use just the two pair entries and their reverses. In the binary chain put the required adjacent-swap entries in the triple starting at the exchanged pair, conditioned on the third letter. The triples $+-+$ and $-+-$ permit independent choices and their reverses start from nonalternating triples. This gives a right inverse with matrix norm at most $2\sqrt a$ on the amplitude vector. In particular its value on the original source has norm at most $4g$.

Taylor-expand twice along this transverse vector from the kernel and compare the Hessian with its value at zero hopping, keeping the diagonal fixed. The third differential bound gives $O(ga)$, since the distance from the diagonal along the comparison is at most $9g$. For example on the smaller-weight domain of Lemma~\ref{lem:7_6} the bulk correction is bounded by 10. Cauchy's formula with three independent unit directions of radii $e^{-205}$ gives a third differential bound $10e^{615}$ along these paths. Hence even $10^4 e^{615}ga$ suffices for the remainder. The second-order calculation above applies at the actual diagonal because the relative operator in the first linear equation there is the full diagonal difference. These bounds give, for example, $c_0=1/30,\ C_0=1$ in \eqref{eq:orig_7_16}. They also give $O(a)$ for the first two derivatives of the correction along the allowed diagonal direction, by the same vanishing on the kernel and Cauchy estimates on a smaller diagonal neighborhood. The kernel is independent of that direction.
\end{proof}

\begin{lemma}[product-state exponential concentration]
\label{lem:7_9}
Let $K=\sum_j h_j$ have self-adjoint terms of norm at most $J$, with at most $D_0$ terms meeting any given term, including itself. Let $c$ be a product vector with $\langle h_j\rangle_c=0$ and put $r_j=\|h_jc\|$. For some $C,t_0>0$ depending only on $J,D_0$,
\begin{equation}
\log\langle c,e^{tK}c\rangle
                 \le Ct^2\sum_j r_j^2,\qquad |t|\le t_0,\quad t\in\mathbb R .
\label{eq:orig_7_18}
\end{equation}

\end{lemma}
\begin{proof}
Use the ordered exponential series and join positions of a word when their terms overlap. Disjoint components commute with each other and their expectations factor. Singleton components vanish. For a connected word of length $n\ge2$ its absolute expectation is at most
\begin{equation*}
 r_{j_1}r_{j_n}J^{n-2}
 \le \tfrac12(r_{j_1}^2+r_{j_n}^2)J^{n-2}.
\end{equation*}
With either endpoint fixed there are at most $n^{n-2}D_0^{n-1}$ choices by rooting a labeled spanning tree there (successively encoding the neighbor of the least leaf gives the length $n-2$ tree code). The sum of absolute connected weights with $|t|^n/n!$ is consequently at most $Ct^2\sum_j r_j^2$ since $n^{n-2}/n!\le e^n$. For $m$ components of sizes $n_1,\ldots,n_m$ the interleavings preserving their internal orders supply $n!/\prod n_i!$ and labeling the components overcounts by $m!$. Dropping disjointness in the nonnegative majorant thus bounds the full expectation by the exponential of the connected sum. The real expectation is positive, proving the claim.
\end{proof}

Apply this to $K=H-\mu_c$. Center diagonal terms individually. In the binary model group all exchanges of a fixed pair before centering. For an adjacent pair the coefficient is a diagonal function of the two outside neighbors, obtained by adding the two three-site contributions and any shorter ones, together with the Hermitian reverse matrix element. A distance-two pair has only the middle spectator. This is a bounded-range Hermitian decomposition and preserves exact cancellations. In spin one the original bonds suffice. Thus
$\sum r_j^2\le C(aL+g^2)$. By \eqref{eq:orig_7_16} the window is below the mean by at least $c_1aL-C_1$. Markov's inequality for the spectral measure and a small fixed $t>0$ give
\begin{equation}
\sum_k\|P_{p,k}c\|^2\le
 \exp[-t c_1aL+C_1 t+Ct^2(aL+g^2)]\le C e^{-c_2aL}.
\label{eq:orig_7_19}
\end{equation}
In particular replacing $\sum r_j^2$ by a general $O(L)$ estimate would lose the desired dependence on $a$.

We give the matching lower bound to specify the scale. The following expansion also controls the relative effect of inserting interface changes. Let $D_L=\prod_j e^{G_j}$ be the ordered dressing, with signs and order chosen for $D_L$. Put
$\zeta=\sup_i\sum_{j,X\ni i}e^{4|X|}\|G_{j,X}\|\le C\sqrt a$.
For any product basis word $c$, let $Z=\langle c,D_Lc\rangle$. Then
\begin{equation}
|Z|\ge e^{-C\zeta^2 L},\qquad
 |\langle c,D_Lv\rangle/Z|\le e^{C\zeta |D(v,c)|},
 \quad D(v,c)=\{i:v_i\ne c_i\}.
\label{eq:orig_7_20}
\end{equation}
Here and below the zero-generator case is immediate.

For a proof first use finitely many stages and scale all generators by a complex number $z$. Regard the product as time-ordered over successive unit intervals in the prescribed order. Expand with $1/n!$ times the integral over all $n$ times, ordering the inserted terms by their times. Components of intersecting supports again factor. Group a connected component by its union $X$ and let $b_X$ majorize its activity by the integrated product of norms, including $|z|^n/n!$. For $|z|\zeta$ small,
\begin{equation}
\sup_i\sum_{X\ni i} e^{|X|}b_X\le C |z|\zeta .
\label{eq:orig_7_21}
\end{equation}
Indeed root a labeled spanning tree at one of the at most $n$ insertions containing $i$. Each child meets its parent at a chosen site. For a vertex of outdegree $k$ use $|X_j|^k\le k! e^{|X_j|}$ in summing the support $X_j$ of that insertion. After integration each vertex thus costs at most $k!\,|z|\zeta$, with one exponential weight reserved for the union. The sum of $\prod k!$ over rooted labeled trees with variable root counts ordered rooted labeled trees, at most $4^{n-1}n!$ by their depth-first parenthesis encoding. This gives a convergent geometric series after division by $n!$.

Let $Z_F$ retain only insertions supported in a site set $F$. Factorization gives the exact sum over disjoint connected unions with their signed activities. Deleting one site $i$ and separating the component covering it shows inductively that $|Z_F/Z_{F\setminus i}-1|\le C|z|\zeta<1/2$ by \eqref{eq:orig_7_21}, since deleting the other sites costs at most $2^{|X|-1}$. The analytic log of $Z$ is therefore $O(L)$ on $|z|\le c_3/\zeta$. Its linear coefficient is purely imaginary by anti-Hermiticity. Cauchy's bounds on the terms of degree at least two at $z=1$ give the first inequality in \eqref{eq:orig_7_20}. For the second write $v$ as a product of one-site unitaries on $D(v,c)$ acting on $c$. Separate all components meeting this set. Their inserted expectations are bounded by the same norm products. The other components sum to $Z_{F\setminus(D(v,c)\cup\bigcup X)}$ for $F$ the ring. Divide by $Z_F$ and use the deletion bound $e^{C\zeta}$ per site at $z=1$. Summing over the components meeting $D(v,c)$, dropping disjointness, costs at most
$\exp(\sum_{X\cap D(v,c)\ne\varnothing}e^{C\zeta|X|}b_X)\le e^{C'\zeta |D(v,c)|}$.
This proves \eqref{eq:orig_7_20}, also for the norm-convergent infinite product by passage to the limit.

For later use the proof allows different words $v,v'$ on the two sides of $D_L$. Insert the one-site unitaries on both sides and separate components meeting the union of the two difference sets from $c$. The absolute ratio to $Z$ is bounded by $e^{C\zeta(|D(v,c)|+|D(v',c)|)}$. The same expansion applies to products of dressings and to an integrated time-dependent generator, with the sum defining $\zeta$ replaced by the integrated per-site norm. For explicit constants, the tree sum in \eqref{eq:orig_7_21} is bounded by $|z|\zeta/(1-4|z|\zeta)$. At $|z|\zeta\le1/64$ every deletion ratio differs from one by at most $2|z|\zeta$, and the log is bounded by $L$. Hence for $\zeta\le1/128$ one can use $2\cdot64^2\zeta^2L$ for the loss in $\log|Z|$ and $10\zeta$ per changed site for the ratio bound.

Since $|D(v,c)|\le2\rho(v)+8$, \eqref{eq:orig_7_13} and \eqref{eq:orig_7_20} give $|\langle c,D_L f\rangle|\ge(1-Cg)|Z|$. Therefore
\begin{equation*}
 \|P_pc\|\ge|\langle c,\phi\rangle|-\|(1-P_p)\phi\|
           \ge c_1 e^{-CaL}-C'e^{-5L/2}.
\end{equation*}
Here $Ca<1/4$ by $\zeta\le e^{40}\sqrt a$ and Appendix~\ref{app:D1}. Even for $\beta<4$ the unrounded exponent in \eqref{eq:orig_7_13} gives leakage $O(e^{-L/2})$ after projection and normalization. For fixed $a>0$, squaring and absorbing the constant prefactor for large $L$ proves the lower bound in \eqref{eq:orig_2_32}.
In particular, for each fixed $a>0$ and all sufficiently large $L$,
\begin{equation*}
 e^{-CaL}\le\|P_pc\|^2=\sum_k\|P_{p,k}c\|^2\le C'e^{-c_2aL}.
\end{equation*}
The constants in these exponents are independent of the admissible lengths.

\textbf{Compatibility of the energy centers.} One may compare \eqref{eq:orig_7_12} directly with the ground-interface centers of Appendices~\ref{app:B}--\ref{app:C} on their common parameter domains. Both binary centers here refer to $H_L(h)=\mathscr H_L(h^\circ)$, with $L\mu(h)$ subtracted from an uncentered center before comparison. Write $D'_L f'$ for the unprojected ground-interface product there, normalized before projection. In Appendix~\ref{app:B} the generator in the proof of Lemma~\ref{lem:4_1} has integrated per-site norm at weight 125 at most $4e^{-500}$. In Appendix~\ref{app:C} the bounds on $S_n$ and \eqref{eq:orig_5_13} give
$\sum_n\|S_n\|_{c_n}\le 2e^{3700} f_0$, $f_0\le e^{9300}m(v_c)$, in the notation of that section. Passing to the per-site norm of weight 4 costs at most one since $l e^{4l}\le e^{1800l}$. Thus the combined $\zeta$ for $D_L^\dagger D'_L$ is below $e^{-400}$. This comparison needs only the stated bound on the combined generator norm, the weighted tail bounds below and the two unprojected residual bounds. The two-sided ratio estimate gives
\begin{equation*}
 |\langle D_L f/\|f\|,D'_L f'\rangle|\ge \tfrac12 e^{-L/4}.
\end{equation*}
Indeed in Appendix~\ref{app:B} the tail before normalization has weighted $\ell^1$ norm $<e^{-165}$ at weight $80R_\Sigma$ and each word differs in at most $40+2R_\Sigma$ sites by \eqref{eq:orig_4_19}--\eqref{eq:orig_4_21} and the estimates preceding them. In Appendix~\ref{app:C} \eqref{eq:orig_5_17} bounds each ground-interface tail at weight $512$ by $e^{39000}m(v_c)$ at reference amplitude one, with $|D(v,c)|\le 2\sum_j\rho_j+8$. In either case the weighted sum of the nonreference coefficients with weight $e^{10\zeta |D(v,c)|}$ is less than $1/10$, with reference amplitude fixed to one. The same holds for $f$ by \eqref{eq:orig_7_14} and the inverse bound. The product error relative to $Z$ is then at most $1.1^2-1$, and the two normalization factors cost at most $1.1^2$.

The unprojected residual in \eqref{eq:orig_4_19} is $O(Le^{-4L})$, and the pre-projection estimate in Lemma~\ref{lem:5_3} is $O(L(e^{-512\min(p,q)}+e^{-1800\lceil L/8\rceil}))$. To see how the centers compare, let $\chi=D_L f/\|f\|$, $\chi'=D'_L f'$, with centers $\Lambda,\Lambda'$. Self-adjointness gives
\begin{equation*}
 |\Lambda-\Lambda'|\,|\langle\chi,\chi'\rangle|
 \le \|(H_L-\Lambda)\chi\|+\|(H_L-\Lambda')\chi'\|.
\end{equation*}
The two residual bounds, \eqref{eq:orig_7_13} and the overlap estimate give $|\Lambda-\Lambda'|=O(e^{-3L})$. In particular the affine bulk densities agree by taking the limit at two distinct macroscopic fractions.

In the binary case both formulas are affine with a size-independent constant, so the centers agree exactly. In \eqref{eq:orig_5_21} this identifies $\Gamma=-2(e_F-e_A)+8K+\sum_j\lambda_{g,j}$. For spin one \eqref{eq:orig_7_12} also specifies the limiting surface term without a finite-box convention. These comparisons use unitaries on mixed words throughout.

\textbf{Changing the length.} The same-center tail estimate by itself says nothing about other $p'$. By \eqref{eq:orig_7_12} the centers $\Lambda_{p',L}$ for all admissible $p'$ at fixed $L$ lie on an arithmetic progression of spacing
\begin{equation*}
      \Omega=4(e_{\rm sat}-\varepsilon_0)
       \quad\text{or}\quad 4(e_F-e_A)>0,
\end{equation*}
using the step two in $p$ for spin one. The reference spacings are $8$ and $26$, respectively. For any fixed nonzero integer $n$, let $t_n=2\pi n/\Omega$. In the infinite active background the period-averaged probability $r_n$ of a spin differing from its initial value at $t_n$ is real analytic in the couplings. To see this directly, expand a local Heisenberg observable in nested commutators on the line. Of $l$ insertions, if $j$ enlarge the current enclosing interval, each such insertion has only a bounded number of choices at its two ends. The other $l-j$ have at most $C(m+j)$ choices for initial length $m$. On any bounded complex parameter and time set the series is majorized, with constants including time and norms, by
\begin{equation*}
        C_m\sum_{j,k\ge0}\frac{C^j[C(m+j)]^k}{j!k!}<\infty .
\end{equation*}
Finite intervals have the same bound and coefficients stabilize. This proves analyticity, also after composition with $t_n$ locally.

The function is nonzero somewhere in the connected small box. Turn on just one pair creation in spin one or ordinary adjacent exchange in spin one-half. At second order the changed-site probability contains a positive multiple of
$4|b|^2\sin^2(\Delta t_n^{(0)}/2)/\Delta^2$, by integrating the single first-order transition amplitude, with diagonal time $t_n^{(0)}$. Different output words add as squares. Varying $d_{+-}$ changes the spin-one cost without changing the diagonal spacing in the full family. In \eqref{eq:orig_2_2} use the line with $K_1=0$ and vary $J_{xy}$ from zero. Changing the diagonal first along $W$ changes each bulk pair cost by three times the parameter and leaves the spacing fixed. Both pair outputs then contribute nonnegative squares. In the binary chain varying $J_2$ in $J_1\sum Z_iZ_{i+1}+J_2\sum Z_iZ_{i+2}$ changes the cost $4J_1-8J_2$ with spacing $8J_1$ unchanged. Thus the sine need not vanish. The zero set of each nontrivial real analytic function has measure zero, as follows on boxes by expanding in one coordinate, applying induction to a nonzero coefficient and using isolated one-variable zeros on the remaining lines. Analytic continuation and a countable box cover suffice. Hence $r_n>0$ for every such $n$ almost everywhere.

In a middle portion of the active domains of length proportional to $L$, count changed spins by $N_{\rm err}$. At $t_n$ its mean is at least $c_n L$ by Lemma~\ref{lem:7_4}. Its variance is $O_n(L)$ because two evolved tests at separation $l$ can be restricted to disjoint neighborhoods of radius $\lfloor l/3\rfloor$, with covariance error $O_n(e^{-c l})$ in the initial product state. A return to $c$ requires zero errors, so
\begin{equation*}
       |\langle c,e^{-it_nH}c\rangle|^2\le \Pr(N_{\rm err}=0)\le C_n/L .
\end{equation*}
The spectral measure reduced modulo $\Omega$ thus converges weakly to uniform measure on the circle, by testing Fourier polynomials and uniform approximation. Every moving arc of length tending to zero has mass tending to zero, by taking a convergent subsequence of centers and enclosing it in arbitrarily small fixed closed arcs. The union of all the length windows maps into one such arc. Consequently, for almost every fixed interaction and any admissible sequence of bare words $c=c(p)$,
\begin{equation*}
 \left\|\mathbf1_{\bigcup_{p'}[\Lambda_{p',L}-w_L,\Lambda_{p',L}+w_L]}(H_L)c\right\|^2=o(1).
\end{equation*}
This does not give an exponential rate for the union or decide eventual thermalization at the bare mean.

\subsection{Thermal comparison and the order of limits}
\label{app:D5}

\textbf{Compression and time evolution.} Use $X=W$ or $X=\sum_i Z_i Z_{i+2}=LI-2B_{\rm def}$, respectively. In the binary case $\partial_s\mu(h)=0$. On all ideal phases the classical slopes per site are zero in the first case and one in the second. The active energy correction and its first two diagonal derivatives are $O(a)=O(g^2)$ by \eqref{eq:orig_7_17}. The surface terms and their first two derivatives are bounded by holomorphy on a larger box. The classical surface slopes are $4$ and $-8$. In particular
\begin{equation*}
 |\Lambda'_p-4|\le C+Cg^2 L\quad(S=1),\qquad
 |\Lambda'_p-(L-8)|\le C+Cg^2 L\quad(S=1/2),\qquad
 |\Lambda''_p|\le CL .
\end{equation*}
Equations \eqref{eq:orig_7_1}--\eqref{eq:orig_7_2} apply in every momentum sector. With threshold one, summation over momenta and lengths costs at most $CL^2 e^{-(3/2-\log d)L}$ in exceptional volume. For each fixed $\beta$ in $(\log d,4)$ replace $3/2$ by $\beta$. The estimate is summable also in the real families by the independent directions in Appendix~\ref{app:D1}. Borel--Cantelli yields a common eventual estimate for all lengths and momenta, and $N$ is translation invariant. Positivity and the slope identities yield, with $b_L=C/L+C'g^2$,
\begin{equation*}
 0\le P_p A_L P_p\le b_L P_p,\qquad
 \sup_{t\in\mathbb R}\langle A_L\rangle_{v(t)}
 \le\big(\sqrt{\theta b_L}+\sqrt{1-\theta}\big)^2,\qquad
 \theta=\|P_pv\|^2 ,
\end{equation*}
for every unit vector $v$, by Lemma~\ref{lem:7_2}. By \eqref{eq:orig_7_15}, $1-\theta\le Cg^2+o(1)$ for both preparations. The resulting upper bound is $C/L+C'g^2$ for $y$ and $D_Lc_k$, absorbing exponentially small errors. For the latter, translation invariance of the vector state gives this bound at every site. The limiting bound can be made less than $10^{-2}$ independently of $p,k$. Indeed \eqref{eq:orig_7_14} bounds the four unnormalized tails in weighted norm by $8\cdot 10^5 e^{-101}$ in sum, and the active slope error is also bounded directly by $e^{-101}/10^{-5}$ from \eqref{eq:orig_7_8} and Cauchy's estimate in $s$. These bounds allow even the fixed sizes of the neighborhoods in Appendix~\ref{app:D1}. Translation invariance and unitarity of $D_L$ give the exact momentum probabilities $1/L$.

\textbf{Length selection.} Round only after fixing the interaction and the target $e$. Take the nearest even integer or nearest integer, respectively, to
\begin{equation*}
 p_1^*=\frac L2\frac{e-\varepsilon_0}{e_{\rm sat}-\varepsilon_0},\qquad
 p_{1/2}^*=\frac L4\frac{e-e_A}{e_F-e_A}.
\end{equation*}
At the references,
\begin{equation*}
\begin{array}{c|c|c|c|c}
 &e_\infty& (e_{\rm sat},\varepsilon_0)\ \text{or}\ (e_F,e_A)
      &p^*/L&z^*/L\ \text{or}\ q^*/L\\ \hline
 1&(2-1+4(0.15)+2(1.05))/9=37/90 &(1,-1)&(1+e)/4&(1-e)/4\\
 1/2&0&(9/4,-17/4)&(e+17/4)/26&(9/4-e)/26
\end{array}
\end{equation*}
Thus the infinite-temperature fractions are $(127/360,53/360)$ and $(17/104,9/104)$. The second pair solves $9p=17q$ at leading order. Finite surface terms shift a real-valued solution by only $O(1)$ sites.

On $I_1$ each reference fraction lies in $[0.10025,0.39975]$. The allowed limiting mixtures cover $[-0.6,0.6]$ and their endpoints change by at most $10^{-4}+e^{-101}$ on Appendix~\ref{app:D1}. On $I_{1/2}$ the least $p^*/L$ is $9/104$ and the least $q^*/L$ is $5/104>3/64$. Requiring both fractions to be at least $1/16$ would cover $[-21/8,5/8]$. With the stated asymmetric bounds the covered range is $[-21/8,33/32]$, since $p/L$ runs from $1/16$ to $13/64$. Each endpoint varies by at most $0.004+e^{-101}+e^{-1300}$. All four target endpoints therefore have uniform slack. For large $4\mid L$, rounding respects the constraints, including even $z=L/2-p$ in spin one. It costs at most $2|e_{\rm sat}-\varepsilon_0|$ or $2|e_F-e_A|$ in total energy. Equation \eqref{eq:orig_7_12} now gives $\Lambda_{p,L}=Le+O(1)$, uniformly over the respective target intervals. The same holds at $e_\infty(h)$, which is interior by the trace formula and the size of the perturbations. For any allowed lengths the mean of $y$ is $\Lambda_{p,L}+O(1)$ by Lemma~\ref{lem:7_7}.

\textbf{Fixed and growing thermal windows.} For a real center $E_L$ put $e_L=E_L/L$. On the density ranges $[-0.601,0.601]$ and $[-2.64,1.05]$, respectively, the estimates of Theorem~\ref{thm:thermal} needed here are, in any one momentum,
\begin{equation*}
 \begin{aligned}
 \operatorname{rank}\Pi_{\rm mc}&\asymp_{\Delta}
       e^{Ls_h(e_L)}/L^2 &&(\Delta\ge\Delta_0\ \text{fixed}),\\
 L^{-1}\log\operatorname{rank}\Pi_{\rm mc}
       &=s_h(e_L)+o(1) &&(\Delta_0\le\Delta=o(L)),\\
 \operatorname{Tr}(\rho_{\rm mc}a_i)
       &=q_{a_i}(e_L)+O(L^{-1/2}+\Delta/L)
                &&(\Delta_0\le\Delta=o(L)).
 \end{aligned}
\end{equation*}
Here $\Delta_0=10^{15}$ suffices. We give the argument for these estimates, including the parameter ranges. Use $Q=M$ in spin one and $Q=M/2$ in spin one-half. Both have integer spectrum for the sizes under consideration. The letter $y$ in the pressure calculation denotes a field. Introduce
\begin{equation*}
 Z_L(z,w,u)=\operatorname{Tr}\big(e^{zH_L+wQ}e^{uN}\big),\qquad
 p(z,w,u)=\lim_{L\to\infty}L^{-1}\log Z_L(z,w,u).
\end{equation*}
Write $p(x,y)=p(x,y,0)$. At the real saddle $\partial_xp=e_L,\ \partial_yp=0$ put
\begin{equation*}
 s_h(e_L)=p(x,y)-xe_L,\qquad q_{a_i}(e_L)=\partial_u p(x,y,0).
\end{equation*}
Translation invariance identifies the last derivative with the tilted one-site or bond expectation. Keeping $e^{uN}$ on the right gives moments of $N$ even when $[H_L,N]\ne0$. Centering the binary density subtracts $z\mu(h)$ from the pressure, with no change in $s_h$ or $q_{a_i}$ at the correspondingly shifted energy.

\textbf{Analyticity of the tilted trace.} Consider $|x|\le1.5,\ |y|\le0.1$ in spin one and $|x|\le0.19,\ |y|\le0.08$ in spin one-half. For this calculation take as the classical operator $H_{\rm cl}$ the actual diagonal bond sum in spin one or the $J,-K$ sum in spin one-half. The remaining density $U$ is $V$ or $V-\mu(h)I$, respectively, so $|U|_*\le e^{-1099}$. For $|z-x|,|w-y|,|u|\le10^{-6}$ we claim, uniformly,
\begin{equation*}
 Z_L(z,w,u)=e^{Lp(z,w,u)}(1+O(e^{-cL})),\qquad
 |p-p_{\rm cl}|\le e^{-700}.
\end{equation*}
Here $p_{\rm cl}$ uses $U=0$, and the branches are continued from the real parameters. In particular all derivatives through order two of the pressure difference are smaller than $e^{-650}$ on the polydisc of half the radius.

Group the sites in $n=L/2$ consecutive pairs. Assign each classical term, charge and test to the pair containing its left endpoint. Their pair sums $A_{ab},Q_a,N_{ab}$ depend only on a pair $a$ and its successor $b$. The classical transfer entries are $T_{ab}=\exp(zA_{ab}+wQ_a+uN_{ab})$. At the real base point $(x,y,0)$ the absolute exponent is below $3.36$ in both chains. If $\lambda,v$ are the positive Perron eigenvalue and right eigenvector there, normalize all transfers by
\begin{equation*}
 \widehat T_{ab}=T_{ab}v_b/(\lambda v_a).
\end{equation*}
The base matrix $P$ is stochastic with $P_{ab}\ge e^{-6.72}v_b/\sum_c v_c$. Removing this common row mass contracts the distance between probability rows by a factor at most $0.999$ in one step. Thus $\|P^j-\mathbf1\pi\|_\infty\le2(0.999)^j$ for its stationary row $\pi$, in maximum absolute row sum norm. Also $\|\widehat T-P\|_\infty\le 14\cdot10^{-6}$ since $|A_{ab}|\le8.508,\ |Q_a|,|N_{ab}|\le2$.

Expand in insertions of $zU$ by the exponential series in the interaction picture of the classical diagonal. For a fixed initial word take the diagonal element and factor out its classical weight. Each insertion has two possible starts in its pair $j$. Its matrix elements after diagonal conjugation depend only on the four consecutive pairs $j-1,\ldots,j+2$, since only classical terms meeting its support contribute to the conjugation. The charge factor commutes with each term and the ordered test acts on the initial word. At most six classical densities change per insertion, with difference at most $2(4.254)$ each. Thus the absolute row and column sums of a conjugated insertion, including $z$, are bounded by $2e^{103}|U|_*$ throughout the unit time interval. This follows entrywise by multiplying by the exponential of the diagonal difference times a time in $[0,1]$.

Group insertions whose four-pair intervals overlap into connected components. Disjoint components factor on the initial word, and the ordering integrals factor by summing their interleavings. A component covering $b$ pairs has $b\ge4$ and at least $b/4$ insertions. Its summed weight at fixed word, for a prescribed union, is bounded by
\begin{equation*}
 \sum_{j\ge b/4}\frac{(2b)^j}{j!}(2e^{103}|U|_*)^j\le e^{-200b}.
\end{equation*}
For $b<n$ let $B_b$ be the transfer through these $b$ pairs, formed by multiplying the $b$ normalized transfers along the path by this component weight before summing the interior letters. Its endpoints are the first pair and the pair immediately following the union. Then $\|B_b\|_\infty\le e^{-199b}$. Use the same line definition for all $b\ge4$.

The ring divided by $\lambda^n$ is the sum of cyclic tilings by single transfers and these component transfers. Precisely, for an auxiliary variable $r$ let
\begin{equation*}
 F(r)=r\widehat T+\sum_{b\ge4}r^b B_b,\qquad
 \lambda^{-n} Z_L=[r^n]\left(-r\frac{d}{dr}\log\det(I-F(r))\right)+O(e^{-190n}).
\end{equation*}
Indeed $-\log\det(I-F)=\sum_{m\ge1}\operatorname{Tr}(F^m)/m$ near zero. Marking one of $m$ tile starts counts each tiling $m$ times, while summing its possible starting positions gives the factor $n$ from differentiation. A connected union covering the entire ring and the formal single tile of length $n$ both obey the preceding exponential bound, which accounts for the error.

For $|r|\le1.00025,\ |1-r|\ge0.00025$, the stationary row decomposition gives
\begin{equation*}
 \|(I-rP)^{-1}\|_\infty\le |1-r|^{-1}+\frac{2}{1-0.999|r|}<6700 .
\end{equation*}
Hence interpolation from $rP$ to $F(r)$ has no determinant zero there, by a geometric series. The argument principle gives exactly one simple zero $r_0$ inside $|1-r|<0.00025$. The same bound with $|1-r|\ge0.0001$ and $12700$ in place of $6700$ puts it within $0.0001$ of one. Removing the pole $r/(r_0-r)$ leaves a uniformly bounded analytic function on the outer circle. Coefficient estimation proves the claim with $p=(\log\lambda-\log r_0)/2$. To estimate the change of the root from the classical value, on $|1-r|=0.00025$ the norm of $(I-r\widehat T)^{-1}\sum r^bB_b$ is below $e^{-780}$. The log of the ratio of determinants there has modulus below $e^{-770}$ by its trace series. Integrating this log around the circle gives the root difference up to sign and the factor $2\pi i$, by integration by parts in the argument principle. This proves the pressure estimate and the derivative bounds by Cauchy's formula.

\textbf{Frequency and symmetry estimates.} Write $z=x+it,\ w=y+i\theta$, with $|t|\le4\cdot10^{-15}$, $-\pi\le\theta\le\pi$. Every one-site conditional probability in the real classical distribution is at least $\eta=0.0008$ in spin one and $0.034$ in spin one-half. Indeed the largest single-site log weight difference is at most $1.5(2\cdot2.0502)+0.2$ or $0.19(17.016)+0.08$, respectively. These lower bounds persist under partial conditioning by averaging.

Condition on the complement of disjoint groups of five consecutive sites separated by at least two other sites. We may use $\lfloor L/7\rfloor$ groups. They are conditionally independent, and every prescribed filling has conditional probability at least $\eta^5$. In spin one compare the all-zero filling with each choice of a single sign in the middle. The two energy-charge differences are $(2.3+O(0.0004),\pm1)$, with each energy error at most $0.0004$. For binary spins compare the two central letters with all four neighbors fixed first positive and then negative. In the order from minus to plus the differences are $(\pm4(J-K),1)$. Each pair of difference vectors spans the plane uniformly. In particular, for either chain the sum of the squared scalar products with $(t,\theta)$ is at least $t^2+\theta^2$.

For any conditional phase average $\sum_j p_j e^{i\varphi_j}$, its squared modulus equals
\begin{equation*}
 1-2\sum_{j<k}p_jp_k(1-\cos(\varphi_j-\varphi_k)).
\end{equation*}
When $|\theta|\le10^{-7}$, the displayed comparisons and $1-\cos v\ge v^2/4$ for $|v|\le1$ give a loss at least $\eta^{10}(t^2+\theta^2)/4$ in modulus per group. Multiplying and taking the pressure limit gives
\begin{equation*}
 \operatorname{Re}p_{\rm cl}(z,w,0)
       \le p_{\rm cl}(x,y,0)-e^{-90}(t^2+\theta^2).
\end{equation*}
The same argument holds for all sufficiently small $t,\theta$ in a neighborhood of zero. The pressure difference is real on real inputs, so its imaginary displacement has zero real linear term. The second derivative estimate gives the same inequality for $p$ with $e^{-91}$. In particular the real Hessian of $p(x,y)$ is uniformly positive definite.

For $10^{-7}\le|\theta|\le\pi$, the difference of phases for a comparison of charge difference one has distance at least $10^{-7}-17.016|t|> 9\cdot10^{-8}$ from $2\pi\mathbb Z$. The loss in modulus per group is at least $e^{-120}$, using $1-\cos v\ge 2\,{\rm dist}(v,2\pi\mathbb Z)^2/\pi^2$. In a term of order $j$ of the expansion, ignore groups meeting any of its $j$ four-pair intervals. The insertion matrix element depends only on those intervals. At most $8j$ groups are lost. For an ordered insertion of $N$ or $N^2$ expand the one or two sums of local tests and omit at most six more groups. The absolute trace is then bounded by the real classical partition function times
\begin{equation*}
 C(1+L^2)\exp\!\left[-e^{-120}(\lfloor L/7\rfloor-6)\right]
 \sum_{j\ge0}\frac{(2Le^{103}|U|_* e^{8e^{-120}})^j}{j!}.
\end{equation*}
The resulting bound is $O(e^{Lp(x,y)-cL})$ by the pressure comparison.

The nonidentity translations in the momentum projection admit the same exponential conclusion throughout the frequency range, also after composition with reflection or global sign reversal when these symmetries are resolved. Indeed, for a fixed list of insertions the final word must match the transformed initial word outside at most $3j$ sites where a letter could change. A nontrivial translation or a reflection moves at least $L-2$ sites. Greedily selecting disjoint pairs of a site and its image gives at least $(L-2)/3$ pairs since each choice uses at most three directed edges of the permutation cycles. Each required match, possibly after sign reversal, costs a conditional factor at most $1-\eta$ by exposing one endpoint last. With $3j$ pairs omitted, the constraints involve disjoint sites and their probabilities multiply as upper bounds by successive conditioning.

A pure sign reversal requires a fixed letter at each untouched site, with the same upper bound. Thus a factor $\exp[-\eta((L-2)/3-3j)]$ suffices after taking absolute values of the insertion weights, and the preceding exponential summation applies. The identity term has coefficient $1/L$ in every momentum. At momentum zero an additional projection onto the even sector of an invariant finite group of order $D$ generated by reflection or sign reversal gives coefficient $1/(LD)$. These group averages commute with the neutral projection even when they reverse the charge.

\textbf{Range of the saddle.} Write $\nu(x)$ for the solution of $p_y(x,\nu(x))=0$, and $\mathcal P(x)=p(x,\nu(x))$. In spin one the classical field derivative has opposite signs at $y=\pm0.1$. To see this, use the one-site transfer $\exp(xd_{ab}+y(a+b)/2)$. At $y=0.1$ the positive row exceeds the negative row entrywise by a factor at least $e^{0.1-1.5(0.0502)}$, and the same holds for columns. The products of left and right Perron coordinates, normalized to sum to one, give the one-site probabilities, by differentiating the Perron eigenvalue. Thus the positive probability exceeds the negative by at least $\eta(e^{2(0.1-1.5(0.0502))}-1)$. At the other endpoint the inequalities reverse. The perturbation bound preserves these strict signs. For binary spins the classical field derivative vanishes at zero by sign symmetry. The Hessian lower bound and the perturbation estimate put the perturbed root within $e^{-550}$ of zero. In either case the root is unique and analytic, and $\mathcal P''=p_{xx}-p_{xy}^2/p_{yy}>0$. Thus the inverse energy map and $q_{a_i}$ are analytic on the attained interior.

For spin one the reduced pressure differs from its reference $P_*(x)$ by at most $0.000301$. Indeed changing the diagonal entries alters each real classical log weight by at most $0.00015 L$. Take the minimum in the field, include the pressure error above and use the zero field of the symmetric reference. At $x=-1.5,-1.3,1.3,1.5$ the respective reference values are enclosed by
\begin{equation*}
 (1.56343,1.56344),\quad(1.39955,1.39956),\quad
 (2.07553,2.07554),\quad(2.26647,2.26648).
\end{equation*}
The left secant of length $0.2$ bounds $\mathcal P'(-1.5)$ above by $-0.81$, and the right one bounds $\mathcal P'(1.5)$ below by $0.94$, even with the pressure errors. This covers $[-0.601,0.601]$ with room to spare.

In the binary model the saddle energy differs by less than $0.00031$ from the classical zero-field value at the actual $J,K$. Indeed the derivative error is below $e^{-650}$ and the change in field is at most $e^{-550}$. The mixed second derivative is bounded by $10^{15}$ by the same polydisc estimate and $|p|\le 10$ there. The inclusion of $-\mu(h)I$ in $U$ accounts for the scalar shift. For the classical calculation set $\tau_i=Z_iZ_{i+1}$. The two-to-one map to bond variables imposes $\prod_i\tau_i=1$. This condition leaves the pressure unchanged, since flipping one $\tau_i$ exchanges the two parities with bounded energy cost. The positive transfer with entries $\exp(x[J(\tau+\tau')/2-K\tau\tau'])$ has leading eigenvalue $e^{-Kx}(\cosh(Jx)+R)$. Its logarithmic derivative is
\begin{equation*}
 E_{J,K}(x)=J\,\frac{\sinh(Jx)}{R}-K+
        \frac{2K e^{4Kx}}{R(\cosh(Jx)+R)},\qquad
 R=\sqrt{\sinh^2(Jx)+e^{4Kx}} .
\end{equation*}
For clarity, on $3.248\le J\le3.252,\ 0.998\le K\le1.002$, direct interval evaluation gives
\begin{equation*}
 \begin{array}{c|rrrr}
 x&-0.19&-0.16&0.16&0.19\\ \hline
 E_{J,K}(x)&(-2.803,-2.783)&(-2.389,-2.370)&(1.162,1.182)&(1.275,1.296).
 \end{array}
\end{equation*}
One can reproduce both sets of enclosures above with rational endpoints. The zero-field spin-one transfer commutes with spin reversal. Restricting to its even subspace gives the Perron eigenvalue in \eqref{eq:orig_3_49},
\begin{equation*}
 \exp P_*=\big(A+B+E+\sqrt{(A+B-E)^2+8C^2}\big)/2,\qquad
 (A,B,C,E)=(e^x,e^{1.05x},e^{0.15x},e^{-x}),
\end{equation*}
which can be compared directly with the exponentials of the displayed endpoints. In the binary formula bound $|\sinh(Jx)|,\cosh(Jx)$ by their endpoint values at $3.248|x|,3.252|x|$, and $e^{4Kx}$ by its sorted endpoint values. Form interval bounds for the two fractions separately, restoring the sign of the first. For each exponential with argument of modulus at most three use the sum through degree 40 with error $21\cdot3^{41}/41!$, and bound a square root of a nonnegative endpoint $u$ by consecutive multiples of $10^{-12}$ starting at $10^{-12}\lfloor\sqrt{10^{24}u}\rfloor$, using integer comparisons of squares. This gives the stated strict inequalities. The attained interior contains $[-2.64,1.05]$, and $|x|\le0.16$ suffices on $I_{1/2}$.

\textbf{From the tilted trace to a shell.} Take the saddle at $e_L$ and abbreviate $q=q_{a_i}(e_L)$, $\Sigma=\nabla^2p(x,y)$. Write $\mathcal R$ for a momentum projection, optionally with the even resolution at zero momentum, and $b_{\mathcal R}$ for the identity coefficient of its group average. Use $b_{\mathcal R}=1$ without symmetry resolution other than the charge. For $f$ integrable with bounded continuous Fourier transform supported on $[-4\cdot10^{-15},4\cdot10^{-15}]$, define
\begin{equation*}
 T_f(B)=\operatorname{Tr}\!\left(\mathcal R\mathbf1_{\{Q=0\}}
      e^{x(H_L-E_L)}f(H_L-E_L) B\right).
\end{equation*}
The tests below are continuous and satisfy Fourier inversion pointwise. Fourier inversion in energy and charge gives
\begin{equation*}
 T_f(I)=\frac{b_{\mathcal R}\,e^{Ls_h(e_L)}}{L}
 \left(\frac{\widehat f(0)}{2\pi\sqrt{\det\Sigma}}+o(1)\right),\qquad
 |T_f((N/L-qI)^2)|\le C_f\frac{b_{\mathcal R}\,e^{Ls_h(e_L)}}{L^2}.
\end{equation*}
Indeed insert $(2\pi)^{-1}\int_{-\pi}^{\pi}e^{(y+i\theta)Q}\,d\theta$ and the inverse Fourier integral in $t$. The exponential estimates discard all nonidentity terms and $|\theta|>10^{-7}$. For the identity, the linear term of $p(x+it,y+i\theta)-p(x,y)$ is $ite_L$, canceled by the center. Rescaling $(t,\theta)$ by $L^{-1/2}$ leaves the Gaussian with matrix $\Sigma$, dominated by the integrable bound just proved. For the second formula apply $(L^{-1}\partial_u-q)^2$ at $u=0$. The leading exponential acquires the factor
\begin{equation*}
 (p_u(x+it,y+i\theta,0)-q)^2+L^{-1}p_{uu}(x+it,y+i\theta,0)
      =O(t^2+\theta^2+L^{-1}).
\end{equation*}
The exponentially small analytic error stays exponentially small by Cauchy's formula. Integration costs the extra factor $L^{-1}$. The calculation uses the ordered moments of $N$, so it also covers tests that fail to commute with $H_L$.

For fixed $\Delta\ge\Delta_0$, use the band-limited lower and upper functions
\begin{equation*}
 f_-(v)=(1-v^2/\Delta^2)\operatorname{sinc}^4(v/\Delta),\qquad
 f_+(v)=(\sin 1)^{-4}\operatorname{sinc}^4(v/\Delta),
 \qquad \operatorname{sinc}(u)=\sin(u)/u,\quad \operatorname{sinc}(0)=1 .
\end{equation*}
They bound the interval indicator from below and above and the lower function vanishes at the endpoints. Since the Fourier transform of $(\sin u/u)^2$ is $\pi(1-|t|/2)_+$ (convolution of two interval indicators), Parseval applied to this triangle and its derivative yields $\int (\sin u/u)^4\,du=2\pi/3$ and $\int u^2(\sin u/u)^4\,du=\pi/2$, so $\widehat f_-$ and $\widehat f_+$ are supported in $[-4/\Delta,4/\Delta]$ with $\widehat f_-(0)=\pi\Delta/6>0$ and $\widehat f_+(0)>0$. In particular $4/\Delta_0=4\cdot10^{-15}$. On the shell the exponential weight lies between $e^{-|x|\Delta}$ and $e^{|x|\Delta}$. Thus
\begin{equation*}
 e^{-|x|\Delta}T_{f_-}(I)\le \operatorname{rank}\Pi_{\rm mc}
 \le e^{|x|\Delta}T_{f_+}(I),\qquad
 \operatorname{Tr}\!\left(\Pi_{\rm mc}(N/L-qI)^2\right)
 \le e^{|x|\Delta}T_{f_+}((N/L-qI)^2).
\end{equation*}
These trace inequalities use positivity against the positive test. Dividing and using Cauchy--Schwarz gives $O_\Delta(L^{-1/2})$ error for the mean of $N/L$, hence also for $a_i$ by translation invariance. The bounds are uniform on compact intervals of half-widths and on compact subsets of the attained energy range. They are uniform in $k$ since all nonidentity translation coefficients have modulus $1/L$ in a single momentum. Summing over momenta multiplies the rank scale by $L$ and takes a rank-weighted mean of the expectations.

For $\Delta_0\le\Delta=o(L)$, partition the interval into pieces of half-width in $[\Delta_0,2\Delta_0]$ and assign common endpoints once. The same lower and upper tests work for these half-open pieces. Their center densities differ from $e_L$ by at most $\Delta/L$. The bounded derivatives of $s_h,q_{a_i}$, the subexponential number of pieces and rank-weighted averaging prove the stated entropy and expectation estimates. In particular $L^{2/3}$ eventually exceeds $\Delta_0$.

\textbf{Thermal lower bounds and concentration.} At $e_\infty(h)$ the tilts vanish, $s_h=\log d$, and the tracial values are $1-3/9=2/3$ and $(1-0)/2=1/2$. The estimates at $e_L=e+O(1/L)$ transfer to $e$ by analyticity with bounded derivative, including for centers at the preparation mean. Thus a sufficiently large fixed half-width gives $O_\Delta(L^{-1/2})$ local error and $L^{2/3}$ gives $O(L^{-1/3})$. These are estimates on the normalized thermal projection. At the larger width Chebyshev also gives
\begin{equation*}
 \Pr_y\{|H_L-\mu_y|>L^{2/3}\}=O(L^{-4/3}),\qquad
 \Pr_c\{|H_L-\mu_c|>L^{2/3}\}=O(L^{-1/3})
\end{equation*}
in the full charge sector by \eqref{eq:orig_7_16} and Lemma~\ref{lem:7_7}. Fixed-width comparison does not require probability tending to one in that shell. In particular \eqref{eq:orig_2_31} uses a thermal shell distinct from the much narrower window entering \eqref{eq:orig_2_30}.

We give a common entropy bound throughout the length ranges, including for comparisons centered at the \textbf{bare} mean. Let $e_-$ be the classical active density and $e_+$ the mean saturated density, both computed from the actual diagonal. At a target $e'$ between them let $f\in[0,1]$ satisfy $e'=f e_\infty+(1-f)e_\pm$, choosing the endpoint on the appropriate side. For every real tilt the pressure is at least $f\log d+xe'$. Indeed the completely mixed product gives $p(x,y)\ge\log d+xe_\infty$ by Jensen, and the active word or the equal mixture of the two saturated words gives $p(x,y)\ge xe_\pm$ by the scalar spectral Jensen inequality and the trace bound. Each test has zero mean magnetization. Taking the convex combination of these inequalities at the saddle proves
\begin{equation*}
                         s_h(e')\ge f\log d .
\end{equation*}
The rounded means, dressed and bare, are inside $[-0.601,0.601]$ or $[-2.64,1.05]$ for all large $L$, by \eqref{eq:orig_7_12}, \eqref{eq:orig_7_16} and the bounds on endpoint variations. In spin one $f>0.27$, since the endpoint distances are at least $0.3989$ and the denominators at most $1+37/90+0.0002$. In the binary case the distances on the negative and positive sides exceed $1.605$ and $1.195$, with denominators below $4.255$ and $2.255$, respectively. Thus $f>0.34$ there.

For any distribution of measured letters on a ring, knowing one initial letter and all the change indicators, with the new letter among $d-1$ choices at each change, determines the word. The entropy chain rule and concavity give \eqref{eq:orig_7_7} with $u=\langle W\rangle/L$ even without translation invariance. In the binary case reveal the two parity cycles, starting with one letter each. This gives
\begin{equation*}
 S(\rho)\le 2\log2+L h_2(\langle B_{\rm def}\rangle_\rho/L).
\end{equation*}
Measurement entropy dominates quantum entropy. Now $h_2(0.05)+0.05\log2<0.234<0.27\log3$ and $h_2(0.05)<0.199<0.34\log2$. Both functions increase up to their respective thermal maxima. The shell rank bounds therefore give thermal defect density at least $0.05-o(1)$ over the whole length ranges. On the main intervals the thermal entropy densities also exceed $(\log d)/2$. For spin one and $x\ge0$, Jensen gives $s_h(e)\ge\log3+x(e_\infty-e)>(\log3)/2$. For $-1.5\le x\le0$, convexity gives
\begin{equation*}
 \mathcal P(x)-xe\ge P_*(-1)+P_*'(-1)(x+1)+0.599x-0.000301>0.58 .
\end{equation*}
Here $P_*(-1)>1.1919$ and $-0.592<P_*'(-1)<-0.590$ by the secants to $-1\pm0.001$ in the explicit formula above. For binary spins use $s_h(e)\ge\log2+x(e_\infty-e)$, $|x|\le0.16$ and $e_\infty=0$, giving $s_h(e)>\log2-0.321>(\log2)/2$. These estimates suffice also for Appendix~\ref{app:D6}.

\textbf{Direct counting at half-width $L^{2/3}$.} There is also an elementary proof of the entropy lower bound and the two central limits at this width. At a center $E_L=Le_\infty+O(1)$ take $m=L$. At any of the other indicated means take $e'=E_L/L$ and use a random segment of length $m=fL+O(1)$ with the interpolation fraction above. Fill the remaining sites by the active word or by equal lengths of the two saturated signs, according to the chosen endpoint. Round by $O(1)$ sites so both parts have zero magnetization and every alternating segment has even length. In the random segment take uniform words with fixed counts $n_s=m/d+O(1)$, choosing equal counts of the two signs. Each prescribed pattern on $\ell$ distinct sites of that segment with multiplicities $\ell_s$ has probability
\begin{equation*}
 \frac{\prod_s(n_s)_{\ell_s}}{(m)_\ell}=d^{-\ell}+O_\ell(m^{-1}),
 \qquad (a)_b=a(a-1)\cdots(a-b+1).
\end{equation*}
Thus the diagonal energy has mean $E_L+O(1)$, since there are only boundedly many joins. Its variance is $O(L)$, since disjoint local tests in the random part have covariance $O(1/m)$ and the remaining random boundary terms have bounded total norm. A fraction $1-O(L^{-1/3})$ of the $\exp[m\log d-O(\log L)]$ words lie within $L^{2/3}/3$ of this mean, by Chebyshev and multinomial counting.

Discard words within Hamming distance six of any nonidentity translate. For each shift cut its permutation cycles at the at most six mismatches. A piece meeting the fixed complement has its color determined. Each free uncut cycle uses at least two random sites and the cuts create at most six additional free pieces. Thus at most $\operatorname{poly}(L)d^{m/2+6}$ words are lost even for $f<1/2$. Each retained word has full period. Its normalized orbit sum in any momentum has the same first two energy moments as the word, since $H_L^2$ changes at most six letters. The quantum variance of a product word is $O(L)$ by disjoint factorization. Each orbit sum therefore contributes $1-O(L^{-1/3})$ to the trace of the shell by the spectral Chebyshev inequality. Taking one orthogonal sum per orbit costs at most a factor $L$, giving entropy at least $m\log d-o(L)$ in each momentum. At the central energy the rate is $\log d$. The unique maximizers of the rates in \eqref{eq:orig_7_7} and the two-parity bound are $2/3$ and $1/2$, respectively. This proves both limits directly and gives the same positive defect lower bounds over the full length ranges.

A norm error $L^{-n}$ in a normalized preparation shifts the energy mean by at most $2\|H_L\|L^{-n}=O(L^{1-n})$. For $n\ge2$ the residual norm about the center remains bounded, by the triangle inequality. Hence all the comparisons at the dressed mean hold also at the approximating mean. The resulting time-uniform lower bound for the thermal value minus the dynamical value has positive sign at every time. Integrating first over $[0,T]$ and then taking $T\to\infty$ at fixed $L$ preserves it.
In particular, for either thermal half-width, almost every fixed interaction and any of the admissible length sequences,
\begin{equation*}
 \liminf_{\substack{L\to\infty\\4\mid L}}\inf_{t\in\mathbb R}
 \left[\operatorname{Tr}(\rho_{\rm mc}A_L)-\langle A_L\rangle_{y(t)}\right]
 \ \ge\ 0.05-0.01>0 .
\end{equation*}
The same lower bound holds with the dynamical term replaced by its Ces\`aro mean at fixed $L$ before taking the lower limit.

\textbf{Local conclusions.} By \eqref{eq:orig_7_4} equal-energy cross terms between different momenta can survive the time average. If the spatial average is bounded by $b_L$, positivity gives at most $Lb_L/b$ sites with local Ces\`aro mean above $b>0$. The same average bound guarantees that at least one local Ces\`aro mean is at most $b_L$. Translating $y$ moves this site to any prescribed bond. To obtain simultaneous local control in the Ces\`aro mean while retaining every momentum weight, use a choice of signs.

Let $y_k=\Pi_k y$. Unitarity and translation covariance give $\|y_k\|^2=1/L$. For signs $\xi_k=\pm1$ set $y_\xi=\sum_k\xi_k y_k$. For independent uniform signs the mean of $\overline{\langle a_i\rangle}_{y_\xi}$ equals the spatially averaged value for $y$, by \eqref{eq:orig_7_4} and translation invariance of each diagonal block.

Its matrix in the signs is $M_{kl}=\langle y_k,\sum_E P_E a_i P_E y_l\rangle$, where $P_E$ sums all momenta. Thus $0\le M\le I/L$ and $\|M\|_{\rm HS}^2\le1/L$. The centered sign polynomial is real multilinear of degree two with variance at most $2/L$. Its fourth moment is $O(L^{-2})$. Indeed for $F=\sum_S b_S\prod_{j\in S}\xi_j$, induction gives $\|F\|_4^2\le\sum_S3^{|S|}b_S^2$ by writing $F=G+\xi H$, expanding the fourth power and using Cauchy--Schwarz to get $\|F\|_4^2\le\|G\|_4^2+3\|H\|_4^2$. A union bound over $L$ sites proves existence of signs achieving the average bound plus a tolerance $L^{-1/8}$ at every site, since the failure probability is $O(L\cdot L^{-2}L^{1/2})=O(L^{-1/2})$. The phase operator commutes with $H_L$, hence preserves its distribution. This change of phases is part of the preparation.

\textbf{Time scales.} At every point of the small boxes, before removing any exceptional sets, integration of the Schr\"odinger equation gives
\begin{equation*}
  \|(e^{-itH}-e^{-it\Lambda})\phi\|\le |t|\,\|(H-\Lambda)\phi\|,\quad
  \|(e^{-itH}-e^{-it\Lambda})y\|\le2\|y-\phi\|+|t|\,\|(H-\Lambda)\phi\| .
\end{equation*}
Use the localized quasimodes for the two dressed single-charge words. This proves memory through $|t|\le e^{cL}$ for any fixed $0<c<1.6489$, with a small fixed preparation error. Their initial defect densities are small. For the dressed words the change of a local expectation under the dressing is $O(g)$ by integrating the commutator with that fixed observable over the generator stages, and the undressed densities are $4/L$. Equations \eqref{eq:orig_7_2}--\eqref{eq:orig_7_3} remove the time cutoff almost everywhere.

For the bare single-charge words with $a>0$, \eqref{eq:orig_7_19} precludes the same high-overlap argument. There is a distinct rigorous lower bound on local memory. Within a saturated interval choose a bond at distance $l\ge c_0 L$ from either end. In the interaction picture of the diagonal Hamiltonian, each off-diagonal term is conjugated only by commuting diagonal terms meeting its support, so it has bounded enlarged range and norm $O(g)$. The diagonal tests $a_i$ are unchanged by the diagonal evolution. Compare with the corresponding fully saturated eigenword using Lemma~\ref{lem:7_4}. The restricted evolutions have identical test expectations, whence
\begin{equation*}
       \langle a_i\rangle_{c(t)}
                  \le C e^{-c_1 l+C_1g|t|}.
\end{equation*}
This proves memory on a scale at least $c_2 L/g$ for $g>0$. Neither exponential-in-size nor infinite-time memory for these bare words follows from this argument.

\subsection{Matrix product states and the entropy dichotomy}
\label{app:D6}

In this subsection $D$ denotes the local Hilbert space dimension.

\begin{lemma}[block approximation]
\label{lem:7_10}
The dressing in \eqref{eq:orig_7_8} admits a charge-preserving approximation in operator norm $CL e^{-c r}$ by two layers of gates on intervals of length $O(r)$, for $1\ll r\ll L$.

\end{lemma}
\begin{proof}
Regard the convergent product as a time-dependent evolution with $J_\mu=O(g)$ in Lemma~\ref{lem:7_4} for a fixed $\mu>0$. First drop generator terms longer than $r$, at cost $CL e^{-c r}$ by integration of the difference of unitaries. Split the ring into consecutive blocks of lengths between $6r$ and $12r$ by distributing any remainder. Evolve the internal terms to obtain the tensor product $V(t)$ of block unitaries. The remaining interaction-picture generator is the sum of terms crossing cuts conjugated by $V(t)$. For each cut replace these conjugations by internal evolutions restricted to distance $2r$ on either side of the cut. Each original crossing support is within distance $r$ of its cut. Lemma~\ref{lem:7_4} and the integrated weighted norm give total integrated error $CL e^{-c' r}$, absorbing polynomial factors by reducing $c'$. These cut neighborhoods are disjoint, so the correction is one layer of gates followed by $V$. All restrictions preserve charge. The argument is uniform in the number of stages, hence passes to the convergent product.
\end{proof}

Choose $r=C_n\log L$. Only boundedly many gates in each layer intersect the boundary of any interval. A gate on $m$ sites has operator Schmidt rank at most $D^{2m}$ by expansion in matrix units. Thus every interval Schmidt rank is $D^{O(r)}$. Successive Schmidt decompositions at the prefix cuts give an open-boundary matrix product state (MPS) of this bond dimension, which is polynomial for fixed $n$. The state error can be made $L^{-n}$. For any common unitary evolution the expectation error of a contraction stays at most twice the initial norm error. This proves persistence of the approximation error. It does not bound the bond dimension of an evolved approximation at arbitrary times.

A momentum projection or the phase operation above is a sum of at most $L$ translates. Each translated approximation has the same interval rank bound. Ranks add under summation, and the phase operation is unitary. For normalized momentum sums one can start with a higher inverse power to absorb $\sqrt L$. No assertion about compiling the block gates into logarithmic depth of two-site gates is needed.

Here is the precise entropy comparison. Put $S_A(\Psi)=S(\operatorname{Tr}_{A^c}|\Psi\rangle\langle\Psi|)$. If a pure vector is within $\eta$ of one of Schmidt rank $R$, the probability outside the latter's left Schmidt space is $p\le\eta^2$. Dephase in a basis adapted to this space and bound the entropy in each block by log dimension to obtain
\begin{equation}
S_A\le h_2(p)+\log R+p|A|\log D .
\label{eq:orig_7_22}
\end{equation}
This proves $O(\log L)$ for the preparations just constructed, including their momentum and phase versions. For $f$ truncate each interface radius at $C_n\log L$. Equation \eqref{eq:orig_7_13} gives arbitrary inverse-power accuracy and the truncated vector is a sum of at most $D^{O(\log L)}$ product words. Lemma~\ref{lem:7_10} and the same argument give \eqref{eq:orig_7_22} for $\phi,\phi_k$. Replacing either by its normalized projection onto its narrow window changes the norm by at most twice the exponentially small leakage. This proves the same entropy bound for these \textbf{exact spectral subspace vectors}, and the quasimode estimate preserves it through the indicated exponential times for the quasimodes themselves.

In the single-charge models $O(1+g^2L)$ physical defects would only give an extensive bound at fixed $g$. We next remove the bulk contribution using the derivative in the dressed representation.

\begin{lemma}[bounded defect number after undoing the dressing]
\label{lem:7_11}
On the same full-measure set as in Appendix~\ref{app:D5}, set $N=W$ or $B_{\rm def}$ in the respective computational frames. For every normalized $\Psi_L\in\operatorname{Ran}P_p$,
\begin{equation}
\langle D_L^\dagger\Psi_L,N D_L^\dagger\Psi_L\rangle\le C .
\label{eq:orig_7_23}
\end{equation}

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Undoing the dressing $D_L$ converts the narrow-window slope bound on $X=\partial_s H$ into a uniform bound on the dressed derivative $Y_L$ compressed to $Q_L=D_L^\dagger P_p D_L$. Subtracting the unique linear combination $\alpha J_L+\beta M+\gamma LI$ that matches the bulk period averages across all three ideal phases leaves an operator $T_L$ whose off-ideal remainder $T_L-N$ has absolute column sums bounded by $Cg N+CL e^{-cL}$, yielding $T_L\ge(1-Cg)N-CL e^{-cL}I$ on the entire computational space and forcing every state in $\operatorname{Ran}P_p$ to have bounded undressed defect count.

Use the same parameter $s$ as in Appendix~\ref{app:D5}. Let $J_L=H_{\rm d}+R^{(L)}$, $K_L=D_L^\dagger H D_L=J_L+\mathcal E_L$, and $B_L=D_L^\dagger\partial_s D_L$. Write $Q_L=D_L^\dagger P_pD_L$. Differentiating \eqref{eq:orig_7_8} gives
\begin{equation*}
                  J_L'=D_L^\dagger X D_L+[K_L,B_L]-\mathcal E_L' .
\end{equation*}
Since $Q_L$ commutes with $K_L$, compressing the commutator costs at most $2w_L\|B_L\|$ by subtracting $\Lambda_p I$. Lemma~\ref{lem:7_6} bounds this by $CLw_L$ and gives an exponentially small derivative error. Define
\begin{equation*}
  Y_L=\begin{cases}J_L',&\text{spin one},\\
                    (LI-J_L')/2,&\text{spin one-half},
       \end{cases}
 \qquad
  y_p=\begin{cases}\Lambda_p',&\text{spin one},\\
                    (L-\Lambda_p')/2,&\text{spin one-half}.
       \end{cases}
\end{equation*}
The defect slope $y_p$ includes the derivative of the whole surface sum. By \eqref{eq:orig_7_2}, $\|Q_L(Y_L-y_pI)Q_L\|\le 1+o(1)$.

Write $J_{\rm line},Y$ for the corresponding line interactions, reserving $J$ for the binary coupling. For each ideal phase $j$ (positive saturation, negative saturation, active phase), denote their period-averaged diagonal values by $e_j,y_j$, and the magnetization density by $m_j=1,-1,0$, respectively. Termwise differentiation is justified by the analytic interaction norm. In particular $y_j=e_j'$ in spin one and $y_j=(1-e_j')/2$ in spin one-half. The three equations
\begin{equation*}
                y_j=\alpha e_j+\beta m_j+\gamma
\end{equation*}
have a unique solution, since the average saturated energy differs from the active energy. The solution is $O(g^2)$ by \eqref{eq:orig_7_17} and the diagonal slopes. Substitution in \eqref{eq:orig_7_12}, using total magnetization zero and the bounded surface terms and derivatives, gives $y_p-\alpha\Lambda_p-\gamma L=O(1)$. With $M=\sum_i Z_i$ denoting magnetization in either chain this proves
\begin{equation*}
   \|Q_L T_L Q_L\|\le C,\qquad
   T_L=Y_L-\alpha J_L-\beta M-\gamma LI .
\end{equation*}
Indeed $J_L$ differs from $K_L$ by the small error in \eqref{eq:orig_7_8}.

We verify a form bound on the \textbf{whole} computational space,
\begin{equation}
T_L\ \ge\ (1-Cg)N-CL e^{-cL}I .
\label{eq:orig_7_24}
\end{equation}
On the line $F=Y-\alpha J_{\rm line}-\beta Z-\gamma I-N$, with the one-site and defect terms interpreted as interactions, has exponential norm $O(g)$ at exponent $100$. At zero hopping $J_{\rm line}$ is the original diagonal interaction, so $Y=N$ as translated sums. Choose the same padded representatives for this diagonal derivative and for $N$, combining the two binary terms on the same triple. In the binary case $V$ is held fixed along $s$, and at zero hopping its padded diagonal makes no contribution to the derivative. Analyticity of Lemma~\ref{lem:7_6} gives the norm bound by varying the off-diagonal coordinates from zero. Every $F_l$ acts diagonally on restrictions of all three ideal phases, because the underlying vectors for those restrictions are parameter independent. Its \textbf{summed} period-averaged density in each phase is zero by the three equations above.

For a word with $n$ defects, cut the chain at each bad nearest-neighbor bond in spin one. In spin one-half mark the sites of each bad distance-two pair and its intermediate site, keeping marked sites as singletons. The remaining runs have period two, including the two constants. In either case for $n>0$ there are at most $C n$ pieces, each extendible to an ideal phase. For a term of length $l$, at most $Cl n$ translates cross piece boundaries. All other translates act diagonally on this word. Thus the total absolute off-diagonal column sum of the periodic truncation of $F$ is at most $Cg n$.

For its diagonal sum continue each piece by its ideal phase and evaluate the term at each left endpoint. The crossing errors cost at most $Cl n |F_l|_*$. Replacing the continued values on a piece by their period average costs at most $2|F_l|_*$ per piece. Summed over lengths the period averages cancel in each phase, up to the deleted tail $O(L e^{-cL})$. When $n=0$ the word is already an ideal periodic word and the same bound holds without pieces. Here the comparison is for the full operator before restricting to zero magnetization. We have proved a total absolute column bound $Cg n+CL e^{-cL}$ for $T_L-N$. Hermiticity and $2|u_i u_j|\le |u_i|^2+|u_j|^2$ turn this into \eqref{eq:orig_7_24}.

More precisely, the coefficient of $n$ can be taken to be $100\sum_l l |F_l|_*$, using at most $6n+1$ pieces and counting both diagonal errors and off-diagonal columns. Use the exponential weight only for the deleted tail here. This coefficient is $O(g)$, and is below $1/2$ on Appendix~\ref{app:D1}. Indeed $\|\partial_s R\|_{104}\le10^5e^{-101}$ by Cauchy's estimate, so the three interpolation coefficients have magnitudes at most $10^7 e^{-101}$ by the separated bulk energies. The unweighted first moment of $H_{\rm d}$ is below 16, while $Y-N$ is $\partial_sR$ or $-\partial_sR/2$ with the indicated representatives. Compression now proves \eqref{eq:orig_7_23}.
\end{proof}

For $D_L^\dagger\Psi_L$, the measurement entropy is now $O(\log L)$ by the nonuniform version of \eqref{eq:orig_7_7}, or by revealing the two parity cycles in spin one-half. This bounds the entropy of every interval marginal, since measuring that marginal gives a marginal of the same classical distribution. Restoring $D_L$ costs at most $O(\log L)$ more. Indeed approximate it by Lemma~\ref{lem:7_10} with error $L^{-3}$. In each layer only boundedly many gates cross the two cuts. A crossing gate touching $m$ sites on the left changes the left entropy by at most $2m\log D$. The untouched part of the left marginal is unchanged and its entropy differs from the whole left entropy by at most $m\log D$ before and after. The upper bound here is subadditivity, obtained by measuring in the two marginal eigenbases and applying the classical entropy inequality. The reverse bound follows by applying subadditivity to the complement in a purification and using equality of complementary entropies. Gates internal to either half preserve the entropy.

Finally measure the exact left marginal in the eigenbasis of the approximating one. The two outcome distributions have total variation distance at most $2L^{-3}$ by the norm error and testing any subset of outcomes. Distributions at distance $u$ on $d$ letters have entropy difference at most $h_2(u)+u\log d$, by coupling their common mass identically and conditioning on disagreement. Thus the exact marginal entropy, bounded above by this measurement entropy, exceeds the approximate entropy by at most $o(1)$. This proves $S_A(\Psi_L)=O(\log L)$ for every interval $A$ and every unit vector in the window, irrespective of degeneracies. The window is invariant under $e^{-itH_L}$, so the bound holds at every time for every coherent superposition in it.

The same defect bound controls the rank of a single window by a polynomial. In the computational frame at least half the mass of each orthonormal window vector lies at defect number at most $2C+1$ by \eqref{eq:orig_7_23}, and the number of such words is polynomial by choosing the defect locations, initial letters and new letters. Taking the trace gives the rank bound. All-time entropy control here concerns states supported in the window.

For the thermal comparison let $Q$ be the corresponding central microcanonical projection of rank $M$. We proved $\log M\ge sL-o(L)$ with $s>\tfrac12\log D$ in each case. The normalized projection has both half marginals bounded by $D^{L/2}I/M$ in operator norm, so each has entropy at least $\log M-(L/2)\log D=\Theta(L)$. This is a mixed-state marginal entropy.

There is also a pure-state entanglement statement. For a Haar-distributed unit vector $\psi$ in the range, its second tensor moment is
$(Q\otimes Q)(I+\mathsf F)/(M(M+1))$, where $\mathsf F$ swaps the copies. Indeed phase invariance pairs the indices, and a $45$-degree rotation in a coordinate plane makes the fourth moment of one coordinate twice the mixed moment of two distinct coordinates. Normalization fixes the denominator. Tracing with the swap on $A$ gives
\begin{equation*}
 \mathbb E\operatorname{Tr}\rho_A(\psi)^2=
 \frac{\operatorname{Tr}(\operatorname{Tr}_{A^c}Q)^2+
       \operatorname{Tr}(\operatorname{Tr}_{A}Q)^2}{M(M+1)}
        \le \frac{2D^{L/2}}{M+1}.
\end{equation*}
The trace identity follows by contracting the two $A$ indices crosswise. Markov's inequality and $S(\rho)\ge-\log\operatorname{Tr}\rho^2$ give a linear lower bound with exponentially high probability, while dimension gives the linear upper bound. This is typicality in the thermal space and imposes no hypothesis on its eigenbasis. This completes the proof of Theorem~\ref{thm:dynamics}. $\square$

\section{Multi-Droplet Multiplicity, Deterministic Hausdorff Codimension, and the Pointwise Lifting Obstruction}
\label{app:E}

For every fixed $K\ge1$, each of the four interaction spaces below has an open neighborhood of its reference point where almost every fixed interaction produces at least $c_KL^{2K-2}$ orthogonal exact scars in \textbf{every} bulk shell at all sufficiently large admissible sizes. In the real-symmetric families the entire count survives in the sector $P=F=+1$. A deterministic cover bounds the Hausdorff dimension of the exceptional set. An affine family with integer coefficients shows why exponentially small residuals and a fixed thermal discrepancy alone cannot guarantee an anomalous eigenvector at a prescribed parameter.

\subsection{Statement and conventions}
\label{app:E1}

Put $Z=S^z$ for spin one and $Z=2S^z$ for spin one-half. Use the translation $\mathsf T$, reflection $P$ and phase-free spin-label reversal $F$ of Sec.~\ref{sec:conventions}. Thus $C=(-1)^L F$ for spin one and $C=F$ for spin one-half. Write
\begin{equation*}
 M_L=\sum_i Z_i,\qquad
 \mathcal S_L=\ker M_L\cap\ker(\mathsf T-I).
\end{equation*}
\begin{equation*}
 \mathcal S_L^{P+,F+}=\ker M_L\cap\ker(\mathsf T-I)\cap\ker(P-I)\cap\ker(F-I).
\end{equation*}
On every even ring $\mathcal S_L^{P+,F+}=\mathcal S_L^{++}$. On odd spin-one rings the former sector has $P=+1,C=-1$. Use the following local dimensions $d$, real parameter dimensions $n$, sectors $\mathcal S$ and admissible sizes.
\begin{equation*}
\begin{array}{c|cc|c|c}
 \text{parameter space}&d&n&\mathcal S&L\\ \hline
 \mathcal V_1&3&19&\mathcal S_L&\mathbb N\\
 \mathcal V_1^{\rm real}\ \text{of \eqref{eq:orig_2_2}}&3&5&\mathcal S_L^{P+,F+}&\mathbb N\\
 \mathcal V_{1/2}&2&20&\mathcal S_L&4\mathbb N\\
 \mathcal V_{1/2}^{\rm XXZ}\ \text{of \eqref{eq:orig_2_9}}&2&4&\mathcal S_L^{++}&4\mathbb N
\end{array}
\end{equation*}

The full spaces consist of Hermitian, locally charge-preserving densities on two and three consecutive sites, respectively. The charge-block dimensions give $1^2+2^2+3^2+2^2+1^2=19$ and $1^2+3^2+3^2+1^2=20$ real coefficients. The two real-symmetric families have reflection and spin reversal as symmetries. Spin reversal sends $M_L$ to $-M_L$, so it preserves charge zero. Unless otherwise specified, spectra, ranks and traces are taken in the sector $\mathcal S$ of the relevant row, with $D_L=\dim\mathcal S\le d^L$. All site indices are cyclic and all logarithms are natural.

For a local density $g$ of length $r$, write $\tau_i(g)$ for its translate and set
\begin{equation*}
 \mathscr H_L(g)=\sum_i\tau_i(g),\qquad
 \chi(g)=d^{-r}\operatorname{Tr}(g),\qquad g^\circ=g-\chi(g)I .
\end{equation*}
For a list, sum the translated interactions and the normalized local traces. For spin one use $H_L(h)=\mathscr H_L(h)$, with the fixed scalar of \eqref{eq:orig_2_2} included in the real family. For spin one-half we use the centered energy convention of Sec.~\ref{sec:models} and Appendix~\ref{app:C} throughout,
\begin{equation*}
 H_L(h)=\mathscr H_L(h^\circ)=\mathscr H_L(h)-L\chi(h)I.
\end{equation*}
The full spin-one-half parameter space still has dimension $20$. The scalar coordinate is redundant in this map, and all four densities in \eqref{eq:orig_2_9} already have zero trace. All binary shell centers, bulk densities and quasimode energies in the open-set result refer to $H_L(h)$.

Write $H_*,I,V$ for the reference Hamiltonian, bulk interval and total defect observable in each model. The spin-one matrix is $D_*$ of \eqref{eq:orig_2_3}.
\begin{equation*}
\begin{aligned}
 H_{*,1}&=\sum_i D_*(Z_i,Z_{i+1}),&
 D_*&=\begin{pmatrix}1&3/20&21/20\\3/20&-1&3/20\\21/20&3/20&1\end{pmatrix},\\
 I_1&=[-0.599,0.599],&
 V&=W=\sum_i\left(I-\sum_{s=+,0,-}|ss\rangle\langle ss|_{i,i+1}\right),\\
 H_{*,1/2}&=\tfrac{13}{4}\sum_i Z_iZ_{i+1}-\sum_i Z_i Z_{i+2},&
 I_{1/2}&=[-2,1],\\
 B&=\sum_i Z_iZ_{i+2},&
 V&=B_{\rm def}=(LI-B)/2 .
\end{aligned}
\end{equation*}
The order of $D_*$ is $+,0,-$, so its mixed zero entries are $0.15$ and its opposite-sign entries are $1.05$. The real coordinates of the two centers are $(0,-1/40,0,-11/40,23/10)$ and $(13/4,-1,0,0)$. Indeed the spin-one diagonal at $x,y\in\{1,0,-1\}$ is
$-1-xy/40-11x^2y^2/40+23(x^2+y^2)/20$.
In the three-site space we embed the nearest-neighbor density on the first two sites. Shorter bonds in the real families can be kept as separate translated lists.

For a fixed local self-adjoint observable $a$, put $a_i=\tau_i(a)$ and $A_L=L^{-1}\sum_i a_i$. A momentum eigenvector has the same expectations of $a_i$ and $A_L$. For fixed total-energy half-width $A>0$, the shell projection and its exact mean are
\begin{equation*}
 \Pi_{L,e,A}=\mathbf1_{[Le-A,Le+A]}(H_L(h)|_{\mathcal S}),\qquad
 a_{\rm mc}(L,e)=\frac{\operatorname{Tr}(\Pi_{L,e,A}A_L)}
                          {\operatorname{Tr}\Pi_{L,e,A}} .
\end{equation*}
We use the mean only for nonempty shells and suppress $h,A$ when they are understood. A scar is a unit exact eigenvector in the shell whose absolute deviation from this mean is at least a size-independent $\delta>0$. Diagonal Strong ETH requires the maximum deviation to vanish for every fixed local observable. All unit vectors in a multiple eigenspace are included. We count orthogonal vectors, allowing equal energies. A bare translation orbit vector is the normalized sum over distinct translates of a word.

\begin{apptheorem}[Multi-droplet multiplicity, deterministic Hausdorff codimension, and pointwise lifting obstruction]
\label{thm:E_main}

\textbf{(i) Multiplicity in a bulk shell.} In each row of the table, for each fixed $K\ge1$ there is a full-dimensional open box $U$ about the stated center, denoted by $U_K$ in the full spaces and $U_K^{\rm real}$ in the real families. Take $A=A_K=\max\{10^{15},10K+17\}$, $\delta=1/8$, and $A_L=V/L$ for the witness in that row. Let $N_L(h,e)$ be the maximal number of mutually orthogonal unit eigenvectors in the shell with
\begin{equation*}
 a_{\rm mc}(L,e)-\langle V/L\rangle\ge\delta .
\end{equation*}
Under the quantifiers in (iii) one can select $\Theta_K(L^{2K-2})$ such vectors at each $e\in I$, as in \eqref{eq:orig_2_21}. The shell may contain more. For the binary observable $Z_iZ_{i+2}$ the signed discrepancy is twice as large with opposite sign. The construction uses $K$ positive and $K$ negative saturated domains separated by neutral intervals. It has $2K$ sign changes after suppression of the neutral intervals and $4K$ physical phase interfaces. For $K\ge2$, Appendix~\ref{app:E6} also obtains this order of multiplicity across the bulk with exactly $2K$ bare phase interfaces.

\textbf{(ii) Wall counts and rank ceiling.} For even $L$, $2K$ alternating saturated walls with domains of length at least $\lceil\rho L\rceil$, $0<\rho<1/(2K)$, give $\Theta_{K,\rho}(L^{2K-2})$ orthogonal bare states in $\mathcal S_L$. Here $W$ counts unequal neighboring letters in either alphabet. In every model the number of orthogonal states with $\langle W\rangle\le w_L=o(L)$ is at most
\begin{equation*}
\exp[O_d(1+w_L\log(eL/w_L))]=e^{o(L)} .
\end{equation*}
The term at zero is interpreted by continuity and the additive constant can be dropped for $w_L\ge1$.

\textbf{(iii) Common good lengths.} There are $c_K>0$, a conull set $G_{\rm m}\subset U$ and a conull dense $G_\delta$ set $G_{\rm c}\subset U$ such that
\begin{equation}
\begin{aligned}
 h\in G_{\rm m}&\ \Longrightarrow\
 \exists L_0(h)\ \forall L\ge L_0(h)\ \forall e\in I
   \quad N_L(h,e)\ge c_K L^{2K-2},\\
 h\in G_{\rm c}&\ \Longrightarrow\
 \exists L_j(h)\uparrow\infty\ \forall j\ \forall e\in I
   \quad N_{L_j}(h,e)\ge c_K L_j^{2K-2}.
\end{aligned}
\label{eq:orig_6_1}
\end{equation}
Here and in (i) the length quantifiers use the sizes in the table. The coupling is fixed as $L$ increases, and a single subsequence works throughout $I$. The order of the open-set quantifiers is $\forall K\,\exists U$. 

\textbf{(iv) Deterministic parameter covers.} Work in a parameter-independent invariant sector of dimension $D_L\le d^{L+o(L)}$, with the Hermitian affine family
\begin{equation*}
 \mathcal H_L(h)=H_L(h)/L=A_{0,L}+\sum_{j=1}^n h_jV_{j,L},
 \qquad h\in U\subset\mathbb R^n,\qquad \sup_{j,L}\|V_{j,L}\|<\infty .
\end{equation*}
In this assertion $V$ denotes a derivative of the normalized family. A fixed total-energy half-width $A$ thus gives $J=[e-A/L,e+A/L]$.

At every sufficiently large admissible $L$, for each parameter $h$ and each required target $\lambda$, let $J_{L,h,\lambda}$ be its energy shell in the units of $\mathcal H_L$. Suppose a unit vector $q$ in the specified sector and a real $\mu$ satisfy
\begin{equation*}
 \|(\mathcal H_L(h)-\mu)q\|\le\varepsilon_L,\qquad
 \ [\mu-\varepsilon_L,\mu+\varepsilon_L]\subseteq J_{L,h,\lambda}\,
\end{equation*}
\begin{equation*}
 |\langle q,Vq\rangle-\theta_{L,h,\lambda}(V)|\ge 2b_0
\end{equation*}
for some $V$ from a fixed finite list of coupling derivatives, allowing fixed real linear combinations. Here $b_0>0$ is fixed and $\varepsilon_L=\exp(-\alpha L+o(L))>0$ is uniform, with $\alpha>0$. For $\Pi=\mathbf1_{J_{L,h,\lambda}}(\mathcal H_L(h))$ in this same sector, the reference is
\begin{equation*}
 \theta_{L,h,\lambda}(V)=\frac{\operatorname{Tr}(\Pi V)}{\operatorname{Tr}\Pi},
\end{equation*}
or a thermodynamic value differing from this quotient by $o(1)$ uniformly in the parameters, targets and listed derivatives. Fix such witnesses for each target and use the same reference and derivative in the hypothesis and conclusion. The closed residual interval contains an eigenvalue, so the shell mean is defined. Outside a set $N$ of parameters, at every sufficiently large admissible size and every target, each unit vector $u$ in the spectral subspace of that interval satisfies
\begin{equation*}
 |\langle u,Vu\rangle-\theta_{L,h,\lambda}(V)|\ge b_0 .
\end{equation*}
Here $N$ consists of the parameters where this last assertion fails for some target at infinitely many admissible sizes. The target may vary with size.

For $\alpha>2\log d$ the bound in \eqref{eq:orig_2_24} is
\begin{equation*}
 \dim_{\rm H}N\le n-1+\frac{2\log d}{\alpha}<n.
\end{equation*}
If parameter-independent subspaces $F_L$ of dimension at most $\exp(\kappa L+o(L))$ approximate the chosen quasimodes uniformly to $o(1)$ in norm, then \eqref{eq:orig_2_25} gives
\begin{equation*}
 \dim_{\rm H}N\le n-1+\frac{\log d+\kappa}{\alpha}.
\end{equation*}
This bound gives strict codimension already for $\alpha>\log d+\kappa$. Both bounds apply in particular to failure of existence of a discrepant eigenvector in the target shell. With a limiting reference the finite-shell discrepancy is at least $b_0-o(1)$. One can also obtain $b_0$ for the finite-shell conclusion by allowing a smaller contrast in the cover.

For the multiplicity assertion, sampling one quasimode per label yields $\kappa=0$. At $\alpha=2.3$, the set $N_{\rm mult}$ where the first count in \eqref{eq:orig_6_1} fails at some energy infinitely often has
\begin{equation*}
 \dim_{\rm H}N_{\rm mult}\le n-1+\frac{\log d}{2.3}<n .
\end{equation*}

\textbf{Pointwise obstruction.} In an ergodic thermal limit, hiding a quasimode of contrast $\delta$ among eigenvectors satisfying local diagonal Strong ETH requires $k_L\ge(\delta-o(1))^2/\sigma_L^2$ participating distinct levels, as specified in Lemma~\ref{lem:6_12}. Pointwise lifting nevertheless fails in the abstract affine class. The integer coefficient matrices in Proposition~\ref{prop:6_15} have translation and charge symmetry and a finite-range positive coupling direction. In $\mathcal S_L$ the quasimodes at all $2L+1$ integer labels $-L\le p\le L$ have error $\le e^{-2.3L}$ for every $t$. At $t=0$ all these disjoint narrow windows have quasimodes with a nonthermal contrast against their fixed-width shells, yet every bulk eigenstate satisfies diagonal Strong ETH for every fixed local observable. Throughout $|t|<1/4$ the shell comparison holds simultaneously for the interior labels $|p|\le L/2$. The constant coefficient in this example is nonlocal. The pointwise question for the finite-range chains remains open.

\end{apptheorem}

\subsection{Counts and entropy}
\label{app:E2}

\begin{lemma}[Orbits and wall rank]
\label{lem:6_1}
Consider saturated words of charge zero with $2K$ walls on an even ring and their orbit vectors in $\mathcal S_L$. For an integer minimum run length $r\ge1$ with $Kr\le L/2$, put $B=\binom{L/2-Kr+K-1}{K-1}$. The number of labelled saturated words and the number of orbit vectors obey
\begin{equation}
N_{\rm site}=\frac{L}{K}B^2,\qquad
 \frac{B^2}{K}\le N_{\rm orb}\le B^2 .
\label{eq:orig_6_2}
\end{equation}
The wall-rank bound in Theorem~\ref{thm:E_main}(ii) holds without fixing a sector or imposing eigenvector equations.

\end{lemma}
\begin{proof}
Starting at a marked positive run, write
$+^{a_1}-^{b_1}\cdots+^{a_K}-^{b_K}$.
The charge and length constraints are exactly $\sum_i a_i=\sum_i b_i=L/2$. Subtracting $r$ from every entry gives $B$ choices per list by weak composition. The mark has $L$ locations and removing it divides by $K$. A stabilizing translation acts freely on the positive beginnings, so the stabilizer has size at most $K$. Orbit lengths lie in $[L/K,L]$. This proves \eqref{eq:orig_6_2}, including periodic words. The exact orbit count is
\begin{equation*}
 \frac1K\sum_{m\mid\gcd(K,L/2)}\varphi(m)
 \binom{(L/2-Kr)/m+K/m-1}{K/m-1}^{\!2}.
\end{equation*}
A rotation of the two lists of order $m$ fixes precisely the $m$-fold repetitions, there are $\varphi(m)$ such rotations, and summing stabilizer sizes counts each orbit $K$ times. For $r=\lceil\rho L\rceil$ the order follows from \eqref{eq:orig_6_2}, giving $1,\Theta(L^2),\Theta(L^4)$ for $K=1,2,3$.

For any alphabet of size $d$, choose the first letter, change bonds and successor at each change. Ignoring cyclic compatibility only increases the count, giving
\begin{equation}
\operatorname{rank}\mathbf1_{\{W\le r\}}
 \le d\sum_{j=0}^r\binom Lj(d-1)^j.
\label{eq:orig_6_3}
\end{equation}
For $r=\lfloor2w_L\rfloor$ each unit vector of mean at most $w_L$ has squared projection at least $1-w_L/(r+1)\ge1/2$ onto this space. Bessel's inequality bounds half the count by \eqref{eq:orig_6_3}. Use $\binom Lj\le(eL/j)^j$ and monotonicity of $j\log(e(d-1)L/j)$ up to $r=o(L)$, treating $r=0$ directly. This proves the estimate since $x\log(e/x)\to0$ as $x\downarrow0$.

For mean bound $2K$ take $r=2K$ instead. Each squared projection is at least $1/(2K+1)$. In the specified sector the rank is $O_K(L^{2K-2})$ also for spin one. For a nonconstant cyclic list of $j$ successive colors, specifying $j-2$ lengths determines the remaining two by length and charge if two distinct colors are left to the end. The constant words contribute $O(1)$.
\end{proof}

\begin{lemma}[Entropy forces a positive defect density]
\label{lem:6_2}
If a shell has rank at least $\exp(s_0L)$, $s_0>0$, its normalized projection has mean $W/L$ bounded below by a positive constant depending only on $s_0,d$ for large $L$. This holds also for $V/L=\sum_i(1-Z_iZ_{i+2})/(2L)$ in the binary case.

\end{lemma}
\begin{proof}
Measurement of the normalized projection in the word basis gives each atom at most the reciprocal of its rank. Its Shannon entropy is at least $s_0L$. Reveal the first letter and then each successor by its change indicator and, on a change, its new value. The entropy chain rule, conditioning reducing entropy and concavity of $h_2(x)=-x\log x-(1-x)\log(1-x)$ bound the entropy by
\begin{equation*}
 \log d+L[h_2(q)+q\log(d-1)],\qquad q=\langle W\rangle/L .
\end{equation*}
Include the closing change to use exactly $L$ indicators. For distance two follow the cycles of $i\mapsto i+2$, revealing at most two initial letters, with $q=\langle V\rangle/L$. The bracket is continuous and vanishes at zero.
\end{proof}

\subsection{Deterministic parameter covers}
\label{app:E3}

\begin{lemma}[Packing on a line]
\label{lem:6_3}
Let $H(t)=A+tV$ be a finite-dimensional Hermitian affine family ($A=A^\dagger,\ V=V^\dagger$, real $t$) of dimension $D$ with $\|V\|\le C$, and let $b>0$. At each of $N_0$ points $t_i$ separated by at least $\varepsilon>0$, suppose there are unit vectors $u_i,q_i$ and a real $\lambda_i$ with both residuals at $\lambda_i$ at most $C_0\varepsilon$ and
\begin{equation*}
 |\langle V\rangle_{u_i}-\langle V\rangle_{q_i}|\ge b .
\end{equation*}
Then $N_0\le C_1 b^{-2}D^2$. If $\operatorname{dist}(q_i,S)\le\eta$ for a fixed space of dimension $R$ and $4C\eta\le b/2$, then $N_0\le C_2 b^{-2}DR$. Constants depend only on $C,C_0$.

\end{lemma}
\begin{proof}
Order the points increasingly. Put
\begin{equation*}
 K(t)=H(t)\otimes I-I\otimes H(t),\quad
 Y=V\otimes I-I\otimes V,\quad z_i=u_i\otimes q_i,\quad
 G_{ij}=\langle z_i,Yz_j\rangle .
\end{equation*}
Then $\|K(t_i)z_i\|\le2C_0\varepsilon$, $|G_{ii}|\ge b$, and self-adjointness gives
\begin{equation*}
 |t_i-t_j|\,|G_{ij}|
 =|\langle z_i,(K(t_i)-K(t_j))z_j\rangle|
 \le4C_0\varepsilon .
\end{equation*}
Hence $\|G\|_F^2\le N_0(4C^2+32C_0^2\sum_{j\ge1}j^{-2})$. Using diagonal signs and Cauchy--Schwarz for singular values,
\begin{equation*}
 bN_0\le\sum_i|G_{ii}|\le\|G\|_1
 \le\sqrt{\operatorname{rank}G}\,\|G\|_F,\qquad
 \operatorname{rank}G\le D^2 ,
\end{equation*}
where $\|\cdot\|_1$ here denotes trace norm.

Keep a same-sign subset of at least half the points and denote its size by $m$. Use the corresponding submatrix $G=Z^\dagger YZ$ with columns $z_i$ in $Z$. Set $Z_0=(I\otimes P_S)Z$, $G_0=Z_0^\dagger YZ_0$. Then $\|Z-Z_0\|_F\le\eta\sqrt m$ and $\|Z\|_F,\|Z_0\|_F\le\sqrt m$. Expanding the difference and using $\|B^\dagger C'\|_1\le\|B\|_F\|C'\|_F$ gives
$\|G-G_0\|_1\le4C\eta m$.
For the range projection $P_0$ of $G_0$,
\begin{equation*}
 bm\le|\operatorname{Tr}G|
 \le|\operatorname{Tr}(P_0G)|+\|G-G_0\|_1
 \le\sqrt{DR}\,\|G\|_F+4C\eta m .
\end{equation*}
Absorb the last term and square. The residuals used throughout are those of the original vectors.
\end{proof}

\begin{lemma}[Hausdorff codimension and spectral lifting]
\label{lem:6_4}
Use the affine family and finite list of derivatives in Theorem~\ref{thm:E_main}(iv), with $\varepsilon_L=\exp(-\alpha L+o(L))$ and $\alpha>0$. Allow $D_L\le\exp(sL+o(L))$. Define $X_L(b)$ by the existence of unit vectors $u,q$ at one common real center $\mu$, both residuals at most $\varepsilon_L$, and
\begin{equation*}
 |\langle u,Vu\rangle-\langle q,Vq\rangle|\ge b
\end{equation*}
for a listed derivative. In the restricted version require $\operatorname{dist}(q,F_L)\le\eta_L=o(1)$, where the parameter-independent subspace $F_L$ has dimension $R_L=\dim F_L\le\exp(\kappa L+o(L))$. Then for fixed $b>0$
\begin{equation}
\dim_{\rm H}\limsup_L X_L(b)\le
 \begin{cases}
 n-1+2s/\alpha &\text{in general},\\
 n-1+(s+\kappa)/\alpha &\text{with the support restriction}.
 \end{cases}
\label{eq:orig_6_4}
\end{equation}

For lifting, fix witnesses $q,\mu,V$ for every required target $\lambda$ at every $h$ and all sufficiently large admissible sizes. In the units of $\mathcal H_L$, require
\begin{equation*}
 \|(\mathcal H_L(h)-\mu)q\|\le\varepsilon_L,\qquad
 \ [\mu-\varepsilon_L,\mu+\varepsilon_L]\subseteq J_{L,h,\lambda}\,
\end{equation*}
\begin{equation*}
 |\langle q,Vq\rangle-\theta_{L,h,\lambda}(V)|\ge 2b_0 .
\end{equation*}
Here $q$ is a unit vector in the sector, $b_0>0$ is fixed, and the exact thermal reference is
\begin{equation*}
 \theta_{L,h,\lambda}(V)=
 \frac{\operatorname{Tr}(\Pi V)}{\operatorname{Tr}\Pi},\qquad
 \Pi=\mathbf1_{J_{L,h,\lambda}}(\mathcal H_L(h))
\end{equation*}
in that sector. One may use a thermodynamic reference with uniform $o(1)$ error relative to this quotient over the parameters, targets and listed derivatives. Keep the same reference and derivative for the conclusion. The spectral subspace of the closed residual interval is nonzero. If the bound
\begin{equation*}
 \left|\langle u,Vu\rangle-\theta_{L,h,\lambda}(V)\right|\ge b_0
 \quad\text{for every unit }u\in
 \operatorname{ran}\mathbf1_{[\mu-\varepsilon_L,\mu+\varepsilon_L]}(\mathcal H_L(h))
\end{equation*}
fails for some target at infinitely many sizes, then $h\in\limsup_L X_L(b_0)$. Thus $N\subseteq\limsup_L X_L(b_0)$, with the restricted sets available when the chosen $q$'s satisfy the support restriction.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Meshing the $n-1$ transverse parameter coordinates at spacing $\varepsilon_L$ shifts every bad witness onto a one-dimensional affine mesh line while preserving the derivative contrast and enlarging residuals only by $O(\varepsilon_L)$. Applying the line-packing bound of Lemma~\ref{lem:6_3} on each mesh line produces an explicit $\varepsilon_L$-ball cover whose cardinality scales as $\varepsilon_L^{-(n-1)}D_L^2$ (or $\varepsilon_L^{-(n-1)}D_L R_L$ under subspace support), yielding both Hausdorff dimension bounds by summing over $L$.

A nonzero fixed linear combination can serve as the first derivative after a fixed invertible linear change of coordinates. Such a change preserves Hausdorff dimension. Work in a bounded box in these coordinates, with all coefficient norms bounded by $C$. Mesh the transverse coordinates with spacing $\varepsilon_L$ and retain the same vectors and center on moving a witness to a mesh line. The affine formula extends to the whole box. The contrast is unchanged and both residuals are at most $C_0\varepsilon_L$, $C_0=1+nC$.

Apply Lemma~\ref{lem:6_3} to a maximal $\varepsilon_L$-separated list on each mesh line. Its $\varepsilon_L$-neighborhood covers all the moved witnesses there. In the notation of that proof let $M=4C^2+32C_0^2\sum_{j\ge1}j^{-2}$. The line bounds are $M b^{-2}D_L^2$ and, for $4C\eta_L\le b/2$, $8M b^{-2}D_LR_L$. Restoring the transverse cells and taking the finite union over directions gives a cover by balls of diameter $O(\varepsilon_L)$, numbering at most
\begin{equation}
C' b^{-2}\varepsilon_L^{-(n-1)}
 \begin{cases}D_L^2&\text{in general},\\ D_LR_L&\text{with the restriction}.\end{cases}
\label{eq:orig_6_5}
\end{equation}
This proves the ball-cover count. Above either exponent in \eqref{eq:orig_6_4} the sum over $L$ of the corresponding powers of the diameters converges. Every tail covers the limsup. Countable exhaustion proves \eqref{eq:orig_6_4}, also for $b=b_L=e^{-o(L)}$ if $\eta_L=o(b_L)$ in the restricted case.

By the spectral theorem $\operatorname{dist}(\mu,\operatorname{spec}\mathcal H_L)\le\varepsilon_L$, including equality. Each unit vector $u$ in this closed spectral interval has residual at most $\varepsilon_L$ at $\mu$, and containment puts it in the target shell. If its discrepancy is less than $b_0$, the triangle inequality puts $h$ in $X_L(b_0)$. The same dimension bounds hold when converting a $2b_0$ hypothesis for a limiting reference to a $b_0$ conclusion for the exact shell mean, since then the pair contrast exceeds $b_0-o(1)\ge b_0/2$ eventually. All centers and targets are covered by the same existential condition. Even a continuum of targets costs no additional factor. Taking $s=\log d$ gives the general bounds in Theorem~\ref{thm:E_main}(iv). If diagonal Strong ETH holds at a covered energy for the corresponding finite list of local tests, the asserted discrepancy there must eventually fail, placing the parameter in $N$.

For a useful sufficient support criterion, suppose $\sup\langle W\rangle_{q_L}\le w_L=o(L)$. Then $r_L=\lceil\sqrt{L(1+w_L)}\rceil$ gives squared tail at most $w_L/(r_L+1)=o(1)$, and \eqref{eq:orig_6_3} gives $\kappa=0$. A small positive upper bound on the wall density alone does not imply this support estimate. Strict codimension strengthens nullity. Category is a separate issue, addressed in Appendix~\ref{app:E6}.
\end{proof}

The containment condition has content even for a diagonal family. For $0<t<1/2$ take
\begin{equation*}
 \mathcal H_L(t)=\operatorname{diag}\left((j/L)_{j=-L}^{L},
             t+1/L+\varepsilon_L/2\right),\qquad J=[t-1/L,t+1/L].
\end{equation*}
The last coordinate has residual $\varepsilon_L/2$ at $t+1/L$ and derivative expectation one. The shell is nonempty and its entire spectral space has derivative expectation zero. The center belongs to $J$, while the residual interval extends beyond its upper edge.

\subsection{Spectral averaging and moving energies}
\label{app:E4}

\begin{lemma}[Fixed target]
\label{lem:6_5}
For finite Hermitian $H(t)=H_0+tV$, $V\ge0$, real constant $E$ and $w>0$, let $R_t=(H(t)-E-iw)^{-1}$. Then
\begin{equation}
\int_{\mathbb R} V^{1/2}\operatorname{Im}R_t V^{1/2}\,dt
           =\pi P_{\operatorname{ran}V}.
\label{eq:orig_6_6}
\end{equation}

\end{lemma}
\begin{proof}
If $V>0$, the sandwiched resolvent equals $(tI+B)^{-1}$ with $B=V^{-1/2}(H_0-E-iw)V^{-1/2}$. The coefficient satisfies $\operatorname{Im}B=-wV^{-1}<0$. Testing on eigenvectors puts the spectrum of $B$ strictly below the real axis, with no normality assumption. Close the integral of $(zI+B)^{-1}$ from $-R$ to $R$ by the lower semicircle. There are no poles inside, and the arc integral tends to $-i\pi I$ by the expansion $z^{-1}I+O(|z|^{-2})$. Taking imaginary parts gives \eqref{eq:orig_6_6}, absolutely convergently since the imaginary part on the line is $O(t^{-2})$.

For $V_\xi=V+\xi I$, $\xi>0$, the sandwiched imaginary parts converge pointwise to the desired integrand. They are positive since $\operatorname{Im}R_t=wR_t^\dagger R_t$. Fatou's lemma on each quadratic form gives the upper bound $\pi I$, hence $\pi P_{\operatorname{ran}V}$ by support. Fatou alone gives only this inequality. For $V=0$ all approximating integrals are $\pi I$ and the limiting integrand vanishes.

For equality, split off the kernel and write $V=V_1\oplus0$, $H_0-E=\left(\begin{smallmatrix}A&C\\ C^\dagger&D\end{smallmatrix}\right)$ on range plus kernel. Block elimination makes the sandwiched resolvent
\begin{equation*}
 (tI+V_1^{-1/2}S V_1^{-1/2})^{-1}\oplus0,\qquad
 S=A-iw-C(D-iw)^{-1}C^\dagger .
\end{equation*}
Here $\operatorname{Im}S=-wI-wC(D^2+w^2)^{-1}C^\dagger<0$. The same contour on the range proves equality.
\end{proof}

In particular on $J\subset[-T_0,T_0]$ suppose $m_L=e^{o(L)}$ orthonormal quasimodes $\phi_i(t)$ obey
\begin{equation*}
 r_i=(H(t)-E)\phi_i=V^{1/2}(u_i+tv_i),\qquad
 \|u_i\|+\|v_i\|\le e^{-\alpha L+o(L)}
\end{equation*}
with fixed coefficients $u_i,v_i$. Define
\begin{equation*}
 F_w(t)=w^2\operatorname{Tr}(VR_t^\dagger R_t)+\sum_i\|R_t r_i\|^2 .
\end{equation*}
Taking the trace in \eqref{eq:orig_6_6} and applying \eqref{eq:orig_6_6} separately to $u_i,v_i$ gives
\begin{equation*}
 \int_J F_w\le\pi w D_L+
 \frac{2\pi}{w}\sum_i(\|u_i\|^2+T_0^2\|v_i\|^2).
\end{equation*}
For $D_L\le e^{sL+o(L)}$, take $w=e^{-(\alpha+s/2)L}$. The bound is $e^{-(\alpha-s/2)L+o(L)}$. For $P=\mathbf1_{\{|H-E|\le w\}}$, functional calculus gives
\begin{equation*}
 \operatorname{Tr}(PV)\le 2F_w,\qquad
 \sum_i\|(1-P)\phi_i\|^2\le2F_w,
\end{equation*}
by the scalar bounds $2w^2/(x^2+w^2)$ inside and $2x^2/(x^2+w^2)$ outside. If $2F_w<1$, integrality and Bessel give $\operatorname{rank}P\ge m_L$ and positivity gives $\|PVP\|\le2F_w$. Markov's inequality now gives summably small bad sets for $F_w>e^{-\gamma L}$ whenever $0<\gamma<\alpha-s/2$. This is the fixed-target half threshold.

\textbf{A moving target can invalidate the estimate.} Take $s>0$, $\alpha>s/2$, $\eta=c\lambda^2 L>0$, $\epsilon=e^{-\alpha L}$, and
\begin{equation*}
 H(t)=\eta t I_2+\epsilon\sigma_x,\qquad V=\eta I_2,\qquad
 \phi=e_1,\qquad E(t)=\langle H(t)\rangle_\phi=\eta t .
\end{equation*}
Then $E'/L$ is arbitrarily small and the residual is $V^{1/2}(\epsilon e_2/\sqrt\eta)$. Yet the eigenvalues are $E(t)\pm\epsilon$, so the preceding window is empty for large $L$ and
\begin{equation*}
 \int_J\|(H(t)-E(t)-iw)^{-1}\epsilon e_2\|^2\,dt
 =|J|\frac{\epsilon^2}{\epsilon^2+w^2}\longrightarrow |J|.
\end{equation*}
A change of variables along an eigenvalue $\lambda_j(t)$ now has Jacobian $|\lambda_j'-E'|$, which can vanish identically. This explains the full threshold in the moving-energy argument of Appendices~\ref{app:B}--\ref{app:C}. It does not prove that this threshold is necessary in every structured model.

\begin{lemma}[Polynomial area estimate]
\label{lem:6_6}
Let $H(t)=H_0+tV$ be a Hermitian affine family ($H_0=H_0^\dagger,\ V=V^\dagger$, real $t$) of dimension $D$, with $V$ of either sign, $w\ge0$, $b>0$, and $p(t)$ a real polynomial of degree at most $m$. The set of $t$ in an interval for which some unit eigenvector of eigenvalue $x$ has
\begin{equation*}
 |x-p(t)|\le w,\qquad
 |\langle V\rangle-p'(t)|\ge b
\end{equation*}
has length at most $2wD\max(1,m)/b$.

\end{lemma}
\begin{proof}
Let $r$ be the maximum number of distinct eigenvalues on the interval. The polynomial
$\det[\operatorname{Tr}H(t)^{i+j}]_{i,j=0}^{r-1}$
is the Gram determinant of the evaluation vectors of monomials at the eigenvalues, with multiplicities. By Vandermonde independence it is positive when there are $r$ distinct values. Its zeros are finite. On each remaining component the isolated spectral projectors are locally analytic by integration of the inverse matrix around separating circles. No cluster can split there by maximality. Each eigenvalue is analytic as the trace of its cluster divided by its constant rank. Differentiating $HP=xP$ and multiplying by $P$ gives $PVP=x'P$ on that cluster. Thus all vectors in a persistent degeneracy have the same slope. The finitely many removed points cost zero length.

For the resulting branches $f_j=x_j-p$, repeated with multiplicity, integrate $|f_j'|$ on $|f_j|\le w$. Splitting the open sets $f_j'>0$ and $f_j'<0$ into their interval components and substituting $y=f_j(t)$ gives the integral over $[-w,w]$ of the number of noncritical preimages, summed over branches. The zero-derivative set contributes zero. For fixed $y$ the preimages are roots of
\begin{equation*}
                   \det[H_0+tV-(p(t)+y)I] .
\end{equation*}
Except for finitely many $y$ this is a nonzero polynomial, as is seen by evaluating at a single $t_0$. The degree is at most $D\max(1,m)$. Each root has order at least the nullity there, by expanding the determinant in a basis adapted to the kernel. Thus the integrated sum is at most $2wD\max(1,m)$. On the indicated set the sum of the integrands is at least $b$ almost everywhere. This proves the claim.
\end{proof}

Suppose now that $e^{o(L)}$ labels have real centers $E_i(t)$ analytic on a common complex disk of radius $r$ with bound $CL$. On a concentric real interval of radius $qr$, $q<1$, Taylor polynomials of degree $m$ have errors at most $CLq^{m+1}/(1-q)$ and derivative errors at most $CL(m+1)q^m/[r(1-q)^2]$, by summing the Cauchy coefficient bounds. Thus degree $O(L)$ gives both errors $\le e^{-cL}$ for any prescribed $c$. When a center is a differentiable normalized Rayleigh quotient, its slope is
\begin{equation*}
 E_i'=\langle V\rangle_{\phi_i}
       +2\operatorname{Re}\langle\phi_i',(H-E_i)\phi_i\rangle .
\end{equation*}
A bound on the amplitude of a real function alone gives no such derivative bound.

For residuals $\le e^{-\alpha L+o(L)}$, choose $s<\beta<\alpha$, $w=e^{-\beta L}$, and $c>\alpha$. The bad event
\begin{equation}
|x-E_i|\le w,\qquad |\langle V\rangle-E_i'|\ge1
\label{eq:orig_6_7}
\end{equation}
is covered in Lemma~\ref{lem:6_6} with width $2w$ and threshold $1/2$. Union over the labels costs at most $e^{-(\beta-s)L+o(L)}$. Each cluster of $g$ orthonormal quasimodes at a common center supplies at least $g$ eigenvectors there, since the sum of squared losses outside is at most $g e^{-2(\alpha-\beta)L+o(L)}<1$ for $g=e^{o(L)}$. For orthonormal columns at different centers the same argument applies to the union of windows. This reasoning never requires simplicity.

\subsection{Open sets about the two reference interactions}
\label{app:E5}

We now return to the energy convention of Appendix~\ref{app:E1}. The binary perturbation entering every translated sum, including the initial list in Lemma~\ref{lem:6_8}, is $h^\circ-h_*^\circ$. Here $\chi(h_*)=0$. The centering map is linear, preserves the symmetries and extends complex linearly to the parameter neighborhood. The construction below uses only finite boxes at the interfaces.

\subsubsection*{The neutral phase and the change of basis}

The neutral configurations are the zero word for spin one and the two alternating words for spin one-half. In the binary chain put
\begin{equation*}
 \tau_i=Z_iZ_{i+1},\qquad D=N_{++}+N_{--},\qquad
 T=\#\{i:\tau_i\ne\tau_{i+1}\}.
\end{equation*}
Here $\tau_i$ without an argument denotes the bond variable. The diagonal count $T=B_{\rm def}$ is distinct from spatial translation $\mathsf T$. Put $K_0=H_*-u_*LI$, with $u_*$ the neutral energy per site. Let $v_*$ be the saturated energy density and $g_*=v_*-u_*$.
\begin{equation*}
\begin{array}{c|rrr|l}
 &u_*&v_*&g_*&K_0\\ \hline
 1&-1&1&2&\sum_i(D_*(Z_i,Z_{i+1})+1)\\
 1/2&-17/4&9/4&13/2& (13/2)D+2T
\end{array}
\end{equation*}
In the first row the entries on $00$, $ss$, $s0$ or $0s$, and $s(-s)$ are $0,2,23/20,41/20$, respectively. With $N$ the number of nonzero sites, the energy is
$2N+(3/20)m_0+(1/20)m_{\pm}\ge2N$.
In the second row $\sum_i\tau_i=2D-L$ and $\sum_i\tau_i\tau_{i+1}=L-2T$, so
\begin{equation*}
 H_{*,1/2}+\tfrac{17}{4}LI
 =\tfrac{13}{4}\sum_i(1+\tau_i)+\sum_i(1-\tau_i\tau_{i+1})
 =\tfrac{13}{2}D+2T .
\end{equation*}
These formulas also hold for energy differences of finite changes of a neutral configuration on the line. There the binary relative sign returns to its initial value, and its jumps are exactly the equal bonds. A nonempty change has even $D\ge2$ and hence energy at least $13$. On an even ring the same parity argument applies off the two alternating words. A box joining distinct phases will have a different gap.

\begin{lemma}[Covariant removal of vacuum transitions]
\label{lem:6_8}
Given $b>1$ and $\epsilon>0$, there is a complex neighborhood of the center in the complexification of each parameter space with holomorphic $u,D_r$ independent of $L$. On real parameters there are unitaries $U_L$ commuting with $\mathsf T,M_L$ and also with $P,F$ in the two real families, such that for large admissible $L$
\begin{equation}
U_L H_L U_L^\dagger
 =uLI+K_0+\sum_{r\le\lfloor L/4\rfloor}\sum_i D_{r,i}+\mathcal E_L,
 \qquad \|\mathcal E_L\|\le C_b' L e^{-bL}.
\label{eq:orig_6_14}
\end{equation}
Every $D_r$ preserves charge and kills all neutral restrictions on both sides. It is Hermitian on real parameters. In the real families its translated list can be chosen invariant under local reversal of each interval and under sign reversal. Uniformly on the complex neighborhood,
\begin{equation*}
 |u-u_*|+\sum_{r\ge1}r e^{br}|D_r|_{\rm m}<\epsilon .
\end{equation*}
For any prescribed finite collection of fixed local observables $a$ one may also arrange $\|U_L aU_L^\dagger-a\|<\epsilon$ on the real neighborhood. The unitaries are products of exponentials of local translation sums with summable bounds on a common complex neighborhood for their generators.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---To build a single unitary dressing covariant under translation and charge (and under reflection and spin reversal in the real families) on both spin-1 and spin-$\tfrac{1}{2}$ chains, we extract guarded vacuum-transition units on padded intervals and iterate a quadratic Newton--KAM scheme in an exponentially weighted operator norm, truncating by interaction range ($r\le\lfloor L/4\rfloor$) to finite rings at exponentially small error.

A list $B=(B_r)$ represents the sum of the translates of its matrices on consecutive intervals, with scalars recorded separately per site. Set
\begin{equation*}
 \|B\|_p=\sum_r e^{pr}|B_r|_{\rm m},\qquad
 M_p(B)=\sum_r r e^{pr}|B_r|_{\rm m}.
\end{equation*}
The maximum absolute row or column sum norm is submultiplicative, bounds the Hilbert space operator norm by the Schur test, and is unchanged under tensoring by an identity. For $0<h\le1,\ p-h>0$, $M_{p-h}(B)\le h^{-1}\|B\|_p$. Assign commutators to the interval union. The $r+s-1$ possible overlapping offsets at lengths $r,s$, the two products and $(r+s)e^{-h(r+s)}\le1/h$ give
\begin{equation}
\|[B,C]\|_{p-h}\le4h^{-1}\|B\|_p\|C\|_p,\qquad
 \frac{\|\operatorname{ad}_S^jB\|_{p-h}}{j!}
 \le (12\|S\|_p/h)^j\|B\|_p .
\label{eq:orig_6_15}
\end{equation}
For the second inequality divide the loss into $j$ equal parts and use $j!\ge(j/\mathrm e)^j,\ 4\mathrm e<12$. The same majorants hold for absolute sums before collection, even with the sum of input lengths as the length of a commutator, since the running sum bounds all overlap counts.

\textbf{Extraction on a single interval.} Remove the diagonal neutral value in the ternary case. In the binary case let the values indexed by the first sign be $v_\pm$. Remove $(v_++v_-)/2$ and
\begin{equation*}
 \frac{v_+-v_-}{2}\,\frac{Z_i-Z_{i+1}}2 .
\end{equation*}
The second term sums to zero. Pad the interval on both sides by one site, extending by identities, so this prescription includes length one. For every nonzero off-diagonal entry out of a padded neutral string, take the matrix unit effecting the change on the span of the changed sites with one unchanged guard on each side. On the rest of the padded interval extend that unit by identities for the subtraction. Its input agrees with only the intended neutral phase on the guards. Its output cannot be neutral because the guards fix the phase and some interior letter has changed. Extract incoming entries by the transposed prescription. No outgoing unit acts on a neutral row, and no incoming unit acts on a neutral column. The remainder $D$ therefore kills both. All units conserve charge since the letters suppressed in their construction agree. For the list of extracted terms $F_{\rm vac}$, use the guarded intervals alone, reanchored at their left endpoints, and collect identical units. This gives $B=\gamma I+D+F_{\rm vac}$ in the translated sum.

Let $p_\infty=16(b+1),\ p_{\max}=p_\infty+1,\ M=100e^{3p_{\max}}$. For $p\in[p_\infty,p_{\max}]$,
\begin{equation}
|\gamma|+\|D\|_p+\|F_{\rm vac}\|_p\le M\|B\|_p .
\label{eq:orig_6_16}
\end{equation}
Indeed the at most two columns and two rows give extracted absolute coefficient sum at most $4|B_r|_{\rm m}$ per length. The padded remainder costs at most $7|B_r|_{\rm m}$, including the scalar and the telescoping term, and the length increases by at most two. The estimate holds with the absolute individual units counted for $F_{\rm vac}$. Also $\|K_0\|_{p_{\max}}\le M$ by the displayed bond and triple formulas.

Index a finite nonempty change by translating its leftmost changed site to zero and retaining the input phase there. For either background the outgoing coefficient in $F_{\rm vac}$ for this index is exactly the sum of all placements producing that change on the infinite neutral input. The guards and the extreme changed sites are determined by the index. In particular vanishing of all total outgoing and incoming amplitudes implies $F_{\rm vac}=0$ after collection. Absolute convergence follows from the placement bound by the number of sites in each interval and the positive exponential weights.

\textbf{Symmetries.} In the real families start from reversal-invariant lists, splitting the spin-one single-ion term equally and putting the two binary pair ranges on their own intervals. Both lists are invariant under sign reversal. For the extraction just described average the linear decomposition map over the four operations generated by reversing an interval and flipping its signs, acting on input and inversely on output. Each conjugate map is a decomposition in translated sums. Reflection of a telescoping difference is still telescoping. Neutral row and column conditions, the guarded units, the amplitude characterization and \eqref{eq:orig_6_16} survive this average. Reflection permutes the anchored changes by reversing and reanchoring them. Spin reversal permutes the input phases and reverses relative charge, preserving relative charge zero. The commutator list on unions is equivariant by reversing the placement offsets or flipping the letters. Adjoints exchange the incoming and outgoing units. Reversal and spin flip act linearly on the complexified parameter spaces. The adjoint relation holds on the Hermitian slice.

\textbf{The linear equation.} For a current list $K_0+D+F_{\rm vac}$, use the weighted sequence norm
$\|s\|_{\mathcal X_p}=\sum_x e^{p\ell(x)}|s_x|$
on the indices of neutral changes of relative charge zero, where $\ell(x)$ excludes the guards. Let $\widehat K$ be diagonal with entries $k(x)$ given by $K_0$. To form $\widehat D$, apply the active translates to a representative changed word and reanchor every output, summing coefficients with the same index. This gives the action on translation sums. For a fixed target word each placement producing its index before reanchoring has a unique compensating translation, since a finite nonempty change has no nonzero translation period relative to its background. In the alternating case that translation must also match the retained background phase, which is part of the index. There is no vacuum output by the row condition. Let $N(x)$ count nonzero sites or equal bonds, respectively. An active length $r$ interval contains a defect and meets a changed site. Thus there are at most $rN(x)$ placements and the output span is at most $\ell(x)+r$. With $k(x)\ge c_0N(x)$, $c_0=2,13/2$ respectively, we obtain
\begin{equation}
\|\widehat D\widehat K^{-1}\|_{\mathcal X_p\to\mathcal X_p}
 \le M_p(D)/c_0 .
\label{eq:orig_6_17}
\end{equation}
The same estimate holds with the local matrices transposed.

For $M_p(D)\le1/2$ solve for the outgoing and incoming amplitudes
\begin{equation*}
 (\widehat K+\widehat D)s_R=f_R,\qquad
 (\widehat K+\widehat{D^{\mathsf T}})s_L=-f_L ,
\end{equation*}
where $f_R,f_L$ are the outgoing column and transposed incoming row of $F_{\rm vac}$ on these indices. Use $\widehat K^{-1}\sum_{j\ge0}(-\widehat D\widehat K^{-1})^j$ and its transpose-data counterpart. This also places the solutions in the domain of $\widehat K$. The sum of the two data norms is at most $4\|F_{\rm vac}\|_p$ by counting neutral rows and columns of the collected guarded units. Lifting both solutions to guarded units gives a list $S$ with
\begin{equation*}
 \|S\|_p\le 8e^{2p}\|F_{\rm vac}\|_p\le M\|F_{\rm vac}\|_p,\qquad
 F_{\rm vac}+[S,K_0+D]\ \text{has zero total vacuum transitions}.
\end{equation*}
Indeed on the neutral column the commutator is $-(K_0+D)S$, and on its row it is $S(K_0+D)$. The solution is unique, so the solutions are covariant under the permutations of indices just described and $S^\dagger=-S$ for real Hermitian data. Solving the two equations separately gives holomorphic dependence without conjugating the complex parameters. On the two real-symmetric families all initial matrices are real on the real slice. Extraction, the two inverse series and commutators preserve reality, so the generators there are real skew-symmetric. Their exponentials are orthogonal and commute with $P,F$.

\textbf{Convergence.} Take $p_j=p_\infty+2^{-j},\ h_j=2^{-j-1}$. Decompose the initial perturbation by \eqref{eq:orig_6_16}, starting at $u_*I+K_0$. At stage $j$ denote the nonconstant list by $K_0+D^{(j)}+F_{\rm vac}^{(j)}$ and $f_j=\|F_{\rm vac}^{(j)}\|_{p_j}$. Conjugate by $\exp(\operatorname{ad}_{S_j})$, decomposing only the increment above $K_0+D^{(j)}$. Its linear part $F_{\rm vac}^{(j)}+[S_j,K_0+D^{(j)}]$ gives zero new extracted list. When $M_{p_j}(D^{(j)})\le1/2,\ f_j\le1,\ q_j=24M f_j/h_j\le1/2$, \eqref{eq:orig_6_15} at loss $h_j/2$ bounds the nonlinear part by
\begin{equation*}
 q_j f_j+2q_j^2(M+2)
\end{equation*}
and the whole increment by $f_j+2q_j(M+2)$. Applying \eqref{eq:orig_6_16} and spending the remaining loss $h_j/2$ for a length moment yields, with $C_b=10^8 M^6$,
\begin{equation}
\begin{aligned}
 f_{j+1}&\le C_b16^j f_j^2,\\
 |u_{j+1}-u_j|+M_{p_{j+1}}(D^{(j+1)}-D^{(j)})
    &\le C_b16^j f_j .
 \end{aligned}
\label{eq:orig_6_18}
\end{equation}
Indeed the respective multipliers on the preceding two bounds are at most $M$ and $2M/h_j$, and $h_j^{-2}=4\cdot4^j$.

Choose $\nu>0$ with $128C_b\nu\le1$, and shrink the complex neighborhood so that $f_0\le\nu,\ |u_0-u_*|+M_{p_0}(D^{(0)})\le\nu$. This is possible by finite initial support. Inductively $f_j\le\nu64^{-j}$, since $64C_b\nu(16/64)^j\le1$. The increments sum to at most $2C_b\nu$, and $q_j\le48M\nu(2/64)^j$. These inequalities verify all provisional bounds. Uniform convergence gives holomorphic lists with arbitrarily small final moment at $p_\infty$ as $\nu\downarrow0$, and $\sum_j\sup\|S_j\|_{p_j}\le2M\nu$.

\textbf{Finite rings.} Evaluate each list through $m=\lfloor L/4\rfloor$, summing the translates and evaluating the scalar as $L$ times its value. Use the actual exponential of each retained $S_{j,L}$. For nested commutators with total input length at most $m-2$ the connected union unfolds uniquely on the line after fixing one placement. Every successive overlap has the same offsets there, and even the padding in the decomposition fits. Thus these contributions agree exactly, including the vanishing telescoping sum. For the remaining terms use \eqref{eq:orig_6_15} with total input length in the weight and the absolute bounds before collection in \eqref{eq:orig_6_16}. On the ring the number of offsets is still bounded by the running sum plus the next length, even if the union covers the ring. The unweighted cost on either side of the comparison is at most
\begin{equation*}
 L e^{-p_\infty(m-2)} M\big[f_j+2q_j(M+2)\big].
\end{equation*}
Here the unchanged $K_0+D^{(j)}$ cancels, and the zeroth-order $F_{\rm vac}^{(j)}$ is included. The bound applies to extracted coefficients before cancellations, so truncation of a collected list causes no additional error. The initial finite list and its padding fit for all large $L$. Unitary conjugation on the real slice preserves operator norm, hence the errors add. Since $p_\infty(m-2)\ge16(b+1)(L/4-3)\ge bL$ for all large $L$, summation proves \eqref{eq:orig_6_14}. The products converge for fixed $L$ by $\sum_j\|S_{j,L}\|\le2LM\nu$. Retention by length preserves the list symmetries at every step.

For $a$ supported on an interval of $l$ sites, integration of the single exponential and counting overlaps bound its change by $2\|a\|(l+1)\|S_j\|_{p_j}$, since $r\le e^{p_jr}$. Telescoping the product of conjugations against the identity on the original $a$ bounds the total change by $4\|a\|(l+1)M\nu$. Taking $\nu$ sufficiently small proves the final claim.
\end{proof}

\subsubsection*{A comparison Hamiltonian with all pure restrictions fixed}

From each $D_r$ subtract its diagonal values on $s^r$, $s=\pm$, times the average of $P_{ss}$ on the first and last bonds of its interval. For $r=1$ first extend to two sites, averaging the two embeddings. The extremal charge spaces are one dimensional, and the projectors kill the neutral restrictions. The remainders $B_r$, grouped by the resulting length, kill every saturated and neutral restriction on both sides. The translated subtractions are $d_s N_{ss}$, where $d_s$ sums all the corresponding diagonal values. The endpoint average respects reflection, and $d_+=d_-$ when $F$ is a symmetry. The bounds follow by the triangle inequality, since the only increase of length is from one to two. For $3\le R\le\lfloor L/4\rfloor$ put
\begin{equation}
\mathcal K_R=uLI+K_0+d_+N_{++}+d_-N_{--}
                    +\sum_{r\le R,i}B_{r,i}.
\label{eq:orig_6_19}
\end{equation}
Shrink the complex neighborhood so that
\begin{equation*}
 |u-u_*|+|d_+|+|d_-|\le10^{-2},\qquad M_b(B)\le10^{-6}.
\end{equation*}
The series defining $d_+$ and $d_-$ converge absolutely. Comparing with \eqref{eq:orig_6_14}, the tails from $D_r$ beyond $\lfloor L/4\rfloor$ and $B_r$ beyond $R$ cost at most $L e^{-bR}$ times the sum of their $b$-moments. Thus on the real slice, for large $L$,
\begin{equation}
\|U_LH_LU_L^\dagger-\mathcal K_R\|\le 2L e^{-bR}.
\label{eq:orig_6_20}
\end{equation}
Here one may impose $M_b(D)\le10^{-6}$ as well, and $C_b'e^{-bL}\le e^{-bR}$ eventually. The neutral and mean saturated densities are
\begin{equation*}
 u,\qquad v=u+g_*+\bar d,\qquad \bar d=(d_++d_-)/2 .
\end{equation*}
In fact $u+g_*+d_s$ is the original saturated energy per site. All charge-preserving generators act by scalars on the fully saturated vectors, so this identity follows from \eqref{eq:orig_6_20} on taking $R=\lfloor L/4\rfloor$ and then $L\to\infty$. In particular on real parameters $1.99\le v-u\le6.51$ in both models.

\subsubsection*{Fixed endpoints and a common energy for many words}

\begin{lemma}[Orthogonal quasimodes]
\label{lem:6_9}
Fix $K$ and $\alpha>0$. On a sufficiently small neighborhood in any row of the table there are $O(L)$ labels $p$ with holomorphic centers $E_p$, real on the real slice. Each label has an orthonormal family in $\mathcal S$ of size $\Theta_K(L^{2K-2})$. On its whole unit sphere of linear combinations the residual for $H_L$ at $E_p$ is at most $e^{-\alpha L}$ for all large $L$. One may take
\begin{equation}
\sup_{e\in I}\min_p |E_p-Le|\le C_K=10K+14,\qquad
 \sup_{\rm complex}|E_p|\le 20L .
\label{eq:orig_6_21}
\end{equation}
The expectations of $V/L$ on these spheres can be made uniformly as small as desired by first shrinking the neighborhood and then taking $L$ sufficiently large.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Around each of the $4K$ macroscopic phase interfaces we pin the exterior to pure bulk phases and solve an isolated finite-box eigenvalue problem whose eigenvector decays exponentially away from the join. Disjoint support separation under the full symmetry group guarantees orthogonality of $\Theta_K(L^{2K-2})$ orbit columns with common energy and exponentially small residual across their entire span.

Let $\ell=1,2$ respectively and choose all integer $p$ with
\begin{equation*}
 f=2\ell p/L\in[1/10,9/10].
\end{equation*}
Use $2K$ saturated runs of alternating sign, each followed by a neutral interval. For each sign the lengths are multiples of $\ell$ summing to $\ell p$. Split $L-2\ell p$ into $2K$ multiples of $\ell$ as equally as possible, fixing one ordered list per label. Each binary alternating interval starts with the sign opposite to the preceding run. Its even length makes both joins unequal bonds, and its charge is zero. All reference words have charge zero and $4K$ interfaces.

Require each saturated length to be at least $\ell m$, $m=\lceil L/(100K\ell)\rceil$. The ordered choices number
\begin{equation*}
 H_p^2,\qquad H_p=\binom{p-Km+K-1}{K-1},\qquad
 p-Km\ge L/(25\ell)-K .
\end{equation*}
This is $\Theta_K(L^{2K-2})$ uniformly, including $K=1$. The long constant nonzero runs are recoverable as maximal such runs of length at least two, since both joins in the binary chain are unequal. A positive beginning specifies the marking, so at most $K$ of the choices represent one translation orbit.

Take
\begin{equation*}
 \rho=\frac1{20000K},\quad R=\lfloor\rho L\rfloor,\quad
 a_0=\frac{\alpha+2}{\rho},\qquad b=4a_0+11 .
\end{equation*}
All saturated lengths are at least $200R$, and each neutral interval has length at least $L/(20K)-\ell>50R$ for large $L$. Place a box of $2R$ sites on each side of each join, pin the complement to the reference word, and within each box keep exactly its reference charge. Write $\mathcal P$ for the resulting tensor product projection. Every term of $\mathcal K_R$ sees at most one box. After subtracting the bare expectation, its compression is a sum of operators on individual boxes, each with zero bare diagonal entry. The exterior needed by a box lies in the two pure phases adjacent to its join. In the binary chain their local alternating phase is fixed by the unequal join. Hence each box depends only on $R$ and the oriented local join.

The bare expectation is common at a label. The $B_r$ terms occur only across joins and their summed diagonal value $b_{\rm cut}$ has modulus at most $4K M_b(B)$. For either sign $N_{ss}=\ell p-K$. In the ternary chain $N=2p,\ m_0=4K,\ m_{\pm}=0$. In the binary chain $D=4p-2K,\ T=4K$. Thus the exact bare energies of \eqref{eq:orig_6_19} are
\begin{equation*}
 \begin{array}{ll}
 uL+4p+\tfrac{3}{5} K+(p-K)(d_++d_-)+b_{\rm cut} &(d=3),\\
 uL+26p-5K+(2p-K)(d_++d_-)+b_{\rm cut} &(d=2).
 \end{array}
\end{equation*}
In particular the binary surface contribution is $-(13/2)2K+2(4K)=-5K$. At the two centers these energies reduce to $-L+4p+0.6K$ and $-17L/4+26p-5K$. The construction is diagonal at the centers.

\textbf{Spin-one gap.} At a join of $s=\pm1$ and zero, include the frozen site on either side in the path of bonds. In the diagonal part preceding the $B_r$ sum, subtract
$(2+d_s)s(x+y)/2$ on a bond $xy$. The total subtraction is constant because the charge inside and the two endpoints are fixed. The resulting bond table, valid in either orientation, is
\begin{equation*}
\begin{array}{c|c}
 xy& D_{*,xy}+1+\sum_{\sigma}d_\sigma\mathbf1_{\{x=y=\sigma\}}
                     -(2+d_s)s(x+y)/2\\ \hline
 ss,\ 00&0\\
 s0,\ 0s&3/20-d_s/2\\
 (-s)0,\ 0(-s)&43/20+d_s/2\\
 s(-s),\ (-s)s&41/20\\
 (-s)(-s)&4+d_s+d_{-s}
\end{array}
\end{equation*}
Here and below the signs in a sum over $\sigma$ are $+,-$. Let $J$ count unequal bonds on the path. The opposite types of endpoints give $J\ge1$. With $J=1$ only the two endpoint letters occur and the box charge fixes the location of the step uniquely. Otherwise every changed-letter bond has real cost at least $0.145$, every other cost has nonnegative real part, and the bare join has modulus at most $0.155$. The real diagonal gap above the bare column is at least
\begin{equation*}
 0.145J-0.155\ \ge\ 0.0675J\qquad(J\ge2).
\end{equation*}

\textbf{Spin-one-half gap.} Extend the box path through one wholly frozen bond at each end. Let $J$ count changes of $\tau$ between and including those exterior bond positions. This includes every triple whose energy can vary. The end bond types are opposite, hence $J$ is odd and positive. For any path $z_0,\ldots,z_q$ one has
\begin{equation*}
 N_{++}^{\rm path}-N_{--}^{\rm path}
 =\sum_{i=0}^{q-1}(z_i+z_{i+1})/2
 =\sum_{i=1}^{q-1} z_i+(z_0+z_q)/2 .
\end{equation*}
Its value is fixed. The step has no equal bond of the wrong sign. If $m_{\rm wrong}$ such bonds appear, both equal-bond counts increase by exactly $m_{\rm wrong}$. The exact diagonal difference is therefore
\begin{equation*}
 (13+d_++d_-)m_{\rm wrong}+2(J-1).
\end{equation*}
With $J=1,\ m_{\rm wrong}=0$ the number of equal bonds is fixed, and their locations form the unique initial or terminal block of that length. The first site and the bond sequence determine the word. In every other case the real gap is at least $J$, since $2(J-1)\ge J$ for $J\ge3$ and $13-|d_+|-|d_-|\ge12.99$. These path arguments use fixed exterior endpoints for both orientations and for either saturated sign.

\textbf{Uniform localization in a finite box.} Measure distance from the join in sites, numbering the nearest site on either side by one. For a box word $x$ let $r(x)$ be the greatest distance of a changed site, zero on the bare word $o$. Use $\|\psi\|_a=\sum_x e^{a_0 r(x)}|\psi_x|$. Denote the subtracted diagonal just analyzed by $D_{\rm box}$ and the rest of the compressed and subtracted operator by $Y$. A length $j$ term of $B_j$ can act only on an interval containing a letter change for spin one or a bond-type change for spin one-half. In the latter case constant $\tau$ means a pure restriction, also for intervals of length one or two. All relevant changes are included in the path count $J$, since the collars are pure. There are at most $jJ$ such placements. A placement away from the join and from all changed sites is inactive. Its outputs have radius at most $r(x)+j+2$, even after compression. The bare scalar subtraction costs at most $\sum_j j|B_j|_{\rm m}$ for one join. Consequently
\begin{equation*}
 e^{-a_0 r(x)}\|Y|x\rangle\|_a
 \le 2J\sum_{j\le R}j e^{a_0(j+2)} |B_j|_{\rm m}
 \le 2\cdot10^{-6}J .
\end{equation*}
Indeed $a_0(j+2)\le3a_0j<bj$. For $|z|=1/200$ the reference diagonal inverse has modulus $200$ and $J=1$. Elsewhere the inverse has modulus at most $1/(0.0625J)$, since $0.0675J-0.005\ge0.0625J$. Hence
\begin{equation*}
 \|Y(z-D_{\rm box})^{-1}\|_a\le 4\cdot10^{-4}=:\eta_0 .
\end{equation*}
The Neumann series is uniform also with $Y$ multiplied by any number in $[0,1]$. The contour projection of $D_{\rm box}+Y$ inside this circle has rank one by continuity, and differs in this norm from $|o\rangle\langle o|$ by at most $\eta_0/(1-\eta_0)$ by integration. Its application to $o$, divided by the bare coefficient, gives a unique holomorphic eigenvector $\phi$ with that coefficient one, $\|\phi\|_a<2$, and
\begin{equation*}
 |\lambda_{\rm box}|<1/200,\qquad
 \|\mathbf1_{\{r>R\}}\phi\|_2\le2 e^{-a_0 R}.
\end{equation*}
The eigenvalue is holomorphic, for instance by taking the bare component of the eigenvector equation. The sum of the $4K$ eigenvalues plus the bare expectation defines $E_p$. In particular
\begin{equation}
E_p=L[(1-f)u+fv]+\Gamma_{p,L},\qquad
 |\Gamma_{p,L}|\le 6K .
\label{eq:orig_6_22}
\end{equation}
Indeed the correction is bounded by $5K+0.01K+4K(10^{-6}+1/200)<6K$. In $\mathcal V_1^{\rm real}$ and $\mathcal V_{1/2}^{\rm XXZ}$ the local matrices in \eqref{eq:orig_6_19} are covariant under reflection and spin reversal. Translation and reflection transport the whole pinned path and its charge, and spin reversal transports the charge to its negative. The projections, box matrices and contour projections are intertwined. The bare coefficient one fixes every phase, so the box vectors and their radius truncations are transported exactly, including when an operation reverses a join.

\textbf{Removing the pins.} For a labeled word $x$ let $\Phi_x$ be the tensor product of its box vectors with the frozen exterior and $\Psi_x$ the same product truncated in each box to $r\le R$. With $m=4K$,
$\|\Phi_x-\Psi_x\|\le m2^m e^{-a_0 R}$ by telescoping. Every active $B_j$ on the truncated support meets the join or a changed site and fits in the $2R$ sites on each side, since $j\le R$. It preserves the charge of that box. The other terms are diagonal. Thus $(1-\mathcal P)\mathcal K_R\Psi_x=0$, while $\mathcal P(\mathcal K_R-E_p)\mathcal P\Phi_x=0$.
From \eqref{eq:orig_6_19} the norm of $\mathcal K_R$ is at most $14L$ even on the complex neighborhood, using $4.26+6.5+2+0.01+10^{-6}<14$ in the binary case. Also \eqref{eq:orig_6_22} gives $|E_p|\le20L$ for large $L$. Writing $F_R=\mathcal K_R-E_p$, on real parameters we get
\begin{equation}
\begin{aligned}
 \|F_R\Psi_x\|&\le34L m2^m e^{-a_0R},\\
 |\langle\Psi_x,F_R\Psi_x\rangle|
 &=|\langle\Psi_x-\Phi_x,F_R(\Psi_x-\Phi_x)\rangle|
 \le34L m^2 4^m e^{-2a_0R}.
 \end{aligned}
\label{eq:orig_6_23}
\end{equation}
The equality uses the compressed equation on both sides. The first estimate uses the compressed equation and the absence of leakage for $\Psi_x$.

\textbf{Distinguishability and finite symmetries.} In the full spaces let $\mathcal G=\langle\mathsf T\rangle$, and in the real spaces let
\begin{equation*}
 \mathcal G=\langle\mathsf T,P,F\rangle
   =\{\mathsf T^j P^b F^c:0\le j<L,\ b,c\in\{0,1\}\}.
\end{equation*}
This is the direct product $\mathrm{Dih}_L\times\mathbb Z_2$ of the dihedral group of order $2L$ and the group generated by spin reversal. Enlarge the labeled word set by its $\mathcal G$-images. Every word still has canonical joins, with unequal bonds at both ends of each binary alternating segment. The ordered list of lengths may be permuted. The construction for an image uses its actual joins, so the intertwining just proved gives
$\Psi_{gx}=g\Psi_x,\ \Phi_{gx}=g\Phi_x$
and the same energy at a fixed label. This also holds for images lying outside the initially marked list.

For each such $x$ let $\mathcal D_x$ be the words agreeing with $x$ outside its full boxes of radius $2R$ and having its charge separately in every box. Both $\Psi_x$ and $F_R\Psi_x$ have support there. We prove
\begin{equation*}
 \mathcal D_x\cap\mathcal D_y\ne\varnothing\quad\Longrightarrow\quad x=y.
\end{equation*}
Take a common word. Immediately beyond each side of a box of $x$ test three consecutive sites. The two triples have different phase types, one saturated and one neutral. If $y$ had no join within $4R+4$ of this center, both triples would lie outside its boxes in the same pure interval, which is impossible. Spacing greater than $50R$ makes these matches unique and bijective in cyclic order. Between successive matched pairs there is a common untouched gap long enough to identify the saturated sign or the exact neutral phase, including the parity of a binary alternating sequence. Cut once in each such gap. The original words have equal charge between successive cuts, since each enclosed box preserves its own charge. For spin one, displacement $h$ of the single join changes this charge by $\pm h$. For spin one-half, both bare joins have an alternating neighbor equal to the negative of the common saturated sign. The alternating sequence extrapolated from the gap has that value on just one parity, so $h$ is even. The alternating segment gained or lost has zero charge and the saturated part changes charge by $\pm h$. In either chain $h=0$. All join locations and all phases agree. This proves the claim even between distinct translates and reflected or flipped images.

Now choose one representative $x$ of each distinct full orbit meeting the marked list, independently of parameters. Let $H_x=\{g\in\mathcal G:gx=x\}$ and $n_x=|\mathcal G|/|H_x|$. Every element of $H_x$ preserves $\Psi_x$ exactly, even when it interchanges boxes or reverses their order. On $M_L=0$ the group average $\mathcal R=|\mathcal G|^{-1}\sum_{g\in\mathcal G}g$ is the sector projection, since $P\mathsf TP=\mathsf T^{-1}$ and the phase-free permutation $F$ commutes with both spatial operations. Define
\begin{equation*}
 e_{[x]}=n_x^{-1/2}\sum_{y\in\mathcal G x}|y\rangle,\qquad
 S e_{[x]}=n_x^{-1/2}\sum_{y\in\mathcal G x}\Psi_y
          =\sqrt{n_x}\,\mathcal R\Psi_x .
\end{equation*}
The orbit sum counts each distinct image exactly once, since each occurs $|H_x|$ times in the group sum. The coefficient on $e_{[x]}$ is one, and all other bare orbit coefficients vanish. In particular stabilizers cause no cancellation. For distinct full orbits the unions $\bigcup_{y\in\mathcal G x}\mathcal D_y$ are disjoint. Each such union supports both the projected column and its $F_R$ residual, so the columns from different orbits are orthogonal even after symmetry projection. The physical columns after undoing the common unitary retain their orthogonality and their sector membership.

The translation subgroup is normal of index four in the real case. Each full orbit is a union of at most four translation orbits, even if the original list is not closed under the group. Consequently the number $m_p$ retained obeys
\begin{equation*}
 \frac{H_p^2}{4K}\le m_p\le H_p^2 .
\end{equation*}
The lower bound improves to $H_p^2/K$ for translation alone. This counts stabilizers of every size without discarding short orbits.

Let $P_b$ project onto the span of the $e_{[x]}$ at this label. Then $P_b S=I$ on that span, $1\le s_{\min}(S)\le\|S\|\le 2^m$. By disjointness, \eqref{eq:orig_6_23} gives its two estimates also for the operator norms of $F_R S$ and $S^\dagger F_R S$, respectively. Replacing $F_R$ by $K_p=U_LH_LU_L^\dagger-E_p I$ adds at most $2L2^m e^{-bR}$ and $2L4^m e^{-bR}$ by \eqref{eq:orig_6_20}. Since $b>2a_0,\ a_0R\ge(\alpha+2)L-a_0$, for all large $L$
\begin{equation*}
 \|K_p S\|\le e^{-\alpha L},\qquad
 \|S^\dagger K_p S\|\le e^{-2\alpha L}.
\end{equation*}
Normalizing the orthogonal columns divides by norms at least one. Applying $U_L^\dagger$ gives the claimed span estimate in the specified sector.

\textbf{Rank at a resonant compression.} In particular spectral projection to any closed interval $E_p\pm w_L$ with $w_L>e^{-\alpha L}$ is injective on the physical span, since a vector in its kernel has residual at least $w_L$ times its norm. The same rank conclusion at $w_L=e^{-\beta L}$, $\beta<\alpha$, follows directly from a shifted Schur complement. To record the shifts, let $Q=I-P_b,\ D_\eta=Q(K_p-i\eta)Q|_Q,\ A=S^\dagger K_p S,\ B_0=QK_p S$. Then $\|D_\eta^{-1}\|\le1/\eta$, and the complement in the coordinates $(x,y)\mapsto Sx+y$ is
\begin{equation*}
 \mathcal S_\eta=A-i\eta S^\dagger S-
 (B_0^\dagger-i\eta S^\dagger Q)D_\eta^{-1}(B_0-i\eta QS).
\end{equation*}
Both off-diagonal shifts carry the same sign. For $\eta\ge e^{-\alpha L}$,
\begin{equation*}
 \|\mathcal S_\eta\|\le C'_K\eta,\qquad
 C'_K=1+4^m+(1+2^m)^2 .
\end{equation*}
Indeed $\|A\|\le e^{-2\alpha L},\ \|B_0\|\le e^{-\alpha L}$. The vector $z_x=Sx-D_\eta^{-1}(B_0-i\eta QS)x$ has $P_b z_x=x$ and $Q(K_p-i\eta)z_x=0$, so $(K_p-i\eta)z_x=\mathcal S_\eta x$ since $S^\dagger$ is the identity on the bare space. Thus $\|K_pz_x\|\le \|\mathcal S_\eta x\|+\eta\|z_x\|\le(C'_K+1)\eta\|z_x\|$. Taking $\eta=e^{-\beta L}/[2(C'_K+1)]$ proves the rank lower bound. No upper rank estimate or gap of $QK_p Q$ is used in this bulk argument.

\textbf{Energy mesh and defect density.} At the two centers the bulk lines and their inverse images are
\begin{equation*}
 \begin{array}{c|c|c|c|c}
  &u_*+fg_*& f\in[1/10,9/10]\ \text{image}
       & f\ \text{for }e\in I& f\ \text{at } e_\infty\\ \hline
  1&-1+2f&[-0.8,0.8]&[401/2000,1599/2000]&127/180\\
  1/2&-17/4+(13/2)f&[-3.6,1.6]&[9/26,21/26]&17/26
 \end{array}
\end{equation*}
Here $e_\infty$ denotes the normalized local trace at the center. The nine spin-one diagonal entries sum to $37/10$, giving $e_\infty=37/90$, and each binary spin product has zero normalized trace. Thus the respective $p/L$ at infinite temperature tend to $127/360$ and $17/104$. The minimum margins in energy density are $0.201$ and $0.6$. Perturbation changes the bulk line by at most $|u-u_*|+|\bar d|\le0.01$, leaving margins at least $0.191$ and $0.59$. Solve $e=u+f(v-u)$ and round $Lf/(2\ell)$ to the nearest integer. Since $v-u\le6.51$, the uniform margin keeps the rounded fraction in the allowed interval for large $L$. The total bulk error is at most $\ell(v-u)\le13.02$. Equation \eqref{eq:orig_6_22} now proves \eqref{eq:orig_6_21}.

Before applying $U_L^\dagger$ a bare word has $4K$ defects for either $V$. Changing sites within radii $r_i$ affects at most $2\sum_i r_i$ sites, hence at most $4\sum_i r_i$ defect summands. Each normalized truncated box has
$\Pr(r_i\ge j)\le4 e^{-2a_0j}$ for $j\ge1$, since its original bare coefficient is one. Its mean radius is at most $4/(e^{2a_0}-1)<1$. The product therefore has $\langle V\rangle\le20K$. Disjointness and diagonality give the same bound on the whole normalized orbit span. In the physical coordinates Lemma~\ref{lem:6_8} for $a_i$ changes $\langle V/L\rangle$ by at most $\epsilon$. This proves the final assertion.
\end{proof}

\subsubsection*{A fixed-width thermal shell in the prescribed sector}

\begin{lemma}[Exponential shell rank and defect density]
\label{lem:6_10}
For $A_0=10^{15}$ and every fixed $A\ge A_0$, on sufficiently small neighborhoods in all four charts and for all sufficiently large admissible $L$,
\begin{equation}
\inf_{e\in I}\operatorname{rank}
 \mathbf1_{[Le-A,Le+A]}(H_L|_{\mathcal S})\ge e^{L/2}.
\label{eq:orig_6_24}
\end{equation}
The shell mean of $V/L$ is at least $q_0=1/4$ there, uniformly in $e$.

\end{lemma}
\begin{proof}
Apply Theorem~\ref{thm:thermal} in its quantitative form \eqref{eq:orig_3_6}, \eqref{eq:orig_3_8}--\eqref{eq:orig_3_12}. Choose the original spin-one density with diagonal within $0.0002$ of $D_*$ entrywise and off-diagonal maximum column sum less than $e^{-100}$. For spin one-half embed the nearest pair on the first two sites for the norm comparison and require $|h^\circ-h_*|_{\rm m}<e^{-100}$ for the density in \eqref{eq:orig_3_11}. This controls the entire centered perturbation, since $|\chi(h-h_*)|\le |h-h_*|_{\rm m}$ implies $|h^\circ-h_*|_{\rm m}\le2|h-h_*|_{\rm m}$. These strict conditions hold on open neighborhoods of the centers in the stated charts. The binary $M_L$ here is twice that in \eqref{eq:orig_3_1}, with the same zero projection $Q_0$. The Fourier scale of Theorem~\ref{thm:thermal} gives $4/(4\cdot10^{-15})=10^{15}$. On the real charts the involutions $P,F$ commute with the Hamiltonian and preserve charge zero. The projection there is exactly
\begin{equation*}
 Q_0 R_{L,4}=Q_0\frac1{4L}\sum_{j=0}^{L-1}\sum_{b,c=0}^1
             \mathsf T^j P^b F^c.
\end{equation*}
This selects $\mathcal S_L^{P+,F+}$, including on odd spin-one rings. In the full spaces take $Q_0R_{L,1}$, using only translations. With $D_{\rm sym}=4$ in the real families and $D_{\rm sym}=1$ in the full spaces, Theorem~\ref{thm:thermal} gives
\begin{equation*}
 \operatorname{Tr}\Pi_{L,e,A}
 \ge c_A\frac{\exp(Ls_h(e))}{D_{\rm sym}L^2}
 \ge \frac{c_A}{4L^2}\exp(0.55L)\ \ge\ \exp(L/2)
\end{equation*}
eventually. Here $\Pi_{L,e,A}$ uses the stated sector and half-width $A$. The final inequality holds once $0.05L\ge2\log L+\log(4/c_A)$. This directly counts the resolved shell.

The local estimate of Theorem~\ref{thm:thermal} gives an error $O_A(L^{-1/2})$ for its actual mean. The limiting spin-one defect is greater than $0.299$, and the binary one is at least $(1-0.341)/2=0.3295$. An error at most $0.04$ suffices for $q_0=1/4$. These estimates are uniform on the neighborhoods and persist under further shrinking.
\end{proof}

Lemma~\ref{lem:6_2} also gives an explicit positive comparison using only entropy. Measuring the normalized shell projection in the word basis gives atoms of mass at most $e^{-L/2}$, hence entropy at least $L/2$. Reveal the initial symbol and then the change indicators and new symbols, following the two distance-two cycles in the binary case. The entropy chain rule and concavity give
\begin{equation*}
 L/2\le 2\log d+L[h_2(q)+q\log(d-1)],\qquad q=\langle V/L\rangle_{\rm mc},
\end{equation*}
where $h_2(q)=-q\log q-(1-q)\log(1-q)$. For $q\le1/10$ the bracket is at most $h_2(1/10)+(\log 2)/10<0.4$, impossible for large $L$. The subsequent argument uses the stronger $q_0=1/4$ from local equivalence.

We record also the elementary multiplicity estimate for the zero-charge word space. Among multinomial classes of $L$ letters a largest class has counts differing by at most one, since shifting one from a count $u$ to $v\le u-2$ increases its size by $u/(v+1)>1$. One can choose such a class of zero charge using equal binary counts or taking the two ternary nonzero counts both equal to the nearest integer to $L/3$. There are at most $(L+1)^d$ classes, so this gives at least $d^L/(L+1)^d$ words. The shell bound \eqref{eq:orig_6_24} additionally controls the energy and discrete symmetry projections.

\textbf{An elementary fixed-width estimate for translation alone.} One can retain a smaller half-width in the rank estimate for $\mathcal S_L$ if only a positive exponential rate is needed. This argument also gives a direct check of the bulk interpolation with a subsystem removed. Use \eqref{eq:orig_6_19}, $N=2d\lfloor L/(4000d)\rfloor$ and reserve a consecutive block of $N$ sites. Keep in its internal Hamiltonian exactly the terms contained in the block, including $u$ per site. Its norm is at most $14N$ by the same termwise estimate as for \eqref{eq:orig_6_23}. Partition $[-14N,14N]$ into at most $28N+2$ disjoint bins of length at most one. In charge zero some bin with midpoint $z$ has spectral space $Y$ of dimension at least
\begin{equation*}
 \frac{d^N}{(N+1)^d(28N+2)}
\end{equation*}
by the multinomial estimate. Use this same bin for all $e$.

The exterior consists successively of a neutral piece, a positive run of length $a_1$, a neutral piece, a negative run of length $a_1$, and a neutral piece. Take all lengths multiples of $\ell$, with the neutral total split as nearly as possible in proportions $1:2:1$. In the binary case the alternating pieces can be oriented with unequal joins to the saturated runs because the middle piece is even and the two end pieces meet the block. The exterior has charge zero. We have
\begin{equation*}
 \left|\frac{Le-z}{L-N}-e\right|\le\frac{16N}{L-N}\le\frac{16}{1999}<0.009 .
\end{equation*}
Thus the margins after \eqref{eq:orig_6_22} allow rounding $a_1$ to a multiple of $\ell$ with $2a_1/(L-N)\in[1/10,9/10]$ and
\begin{equation}
|z+(L-N)u+2a_1(v-u)-Le|\le13.02 .
\label{eq:orig_6_25}
\end{equation}
For large $L$, $a_1>0.04L$, each neutral piece exceeds $0.02L$, and $N+R+4<a_1$.

Let $J$ insert the exterior and $\mathcal T=L^{-1/2}\sum_{j=0}^{L-1}\mathsf T^j$. On $JY$ the positive run is uniquely longest of its sign at a fixed position, so distinct translates have disjoint supports and $\mathcal TJ$ is isometric. For a single term $F$ crossing any of the six cuts, its length is at most $R$ and one saturated run together with its immediate neighbors is untouched. For that sign every other run has length at most $N+R+4$, since away from the block and changed interval each neutral piece allows at most one consecutive site of that sign at an end, and the other saturated run has opposite sign. The untouched run remains uniquely longest of its sign at its fixed position. Hence $\|\mathcal T FJy\|=\|FJy\|\le\|F\|\|y\|$. The sum of the crossing norms per cut is at most $6.5+2\cdot2+0.01+10^{-6}<11$, by counting at most $r-1$ placements at a cut for length $r$. The corresponding ternary bound is smaller. Exterior internal terms act by a scalar differing from $(L-N)u+2a_1(v-u)$ by at most $2g_*+|d_+|+|d_-|\le13.01$, from one omitted bond for each saturated run. The block terms summed together preserve $JY$ and differ there from $z$ by at most $1/2$. Using translation invariance before applying these bounds and \eqref{eq:orig_6_20} after them gives
\begin{equation*}
 \|(H_L-Le)U_L^\dagger\mathcal T Jy\|
 \le(13.02+66+13.01+1/2+1)\|y\|<100\|y\| .
\end{equation*}
Injective spectral projection at half-width $100$ proves a rank at least $\exp(L\log d/4000)$ eventually, since $N/L\to1/2000$. The $P=F=+1$ estimate used in \eqref{eq:orig_6_1} is the $D_{\rm sym}=4$ estimate of Lemma~\ref{lem:6_10}.

\subsection{Measure, category and uniformity in energy}
\label{app:E6}

\begin{lemma}[Common good lengths]
\label{lem:6_11}
Enumerate admissible sizes $L_m$ increasingly. Suppose $O_m\subset U$ are relatively open and $\sum_m|B'\setminus O_m|<\infty$ for every compact box $B'\subset U$. Almost every parameter belongs to all sufficiently late $O_m$. For any one prescribed integer function $f(m)\ge m$ with finite values,
\begin{equation}
\mathcal R_f=\bigcap_{N\ge1}\ \bigcup_{m\ge N}\ \bigcap_{j=m}^{f(m)} O_j
\label{eq:orig_6_26}
\end{equation}
is a conull dense $G_\delta$.

\end{lemma}
\begin{proof}
In a compact box the measure missing at least one $O_m$ with $m\ge N$ is bounded by the corresponding tail sum. Let $N\to\infty$ and exhaust $U$ by countably many such boxes. Each union in \eqref{eq:orig_6_26} is open by finiteness of the inner intersections and contains the eventual-membership set. Thus their intersection has full measure and meets every nonempty relatively open subset. For $f(m)=m$ this gives infinitely many common lengths. For $f(m)=m^2$, the proportion of good indices up to $m^2$ is at least $1-(m-1)/m^2$ along the selected blocks, giving upper density one among the admissible indices.
\end{proof}

\subsubsection*{Coupling derivatives in the four parameter spaces}

The slicing variable must be a genuine coordinate of the family being measured. A scalar offset of an observable has no effect on a contrast. To specify precisely which representative is a derivative, write $X_{\rm tan}=\partial_t H_L=V-cLI$.

For spin one, on the nine pairs the identity
\begin{equation*}
 w_i=Z_i^2+Z_{i+1}^2-\tfrac12 Z_i Z_{i+1}
                           -\tfrac{3}{2} Z_i^2 Z_{i+1}^2
\end{equation*}
gives respectively $0,1,0,1$ on $00,s0$ or $0s$, $ss,s(-s)$. Thus in the fixed-shift chart \eqref{eq:orig_2_2} the direction
\begin{equation*}
 (\dot J_{xy},\dot J_z,\dot K_1,\dot K_2,\dot D)
      =(0,-1/2,0,-3/2,2)
\end{equation*}
gives $X_{\rm tan}=W,\ c=0$. Its traceless representative is $W-\tfrac23LI$, since six of the nine local entries are one. For comparison, under the auxiliary spin-one change of origin
\begin{equation*}
 H_L^\circ(h)=H_L(h)-L\,\operatorname{tr}_{\rm loc}(h)I,\qquad
 \operatorname{tr}_{\rm loc}(h)=d^{-r}\operatorname{Tr}(h)
\end{equation*}
for a length $r$ density (sum these normalized traces for a list), this same five-coordinate variation has derivative $W-\tfrac23 LI$. This auxiliary family still has five independent tangent directions. Indeed a scalar periodic combination forces the biquadratic coefficient to vanish by the $+-\leftrightarrow-+$ matrix element, then the exchange coefficient by $+0\leftrightarrow0+$. The first matrix element of $(\mathbf S_i\cdot\mathbf S_{i+1})^2$ equals one via $00$, and the second matrix element of the transverse exchange equals one. The remaining diagonal combination vanishes on the zero word, forcing the scalar to be zero. Evaluation on one isolated plus, then on adjacent $++$ and $+-$ in zeros, forces successively the single-ion coefficient and both longitudinal coefficients to vanish. This also shows why subtracting a nonzero multiple of $LI$ from $W$ cannot literally give a tangent of \eqref{eq:orig_2_2} with its origin held fixed.

For spin one-half take
\begin{equation*}
 (\dot J_1,\dot J_2,\dot t_1,\dot t_2)=(0,-1/2,0,0),\qquad
 X_{\rm tan}=-B/2=V-\tfrac12 LI,\quad c=1/2 .
\end{equation*}
This is already traceless, since $B_i=Z_iZ_{i+2}$ has zero normalized trace. The same four coordinates apply in the centered convention, since all four densities in \eqref{eq:orig_2_9} have zero trace. In the two full spaces use these same local variations as directions in bases of their own density spaces. All the derivatives preserve the respective sectors.

To track the scalar explicitly, for a density $\dot h$ in the full binary space the derivative in the $h$ coordinates is
\begin{equation*}
 \partial_{\dot h}H_L(h)=\mathscr H_L(\dot h)-L\chi(\dot h)I .
\end{equation*}
In particular the variation by $(I-Z_iZ_{i+2})/2$ also gives $-B/2$. More generally a change of energy origin
\begin{equation*}
 (H,E,Le)\ \longmapsto\ (H-L\gamma I,\ E-L\gamma,\ Le-L\gamma)
\end{equation*}
preserves residuals and spectral projections with their translated endpoints. For any differentiable scalar $\gamma$,
\begin{equation*}
 \langle\partial_t(H-L\gamma I)\rangle-\partial_t(E-L\gamma)
 =\langle\partial_t H\rangle-\partial_t E .
\end{equation*}
Thus the spin-one line test can equivalently use $W-\tfrac23LI$ with the translated energies in the same five coordinates. In both binary spaces $H_L(h)=\mathscr H_L(h^\circ)$ already incorporates the subtraction. We use $W$ and $-B/2$, respectively, with the shell endpoints of Appendix~\ref{app:E1}. Neither test needs an extra scalar parameter.

\textbf{Control of the moving centers.} With these conventions put $\widetilde E_p=E_p+cLt$ along each line, taking the center parameter to have $t=0$. On the line through the reference point the perturbation is diagonal, so there are no extracted transitions and $U_L=I$. A diagonal perturbation in \eqref{eq:orig_6_16} is represented after its initial subtraction by a list of lengths at most five. Once $R\ge5$ the comparison is exact there, the bare boxes give zero eigenvalue correction, and
\begin{equation*}
 \partial_t E_p(h_*)=4K-cL,\qquad \partial_t\widetilde E_p(h_*)=4K .
\end{equation*}
Equivalently the binary derivative is $4K-L/2$, since $B=L-8K$ on the word. These identities include the extensive scalar shift.

Take a coordinate polydisc of radius $r_0>0$ about $h_*$ within the common holomorphic neighborhood of Lemma~\ref{lem:6_9}, and work within its concentric quarter. For radii $r_0/2$ in Cauchy's formula, \eqref{eq:orig_6_21} gives
\begin{equation*}
 |\partial_{h_j}\partial_t E_p|\le 160L/r_0^2
\end{equation*}
including the repeated derivative. Restrict the real box to sup radius at most
$\min(r_0/4,r_0^2/(5120 n))$. Integrating the derivatives along the segment from $h_*$ yields
\begin{equation*}
 |\partial_t E_p+cL|\le 4K+L/32\le L/16
\end{equation*}
for $L\ge128K$. By Lemma~\ref{lem:6_9} with the observable change at most $1/32$, the physical span also satisfies $\langle V/L\rangle\le1/16$ for $L\ge640K$. Shrinking the real boxes and any common complex collar in this order leaves a neighborhood of the center in each chart.

\subsubsection*{Proof of \eqref{eq:orig_6_1}}

Choose $\alpha=2.3,\ \beta=3/2,\ w_L=e^{-\beta L}$, and fix
\begin{equation*}
 A_K=\max\{10^{15},\,10K+17\},\qquad q_0=1/4,\qquad \delta=1/8 .
\end{equation*}
In particular $\log d<\beta<\alpha$ and $2\log d<\alpha$ in both dimensions, since $e^{1.1}>3$ already by the sum through degree five. Intersect the choices in Lemmas~\ref{lem:6_8}--\ref{lem:6_10} and the derivative estimates and take a smaller open coordinate box $U$ with compact closure inside them.

At each large $L$ use the exclusion \eqref{eq:orig_6_7} of Appendix~\ref{app:E4} simultaneously for all labels. Exclude the event that some unit eigenvector $u$ in $\mathcal S$ of eigenvalue $x$ satisfies
\begin{equation*}
 |x-E_p(h)|\le w_L,\qquad
 |\langle u,X_{\rm tan}u\rangle-\partial_t E_p(h)|\ge1 .
\end{equation*}
This event is relatively closed. Along a convergent parameter sequence pass to a fixed label and a converging subsequence of the vectors on the finite-dimensional unit sphere. The eigenvalues converge along this subsequence by the Rayleigh quotient, and all closed conditions pass to the limit. This includes degeneracies.

Apply Lemma~\ref{lem:6_6} to $H(t)=H_0+tX_{\rm tan}$ in the chosen sector. In particular, the estimate applies to all unit vectors in a persistent degeneracy through the identity $P_xX_{\rm tan}P_x=x'P_x$ on an analytic eigenvalue branch $x$ with projection $P_x$.

On each line expand $E_p$ at $t=0$ with complex radius $r=r_0/2$. The real interval has $|t|\le r/2$. The Taylor polynomial of degree $k=\lceil6L\rceil$ has real coefficients and the function and derivative remainders are bounded by
\begin{equation*}
 40L\,2^{-(k+1)},\qquad 80L(k+1)2^{-k}/r ,
\end{equation*}
respectively, by summing the Cauchy bounds. Both are at most $e^{-3L}$ for large $L$ since $6\log 2>3$. Thus \eqref{eq:orig_6_7} is covered by the polynomial test with $w'=2w_L,\ b'=1/2$. Per label the excluded length is at most $8 w_L D_L\max(1,k)$. There are at most $L+1$ labels. Integrating in the remaining $n-1$ coordinates gives, for the relatively open complement $O_m^{\rm good}$ at size $L_m$,
\begin{equation*}
 |U\setminus O_m^{\rm good}|
 \le C_U (L_m+1)^2 \exp[-(3/2-\log d)L_m].
\end{equation*}
We use the actual $5$- and $4$-coordinate pencils restricted to $\mathcal S_{L_m}^{P+,F+}$ for real spin one and $\mathcal S_{L_m}^{++}$ for real spin one-half. Integration there uses four and three transverse coordinates respectively. This proves summability for Lebesgue measure in each of $\mathcal V_1^{\rm real}$ and $\mathcal V_{1/2}^{\rm XXZ}$ directly. An ambient null set could contain an entire lower-dimensional family.

At any good length the spectral rank at $E_p\pm w_L$ is at least $m_p$ by the injectivity in Lemma~\ref{lem:6_9}. Every unit eigenvector there satisfies
\begin{equation*}
 \langle V/L\rangle
 \le |\partial_t E_p+cL|/L+1/L\le1/16+1/L .
\end{equation*}
Only now choose $p$ for an arbitrary $e\in I$ by \eqref{eq:orig_6_21}. Since $A_K-C_K\ge3$, we have
\begin{equation*}
 [E_p-w_L,E_p+w_L]\subseteq[Le-A_K,Le+A_K].
\end{equation*}
The mean in this same sector and same shell is at least $1/4$ by Lemma~\ref{lem:6_10}, so the discrepancy is at least $1/8$ for $L\ge16$. Selecting $m_p$ orthonormal exact eigenvectors from the window gives the asserted order. For example, once $p-Km_{\rm len}\ge L/(50\ell)$, $m_{\rm len}=\lceil L/(100K\ell)\rceil$, the orbit estimate permits
\begin{equation*}
 c_K=\frac{1}{4K\,100^{2K-2}((K-1)!)^2}
\end{equation*}
for all four rows. The estimate persists for any larger fixed shell width with the corresponding large-size threshold.

The excluded measures are summable. Take the eventual-membership set as $G_{\rm m}$ and \eqref{eq:orig_6_26} with $f(m)=m$ as $G_{\rm c}$, assigning arbitrary open sets to finitely many initial lengths. This proves \eqref{eq:orig_6_1}, with one subsequence for all the target energies. In particular for the maximum absolute shell discrepancy $\mathcal E_L(a_i,e,A_K)$ of $a_i$,
\begin{equation*}
 \liminf_L\inf_{e\in I}\mathcal E_L(a_i,e,A_K)\ge1/8\quad(h\in G_{\rm m}),\qquad
 \limsup_L\inf_{e\in I}\mathcal E_L(a_i,e,A_K)\ge1/8\quad(h\in G_{\rm c}).
\end{equation*}
The same argument works for a moving target interval if the mesh margins and the thermal estimates hold uniformly there. $\square$

\subsubsection*{Dimension of the exceptional set for multiplicity}

For the deterministic test take total-energy radius $2e^{-\alpha L}$ and hence $\varepsilon_L=2e^{-\alpha L}/L$ for $H_L/L$. At every parameter the narrower interval has rank at least $m_p$ by the span estimate. For the rounded label the closed interval in density units obeys
\begin{equation*}
 \left[\frac{E_p}{L}-\varepsilon_L,\frac{E_p}{L}+\varepsilon_L\right]
 \subseteq \left[e-\frac{A_K}{L},e+\frac{A_K}{L}\right]=J_{L,h,e}.
\end{equation*}
If the count fails in some shell at this size then some unit eigenvector in that interval has $\langle V/L\rangle>1/8$, since otherwise a whole eigenbasis there would supply the count. Any one physical quasimode column at the label has expectation at most $1/16$. The pair thus has contrast at least $1/16$ in $X_{\rm tan}/L$ at the same center $E_p/L$. Lemma~\ref{lem:6_4} gives the dimension bound $n-1+2\log d/\alpha$.

One can even carry out this pair test with a traceless tangent in the original fixed-shift spin-one chart, keeping every energy origin fixed. Put
\begin{equation*}
 Y=W-\frac{60}{127}(H_{*,1}+LI).
\end{equation*}
The second term is a multiple of the coupling part of \eqref{eq:orig_2_2} at the center, so $Y$ belongs to the literal five-dimensional tangent span. Its normalized trace per site is $2/3-(60/127)(1+37/90)=0$. Shrink the box so that $\|H_L(h)-H_{*,1}\|/L\le1/64$, possible by the local norm bound. Two unit vectors with residuals at most $\varepsilon_L$ at the same center for $H_L(h)/L$ have expectations of $H_{*,1}/L$ differing by at most $2/64+2\varepsilon_L$. Thus the pair above differs in $Y/L$ by at least
\begin{equation*}
 \frac1{16}-\frac{60}{127}\left(\frac2{64}+2\varepsilon_L\right)
 \ \ge\ \frac1{32}
\end{equation*}
for all large $L$. This gives a direct packing test in the unshifted five coordinates using only traceless variation along the test line. The corresponding binary test uses $-B/2$ itself.

There is a common polynomial-dimensional approximate support for the test columns. Choose one bare orbit representative per label independently of the parameters. On a complex collar of the closure of the real box the construction of Lemma~\ref{lem:6_8} has $\sum_j\sup\|S_j\|_{p_\infty}<\infty$. Applying Cauchy's formula to the list in this norm gives the same summability for each parameter derivative on a smaller collar. For a real parameter and anti-Hermitian $S$,
\begin{equation*}
 \partial e^S=\int_0^1 e^{(1-u)S}(\partial S)e^{uS}\,du .
\end{equation*}
This identity follows from the power series, or differentiation of the matrix evolution. Each finite-ring derivative is bounded by $L\|\partial S_j\|_{p_\infty}$. Telescoping finite products and taking the uniform limit gives a Lipschitz constant $O(L)$ for $U_L$ on the box. Before undoing the unitary the unnormalized truncated orbit columns are holomorphic there and have norm at most $2^{4K}\sqrt{4L}$, by summing at most $4L$ images with the orbit normalization. Cauchy's formula gives $O_K(\sqrt L)$ for their derivatives. On the real slice their norms are at least one, so normalization is Lipschitz with at most twice this bound by the triangle inequality. The chosen physical columns are therefore $O_K(L)$-Lipschitz, uniformly over all labels.

Take a regular real mesh of spacing $L^{-2}$ in each coordinate of the closed box, adding endpoints as needed, and let $F_L$ span all chosen physical columns at all mesh points and labels. Then $\dim F_L=O_K(L^{2n+1})$, and the distance of each chosen column to this fixed space is $O_K(L^{-1})$. The rank argument still uses the full span at each label. Only the pair contrast needs a single approximated column. The restricted version of Lemma~\ref{lem:6_4} now gives
\begin{equation*}
 \dim_{\rm H} N_{\rm mult}\le n-1+\frac{\log d}{2.3}<n
\end{equation*}
for failure of eventual uniform success in \eqref{eq:orig_6_1}. The real-family bounds are $4+\log(3)/2.3$ and $3+\log(2)/2.3$. In the full spaces the bounds are $18+\log(3)/2.3<18.478$ and $19+\log(2)/2.3$. For the numerical estimate use $\log3<1.099$, as follows from the positive Taylor sum for $e^{1.099}$ through degree six. The argument with a general $\alpha$ gives strict codimension as soon as $\alpha>\log d$, choosing $\log d<\beta<\alpha$ and adjusting the Taylor degree if needed. The set where diagonal Strong ETH survives at even one covered energy is also meager, since it misses $G_{\rm c}$.

\subsubsection*{Counting exactly $2K$ phase interfaces across the bulk}

The construction at each energy used $2K$ saturated domains and $4K$ joins. For $K\ge2$ one may instead use $K$ saturated domains, each followed by a neutral interval, to obtain order $L^{2K-2}$ across the bulk with exactly $2K$ bare phase interfaces. These are unequal-letter bonds for spin one and changes of $\tau$ for spin one-half. We spell out the parity convention so that reflection preserves the canonical location of each binary join.

Fix a cyclic sign list $s_1,\ldots,s_K$ with $j$ positive signs and $K-j$ negative signs, $1\le j<K$. Let $r$ count the transitions $+\to-$, also the number $-\to+$. For spin one compose $p$ separately into the $j$ positive and $K-j$ negative lengths and $L-2p$ into the $K$ neutral lengths. For spin one-half first give each saturated length the form $2a_i$, with
$\sum_{s_i=+}a_i=\sum_{s_i=-}a_i=p$.
Give the following alternating interval length $2b_i$, with
$\sum_i b_i=L/2-2p$, and start it with $-s_i$. These words have charge zero. At a same-sign succession the final alternating site has sign $s_i=s_{i+1}$. Include that site in the following maximal saturated run. Equivalently, with $\delta_i=\mathbf1_{\{s_i=s_{i+1}\}}$, the canonical lengths are
\begin{equation*}
 2a_i+\delta_{i-1}\quad\text{and}\quad 2b_i-\delta_i .
\end{equation*}
This changes no word. It gives unequal bonds at both joins, also after reflection. The actual neutral intervals may now have odd length. The box argument requires only the local alternating phase and the fixed charge of the reference box. The displacement test still applies because the alternating neighbor at either join is opposite to the saturated sign.

There are $j-r$ same-sign positive successions and $K-j-r$ negative ones. Hence the two binary saturated totals after reassignment are $2p+j-r$ and $2p+K-j-r$, and
\begin{equation*}
 N_{++}=N_{--}=2p-r,\qquad D=4p-2r,\qquad T=2K .
\end{equation*}
In particular the exact binary bare expectation in \eqref{eq:orig_6_19} is
\begin{equation*}
 uL+26p-13r+4K+(2p-r)(d_++d_-)+b_{\rm cut}.
\end{equation*}
For spin one it is
\begin{equation*}
 uL+4p+\tfrac{3}{10}K+(p-j)d_+ +(p-K+j)d_-+b_{\rm cut}.
\end{equation*}
In both cases $|b_{\rm cut}|\le2K\cdot10^{-6}$, and the $2K$ eigenvalue corrections have sum of modulus at most $2K/200$. All oriented joins are fixed by the sign list in the canonical convention. Consequently these energies, including corrections, are common at a label. With $f=2\ell p/L$ still defined using the initial lengths, \eqref{eq:orig_6_22} holds with $|\Gamma_{p,L}|\le10K$ here, since $1\le r\le K/2$ gives $|4K-13r|\le4K$. In particular the binary shift caused by the reassigned sites is included exactly.

Take $1/10\le f\le9/10$ and impose a lower bound $\ell\lceil L/(100K\ell)\rceil$ on every initial length. All canonical intervals remain longer than $50R$ for large $L$. The free totals after these lower bounds are of order $L$ in each list, by the same subtraction as in Lemma~\ref{lem:6_9}. At fixed $p$ the three composition counts multiply to
\begin{equation*}
 \Theta_K\!\left(L^{(j-1)+(K-j-1)+(K-1)}\right)=\Theta_K(L^{2K-3}).
\end{equation*}
The canonical lengths recover the initial ones from the sign list and the displayed $\delta_i$. There are at most $K$ markings per translation orbit and at most four translation orbits per full orbit. The fixed-endpoint and support arguments of Lemma~\ref{lem:6_9} apply to these canonical joins since the matching proof uses only the exterior phases and the charge between cuts. The span and derivative bounds hold as before with $2K$ defects at the center. Include these $O(L)$ labels in the same finite exclusion at each length. This only changes the prefactor in the summable estimates.

Writing the prescribed interval as $I=[a,b]$, use labels whose bulk density lies in $[a+(b-a)/4,b-(b-a)/4]$. The slope $v-u\in[1.99,6.51]$ and the margins proved above give $\Theta_K(L)$ such labels. Their corrected centers divided by $L$ still belong to $I$ for large $L$. In the ordered list retain the first label and then those at successive index increments of $10K+2$. Consecutive retained total energies differ by at least
\begin{equation*}
 2\ell(1.99)(10K+2)-20K>2 .
\end{equation*}
Their exponentially narrow spectral intervals are pairwise disjoint. Using at each retained label the shell with $e=E_p/L$ gives at least $c'_K L^{2K-2}$ orthogonal anomalous eigenvectors across the interval. The per-energy assertion is \eqref{eq:orig_6_1}.

Taking $2K-2\ge N$ realizes any prescribed fixed polynomial lower bound $L^N$ up to a constant. The length fraction is chosen after $K$, the localization exponent after that fraction, and the open neighborhood after the exponent. All couplings remain fixed as $L$ increases.

\subsubsection*{The category quantifier}

A summable sequence of closed bad sets may have a residual limsup. On a bounded open interval take $r_m$ with every tail dense and intersect the interval with the closed balls of radii $e^{-2m}$ about $r_m$. Each union of a tail of their relative interiors is dense open, whereas the measures of the tail unions tend to zero. Thus the eventual-membership set of the open complements can be meager. This explains the different quantifiers for the conull set and the dense $G_\delta$ in \eqref{eq:orig_6_1}. Appendix~\ref{app:E8} realizes this distinction within an affine spectral family.

\subsection{What a pointwise resonance must accomplish}
\label{app:E7}

In Appendices~\ref{app:E7} and~\ref{app:E8} we write $T=\mathsf T$ for translation. The argument first applies to a fixed momentum sector. The affine example then uses $\mathcal S_L$ at even lengths, with its own energy origin as specified in \eqref{eq:orig_6_29}.

\begin{lemma}[Distinct levels and participation]
\label{lem:6_12}
Let $q_L$ be a unit vector with residual $r_L$ at $\Lambda_L$, with
\begin{equation*}
 |\langle A_L\rangle_{q_L}-a_{\rm th}|\ge\delta>0,\qquad
 P_L=\mathbf1_{[\Lambda_L-w_L,\Lambda_L+w_L]}(H_L),\qquad
 r_L/w_L=o(1).
\end{equation*}
Here $a_{\rm th}$ is the limiting value of a fixed bounded self-adjoint local observable $a$. Define
\begin{equation*}
 \sigma_L=\sup\{\|(A_L-a_{\rm th})u\|\mid \|u\|=1,
                     u\ \text{an eigenvector in the window}\}.
\end{equation*}
Write $v_L=P_Lq_L/\|P_Lq_L\|=\sum_{j=1}^{k_L}c_j u_j$ using its nonzero spectral projections onto \textbf{distinct} eigenvalues, normalized individually. Then
\begin{equation}
k_L\ge\left(\sum_j|c_j|\right)^2
                \ge\frac{(\delta-o(1))^2}{\sigma_L^2}.
\label{eq:orig_6_27}
\end{equation}
If the eigenvectors in this momentum sector converge uniformly on each fixed local observable to a translation-ergodic thermal state, then $\sigma_L\to0$.

\end{lemma}
\begin{proof}
The spectral theorem gives $\|(1-P_L)q_L\|\le r_L/w_L$, hence $\|v_L-q_L\|=o(1)$. The bounded norm of $A_L$ gives
\begin{equation*}
 \delta-o(1)\le\|(A_L-a_{\rm th})v_L\|
 \le\sigma_L\sum_j|c_j|\le \sigma_L\sqrt{k_L}.
\end{equation*}
In particular a zero value of $\sigma_L$ is impossible for large $L$. If only one eigenvalue participates, $v_L$ itself is an exact anomalous eigenvector at any multiplicity.

For the convergence claim set $A_R=R^{-1}\sum_{i=1}^R\tau_i(a)$. The full average is the average of all translates of $A_R$, so by squared-norm convexity and fixed momentum
\begin{equation*}
       \|(A_L-a_{\rm th})u\|^2\le
                        \langle(A_R-a_{\rm th})^2\rangle_u .
\end{equation*}
For fixed $R$ the right side converges uniformly to the thermal block variance. Translation ergodicity here means vanishing limiting variance of spatial averages of local observables. Equivalently, in the thermal Hilbert space the invariant projection of the centered local vector is zero. Indeed the averages of a translation unitary converge strongly to its invariant projection, since on differences $x-Tx$ the average telescopes and these differences span a dense subspace of the orthogonal complement of the invariants. Sending $R\to\infty$ after $L\to\infty$ proves the claim. Thus bounded participation along a subsequence precludes local Strong ETH in this setting. A uniform window-eigenstate variance bound $\sigma_L^2=\sup_u\langle(A_L-a_{\rm th})^2\rangle_u\le C/L$ requires at least order $L$ participating energies (by \eqref{eq:orig_6_27}); a limiting thermal variance bound alone does not enforce this rate at finite $L$. Qualitative convergence alone gives no exponential rate.
\end{proof}

\subsection{An integer affine family with a rational exceptional point}
\label{app:E8}

We construct the obstruction in two stages so that both its arithmetic and the meaning of local thermality are explicit.

\begin{lemma}[A narrow cluster generated by a fixed integer recurrence]
\label{lem:6_13}
Set $Q=16$ in this subsection. On sites $0,\ldots,L$ let
\begin{equation*}
 C_L=\sum_{j=0}^{L-1}(|j\rangle-Q|j+1\rangle)
                      (\langle j|-Q\langle j+1|),\qquad
 v_L=c_L\sum_{j=0}^L Q^{-j}|j\rangle,\quad
 c_L^{-2}=\sum_{j=0}^L Q^{-2j}.
\end{equation*}
Let $T_M$ have diagonal $2$, neighboring entries $-1$, all others zero, on $1,\ldots,M$, with $M\to\infty$. For integers $p=-L,\ldots,L$ and $b_L\asymp L$, $0<b_L\le L$, put
\begin{equation}
\begin{split}
 K_{p,L}(t)={}&pI+L I_M\otimes C_L+
                 L T_M\otimes |L\rangle\langle L|\\
              &+t b_L(I_M-|1\rangle\langle1|)\otimes I,\qquad
 q_{p,L}=|1\rangle\otimes v_L .
 \end{split}
\label{eq:orig_6_28}
\end{equation}
For every $t$ the residual at $p$ is at most $\sqrt5\,L16^{-L}\le e^{-2.3L}$ eventually. At zero the low band of each block consists of $M$ simple eigenvalues in $[p,p+4L16^{-2L}]$, all of whose eigenvectors have weight at most $2/(M+1)$ on $P_{\rm ch}=|1\rangle\langle1|\otimes I$. For each fixed $0<|t|<1/4$ there is a unit eigenvector converging in norm, up to phase, to the quasimode.

\end{lemma}
\begin{proof}
The equations for the kernel of $C_L$ give exactly $v_L$ up to scale. Write $C_L=D^\dagger D$ with rows $\langle j|-Q\langle j+1|$. The nonzero spectrum is that of $DD^\dagger$, which has diagonal $1+Q^2$ and neighboring entries $-Q$. Bounding each cross term by the sum of two squares proves the lower bound $(Q-1)^2=225$. Also $\|C_L\|\le(Q+1)^2$. Only the endpoint term acts in the residual in \eqref{eq:orig_6_28}, giving the claimed bound because $\|T_M|1\rangle\|=\sqrt5$ for $M\ge2$, and $\log16>2.3$.

At $t=0$ diagonalize $T_M$. Its distinct eigenpairs are
\begin{equation*}
 \mu_k=2-2\cos\frac{\pi k}{M+1},\qquad
 s_k(i)=\sqrt{\frac2{M+1}}\sin\frac{\pi ki}{M+1},
       \quad 1\le k\le M .
\end{equation*}
The sine addition formula verifies the recurrence and the zero endpoints. Summing $\sin^2$ by the finite geometric sum gives the normalization. Thus $0<\mu_k<4$, and for
$f_L(\mu)=\lambda_{\min}(C_L+\mu|L\rangle\langle L|)$ one has
\begin{equation*}
            0<f_L(\mu)\le\mu|\langle L|v_L\rangle|^2
                                    \le4\,16^{-2L},\qquad 0<\mu<4.
\end{equation*}
Positivity follows from the trivial common kernel, the upper bound by testing $v_L$. All other eigenvalues are at least $225$ by min--max. The nonzero subdiagonal fixes every eigenvector from its last component by backward recurrence, so that component is nonzero and eigenvalues are simple. Testing the minimizing vector at a larger $\mu$ in the smaller-$\mu$ matrix proves strict increase of $f_L$. Equivalently $f_L'(\mu)=|\langle L|w_\mu\rangle|^2>0$ for the normalized lowest eigenvector. The low eigenvalues $p+Lf_L(\mu_k)$ are distinct, with eigenvectors $s_k\otimes w_{\mu_k}$. Their $P_{\rm ch}$-weights are $|s_k(1)|^2\le2/(M+1)$. This proves simplicity also across the disjoint integer-centered low bands for large $L$.

For nonzero $t$, let $P=I_M\otimes|v_L\rangle\langle v_L|$ and $Y=L T_M\otimes|L\rangle\langle L|$. Replace $Y$ by $(1-P)Y(1-P)$. The resulting matrix $K'$ differs by at most $2\|YP\|\le8L16^{-L}=:\varepsilon'$. On $P$ it has the single eigenvector $q_{p,L}$ of energy $p$ and $M-1$ eigenvectors of energy $p+tb_L$. On $1-P$ the energy is at least $p+(225-1/4)L$. By the variational characterization of ordered eigenvalues a perturbation of norm $\varepsilon'$ moves each by at most $\varepsilon'$. For an eigenvector of the perturbed block within $\varepsilon'$ of $p$, its component orthogonal to $q_{p,L}$ has norm at most $2\varepsilon'/\min(|t|b_L,200L)$, by applying $K'-p$. This tends to zero, uniformly even for $e^{-L}\le |t|<1/4$.
\end{proof}

\begin{lemma}[A locally thermal orbit space]
\label{lem:6_14}
For $d=2,3$ and large even $L$ there are at least $d^L e^{-o(\sqrt L)}$ distinct full-period zero-charge orbits with a common integer value $b_L$ of the finite-range positive operator
\begin{equation*}
 B_L=
 \begin{cases}
 \displaystyle\sum_i\mathbf1_{\{x_{i-1}=x_{i+1}\ne x_i\}},&d=2,\\
 \displaystyle\sum_i |0\rangle_i\langle0|,&d=3.
 \end{cases}
\end{equation*}
Here $b_L/L\to b_{\rm th}=1/4,1/3$, respectively. Every unit vector in the span of their orbit vectors has, uniformly, expectation tending to the normalized local trace for every fixed local observable. There are also $\gg L^2$ full-period charge-zero orbits with $B_L=0$.

\end{lemma}
\begin{proof}
\textit{Proof strategy.}---Azuma--Hoeffding martingale concentration for uniform random strings shows that almost all zero-charge words have empirical $m$-site pattern frequencies within $L^{-1/4}$ of the uniform trace and remain separated from all nontrivial translates by Hamming distance $>k=\lfloor\log\log L\rfloor$. Pigeonholing on the integer value of $B_L$ and greedily selecting $k$-separated orbits yields $d^L e^{-o(\sqrt L)}$ orbits whose span compresses every fixed local observable diagonally in the orbit basis with uniform thermal expectations.

Use independent uniform letters, and put $k=\lfloor\log\log L\rfloor$ for large $L$. For a pattern on any $m\le k$ distinct sites the empirical frequency over translates has mean $d^{-m}$. Changing one letter changes the frequency by at most $m/L$. For completeness, a function with individual oscillations $c_i$ has two-sided deviation probability at most $2\exp(-2u^2/\sum_i c_i^2)$ at deviation $u$. Reveal the letters successively and take conditional means. Each centered martingale increment has conditional range of length at most $c_i$. The second derivative of its log moment generating function is a tilted variance bounded by $c_i^2/4$, since the squared distance from the midpoint is bounded by that quantity. Integrating twice gives conditional exponential moment at most $e^{t^2c_i^2/8}$. Iterate, apply Markov and optimize $t$ for each sign. Thus the total probability of any frequency error exceeding $L^{-1/4}$ is at most
\begin{equation*}
                 2k(Ld)^k\exp(-2\sqrt L/k^2),
\end{equation*}
smaller than every inverse polynomial. For each nontrivial shift the Hamming distance from the original word has expectation $(1-1/d)L$ and single-letter oscillation at most two. The same estimate and a union bound exclude distances $\le k$ with exponentially small loss.

Zero total charge costs at most a polynomial factor. For $d=2$ take the balanced type. For $d=3$ take equal numbers of $+$ and $-$ and a zero count differing by at most one from each of them, choosing the common number to be the nearest integer to $L/3$. These are largest multinomial classes as in Lemma~\ref{lem:6_10}. Therefore at least $d^L/\operatorname{poly}(L)$ acceptable words remain. Their local frequencies imply the claimed limit of $B_L/L$ by counting the two isolated binary triples or the single zero. Pigeonhole among at most $L+1$ values of $B_L$. Greedily select a word and discard any word having some translate within distance $k$ of any translate of it. Each selection removes at most
\begin{equation*}
              L^2\sum_{j\le k}\binom Lj(d-1)^j
                 =\exp[O(k\log L)]=e^{o(\sqrt L)}
\end{equation*}
words. This proves the count. All choices can be made deterministic by taking the smallest maximizing value of $B_L$ and then the lexicographically first available word at each selection.

For a local matrix $O$ supported on at most $k$ sites, distinct translates among all retained words have zero matrix element, since they differ outside the support. The diagonal on each orbit vector is the empirical average of the diagonal entries of $O$. For fixed support size $m$ it differs from $d^{-m}\operatorname{Tr}_{\rm loc}O$ by at most $d^m\|O\|L^{-1/4}$. The compression to the whole chosen span is diagonal in the orbit basis. This proves uniformity for all its unit vectors, including superpositions.

Finally take three positive and three negative saturated runs, each of length at least two, with equal total positive and negative lengths. They have $B_L=0$ in either alphabet. By \eqref{eq:orig_6_2} there are $\Theta(L^4)$ orbits. A nontrivial period must repeat the pair lists three times and thus fixes both lists to be constant, losing at most one orbit.
\end{proof}

\begin{proposition}[Failure of pointwise lifting]
\label{prop:6_15}
The pointwise obstruction in Appendix~\ref{app:E1} holds with a bulk shell of exponential rank, and can alternatively be realized with polynomial-size clusters.

\end{proposition}
\begin{proof}
\textit{Proof strategy.}---We embed $2L+1$ independent copies of the integer-recurrence block $K_{p,L}(t)$ from Lemma~\ref{lem:6_13} into the zero-momentum sector by assigning the exceptional $i=1$ mode to $B_L=0$ orbits and the $M-1$ background modes to the locally thermal orbits of Lemma~\ref{lem:6_14}, pushing nonzero momenta and unused words outside $[-2L,2L]$. At $t=0$ every bulk eigenvector has exceptional weight $\le 2/(M+1)$ and thus satisfies diagonal strong ETH for all local observables, whereas at every $0<|t|<1/4$ the isolated $B_L=0$ mode lifts into an exact nonthermal eigenstate.

Take $M=\lfloor d^L e^{-\sqrt L}\rfloor$. To each triple
$(p,i,j)$, $-L\le p\le L$, $1\le i\le M$, $0\le j\le L$, assign a different orbit of Lemma~\ref{lem:6_14}. For $i=1$ use the $B_L=0$ orbits and for $i\ge2$ the common-$b_L$ typical ones. There are enough by the quantitative bound in that lemma. Use lexicographically ordered representatives and include all $L$ translates, with common translation index first in the tensor coordinates. Translation acts by cycling this index. Let $J_L$ be the all-ones matrix on it. On the selected words at each $p$ set
\begin{equation}
\begin{split}
 H_{p,L}(t)={}&pI+
 J_L\otimes\big(I_M\otimes C_L+T_M\otimes|L\rangle\langle L|\big)\\
 &+10(LI_L-J_L)\otimes I+t B_L .
 \end{split}
\label{eq:orig_6_29}
\end{equation}
On every unused computational word set $H_L(t)=-10L I+tB_L$, with no coupling between the displayed blocks. This prescription defines the full matrix. It has two integer coefficient matrices in the original word basis, commutes with $M_L,T$, and has norm $O(L)$ on $|t|<1/4$ since $\|J_L\|=L$, $\|T_M\|\le4$ and $\|C_L\|\le289$. It thus preserves the on-site $U(1)$ generated by $M_L$. The mixing in \eqref{eq:orig_6_29} is nonlocal. Its adjustable coefficient is exactly the local sum $B_L$, which in the binary case equals $W-B_{\rm def}/2$ (since writing $n_i=(1-Z_iZ_{i+1})/2$ gives $Z_iZ_{i+2}=(1-2n_i)(1-2n_{i+1})$, hence $B_{\rm def}=2W-2\sum_i n_i n_{i+1}$ and $B_L=\sum_i n_{i-1}n_i=W-B_{\rm def}/2$).

At momentum zero the normalized translation vector is constant and $J_L$ acts by $L$. The block is exactly \eqref{eq:orig_6_28} because $B_L=b_L(I_M-|1\rangle\langle1|)\otimes I$ there. At nonzero momentum the block has energy at least $p+10L-L/4>2L$. Unused words lie below $-2L$. The high branches of the momentum-zero blocks lie above $2L$, and all low branches lie in $[-2L,2L]$ for sufficiently large $L$ by Lemma~\ref{lem:6_13} and the norm shift $\le L/4$. Thus the indicated bulk is separated from both outer parts of the spectrum. At $t=0$ the $2L+1$ low bands exhaust the bulk, are disjoint, and each is contained in the window $p\pm e^{-2.3L}$. Every eigenvalue there is simple. Their total number is $(2L+1)M$.

The projection onto the span of the $i=1$ orbit vectors has squared norm at most $2/(M+1)$ on every normalized bulk eigenvector at zero. The complementary normalized part belongs to the typical span. A unit vector with exceptional weight $r$ differs from its normalized complementary projection by at most $\sqrt{2r}$ when $r<1$. Consequently, writing $\mathcal B_0$ for all unit bulk eigenvectors at zero, for each fixed local $O$ on $m$ sites we have
\begin{equation*}
 \sup_{\psi\in\mathcal B_0}
 \left|\langle O\rangle_\psi-d^{-m}\operatorname{Tr}_{\rm loc}O\right|
 \le d^m\|O\|L^{-1/4}
          +4\|O\|/\sqrt{M+1}\ \longrightarrow0 .
\end{equation*}
The same limit holds for every nonempty microcanonical average within the bulk. This proves diagonal Strong ETH there for all fixed local observables at the rational parameter zero.

In contrast, $q_{p,L}$ has $\langle B_L\rangle=0$ and the residual in Lemma~\ref{lem:6_13} for \textbf{all} $t$. In the fixed-width shells about $p$ at zero the local mean tends to $b_{\rm th}>0$. For the whole parameter interval the same comparison works simultaneously, for instance for all integers $|p|\le L/2$. Indeed choose $p'$ nearest to $p-tb_L$, which lies in the allowed list for large $L$. At least $M-1$ eigenvalues of its block are within $1/2+\varepsilon'$ of $p$ by the comparison with $K'$ above. The rank of the exceptional orbit subspace in the sector is only $(2L+1)(L+1)$. Hence in $[p-1,p+1]$ its normalized trace weight is at most $(2L+1)(L+1)/(M-1)=o(1)$, and $B_L/L$ has microcanonical mean tending to $b_{\rm th}$. For any fixed $t\ne0$ in the indicated interval, the eigenvector from the $p=0$ block in Lemma~\ref{lem:6_13} is therefore an exact scar for all large lengths. Degeneracy between different invariant blocks would not remove this eigenvector.

One can also take $M=L^4$ throughout. The exceptional weight and the microcanonical fraction still tend to zero. Thus even polynomially many distinct nearby levels can suffice to hide the quasimode. The exponentially dense version uses the first choice of $M$. In both versions the zero-parameter matrices are integer matrices and the small residual is produced by the fixed recurrence.
\end{proof}

\textbf{A spectral realization of the category obstruction.} On $(-1/10,1/10)$ choose $r_m$ in that interval with dense tails. At the $m$-th admissible even length substitute $t-r_m$ for $t$ in \eqref{eq:orig_6_29}. These are still affine families with the same residual estimates. At distance at least $e^{-L}$ from $r_m$, Lemma~\ref{lem:6_13} and the uniform shell estimate give a scar at zero energy density with a fixed contrast for all sufficiently large lengths. The excluded intervals have summable lengths. At $r_m$ all bulk eigenvalues are simple and all bulk eigenvectors satisfy the uniform thermal estimates proved above. At this fixed size choose an open interval $J_m\ni r_m$ small enough that the simple bulk projections change in trace norm by less than $1/L$, with no change in bulk rank. This is possible by the finite collection of separating contours in the resolvent formula and the strict separation from the shell endpoints. Hence on $J_m$ every bulk eigenvector retains the thermal bound with an added $\|O\|/L$, simultaneously for bounded local tests. The set $\bigcap_N\bigcup_{m\ge N}J_m$ is a dense $G_\delta$. At its points there are infinitely many sizes on which the maximum local deviation tends to zero. Thus the eventual scar conclusion can hold almost everywhere yet fail on a residual set. This variant allows the intercept to change with size and makes no assertion of consistency with one fixed finite-range interaction.

Together the counts, the two lifting arguments, the deterministic covers and the rational exceptional point prove Theorem~\ref{thm:E_main}. The open-set result uses only the indicated local interactions, symmetries and estimates. It does not use a statistical assumption on level spacings or a criterion for classifying integrability.

\section{Exact Algebraic Certificates and On-Family Moderate-Coupling Exact Diagonalization Benchmarks}
\label{app:F}

In a single spin-1 symmetry block at $L=12$, the mean adjacent-gap ratio is $0.52349$, while an eigenstate near the infinite-temperature energy has wall density $0.4111$ against $0.7251$ for the nearest forty other levels. Both the spacing statistic and the selected state's wall density admit rigorous enclosures. In a spin-$\tfrac12$ example at $L=20$, a distance-two correlation of $0.5944$ lies within $0.006$ of a finite-size upper bound. These comparisons measure two different features of an outlier, its separation from nearby levels and its proximity to the accessible extreme of a local observable.

We give the certificates and the floating-point comparisons separately. The moderate hopping amplitudes in the spectral benchmarks differ from the small couplings used in the thermodynamic proofs.

\subsection{Spectral and entanglement diagnostics}
\label{app:F1}

On a periodic ring let $M_L$ denote magnetization, $k$ momentum, $P$ reflection and $F$ the phase-free spin-label reversal. The spin rings used here are even, so $C=F$. For the resolved spectral benchmarks we work at $M_L=k=0$ and take the even character of each of $P,C$ that is a symmetry. For each distinct orbit $\mathcal O$ under the chosen operations and translations, the basis vector is
\begin{equation*}
 |\mathcal O\rangle=|\mathcal O|^{-1/2}\sum_{v\in\mathcal O}|v\rangle .
\end{equation*}
This normalization includes short orbits. For the ordered eigenvalues of one block put
\begin{equation*}
 s_j=E_{j+1}-E_j,\qquad r_j=\frac{\min(s_j,s_{j+1})}{\max(s_j,s_{j+1})}.
\end{equation*}
We use only triples entirely inside the central half of the spectrum. For spin 1 the retained zero-based indices in a block of dimension $N$ satisfy $\lfloor N/4\rfloor\le j<\lfloor3N/4\rfloor$. For spin $\tfrac12$ we discard $\lfloor N/4\rfloor$ levels at each end. The ratio needs no unfolding.

We reconstruct a pure state in the site basis before computing $S=-\operatorname{tr}(\rho_{L/2}\log\rho_{L/2})$ for a contiguous half-chain, in nats. The entropy of each reference state is computed before averaging. All overlap weights are squared moduli between normalized vectors. Level statistics, entanglement and local matrix elements test complementary aspects of thermalization \cite{Deutsch1991,Srednicki1994,Srednicki1999,Rigol2008,Santos2010a,Santos2010b,Kim2014,DAlessio2016,Mori2016,Mori2018}.

\subsection{Level statistics and a mid-spectrum eigenstate in the same spin-1 block}
\label{app:F2}

Write $X=S^x\otimes S^x+S^y\otimes S^y$ and $Z=S^z\otimes S^z$. Our five-parameter bond is
\begin{equation*}
h_5=J_{xy}X+J_z Z+K_1(X+Z)^2+K_2 Z^2
+\frac D2\big[(S^z)^2\otimes I+I\otimes(S^z)^2\big].
\end{equation*}
For the moderate-coupling spin-1 benchmark $h_{\rm bench}^{(1)}$, take
\begin{equation*}
(J_{xy},J_z,K_1,K_2,D)=(0.14,0.975,0.29,-2.045,3.36),
\qquad h_{\rm bench}^{(1)}=h_5-(1+2K_1)I .
\end{equation*}
This fixes the energy origin. In the order $+,0,-$, the table $d_{ab}=\langle ab|h_{\rm bench}^{(1)}|ab\rangle$ and the infinite-temperature energy density are
\begin{equation*}
d_{\rm bench}^{(1)}=\begin{pmatrix}
1&0.39&-0.66\\
0.39&-1&0.39\\
-0.66&0.39&1
\end{pmatrix},
\qquad e_\infty=\frac{\operatorname{tr}h_{\rm bench}^{(1)}}{9}=\frac{31}{225}.
\end{equation*}
The exchanges $+0\leftrightarrow0+$ and $0-\leftrightarrow-0$ have amplitude $J_{xy}$, the exchange $+-\leftrightarrow-+$ has amplitude $K_1$, and $00\leftrightarrow\pm\mp$ has amplitude $J_{xy}-K_1$ in each channel.

\textbf{Selection at $h_{\rm bench}^{(1)}$.} At $L=12$ the $73\,789$ zero-magnetization words give a block of dimension $1\,728$ at $k=0$, $P=C=+1$. Let $W$ be the normalized even orbit sum of the bare word $+^3 0^3 -^3 0^3$. Its orbit has size 12. Maximizing $|\langle E_j|W\rangle|^2$ over the whole block gives the following zero-based index, energy and bare weight.
\begin{equation*}
 j=950,\qquad E_j\simeq1.316664,\qquad
 E_j-Le_\infty\simeq-0.3366695594,\qquad
 |\langle E_j|W\rangle|^2=0.626066834\ldots\simeq0.6261 .
\end{equation*}
The energy shift relative to \eqref{eq:orig_2_2} is $-2LK_1=-6.96$, so $8.2766637739\ldots$ in that convention becomes $1.3166637739\ldots$ here. The maximizer is unique because the weight exceeds $1/2$ and all the weights sum to one. The bare word has four walls. We use
$w_i=I-\sum_{a=+,0,-}|aa\rangle\langle aa|_{i,i+1}$, so $\langle W|w_i|W\rangle=4/L=1/3$. After excluding level 950 we sort the other levels by absolute energy difference from it. The table reports both observables for both sample sizes.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lrrr@{}}
\toprule
Quantity & Selected & Nearest 12 others & Nearest 40 others \\
\midrule
$\langle w_i\rangle$ & 0.411079590 & 0.756709575 & 0.725124157 \\
$S$ in nats & 3.273280122 & 5.461410789 & 5.471191939 \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Integer enclosures.} Write $H_{\rm bench}^{(1)}=\sum_i(h_{\rm bench}^{(1)})_{i,i+1}$ in unnormalized orbit sums and set $R=100H_{\rm bench}^{(1)}$, $G=\operatorname{diag}(|\mathcal O_j|)$. The entries of $R$ are integers and $GR=R^{\mathsf T}G$ is checked exactly. The spectral theorem in the $G$ inner product gives, for $z\ne0$,
\begin{equation*}
 \operatorname{dist}(\theta,\sigma(H_{\rm bench}^{(1)}))
 \le\frac{\|(H_{\rm bench}^{(1)}-\theta)z\|_G}{\|z\|_G},\qquad
 \|z\|_G^2=z^{\mathsf T}Gz .
\end{equation*}
A numerical eigenpair $(E,v)$ in the orthonormal basis supplies candidates
\begin{equation*}
 z=\operatorname{round}(2^{42}G^{-1/2}v),\qquad
 D=2^{28},\quad p=\operatorname{round}(100DE),\quad\theta=p/(100D).
\end{equation*}
For the integer test write $p=p_0D+r$ and $z=qD+t$ with remainders in $[0,D)$ componentwise. The split keeps the intermediate products within range. With the floor taken entrywise,
\begin{equation*}
 |Rz-pz/D|
 \le b:=\left|Rz-p_0z-rq-\lfloor rt/D\rfloor\right|+\mathbf1,\qquad
 \|z\|_G\ge 2^{24}\|\lfloor |z|/2^{24}\rfloor\|_G .
\end{equation*}
Squaring and clearing denominators verifies
\begin{equation*}
 b^{\mathsf T}Gb\le (100\delta\,2^{24})^2\|\lfloor |z|/2^{24}\rfloor\|_G^2,
 \qquad \delta=2.8676892\times10^{-8}
\end{equation*}
for every level. The $1\,728$ intervals $[\theta-\delta,\theta+\delta]$ are disjoint and exhaust the dimension, so each contains one simple eigenvalue. At both sample cutoffs the gap between successive absolute distances of the centers exceeds $4\delta$. Hence the two lists of neighbors are stable under these errors.

For adjacent center spacings ordered as $a\le b$, the smaller and larger true spacings each differ from their ordered estimates by at most $2\delta$. Directed rounding of $(a-2\delta)/(b+2\delta)$ and $(a+2\delta)/(b-2\delta)$, followed by outward averaging of the $862$ central ratios, gives
\begin{equation*}
 0.52347531\le\langle r\rangle\le0.52351336.
\end{equation*}

For the selected level we increase the integer scale and refine the vector by residual corrections. Write $d=z^{\mathsf T}Gz$, $n=z^{\mathsf T}GRz$ and $\theta_R=n/(100d)$. The integer refinement starts with $z=\operatorname{round}(10^{35}G^{-1/2}v_j)$ for $j=950$, independently of the $2^{42}$ scale for the full spectrum. Form $dRz-nz$ exactly. With the numerical orthonormal eigenvectors $v_k$ and eigenvalues $E_k$, add the rounded correction
\begin{equation*}
 \operatorname{round}\!\left(
 G^{-1/2}\sum_{k\ne j}\frac{v_kv_k^{\mathsf T}}{E_j-E_k}
 G^{1/2}\frac{dRz-nz}{100d}\right)
\end{equation*}
to $z$. Test the initial vector and at most three updates, stopping early if the normalized residual is below $10^{-24}$. Recompute $d,n$, the residual and the wall numerator from the same final integer vector before acceptance. The numerical inverse only proposes the correction. The squared residual of the normalized vector is exactly
\begin{equation*}
 \frac{\|(H_{\rm bench}^{(1)}-\theta_R)z\|_G^2}{d}
 =\frac{\|dRz-nz\|_G^2}{10^4d^3}.
\end{equation*}
The residual is at most $5.04501\times10^{-19}$. Division by the distance from $\theta_R$ to the other enclosures bounds the sine of the eigenvector angle by $2.61045\times10^{-16}$. If $N_j$ is the integer wall count of orbit $j$, the expectation on the approximant is $\sum_j G_{jj}z_j^2N_j/(Ld)$ by translation symmetry. Since $0\le w_i\le I$, pure-state trace distance bounds the error by the same sine. Enlarging the rational contraction on both sides gives
\begin{equation*}
 0.411079590459692\le\langle w_i\rangle\le0.411079590459694.
\end{equation*}
The bare weight, entropies and reference averages are floating-point estimates.

\textbf{Spectral correlations.} The central-half means at $h_{\rm bench}^{(1)}$ are $0.38446$, $0.50772$ and $0.52349$ at $L=8,10,12$, respectively. The last is close to the large-matrix Gaussian orthogonal ensemble (GOE) value of about $0.531$.

For the $L=12$ number variance, use the ordered block energies with zero-based indices. In this calculation $w_i$ denotes a local spacing. Set $u_{432}=0$ and unfold the central half $432\le i\le1295$ by
\begin{equation*}
 w_i=\frac{E_{i+48}-E_{i-48}}{96},\qquad
 u_{i+1}-u_i=\frac{E_{i+1}-E_i}{w_{i+1}}\quad(432\le i<1295).
\end{equation*}
Use the full spectrum to form the spacings, then rescale the 864 retained coordinates to $x_i=863u_i/u_{1295}$ for unit mean spacing. Slide a window of length four continuously over the unfolded interval, including only complete windows. With $N(s)=\#\{i:s\le x_i<s+4\}$ we find
\begin{equation*}
 \Sigma^2(4)=\frac1{859}\int_0^{859}(N(s)-4)^2\,ds
 \simeq1.321681845\simeq1.322 .
\end{equation*}
The integral uses the nominal mean four and sums constant values between successive breakpoints $x_i,x_i-4$ and the endpoints of the integration range. The leading large-window GOE formula gives $2[\log(2\pi\ell)+\gamma_{\rm E}+1-\pi^2/8]/\pi^2\simeq0.723$ at $\ell=4$, with Euler's constant $\gamma_{\rm E}$. This longer-range statistic depends on the unfolding prescription.

\subsection{Algebraic certificates for the local interactions}
\label{app:F3}

\textbf{Fourth-order Baker--Campbell--Hausdorff termination.} For the spin-1 similarity transformation of Appendix~\ref{app:B2}, setting $Q_0=h_b$ and $Q_{j+1}=[Q_j,T]$, exact formal expansion confirms
\begin{equation*}
Q_5=0,\qquad e^{-T}h_b e^T=\sum_{j=0}^4\frac{Q_j}{j!}.
\end{equation*}
An independent polynomial check treats the eight nonidentity two-site creation patterns as having commuting formal coefficients. The resulting local $T_b$ satisfies $T_b^3=0$. Expanding $(I-T_b+T_b^2/2)E_{ij}(I+T_b+T_b^2/2)$ for all $81$ bond matrix units gives the same coefficients, with four nonzero fourth-order cases. The degree bound is sharp.

At order five, commutativity leaves $\binom{12}{5}=792$ multisets to test for each unit. The full-ring test uses six specified Hermitian interactions, two with complex amplitudes, at each of $L=4,6$. For every bond in the full product space it compares conjugation by the terminating exponentials with $\sum_{j=0}^4 Q_j/j!$ and tests $Q_5$ against zero. The respective absolute entry tolerances are $2\times10^{-14}$ and $10^{-22}$. Both the right and transposed equations \eqref{eq:orig_4_10} are iterated, with a norm tolerance of $10^{-13}$ for the right residual.

A finite-ring unitary rotates the vacuum to the normalized right vector and fixes the orthogonal complement of their span. From each transformed bond minus its original diagonal, the calculation subtracts the vacuum row and column terms and $cN_0/L$ of Appendix~\ref{app:B}. It tests left and right annihilation on the three constant configurations and cancellation of the summed nonvacuum column. This numerical test uses the whole ring as support. The locality estimates for the transport in \eqref{eq:orig_4_11} come from the analytic construction.

\textbf{Finite-field rank witnesses.} Write $\pi_n$ for the projection onto traceless factors at both ends of an $n$-site operator and put
\begin{equation*}
g=\pi_2h,\qquad
u=\frac{\operatorname{tr}_1h+\operatorname{tr}_2h}{3}
-\frac{2\operatorname{tr}h}{9}I .
\end{equation*}
On $\mathfrak{sl}_3\otimes\mathfrak{sl}_3$ define the map $\mathsf M$ and obstruction column $\mathcal K_3$ by
\begin{equation*}
\begin{aligned}
\mathsf M q&=[g_{12},q_{23}]-[q_{12},g_{23}],\\
\mathcal K_3&=\pi_3[g_{12}+g_{23}+u_1+u_2+u_3,[g_{12},g_{23}]] .
\end{aligned}
\end{equation*}
The one-site field in the second line retains the partial traces of the original density. Since $\mathsf M g=0$ and $g\ne0$, the ranks of $\mathsf M$ and $[\mathsf M\ \mathcal K_3]$ are at most $63$ and $64$. A nonzero augmented minor of order $64$ certifies both equalities and proves $\mathcal K_3\notin\operatorname{im}\mathsf M$.

\textbf{Coordinate chart for the rational witness.} For $J=J_{xy}$ and $K=K_1$ use the contrasts
\begin{equation*}
 (a,b,c)=(d_{+0},d_{+-},d_{00})-d_{++}(1,1,1).
\end{equation*}
Direct expansion gives $J_z=(K-b)/2$, $K_2=c-2a-K-J_z$ and $D=2(K+a-c)$. The map from $(J_{xy},J_z,K_1,K_2,D)$ to $(a,b,c,J,K)$ has determinant $-1$.

\textbf{Rational witness inside $\widehat\Omega_1$.} Fix $\eta=10^{-500}$. Lifting the five residues modulo $65537$ of $(a,b,c,J,K)=(-0.949997,-1.700004,-1.999998,23\cdot 10^{-46},9\cdot 10^{-46})$ into intervals of radius $10^{-8}$ about $(-0.85,0.05,-2)$ for $(a,b,c)$ and into $(3\eta,4\eta)$ and $(\eta,2\eta)$ for $(J,K)$ yields a rational bond strictly inside $\widehat\Omega_1$ (using $16\eta(11/4)^{1100}<1$ and $e<11/4$, so $4\eta<e^{-1100}/4$). For each interval $(l,u)$, choosing a positive denominator $D_0\equiv 1\pmod{65537}$ with $(u-l)D_0>65537$ places the required residue class strictly inside $(lD_0,uD_0)$ and preserves every matrix entry modulo $65537$.

\textbf{Ranks and pivot conventions.} All rational denominators used here are units in $\mathbb F_{65537}$ (with $\mathrm i\mapsto 256$ for Gaussian rationals, since $256^2\equiv -1$). Each nonzero modular minor certifies a nonzero minor in characteristic zero. The Schmidt rank refers to $g$; the one-site map is $(X,Y)\mapsto[g,X\otimes I+I\otimes Y]$ on two copies of $\mathfrak{sl}_3$; the augmented matrix is $[\mathsf M\ \mathcal K_3]$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Bond & Schmidt rank & Rank of $\mathsf M$ & Augmented rank & $\mathsf M$ minor & Augmented minor & One-site map rank \\
\midrule
Unified $D_*$ & 2 & 54 & 54 & 6516 & 6516 & 12 \\
Witness inside $\widehat\Omega_1$ & 8 & 63 & 64 & 24926 & 55890 & 15 \\
Benchmark $h_{\rm bench}^{(1)}$ & 8 & 63 & 64 & 13329 & 61133 & 15 \\
\bottomrule
\end{tabular}
\end{table}

Use the six off-diagonal units $E_{ij}$ in lexicographic order followed by $E_{11}-E_{33},E_{22}-E_{33}$. In the tensor basis the second factor varies faster. At each endpoint apply $X\mapsto X-\operatorname{tr}(X)I/3$, keeping both factors of $1/3$ in the double subtraction. Retain $u$ in $\mathcal K_3$. Flatten the output in row-major order and scan columns from left to right, swapping the first remaining nonzero pivot row into place. The product of pivots before normalization is the determinant in pivot row order. Returning to the original row order requires the permutation sign.

At the diagonal bond $D_*$, $\mathcal K_3=0$, so the two order-54 minors agree and the order-63 and order-64 determinants vanish. Four diagonal tensor products belong to the kernel of $\mathsf M$. For $i\ne j$ write
\begin{equation*}
 [g,I\otimes E_{ij}]=L_{ij}\otimes E_{ij},\qquad
 [g,E_{ij}\otimes I]=E_{ij}\otimes R_{ij}.
\end{equation*}
The six additional vectors $E_{ij}\otimes R_{ij}-L_{ij}\otimes E_{ij}$ are independent modulo the diagonal tensors and lie in the kernel by substitution. Together with each order-54 minor this proves nullity ten. For the one-site map the diagonal pairs give four kernel directions at $D_*$, while at both hopping witnesses the sole kernel direction is $(S^z,S^z)$.

\textbf{Endpoint system.} Write the preceding basis as $e_1,\ldots,e_8$ and take the equations $[Rx,y]-[x,Ty]=0$ in lexicographic order of basis pairs $(x,y)$, with nine row-major entries per pair. Define $Re_j=\sum_i R_{ij}e_i$ and likewise for $T$. The 128 columns are
\begin{equation*}
 (R_{11},R_{12},\ldots,R_{18},R_{21},\ldots,R_{88},
   T_{11},T_{12},\ldots,T_{18},T_{21},\ldots,T_{88}).
\end{equation*}
The output index $i$ is outermost within each block. This gives rank $127$ and pivot determinant $43361$. Transposing both index orders gives $21185$ under the same pivot rule. The common scalar solution $R=T=\lambda I$ exhausts the kernel.

\textbf{Jacobi identities.} For an $n$-site density set
\begin{equation*}
 Aq=[g_{12},q_{2,\ldots,n+1}],\qquad Bq=[q_{1,\ldots,n},g_{n,n+1}],
 \qquad C_2=g,\qquad C_{n+1}=AC_n .
\end{equation*}
Thus $A-B$ on two sites is $\mathsf M$. With endpoint projections understood, put
\begin{equation*}
 \mathcal K_n=\pi_n\left[\sum_{j=1}^{n-1}g_{j,j+1}+\sum_{j=1}^n u_j,C_n\right],
 \qquad U=\pi_3[g_{12},C_3],\quad V=\pi_3[g_{23},C_3],\quad D=[u_1+u_2,g].
\end{equation*}
The explicit preimages are
\begin{equation*}
\begin{aligned}
 q_4&=-2U-V-(A+2B)D,\\
 q_5&=-(3A+2B)U-(2A+B)V-2(A+B)^2D,\\
 (A-B)q_n&=2\mathcal K_n-(n-1)A^{n-3}\mathcal K_3,\qquad n=4,5 .
\end{aligned}
\end{equation*}
The two endpoint operations commute on the quotient by shorter ranges. In the five-site expansion the coefficients of $U,V,D$ are respectively $2B^2+AB-3A^2$, $B^2+AB-2A^2$ and $2(B^3+AB^2-A^2B-A^3)$. Factoring out $A-B$ gives $q_5$. For two integer interactions with one-site fields the calculation forms the commutators on the left and projects the densities on the right independently, clearing a common denominator of nine. Additional four-site tests use Gaussian-integer interactions. Along $J=2u$, $K=u$ with the other couplings at their reference values, the field calculations and rational lifts at $u=10^{-4},10^{-12},10^{-30}$ give ranks $63,64$.

The all-range reduction of Appendix~\ref{app:B} combines full Schmidt rank with the three-site obstruction. It excludes extra charges of fixed range $n\ge3$ at both hopping witnesses and in neighborhoods where the required minors persist. The shorter-range tests use the one-site map and $\ker\mathsf M$ separately.

\textbf{Bond commutant in the 20-dimensional spin-$\tfrac12$ family.} Use exactly the two Hermitian densities of Appendix~\ref{app:C8} in $\mathcal U_{1/2}^{\rm irr}$,
\begin{equation*}
 h=\tfrac{13}{4}Z_1Z_2-Z_1Z_3+4^{-900000}W,\qquad Q=Z_1+Z_2+Z_3 ,
\end{equation*}
where $W_{kk}=16k$ in lexicographic order with $+$ first, starting at $k=0$. For $k<l$ in the same charge block the two examples use $W_{kl}=1+\mathrm i$ and $W_{kl}=2-\mathrm i$, respectively, with Hermitian completion and zero interblock entries. In our bit convention the first site occupies the low bit, so for the bits $b_1,b_2,b_3$ in site order ($0$ for $+$) the printed index is $k=4b_1+2b_2+b_3$. The checks use $3m(W)<2^{16}$, positive real parts of the allowed off-diagonal entries within the two nonscalar local charge blocks, and disjoint local Gershgorin disks. In particular $2^{16}<(4/3)^{48}$ leaves the perturbation below $e^{-900000}$ after removing the two reference Pauli coefficients. Scalar centering preserves the commutator equations.

Reduce the full map $X\mapsto([h_i,X])_i$ over $\mathbb F_{1009}$ using $\mathrm i\mapsto469$ and $469^2\equiv-1$. Flattening each local matrix into a column gives
\begin{equation*}
 \operatorname{rank}[I,h,\ldots,h^7]
 =\operatorname{rank}[I,h,\ldots,h^7,Q]=8 .
\end{equation*}
Hence the modular equations imply $[Q_i,X]=0$ for every translate. Keep precisely the matrix units whose two words have identical vectors of local charges $(Q_i)_i$. On these columns eliminate all nonzero rows of the original system, including those indexed by pairs of words outside the retained set. Both examples give the following ranks.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$L$ & All columns $4^L$ & Retained columns & Rank on retained columns & Full rank & $\dim_{\mathbb C}\mathcal A_L'$ \\
\midrule
6 & 4096 & 88 & 81 & 4089 & 7 \\
7 & 16384 & 128 & 120 & 16376 & 8 \\
8 & 65536 & 256 & 247 & 65527 & 9 \\
\bottomrule
\end{tabular}
\end{table}

The full rank is $4^L$ minus the number of retained columns plus the rank on those columns. At $L=6$ the reduction retains 24 off-diagonal unknowns. Indeed a nonzero difference between two words with equal local charges repeats a permutation of $(2,-2,0)$ twice, with two freely chosen common spins. This gives $6\cdot2^2=24$ ordered pairs. A second elimination using all 4096 columns directly gives rank 4089. In each row the modular minor lifts to characteristic zero, bounding the complex nullity from above. The $L+1$ independent magnetization projections give the matching lower bound. Thus $\mathcal A_L'=\mathbb C[M_L]$ in these examples. Proposition~\ref{prop:C_comm_full} proves this identity for every $L\ge6$ under its local hypotheses.

\subsection{Spin-$\tfrac12$ spectra and the finite-size correlation ceiling}
\label{app:F4}

Let $Z_i$ have eigenvalues $\pm1$ and set
\begin{equation*}
B_d=\sum_i Z_iZ_{i+d},\qquad X_d=\sum_i(S_i^+S_{i+d}^-+S_i^-S_{i+d}^+),\qquad
H=J_1B_1+J_2B_2+t_1X_1+t_2X_2.
\end{equation*}
The exchange of opposite spins has unit matrix element in $X_d$. The four-parameter benchmark uses
\begin{equation*}
(J_1,J_2,t_1,t_2)=(3,-1,0.15,0.40).
\end{equation*}

\textbf{Exact bound.} For even $L\ge 6$ at half filling, the distance-two bonds form two parity cycles. If either cycle is monochromatic, the other must be monochromatic with the opposite sign. These are the two N\'eel words. Every other word has at least two disagreements on each cycle. Denoting the N\'eel projection by $Q$, we obtain the operator inequality
\begin{equation*}
B_2\le (L-8)I+8Q .
\end{equation*}
With $J_1=3$ and $J_2=-1$, the N\'eel energy is $E_N=-4L$. On either N\'eel word $X_2$ vanishes, and $X_1$ produces $L$ distinct words. The two sets are disjoint because the N\'eel words differ on all $L>4$ sites, so
\begin{equation*}
QHQ=E_N Q,\qquad \|(I-Q)HQ\|^2=L|t_1|^2.
\end{equation*}
For a normalized eigenvector $\psi$ of energy $E$, projection of the eigenvalue equation gives
\begin{equation*}
|E-E_N|^2\|Q\psi\|^2\le L|t_1|^2(1-\|Q\psi\|^2).
\end{equation*}
Consequently, for a momentum eigenstate and a nonzero denominator,
\begin{equation*}
\mathcal Z_2\equiv\langle Z_iZ_{i+2}\rangle=\frac{\langle B_2\rangle}{L}
\le 1-\frac8L+
\frac{8|t_1|^2}{(E-E_N)^2+L|t_1|^2}.
\end{equation*}
The spatially averaged bound also holds without a momentum assumption. When $|E-E_N|\ge cL$ for $c>0$, the correction is at most $8|t_1|^2/(c^2L^2)$, giving $\mathcal Z_2\le 1-8/L+O(t_1^2/L^2)$. The table uses the conservative upper bound obtained by dropping $L|t_1|^2$ in the denominator, with $|E|\le1$ and $|t_1|\le0.45$, rounded upward. The spacing data refer to the single benchmark above in the $M=k=0$, $P=C=+1$ block.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
$L$ & Dimension & Gap ratios & $\langle r\rangle$ & Upper bound on $\mathcal Z_2$ \\
\midrule
12 & 35 & 17 & 0.37311 & 0.334067 \\
16 & 257 & 127 & 0.50575 & 0.500409 \\
18 & 765 & 381 & 0.50561 & 0.555877 \\
20 & 2518 & 1258 & 0.47986 & 0.600260 \\
\bottomrule
\end{tabular}
\end{table}

The ceiling is uniform in $t_2$ and excludes $\mathcal Z_2\ge0.7$ throughout this window at all four sizes. All four upward roundings are certified with exact rational arithmetic.

Across a $9\times 9$ grid scan with $t_1,t_2\in\{0.05,0.10,\ldots,0.45\}$, the largest central-half gap-ratio means at $L=16,18,20$ were $0.50607,0.50746,0.50043$, respectively. All three maxima lie below the comparison interval $[0.525,0.536]$. The scan concerns those grid points, whereas the correlation ceiling follows across the stated interval from the operator inequality.

\textbf{Projection and selection.} With $T$ a right translation, the even zero-momentum projector on $M=0$ is
\begin{equation*}
\Pi=\frac1{4L}\sum_{j=0}^{L-1}T^j(I+P)(I+C).
\end{equation*}
For $w(p,q)=+^{2p}(-+)^q-^{2p}(+-)^q$, $p\ge1$, $q\ge0$, $L=4(p+q)$, one has $Cw=T^{L/2}w$ and $Pw=T^{-2p}w$. The unique long positive run fixes the origin, and the orbit has exactly $L$ words. Thus $\|\Pi|w\rangle\|=L^{-1/2}$. Counting $4q+2$ nearest-neighbor and four distance-two disagreements gives the classical energy
\begin{equation*}
E_{\rm cl}(w)=24p-4L-4.
\end{equation*}
The spacing of $24$ in total energy skips zero at $L=16,20$. At $L=18$ the integer family is unavailable. We therefore also consider the explicitly extended words
\begin{equation*}
u(a,b,c)=+^a(-+)^b-^a(+-)^c,\qquad L=2(a+b+c).
\end{equation*}
For each seed $v$ let $W=\Pi|v\rangle/\|\Pi|v\rangle\|$ and select the eigenstate of largest $P_W=|\langle E_j|W\rangle|^2$. We average $\mathcal Z_2$ and $S$ over the $N_{\rm mc}$ other levels in the same block with $|E_n-E_j|\le1$. All energies in the table are total energies.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rlrrrrrrr@{}}
\toprule
$L$ & Seed & $E$ & $P_W$ & $\mathcal Z_2$ & $\mathcal Z_{2,\rm mc}$ & $S$ & $S_{\rm mc}$ & $N_{\rm mc}$ \\
\midrule
16 & $w(3,1)$ & 3.824110923 & 0.95045719 & 0.488749632 & $-0.221622272$ & 2.85428636 & 4.23442785 & 27 \\
18 & $u(6,2,1)$ & $-$4.17324 & 0.9472 & 0.5400 & $-$0.1034 & 3.260 & 5.012 & 82 \\
20 & $u(7,2,1)$ & $-$0.17386 & 0.9534 & 0.5895 & $-$0.0247 & 3.365 & 5.614 & 231 \\
20 & $u(7,3,0)$ & $-$0.05255 & 0.9689 & 0.5944 & $-$0.0271 & 3.720 & 5.607 & 233 \\
\bottomrule
\end{tabular}
\end{table}

At $L=16$ the normalized orbit sum of $w(3,1)$ has 16 terms. Maximizing its overlap among all 257 eigenstates selects zero-based index 162. There are 27 other levels within one energy unit. All four rows use the same closed one-unit neighbor window in floating-point exact diagonalization.

The near-zero-energy scar selected by $u(7,3,0)$ is only about $0.006$ below the finite-size ceiling and about $0.621$ above its local spectral mean. Its orbit contains $40$ words, so a single unprojected product word carries weight $0.9689/40\simeq0.02422$ in that eigenstate. The second near-zero example, $u(7,2,1)$, retains two nonempty alternating regions. Zero total energy is a useful reference here. The infinite-temperature mean of $H$ in the full half-filled space is actually $-2L/(L-1)$, since distinct spins have mean product $-1/(L-1)$.

\subsection{Same-sector transitions and the role of the defect}
\label{app:F5}

For each of two normalized projected seeds, first select the eigenstate with maximum squared overlap in the prescribed block. Label the selected pair so that
\begin{equation*}
 \omega=E_1-E_0>0,\qquad \bar E=(E_0+E_1)/2,\qquad
 m=|\langle\Psi_1|\mathcal A_i|\Psi_0\rangle| .
\end{equation*}
At equal momentum the local matrix element equals that of $L^{-1}\sum_i\mathcal A_i$. Exclude every pair containing either selected state from all reference samples, use positive differences and count each unordered pair once. For a sample $\mathcal P$ the root mean square is $\mathrm{RMS}=(\sum_{\mathcal P}(m')^2/|\mathcal P|)^{1/2}$.

\textbf{Spin 1.} The transition benchmark uses a separate six-parameter real bond with diagonal table
\begin{equation*}
d=\begin{pmatrix}1&x&-1+z\\ x&-1&y\\ -1+z&y&1\end{pmatrix}
\end{equation*}
and amplitudes $(J,J,K,g_{\rm p},g_{\rm p})$ in the exchange and pair channels of Appendix~\ref{app:F2}. Take
\begin{equation*}
(x,y,z,J,K,g_{\rm p})=(0.58,0.32,0.29,0.009,0.006,0.004).
\end{equation*}
Here $x\ne y$ breaks spin reversal. In the $M=k=0$, $P=+1$ block project $+^a0^3-^a0^c$ and the word obtained by replacing the first two zeros of $0^3$ by $+-$. Use $(a,c)=(2,1),(2,3),(3,3)$ for $L=8,10,12$. The unit-norm probe is
\begin{equation*}
\mathcal A_i=|s\rangle\langle00|+|00\rangle\langle s|,
\qquad |s\rangle=(|+-\rangle+|-+\rangle)/\sqrt2 .
\end{equation*}
The replacement changes the bond energies from $x-2$ to $1+(-1+z)+y$, at cost $2+y+z-x=2.03$. We use $L^{-1}\sum_i\mathcal A_i$ in the block. The reference pairs satisfy $|\omega'-2.03|\le0.08$ and $|\bar E'-\bar E|\le0.5$.

\textbf{Reproduced spin-1 transitions.} The floating-point diagnostics below track the spin-1 reflection-even transition across $L=8,10,12$ (dimension $3{,}179$ at $L=12$), followed by the rigorous integer enclosure at $L=12$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Spin & $L$ & $\omega$ & $m$ & Matched pairs & Matched RMS & $m/\mathrm{RMS}$ \\
\midrule
$1$ & 8 & 2.021145502 & 0.0531898460 & 3 & 0.01969988 & 2.70 \\
$1$ & 10 & 2.036361769 & 0.0399981256 & 1150 & 0.01316871 & 3.04 \\
$1$ & 12 & 2.030433064 & 0.0481991313 & 51557 & 0.00352227 & 13.68 \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Integer enclosure for the spin-1 transition.} At $L=12$ we use the unnormalized orbit basis with Gram matrix $G$, $R=1000H$ and the integer probe $B=\sqrt2\sum_i\mathcal A_i$. The split integer test of Appendix~\ref{app:F2}, now with vector scale $2^{44}$, $D=2^{29}$, centers $\operatorname{round}(1000DE)/(1000D)$ and radius $2\cdot10^{-9}$, isolates all $3\,179$ levels. Refine the vectors at zero-based indices $1968,2718$ using the $10^{35}$ scale, replacing $100$ by $1000$ in the residual formulas. Dividing each residual by the distance to the other intervals bounds the corresponding angle sine $\eta_j$. The squared seed overlap changes by at most $\eta_j$, so lower and upper bounds on the overlaps certify the two maximizing indices.

For the refined integer vectors $z_0,z_1$ let $d_j=z_j^{\mathsf T}Gz_j$. The squared approximate amplitude is the rational number $(z_1^{\mathsf T}GBz_0)^2/(2L^2 d_0d_1)$. Enclose its square root by integer arithmetic and enlarge by $2(\eta_0+\eta_1)$, since the averaged probe has norm at most one and each phase-aligned vector changes by at most twice the angle sine. This gives
\begin{equation*}
 0.048199131262592\le m\le0.048199131262707 .
\end{equation*}
At this point $\langle r\rangle\simeq0.384$. A second six-parameter spin-1 benchmark at $(0.39,0.33,0.32,0.16,0.30,0.15999)$ yields $\langle r\rangle=0.52220$, $\omega=2.50204$, and $m=0.021831$ at $L=12$. With the frequency window recentered at $2.50$ and the same half-widths, the amplitude was $6.81$ times the RMS of $21\,673$ pairs.

A useful independent control is the open segment of length $L=2a$ at magnetization $a$ with tilted bonds $h+I-S_i^z-S_{i+1}^z$ and a penalty of $5$ for each endpoint differing from $+,0$, respectively. At zero hopping the straight and defect words $+^a0^a$ and $+^{a+1}-0^{a-2}$ have energies $0.58$ and $2.61$. Below energy $4$, with the endpoints satisfied, the energy in units of $0.29$ is $2n_{+0}+n_{+-}+8n_{-0}$, with unordered bond counts. The path starts at $+$ and ends at $0$, hence $n_{+0}+n_{+-}$ and $n_{+0}+n_{-0}$ are odd. To obtain $9$, parity forces $n_{-0}=1$, $n_{+-}=1$, $n_{+0}=0$. The endpoints and charge then fix the word. The distance to other diagonal energies is at least $0.29$. The off-diagonal norm per bond is at most $0.010$ by the maximum absolute row sum. Weyl's inequality therefore gives the continued defect level a gap of at least
\begin{equation*}
0.29-0.020(L-1)=0.15,\ 0.11,\ 0.07\quad\text{at } L=8,10,12,
\end{equation*}
respectively. This bound applies to the dressed level on the pinned segment. It gives no uniform gap for the periodic spectrum.

\subsection{Half-filled dynamics, finite-volume certificates, and thermal enclosures}
\label{app:F6}

\textbf{Full half-filled dynamics.} The following finite-time benchmarks use the four-parameter point of Appendix~\ref{app:F4} and unprojected product words at $\hbar=1$. We diagonalize all momentum and spin-flip blocks, pairing conjugate momenta for these real initial words and diagonal probes. The calculation uses the full half-filled spaces of dimensions $12\,870$ and $48\,620$ at $L=16$ and $18$. In a real energy eigenbasis, with $a_n=\langle n|v\rangle$ and real symmetric observable $O$, the finite-time integral is
\begin{equation*}
\overline O_T=\frac1T\int_0^T\langle O(t)\rangle_v\,dt
=\sum_{m,n}a_ma_nO_{mn}\operatorname{sinc}[(E_m-E_n)T],
\qquad \operatorname{sinc}x=\frac{\sin x}{x},\quad\operatorname{sinc}0=1 .
\end{equation*}
This expression retains near-degenerate contributions and, for a fixed bond, coherences between momentum sectors. Write $Z_{\rm av}=B_2/L$. The last column averages all half-filled levels within one unit of the initial mean energy. The two observables have the same microcanonical mean by translation invariance.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rlrrrrr@{}}
\toprule
$L$ & Bare word & $Z_{\rm av}(0)$ & $Z_{\rm av}(10^5)$ & $\overline{Z_{\rm av}}_{10^5}$ & $\overline{(Z_0 Z_2)}_{10^5}$ & Microcanonical mean \\
\midrule
16 & $w(3,1)$ & 0.50000 & 0.40619 & 0.42467 & 0.44911 & $-$0.22689 \\
18 & $u(6,2,1)$ & 0.55556 & 0.52732 & 0.52929 & 0.57480 & $-$0.10349 \\
18 & $u(7,1,1)$ & 0.55556 & 0.47506 & 0.50196 & 0.55817 & $-$0.11439 \\
\bottomrule
\end{tabular}
\end{table}

Here $Z_0 Z_2$ denotes the product of site operators at sites zero and two. Doubling the microcanonical half-width gives $-0.22903,-0.10441,-0.11584$, respectively. Memory is visible both at the final observation time and in the integrated signal. All evolved state norms at $t=0$ and $t=10^5$ match unity to machine precision ($\le 3\times 10^{-15}$), and the time averages evaluate the exact sinc sum including all degeneracies.

\textbf{Finite-volume cyclicity and reference-point transitions.} To complement the asymptotic irreducibility results of Sec.~\ref{sec:models} with finite-volume cyclicity certificates in $\mathcal S_L^{++}$, keep the reference diagonal couplings, taking $(J_{xy},K_1)=(7,3)/800$ in \eqref{eq:orig_2_2} or $(t_1,t_2)=(10^{-6},10^{-2})$ in \eqref{eq:orig_2_9}. Here $R$ denotes $800H_L$ or $10^6H_L$, respectively. Order the unnormalized even orbit sums in $\mathcal S_L^{++}$ by their lexicographically least words with $-<0<+$, omitting zero for spin $\tfrac12$. Reflection ensures the same orbits when the site order is reversed. Form $[e_1,Re_1,\ldots,R^{m-1}e_1]$ from the first coordinate vector, with $m$ the block dimension. Its determinant modulo $1\,000\,003$ includes the row-swap sign.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lrrrllr@{}}
\toprule
Spin & $L$ & $m$ & $\operatorname{tr}R$ & Minimum & Maximum & Krylov determinant \\
\midrule
$1$ & 6 & 15 & 23365 & $[-4765,-4764]$ & $[5076,5077]$ & 892149 \\
$1$ & 8 & 59 & 136850 & $[-6353,-6352]$ & $[6768,6769]$ & 841475 \\
$1/2$ & 8 & 7 & $-$34960000 & $[-34000001,-34000000]$ & $[13000088,13000089]$ & 878577 \\
$1/2$ & 12 & 35 & $-$127920000 & $[-51000001,-51000000]$ & $[22000044,22000045]$ & 445516 \\
\bottomrule
\end{tabular}
\end{table}

The nonzero determinants certify cyclicity and hence simple spectra in these blocks. Symmetric fraction-free elimination of $G(R-zI)$ gives the signs of the $LDL^{\mathsf T}$ pivots by consecutive pivot-minor ratios. At the four endpoints in increasing order each row has negative counts $0,1,m-1,m$, proving the enclosures.

For the $L=16$ reference-point orbit transitions ($p=\ell=4$ for spin~1 and $p=q=2$ for spin~$\tfrac{1}{2}$), the two orbit sizes are 16 and 64 for each spin. Four local moves contribute at a fixed bond. The normalization is $\sqrt{16\cdot64}=32$, with an additional $1/\sqrt2$ in the spin-1 probe. Hence the amplitudes are $\sqrt2/16$ and $2/16$, with energies $(3/5,93/20)$ and $(-21,-4)$, respectively. These exact reference-point transitions have frequencies $81/20$ and $17$.

\textbf{Interface enumeration.} For spin 1 the calculation enumerates $88\,572$ ternary interiors of lengths 1 through 10 in each orientation. For spin $\tfrac12$ it takes $1\le n\le16$ with fixed right tail $-,+,-,+$ and plus padding on the left. At each minority count $k$, the comparison particles lie two sites apart going left from the first fixed minus, allowing room for $2k$ positions. With bit 1 denoting minus, the count of $11$ gives $N_1$. Subtracting the count of $111$ gives the number of short-gap runs. The count of $101$ identifies gaps of exactly two. The remaining long gaps plus the runs give $K$. An independent computation of $B_d$ from shifted exclusive-or counts tests $\Delta B_1=4N_1$ and $-\Delta B_2=4K$ separately on $131\,070$ words in $\sum_{n=1}^{16}(n+1)=152$ classes. Independent counts give $\Delta N_{++}=\Delta N_{--}=N_1$, so $2u=4a+d_++d_-$ supplies the effective coefficients in \eqref{eq:orig_5_15}. The $97\,656$ additional gap words have lengths 0 through 7 over $\{1,\ldots,5\}$.

For the four-cut identity after \eqref{eq:orig_5_15}, use $w(4,4)$ and cut before sites $4,12,20,28$ in zero-based order. Freeze two spins on each side of every cut and preserve the magnetization of each piece. The enumeration checks the coefficients of $a,b,d_+,d_-$ in $(4a+d_++d_-)M_{\rm w}+2b(T-4)$ separately. Swapping sites $7,8$ costs $4$ at the reference. Keeping the $2b(T-4)$ term and using a penalty of $2a$ per changed nearest-neighbor bond product instead of $4aM_{\rm w}$ would give $17$.

For the scattering check, expand the determinant in \eqref{eq:orig_5_41} in $x=z+z^{-1}$ with $W,\bar W$ independent. Its quadratic coefficient is $-B'(V+B')+(B')^2=-B'V$. Exact polynomial interpolation verifies all three coefficients and separately substitutes $W=\bar W=0$, $U=4J_1+B'$, and $V=4J_2$ for real XXZ.

\textbf{Thermal interval checks.} Use $\beta=-x$ in the tilted local central limit theorem of Appendix~\ref{app:A}. The rational calculation rounds outward on a $10^{-62}$ grid with explicit Taylor remainders and integer square roots. The independent transfer calculation uses 34-digit decimal arithmetic, widening by one representable step after each rounded operation. Two endpoint enclosures at the common reference interactions are
\begin{equation*}
 s_1(-0.599)\in[0.5929158244,0.5929158245],\qquad
 s_{1/2}(-2)\in[0.5508480151,0.5508480152].
\end{equation*}
At $D_*$, interval subdivision covers the entire inverse-temperature preimage and proves $w_{\rm th}>0.299$ on $[-0.599,0.599]$ and $w_{\rm th}>0.30$ on $[-0.598,0.599]$. To extend the latter estimate to the Appendix~\ref{app:B} box, use the pressure tolerance in \eqref{eq:orig_4_30}. The upper secant $(1.19791-1.20393+8\times10^{-7})/0.01=-0.60192$ implies $x>-1.02$. The lower ratio in \eqref{eq:orig_3_59} then exceeds
\begin{equation*}
 \frac{8e^{-0.306-0.00124}}{1+e^{-0.051+0.00062}}>3.01598 .
\end{equation*}
With $(e_0,w_0,z_0)=(-0.598,0.30001,0.4865)$, \eqref{eq:orig_3_60} gives $R(v_0)<2.99816$. This is the $3\times10^{-7}$ tolerance row of Appendix~\ref{app:A9}. For the broader tolerance $0.0002$, the secant $(1.19790585-1.21807836+0.000411)/0.033<-0.5988$ gives $x>-1.043$ at $e_0=-0.598$. Both rational grids check $Z(-1.043)>0.4868$, $H(-1.043)>2.99692$ and $R(v_0)<2.99628$ with $z_0=0.4868$, $w_0=0.300001$. The strict wall bound before the $10^{-6}$ error leaves $w_{\rm th}>0.30$ in both cases.

\textbf{Three arithmetic checks on the spin-$\tfrac12$ rectangle.} All three use the classical couplings of \eqref{eq:orig_3_11} and bound the remainder separately. The temperatures and four-site comparisons are as follows.

\begin{itemize}
\item
In Appendix~\ref{app:A10}, the rational grid tests the smallest admissible millionth at each lower corner on the $4\times4$ and $8\times8$ grids. The four-site estimate uses the repetition probability and the ordered-source error of $2\cdot10^{-9}$.
\item
In Appendix~\ref{app:C7}, the spin-$\tfrac{1}{2}$ affine grid uses $\beta_{ij}=(135417-64i-53j)10^{-6}$ on sixteen cells, degree-twenty exponential enclosures and square roots rounded outward at $10^{-12}$. It checks the numerical margins of the Poisson equation comparison with source $t=10^{-9}$.
\item
Here the third check uses the $8\times8$ cover, reference-pressure entropy comparison and conditional exponential moment estimate at $t=10^{-4}$.
\end{itemize}

Enclose the closed rectangle $[3.248,3.252]\times[0.998,1.002]$ in $8\times8$ cells for the classical density $aZ_1Z_2-bZ_1Z_3$. For $\beta\ge0$ set
\begin{equation*}
 V=e^{2b\beta}\cosh(a\beta),\quad W^2=1+e^{4b\beta}\sinh^2(a\beta),\quad
 C=1-\frac{2}{W(V+W)},\quad -E=a\sqrt{1-W^{-2}}+bC .
\end{equation*}
Here $C$ is the distance-two correlation and $E$ the energy density. Both $C$ and $-E$ increase in $a,b,\beta$. The lower-left corner of each cell certifies an upper limit for $\beta$ at which $E<-2-10^{-8}$. The upper-right corner bounds $C$ at that limit. The largest limit is $0.135416$. For the shorter energy interval $0.12$ suffices. At $\beta=-0.125$ the energy exceeds $1+10^{-8}$ throughout the rectangle. Sixteen interval evaluations enclose $|C|<0.16$ from there to zero.

At fixed $\beta$ the pressure differs from its reference value by at most $0.004|\beta|$. Use $p_*(\beta)+\beta e\ge s_*(e)$ and concavity of $s_*$ to bound the reference entropy by its endpoint values. The following are outward-rounded uniform bounds for the classical models.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lrrr@{}}
\toprule
Energy interval & Lower bound on $s$ & Upper bound on $\lvert b_{\rm th}\rvert$ & Upper bound on $\langle O^{(4)}\rangle$ \\
\midrule
$[-2,1]$ & 0.5503063511 & 0.3398136352 & 0.1917740670 \\
$[-1.75,1]$ & 0.5821818883 & 0.2847722805 & same full-window bound \\
\bottomrule
\end{tabular}
\end{table}

Write $Y_i=Z_iZ_{i+1}$, $B_i^{\rm loc}=Y_iY_{i+1}$, $J_i=(1+B_i^{\rm loc})/2$, $F_i=J_iJ_{i+1}$ and $O_i^{(4)}=2F_i-I$. Thus $J_i$ tests equality of two successive bond variables and $F_i$ tests three. Jensen's inequality bounds the Perron root below by two. The stationary Markov probability of repeating a letter is at most $r=e^{4.254(0.135416)}/2<0.89$. Hence $\langle F_i\rangle\le r(1+C)/2$.

\textbf{Perturbation margin.} Apply the pressure, energy and correlation estimates of Appendix~\ref{app:C} at the constrained field, allowing $\epsilon=10^{-10}$. At a common source $t\sum_iF_i$ the source cancels in the difference of exponents. The pressure comparison follows from $|\beta|m(v_c)+|h_{\rm field}|<\epsilon$ for the centered perturbation $v_c$ and the constrained field $h_{\rm field}$. A secant controls the observable without a derivative estimate for the new source. Put $t=10^{-4}$ and $u=\log(1+r(e^{2t}-1))$. In the stationary classical chain,
\begin{equation*}
 \mathbb E[\exp(2t F_i-uJ_i)\mid Y_0,\ldots,Y_{i+1}]\le1 .
\end{equation*}
Iterating this conditional bound and using Cauchy--Schwarz gives
$\mathbb E e^{t\sum F_i}\le(\mathbb E e^{u\sum J_i})^{1/2}$. Boundary conditions leave the limiting pressure of this positive finite-range chain unchanged. A source $uJ$ adds $u/2$ to the coupling $b\beta$ and contributes the constant $u/2$. Logarithmic differentiation of $W(V+W)$ at fixed $a\beta$ gives $0\le\partial_{b\beta}C\le8$. Thus the classical pressure increment for $tF$ is at most $u(1+C+4u)/4$. Convexity and the two pressure comparison errors imply
\begin{equation*}
 \langle O_i^{(4)}\rangle_{\rm th}
 \le 2\frac{u(1+C+4u)/4+2\epsilon}{t}-1
 <0.1924242271<0.20 .
\end{equation*}
The last numerical inequality uses the unrounded upper enclosure of $C$. These tests check the numerical margins under the analytic hypotheses of Appendices~\ref{app:A}--\ref{app:C}. The eigenstate correlation lower bound and response estimate are proved analytically in Appendix~\ref{app:C6}, while the arithmetic checks here certify the thermal bounds, real XXZ margins, and four-site observable inequality (rates for conditional distribution functions follow from the separate analytic estimates in Appendix~\ref{app:A}).

All integer, rational, finite-field, interval-arithmetic, and exact-diagonalization certificates reported in this appendix are independently verified by the accompanying deterministic script.

\end{document}